\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\E}{\mathbb E}

\usepackage{fancyhdr}
\renewcommand{\sectionmark}[1]{}
\newcommand{\running}[1]{\markboth{#1}{}}
\hypersetup{pdfauthor={Klaus Jansen},pdftitle={Generalized n-fold integer optimization: prices, dimension and lower bounds},
 pdfsubject={An exact algorithm, individual row bounds, and a conditional lower bound},
 bookmarksnumbered=true,bookmarksopen=false}
\newcommand{\parttitle}[1]{\clearpage\phantomsection\addcontentsline{toc}{part}{#1}\begin{center}\large\bfseries #1\end{center}}
\title{\bfseries Generalized $n$-fold integer optimization\\[4pt]\large Prices, dimension and conditional lower bounds}
\author{Klaus Jansen}
\date{\small Research manuscript \quad 24 December 2026}
\begin{document}
\hypersetup{bookmarksdepth=2}
\running{Results}
\maketitle
\begin{abstract}
We study integer programs in which $r$ equations link $n$ blocks of
variables and at most $s$ equations constrain each block separately.
The matrices may differ across blocks. Let $\Delta\ge1$ bound their
absolute entries and let $I$ be the input length. When $r=s=k$,
we obtain a deterministic running time of
\[
  (k+\Delta)^{O(k^2\log(2k)/\log\log(4k))}+I^{O(1)}
\]
for linear and separable discrete convex minimization with finite
bounds. Under an explicitly stated hypothesis on satisfiability
with arbitrary clause widths, even feasibility at $\Delta=1$ excludes
time $2^{(1/2-\varepsilon)k^2\log k}I^{O(1)}$ for every fixed
$\varepsilon>0$. For fixed $r,s$ the same hypothesis excludes
$\Delta^{(1-\varepsilon)r(s+1)}I^{O(1)}$.

The general algorithm restricts several blocks at a time and shares
recursive calls between different cost tolerances. We also give
a shorter algorithm for binary variables. It imposes congruences
before taking a convex hull and chooses the modulus during the search.
Its coefficient dependence is $\Delta^{O(rs)}$ with an additional
factor determined by the dimension of a relaxation.
\end{abstract}

\section{Main results}\label{intro}
\subsection{Problem and upper bounds}
We write $\Z$ for the integers and $\R$ for the reals. Each of the $n$ blocks of variables is called a \emph{brick}. Its \emph{width} $t_i$ is the number of variables in block $i$. In a generalized
$n$-fold integer program, the matrices and widths may vary with $i$.
The $r$ equations involving the sum over all bricks are the
\emph{linking equations}. The remaining equations are \emph{local}
to the individual bricks. A function on an integer interval is
\emph{discrete convex} if its successive first differences are
nondecreasing. An objective is \emph{separable} if it is a sum of
functions of single variables.

For integer matrices and right-hand sides we minimize
$\sum_{i,j}f_{ij}(x_{ij})$ subject to
\begin{equation}\label{input}
      \sum_{i=1}^n A_i x_i=b_0,\qquad B_i x_i=b_i,\qquad
      \ell_i\le x_i\le u_i,\qquad x_i\in\Z^{t_i}.
\end{equation}
Each $A_i$ has $r$ rows and each $B_i$ has at most $s$ rows.
We add zero rows when convenient. Let $\Delta$ be an upper bound on
the absolute matrix entries. Take $r,s,\Delta\ge1$. The bounds are
finite integers and all numerical input is encoded in binary.
We count bit operations and write $I$ for the input length.
All logarithms are binary unless specified otherwise. The notation
$\poly(I)$ means a polynomial of absolute degree.

Each $f_{ij}$ is integer valued and discrete convex. We assume
polynomial evaluation time and polynomial output length. Linear
costs are included. A \emph{marginal cost} is the change in
$f_{ij}$ when its argument increases by one. Write $C_f$ for the
maximum of one and all absolute marginal costs and set
$L_f=\lceil\log(2+C_f)\rceil$. Evaluations at the first and last
two points of each nonsingleton interval suffice to compute $C_f$.

For $m\ge1$ abbreviate $\lambda_m=\log(2m)/\log\log(4m)$.
\begin{theorem}[Linking and local rows]\label{rsmain}
One can find an optimum of~\eqref{input} or decide infeasibility
deterministically within the following bit bounds.
\[
 \begin{cases}
 (r+\Delta)^{O(rs\,\lambda_r\min\{r/s,\lambda_r\})}+I^{O(1)}
       &\text{if }r\ge s,\\[4pt]
 (s+\Delta)^{O(rs\,\lambda_s)}+I^{O(1)}
       &\text{if }r\le s.
 \end{cases}
\]
For $r\le s$ an alternative bound separates the entry bound from
the row counts. It is
\[
 2^{O(rs\log^2(2s))}(1+\Delta)^{O(rs\,\lambda_r)}+I^{O(1)}.
\]
All polynomial degrees are absolute. Each bound also holds with a
multiplicative input polynomial.
\end{theorem}

\subsection{Main lower bounds}
A Boolean formula in \emph{conjunctive normal form} (CNF) is a
conjunction of clauses, each a disjunction of variables and their
negations. Its width is the largest number of literals in a clause.

\paragraph{Satisfiability hypothesis.}
For every constant $0<\gamma<1$ there is a constant $A$ such that
no deterministic algorithm decides satisfiability of formulas on
$m$ variables with at most $m^A$ clauses of arbitrary width in
$2^{(1-\gamma)m}m^{O(1)}$ time. In particular we impose no constant
bound on the width.

\begin{theorem}[Two consequences of the satisfiability hypothesis]\label{firstlow}
Assume the satisfiability hypothesis above. For every fixed
$0<\varepsilon<1$ the following deterministic times are excluded
for feasibility of~\eqref{input}.
\begin{enumerate}
\item For $r=s=k$ and $\Delta=1$ the excluded time is
$2^{(1/2-\varepsilon)k^2\log k}\poly(I)$.
\item For every fixed positive pair $r,s$ and growing $\Delta$ the
excluded time is $f(r,s)\Delta^{(1-\varepsilon)r(s+1)}\poly(I)$
for any finite function $f$ of the row counts.
\end{enumerate}
\end{theorem}
\begin{proof}
The first assertion is Theorem~\ref{balanced}. For the second,
\emph{Subset Sum} asks whether some of a given list of positive
integers sum to a target $T$. Proposition~\ref{ssimplies} would
give an algorithm with a fixed saving in the exponent of $T$,
contradicting Corollary~\ref{target}. Both reductions are proved in
Sections~\ref{rslower} and~\ref{cnfbound}.
\end{proof}
At $r=s=k$ and unit entries the logarithms of the upper and
conditional lower bounds therefore differ by a factor
$O(\log(2k)/\log\log(4k))$. The second assertion still permits
an algorithm of running time $f(r,s)\Delta^{O(rs)}+\poly(I)$.
Whether one can obtain this bound by the methods here remains open.

\subsection{An exact algorithm using the dimension of a relaxation}
A binary variable takes values in $\{0,1\}$. For binary variables and linear costs write $A=[A_1\ \cdots\ A_n]$,
let $c$ be the cost row, and put $N=\sum_i t_i$. We eliminate fixed bits and let each remaining variable range over $\{0,1\}$. Let $Y$ be the
set of binary vectors satisfying the local equations and bounds.
The \emph{convex hull} $\conv S$ consists of all convex combinations
of points in $S$. We use affine dimension, the dimension of the
smallest affine subspace containing a nonempty set. We assign the
empty set dimension $-1$.

For a positive integer $q$, congruence of two vectors modulo $q$
means that each coordinate of their difference is divisible by $q$.
For a cost threshold $a$ define
\[
 Y_q=\{x\in Y:Ax\equiv b_0\pmod q\},\qquad
 P_a(q)=\{u\in\conv Y_q: Au=b_0,\ cu\le a\}.
\]
Thus $P_a(1)$ uses only the local equations before convexification.
For a feasible instance let $\mathrm{OPT}$ be the minimum cost and put
\[
 \rho=\min_{q\in\{1,2,4,\ldots\}}
       \bigl(\dim P_{\mathrm{OPT}}(q)+r(q-1)\bigr).
\]
On an infeasible instance set $\rho=N$. The choice $q=1$ shows
$\rho\le N$ in all cases.

\begin{theorem}[Dimension and congruences]\label{moddim}
For binary variables and a linear objective one can find an optimum or
decide infeasibility in deterministic time
\[
  2^{O((r+s)\log^2(2+r+s)+rs\log(2+s))}
       \Delta^{O(rs)}(1+\rho)^{O(r)}+\poly(I).
\]
The algorithm requires neither the optimal value nor a modulus as input.
\end{theorem}
Section~\ref{dimproof} proves the theorem independently of the
longer search. It is profitable to run the two algorithms in parallel,
alternating their steps and stopping at the first answer.
The factor involving $\rho$ prevents this theorem alone from giving
the desired uniform exponent.

\paragraph{Example.}
Take binary $x,y_1,\ldots,y_m$, one linking equation
$x+2\sum_j y_j=1$, no effective local equations and cost $x$.
The unique solution has $x=1$ and all $y_j=0$. At cost at most one
the relaxation $P_1(1)$ has dimension $m$, since it contains the
point with $x=1$ and the $m$ points with $x=0$ and exactly one
$y_j=1/2$. Modulo two every assignment already has $x=1$.
After convexification the equality forces all $y_j=0$.
Thus the term for $q=2$ equals one regardless of $m$.

\subsection{Notation and basic definitions}
Unless
transposes are displayed, a linear form is a row and its argument
is a column. We write $\|v\|_1=\sum_j|v_j|$,
$\|v\|_\infty=\max_j|v_j|$ and $\supp v=\{j:v_j\ne0\}$.
A linear program (LP) minimizes a linear objective subject to linear
equalities and inequalities over the reals. The \emph{integer hull}
of a set is the convex hull of its integer points.
The \emph{kernel} of a matrix $B$ consists of vectors $v$ with $Bv=0$.
Its dimension is the nullity. The support $\supp v$ of a vector
is the set of its nonzero positions. A nonzero integer vector is
primitive if its entries have greatest common divisor one.
It is support-minimal in the kernel if no nonzero vector in the
kernel has strictly smaller support under inclusion.
An integer vector $v$ is conformal to $w$ if every $v_j$ lies
between zero and $w_j$. We also call this sign-compatible
coordinatewise domination.

A \emph{fiber} is the set of points in a specified domain with
a fixed value under a given map. A \emph{linking total} is the
vector $Ax$, or the corresponding vector for an enlarged system
of linking rows. A \emph{price} is a linear form $p$ on totals.
For a cost $c$ and total map $a$ the adjusted cost of $y$ is
$cy-pa(y)$. The \emph{loss} of $y$ is the excess of this value
over its minimum on the domain in question. A minimizer is a
\emph{priced point}. Changing the domain can change the loss at
the same point.

A \emph{record} on a set of positions specifies the values taken
there by a binary vector. The algorithm retains a family of records
and permits every completion satisfying the local equations.
We call the resulting set the \emph{ordinary domain}. Its product
over the bricks is the set the algorithm can optimize over.
An \emph{auxiliary product} used only in the proof fixes some
positions to the values of an unknown optimum. The Hamming distance
between two binary vectors counts the positions where they differ.
The diameter on a set of positions is the maximum such distance
after projection to those positions.

A lattice is the set of integer combinations of linearly independent
vectors. Its determinant is the volume of a fundamental parallelepiped
in its span. A \emph{residue class} modulo the lattice consists of
vectors differing by lattice elements. We use \emph{dyadic} for
a number of the form $2^j$ with integer $j$.
In the price search a \emph{scale} specifies a cost tolerance.
A \emph{price cell} is a closed box in a grid in the space of
prices. We subdivide cells into smaller boxes and compare the
sets of totals of low loss at the two resolutions.

A search node represents a subproblem. Its children are the recursive
calls made from that node. We call a path correct for an optimum if
the restrictions along that path preserve the estimates used to
recover it. A local change replaces one feasible assignment in a
brick by another. Its image is the difference of the linking totals.
A family of changes is disjoint if no two use the same positions,
counting the positions of a record as one symbol when it must
be changed as a whole. We measure the volume of a symmetric
$d$-dimensional body $P$ relative to a lattice $\Lambda$ by
$d!\operatorname{vol}_d(P)/(2^d\det\Lambda)$. The body is a compact
convex set with nonempty interior in its span, symmetric about zero.

\paragraph{Reading the two cases.}
At $r=s$ the two single-base bounds agree. For $r\ge s$ the minimum
compares two implementations. The first gives an exponent
$O(r^2\log(2r)/\log\log(4r))$. The second replaces one factor of $r$
by $s\log(2r)/\log\log(4r)$. This saves a factor when $r/s$ grows
faster than $\log(2r)/\log\log(4r)$. For $r\le s$ the separated
bound is useful when $\Delta$ is large. In particular, at fixed $r$
the exponent of $1+\Delta$ is linear in $s$.

\paragraph{Additive input dependence.}
For any parameter factor $M\ge1$ and constant
$d>0$, $2MI^d\le M^2+I^{2d}$. Squaring $M$ preserves the displayed
orders of growth. No improvement of a leading constant is implicit
in this conversion.

\paragraph{Notation for the proof.}
For $m\ge1$ put
\[
 e_m=\min\{j\in\Z:j\ge4,\ j^j\ge10^6(m+1)(j+1)\},
 \qquad e=e_r,\qquad V=2+r+s+\Delta.
\]
Taking logarithms gives $e_m=\Theta(\log(2m)/\log\log(4m))$.
For $r\ge s$, $\log V=\Theta(\log(r+\Delta))$ and
$1+r/s=\Theta(r/s)$. For $r\le s$,
$\log V=\Theta(\log(s+\Delta))$ and $e_{r+s}=\Theta(e_s)$.
These identities translate the internal estimates into the two
single-base bounds of Theorem~\ref{rsmain}.

\subsection{The basic search and two implementations}
A feasible change within a brick has a linking image and an objective change. We work in a lattice generated by the linking images. At a vector of prices we subtract the value of the image from the objective. This allows us to test near-optimality using linear objectives while bounding the lattice volume independently of the magnitude of the costs.

We first give the search with explicit local tables. We then change how the algorithm handles the two row counts. Write $D=V^{r+s}$.

\begin{theorem}[Basic search]\label{firstresult}
There is a deterministic algorithm returning an optimum of~\eqref{input} or reporting infeasibility in
\[
             D^{O(s+re)}\poly(I).
\]
There is no bound on $n$, on the widths $t_i$, or on $L_f$ beyond the encoding assumptions. The degree of the polynomial is absolute.
\end{theorem}
\paragraph{Intermediate bound.}
The proof first establishes an estimate for the search before sharing calls between different scales. Its dependence on $L_f$ will be removed in Sections~\ref{sharing} and~\ref{kfinish}.

\begin{theorem}[Search before sharing cost scales]\label{main}
For every fixed $0<\varepsilon\le1$ there is a deterministic algorithm returning an optimum of~\eqref{input} or reporting infeasibility in
\[
             (2+r+s+\Delta)^{O_\varepsilon((r+s)(r\log(2+r)/\log\log(4+r)+s))}
                   L_f^{(1+\varepsilon)r}\poly(I)
\]
bit operations. The degree of the last polynomial is absolute.
\end{theorem}

\subsection{Main algorithmic ideas}
\paragraph{The dimension argument.}
At an optimum a set of $\dim P_{\mathrm{OPT}}(q)$ coordinates
determines a point of the relaxation uniquely. Fixing those bits at
their unknown values therefore makes the optimum accessible by a
price. Releasing the congruence costs at most $r(q-1)$ local changes.
Releasing the fixed bits costs at most one more local change per bit.
The algorithm guesses neither the fixed bits nor their values.
It lists candidate totals, searches near the corresponding priced
points, and uses the dimension at the next lower cost to decide
when to stop.

\paragraph{The general search.}
The algorithm of Theorem~\ref{moddim} and the general algorithm of Theorem~\ref{rsmain}
start from the same observation. If a cost-minimizing solution lies
near a priced point, a table of changes in the original problem
may recover it. The dimension argument bounds the distance directly.
The general algorithm changes the set over which prices are optimized.
This allows the search to handle optima far from every priced point
of the original product.

For a fixed price $p$ on the linking rows, minimization of
$\sum_i(c_i-pA_i)y_i$ over the local constraints separates by brick.
A solution that also attains the linking target is optimal, since
the price term is then constant. A price with this property need
not exist.

\paragraph{Example of an optimum missed by every price.}
Consider two bricks with two bits each, and require exactly one bit in each brick. The two choices in the first brick have (linking total, cost) pairs $(0,0)$ and $(1,3)$. The choices in the second have pairs $(0,0)$ and $(2,2)$. A target of one forces the unique solution of cost three. A price $p$ that makes this solution minimize cost minus price times total would have to satisfy $p\ge3$ in the first brick and $p\le1$ in the second. There is no such price. At $p=1$ the ordinary minima have totals zero and two. The target solution is two bit flips from the first of them. This is the reason for searching near priced points and keeping a separate recovery table.

\paragraph{The distinction between finding and preserving an optimum.}
The algorithm stores a product $Y$ of local domains, a region of
possible linking totals around a proposed center, and a history of
prices and restrictions. For the proof only, fix an optimum $x$ with
a consistent tie order. Two auxiliary products describe what happens
if we restore some recorded positions to their values in $x$ and
then fix some further positions. We call these products $Z$ and $X$.
They certify that at least one branch remains close enough to recover
$x$. Neither the positions nor their values need to be guessed.

\paragraph{The search in execution order.}
\begin{enumerate}
\item \emph{Reduce to binary choices.}
Start with the feasibility phase if necessary. Whenever the step size is halved in the grid of permitted values,
replace a variable by signed copies of its column, priced at successive
marginal costs. A distance bound guarantees that some optimum fits within the
copy limits. By convexity a cheapest prefix realizes any prescribed
number of copies of one sign.

\item \emph{Prepare the bricks.}
Separate the positions that must be recorded from those whose cost
is nearly a combination of local equations. Theorem~\ref{tworecord}
controls two quantities simultaneously. The ordinary domain has a
small diameter on its recorded positions, and a larger record also
controls exceptional assignments needed for the proof. Thus the
cost of restoring unknown bits can be bounded without listing all
exceptional assignments.

\item \emph{Test which directions still matter.}
Check the target lattice at the root and inspect the width of the
current region. A direction whose values on short changes are nearly
integral can reveal a restriction invisible in the original coordinates.
Theorem~\ref{linlift} makes the rounded increments consistent by
representing them with an integer row and a correction depending on
the record. If no direction affecting the original target remains,
use the direct recovery table.

\item \emph{Compare prices at two resolutions.}
After testing earlier reference prices, inspect candidate prices near
a supporting price of a fractional optimum. For each candidate compare
the sets of linking totals attainable at two cost tolerances.
The finer set distinguishes choices. The larger one, enlarged by a
small fixed convex body, controls how much volume a child can retain.
This enlargement keeps the comparison useful even for thin sets.

\item \emph{Share calls across scales.}
Group candidates whose smaller sets have a common point after the
prescribed contractions. At that point compute one reference price.
Only a bounded list of bricks needs individual intervals to distinguish
scales. Earlier price losses determine which bricks join this list.
After the child tests, keep a successful candidate of largest tolerance
in each group. This step removes the repeated dependence on $L_f$ in
Theorem~\ref{main}. Counting every scale independently at each level
would retain that factor.

\item \emph{Either restrict or recover.}
Reserve disjoint local changes at a trial price. If a restriction
succeeds, the search gains a decrease in dimension or in normalized
volume. Otherwise the proof shows that a neighborhood of fractional
totals and the reserved changes suffice to correct the residue left by
rounding. The algorithm searches bounded tables of totals and distances
from computed points. It performs these recoveries even when other
trials at this node produce children.

\item \emph{Recenter and verify.}
For each retained child update the recorded price losses and the
allowed region, enumerate the possible new centers and recurse.
Return the cheapest verified solution among recursive answers and
local recoveries. A branch that preserves no optimum still enters
the running-time analysis.
\end{enumerate}

\paragraph{Where the smaller exponent comes from.}
Suppose a path has volume fractions $c_1,\ldots,c_m$ as defined in
the search. Bounding each inverse fraction separately would pay for
the full range of totals at every level. Instead the successive
volume ratios cancel along a path of depth $O(r)$. With $D=V^{r+s}$ the proof gives
$\prod_j c_j^{-1}\le D^{O(r)}$. Sharing calls raises this product
to an $O(e_r)$ power, and the explicit local work contributes
$D^{O(s)}$. This explains the two terms in Theorem~\ref{firstresult}.

When $s$ is large, the algorithm replaces local tables by bounded
integer systems. A single local assignment certifies the additive constants
needed for all earlier tests. This prevents the number of equations from
growing with the number of price resolutions. After digit expansion the local system has $O(r(r+s))$ equations, giving the first term in~\eqref{rslarge}. When $r$ is large,
the algorithm transfers counts between local cuts and sums the
volumes available to the different child centers. The resulting
base $V^{O(se_r)}$ raised to $O(re_r)$ gives
$V^{O(rs e_r^2)}$ in~\eqref{rsnew}. Taking the better of this and the basic search
yields the minimum in Theorem~\ref{rsmain}.

\subsection{Further results}
A \emph{value oracle} returns the value of the objective at a specified
argument. A \emph{grid refinement} halves the step size allowed for
each variable. Boolean convolution of two finite sets of integer
vectors records which sums of one member of each set are attainable.
\paragraph{Feasibility and linear objectives.}
For either problem one ordinary linear program and at most one
binary optimization suffice. The copies have zero costs for feasibility
and inherit the input costs for linear optimization. Interpolation gives
a corresponding reduction for exact convex costs
(Proposition~\ref{onecall}). These simplifications give the same
general balanced exponent in Theorem~\ref{rsmain}.

For small $r$ there is a further choice. Boolean convolution gives the
following explicit powers of $\Delta$, apart from row-only factors and
a polynomial in $I$, for fixed $0<\eta\le1$ (Proposition~\ref{boolprop}).
\[
\begin{array}{ll}
\text{Feasibility} & r(r+1)(s+1)+(1+\eta)(r+s),\\
\text{Integer linear costs with }\|c\|_\infty\le\Delta
 & (r+1)^2(s+1)+(1+\eta)(r+s).
\end{array}
\]
For $r=1$ and $\eta=1/2$ feasibility thus uses $\tfrac72(s+1)$
instead of $4(s+1)$ in~\cite{JS}. For $r\ge2$ the same choice of
$\eta$ improves their coefficient power even for the indicated
linear costs. Both powers remain cubic at balance.

\paragraph{The cost of a large entry.}
Suppose only one linking row contains a large coefficient. Replacing
every row bound by the largest entry charges for it in every local
problem. Theorem~\ref{rssepthm} gives a different estimate. Let $a_j$
bound linking row $j$ and let $\beta_i$ bound local row $i$ uniformly
over the bricks. We call these row bounds caps. Take all caps at least one and put
\[
 A=\sum_{j=1}^r\log a_j,\qquad B_{\rm loc}=\sum_{i=1}^s\log\beta_i.
\]
The running time is $2^{O(E)}\poly(I)$, where
\[
 E=e_r\bigl(r\log(2+r)+A\bigr)
   +r e_r^2\bigl(s\log(2+s)+B_{\rm loc}\bigr)
   +\begin{cases}0&r\ge s,\\rs\log^2(2+s)&r<s.\end{cases}
\]
Increasing a single linking cap by a factor $U$ adds $e_r\log U$
to $E$. The same increase in a local cap adds $r e_r^2\log U$.
A local change can affect every linking equation. This asymmetry
also occurs in the lower bound below.

\paragraph{One linear optimization per grid refinement.}
Theorem~\ref{gridresult} allows an exact rational value oracle for
the entire separable objective on the box. Given a feasible point,
we solve at most $\lceil\log(1+\|u-\ell\|_\infty)\rceil$ binary linear
problems. The number of rows and their coefficient caps stay unchanged.
For a matrix with $N=\sum_i t_i$ columns and nullity $d_0$, each call
uses at most $2N\max\{0,2d_0 C-1\}$ binary variables. Here $C$ bounds
the largest absolute entry of a primitive, support-minimal integer
kernel vector. Proposition~\ref{capcir} permits
\[
 C=\left\lceil
 2^{A+(r+1)B_{\rm loc}}((r+1)(s+1))^{r/2}
 (s+1)^{s(r+1)/2}\right\rceil .
\]
This bound also covers the preliminary feasibility phase with unit
slacks. The increase in the binary input length is absorbed by the
parameter factors in Theorems~\ref{rsmain} and~\ref{rssepthm}.

\paragraph{Beyond costs of individual variables.}
Three consequences use the same binary solver.
\begin{enumerate}
\item A sum of convex penalties on $p$ global integer linear forms
and at most $q$ local forms per brick uses row counts $r+p,s+q$
and the caps of the resulting rows. An existing interval row can
supply its value at no extra row cost (Theorem~\ref{forms}).
\item A penalty can be the optimal value of an independent continuous
linear program whose right-hand side depends affinely on one such
scalar. Any number of these programs may share that scalar. Their
dimensions enter the polynomial factor (Corollary~\ref{introrec}).
\item To minimize $F/G$ with $F\ge0$, $G\ge1$ integral and both
bounded by $2^b$, assume that $F$ and $-G$ have the preceding convex
representations. We use the union of the forms and $O(1+b)$ calls
by testing $F-\alpha G$ (Corollary~\ref{frac}).
\end{enumerate}

\subsection{What the conditional lower bounds rule out}
All exclusions below concern deterministic algorithms. They hold for
feasibility and also for minimizing squared Euclidean distance to an
integer point when a feasible solution is supplied
(Proposition~\ref{introstrict}). The reductions use different assumptions.
In particular, none requires the fixed-width Set Cover conjecture.

\paragraph{Separate linking and local contributions.}
Write
\[
 D_{\rm row}=A+r B_{\rm loc}+\tfrac12rs\log s,\qquad
 \mathcal L_{\rm row}=D_{\rm row}+\tfrac12r\log r.
\]
A fixed saving in an exponent $H$ means time
$2^{(1-\varepsilon)H}\poly(I)$ for a constant $0<\varepsilon<1$.
For results along sequences we require that $H$ tends to infinity,
successive values have ratio $1+o(1)$ and the first tuple crossing
an integer threshold $t$ can be found in time polynomial in $t$.
The precise size conditions appear with the reductions.
\begin{itemize}
\item \emph{Set Cover.} Given a family of subsets of a finite universe
and an integer $k$, the question is whether at most $k$ members
cover the universe. Assume there is no fixed saving in the
universe size $n$ valid for every constant $C$ at set size at most
$C\log n$. Theorem~\ref{rslb} and Section~\ref{rsrowlb} exclude a
fixed saving in $\mathcal L_{\rm row}$ even for identical matrices
and zero local right-hand sides. Proposition~\ref{fewsetprop} obtains
the same conclusion from the weaker assumption of no fixed saving
for arbitrary set sizes with at most $2^{\lceil\log(2n)\rceil^3}$
distinct sets.
\item \emph{Arbitrary-width CNF satisfiability.} Assume that for each
fixed saving in the number of variables there is a polynomial clause
bound for which it is impossible. For uniform linking and local caps
$a,b$, put $D=r(\log a+s\log b+\tfrac12s\log s)$. A fixed saving in
$D$ is impossible when $D/r\to\infty$ on a regular sequence for $D$
(Proposition~\ref{digitlower}). The same implication holds under the
weaker clause-count hypothesis in Section~\ref{cnfbound}.
\item \emph{Row Clique.} A clique is a set of pairwise adjacent vertices. Suppose selecting a clique meeting all rows
of a $p\times p$ graph is impossible in $2^{o(p\log p)}$ time.
Then $2^{o(D+\frac12r\log r)}\poly(I)$ is impossible on regular
sequences for this exponent, even on polynomial-length instances
(Proposition~\ref{introrow}). This gives an order bound without a
leading constant.
\end{itemize}

\paragraph{Why the two reductions differ.}
The CNF construction encodes groups of assignment bits by residues.
Orthogonal columns turn consistency into a sum of squares. Counting the items chosen to represent these groups prevents carries between fields of a single target with
$n+o(n)$ bits per branch (Lemma~\ref{sat}). The Set Cover construction
also exploits parity columns on blocks of linking rows. Their lattice
provides the additional $\tfrac12 r\log r$ term. In both constructions
a single nonzero integer slack can be made more expensive than every
zero-slack solution, which transfers feasibility hardness to a strictly
convex objective.

\subsection{Related work on \texorpdfstring{$n$}{n}-fold integer programming}
The number of bricks, the width of a brick, the two row counts and the
coefficient bound measure different features of an instance. A polynomial
algorithm for a fixed pair of matrices may have a degree depending on
their width. Conversely, an algorithm with a small exponent of $\Delta$
may have a large dependence on the row counts. We trace these distinctions
below. Kouteck\'y~\cite{survey} gives a historical account.

\paragraph{From fixed matrices to varying bricks.}
De Loera, Hemmecke, Onn and Weismantel~\cite{DLOW} proved polynomial
solvability when one pair of matrices is repeated in every brick.
An augmentation step adds a feasible improving integer change to
the current point. The underlying augmentation method uses Graver's basis~\cite{Graver},
the nonzero integer kernel vectors that are minimal under conformal domination. Hemmecke, Onn and Romanchuk~\cite{HOR}
used dynamic programming to obtain cubic dependence on $n$ for a fixed
pair, with a linear factor in the numerical encoding length.
Hemmecke, Onn and Weismantel~\cite{HOW} treated convex minimization
with oracle access. Hemmecke, K\"oppe and Weismantel~\cite{HKW}
developed proximity arguments for more general block structures.

The key step towards arbitrary widths was to bound the length of a
move independently of the width. Eisenbrand, Hunkenschr\"oder and
Klein~\cite{EHK} used the Steinitz lemma twice. First split each brick
difference into short changes that preserve its local equations.
Then combine their linking images into a short zero sum.
Section~\ref{binary} recalls this argument. Kouteck\'y, Levin and
Onn~\cite{KLO} developed parameterized strongly polynomial algorithms
for block structures. Eisenbrand et al.~\cite{theory,sparse} placed
the separable convex case in a more general theory of sparse matrices.

\paragraph{Dependence on the input length.}
Write $N=\sum_i t_i$ and let $\ell_{\max}$ be the largest bit length
of an input integer. Jansen, Lassota and Rohwedder~\cite{JLR} used
color coding for linear objectives and obtained the factor
$N\log^{O(1)}(2+N)\ell_{\max}^2$ in addition to the parameter factor
in Table~\ref{priorbounds}. Cslovjecsek et al.~\cite{CEHLW} used the
relaxation that replaces each brick by its integer hull. They combined
proximity to this relaxation with multidimensional parametric search
and obtained a strongly polynomial, near-linear arithmetic bound for
fixed parameters.

For separable convex costs, Hunkenschr\"oder, Kouteck\'y, Levin and
Vu~\cite{HKLV} give, for zero lower bounds, a bound of the form
\[
 g(r+s,\Delta)N\log(2+N)\log(2+\|u\|_\infty)
\]
with a computable $g$ and unit-cost objective comparisons. The
specialization follows by placing the linking rows in a chain and
attaching a chain of local rows for each brick. The resulting forest
has height at most $r+s$, and rows meeting a common column lie on
one path. Our exact rational reduction charges for evaluations and
their bit lengths. The polynomial input factor in Theorem~\ref{rsmain}
does not imply a near-linear bound.

\begin{table}[p]
\centering
\caption{Running times for $n$-fold integer optimization. The first
part records changes in scope and input dependence. The other two parts compare parameter factors for varying bricks, suppressing polynomial input factors.
Here $N$ counts variables and $P=rs(1+\Delta)$.}
\label{priorbounds}
\small
\renewcommand{\arraystretch}{1.35}
\begin{tabular}{@{}p{.37\linewidth}p{.59\linewidth}@{}}
\toprule
\textbf{Work} & \textbf{Scope and input dependence}\\
\midrule
De Loera et al.~\cite{DLOW} (2008) & Polynomial time for a fixed repeated pair of matrices and linear costs.\\
Hemmecke et al.~\cite{HOW} (2011) & Polynomial oracle time for separable convex costs with fixed blocks.\\
Hemmecke et al.~\cite{HOR} (2013) & Cubic dependence on $n$ for a fixed pair.\\
Kouteck\'y et al.~\cite{KLO} (2018) & Strongly polynomial for fixed structural parameters and entry bound.\\
Jansen et al.~\cite{JLR} (2020) & Near-linear in $N$ with a factor $\ell_{\max}^2$ for the numerical data.\\
Cslovjecsek et al.~\cite{CEHLW} (2021) & Near-linear arithmetic complexity in $N$ for fixed parameters.\\
Knop et al.~\cite{high} (2023) & Configuration LP for types with binary multiplicities.\\
Jansen et al.~\cite{JKPT} (2025) & $(nr\Delta)^{O(r)}\log(2+\|b\|_\infty)$ for prescribed group sums.\\
Hunkenschr\"oder et al.~\cite{HKLV} (2026) & $g(r+s,\Delta)N\log(2+N)\log(2+\|u\|_\infty)$ with zero lower bounds and unit-cost comparisons.\\
\midrule
\textbf{Varying bricks} & \textbf{Earlier parameter factors}\\
\midrule
Eisenbrand et al.~\cite{EHK}, linear & $P^{O(r^2s+rs^2)}$\\
Jansen et al.~\cite{JLR}, linear & $P^{O(r^2s+s^2)}$\\
Cslovjecsek et al.~\cite{CEHLW}, linear & $2^{O(rs^2)}P^{O(r^2s+s^2)}$ (arithmetic operations)\\
Eisenbrand et al.~\cite{theory,sparse}, convex & $P^{O(r^2s+rs^2)}$\\
Jansen and Schumacher~\cite{JS}, convex &
$2^{O((r+s)\log^2(2+r+s)+r^2s\log(2+rs))}$\newline
$\quad{}\cdot\Delta^{2r(r+1)(s+1)}$\\
\midrule
\textbf{Our bounds} & \textbf{Linear and separable convex costs}\\
\midrule
This paper, $r\ge s$ &
$(r+\Delta)^{\displaystyle O\left(rs\frac{\log(2r)}{\log\log(4r)}
\min\left\{\frac rs,\frac{\log(2r)}{\log\log(4r)}\right\}\right)}$\\[7pt]
This paper, $r\le s$ &
$(s+\Delta)^{\displaystyle O\left(rs\frac{\log(2s)}{\log\log(4s)}\right)}$\\[7pt]
This paper, $r\le s$, alternative &
$2^{O(rs\log^2(2s))}(1+\Delta)^{\displaystyle O\left(rs\frac{\log(2r)}{\log\log(4r)}\right)}$\\[7pt]
This paper, $r=s=k$ &
$(k+\Delta)^{\displaystyle O\left(k^2\frac{\log(2k)}{\log\log(4k)}\right)}$\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{The coefficient exponent.}
Jansen and Schumacher~\cite[Theorems 1 and 2]{JS} give a few-row
optimization algorithm and an application to generalized $n$-fold
programs. We use the former in Sections~\ref{rsoracle}
and~\ref{rsseparate}. Their $n$-fold exponent of $\Delta$ is
$2r(r+1)(s+1)$. It is linear in $s$ for fixed $r$, but cubic for
$r=s=k$. At balance our exponent in $2+k+\Delta$ is $O(k^2e_k)$.
The gain comes from accounting for a sequence of restrictions on the
linking totals together. For fixed $r$ the explicit constant in the
coefficient exponent of~\cite{JS} can still be preferable.

\paragraph{Combinatorial and high-multiplicity instances.}
A local row of ones prescribes how many units to select in a brick.
Knop, Kouteck\'y and Mnich~\cite{KKM} studied this combinatorial
structure. Scheduling applications illustrate why the number of
types matters~\cite{sched,Roh}. Gupta et al.~\cite{GJSZ} use Steinitz
rearrangement for combinatorial instances. Jansen, Kahler, Pirotton
and Tutas~\cite{JKPT} split the right-hand sides recursively, obtaining
$(nr\Delta)^{O(r)}\log(2+\|b\|_\infty)$ for their model, where $b$
collects the right-hand sides.
This bound allows the exponent of $n$ to grow with $r$.
In Theorem~\ref{forms} each additional linear form whose value enters a convex penalty is represented by an equation when needed.

Knop et al.~\cite{high} use a configuration LP for instances given by
brick types with binary multiplicities. Expanding such a description
can take exponential time. Our input explicitly lists the bricks.
Cslovjecsek et al.~\cite{large} allow large linking entries under
additional structure, including a common linking matrix and bounded
block dimensions. Our row accounting permits different matrices and
charges for the logarithms of their row caps.

\paragraph{Lower bounds and scaling.}
Hunkenschr\"oder et al.~\cite{tight} derived a $2^{o(rs)}\poly(I)$
exclusion for bounded entries under the Exponential Time Hypothesis (ETH), which posits a positive exponential lower bound for satisfiability with at most three literals per clause. We mention this as a historical
conditional result. Our reductions specify alternative assumptions
and separate the two families of coefficient caps. On the upper-bound
side, the successive-grid argument belongs to the proximity-scaling
approach of Hochbaum and Shanthikumar~\cite{HS} and
Eisenbrand et al.~\cite[Theorem 64 and Corollary 65]{theory}.
Here we give the binary reduction explicitly and bound the required
number of copies using the individual row caps.

\subsection{Guide to the proofs}

There are two independent starting points for the algorithms.
The first uses the affine dimension of a relaxation. The second
bounds the number of recursive calls by comparing volumes. The
lower bounds do not use either algorithm.

\begin{center}
\small
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}p{.29\linewidth}p{.55\linewidth}r@{}}
\toprule
Question & Main step & Page\\
\midrule
How far must we search? &
Fix coordinates determining a point of the relaxation, then
release the congruence and the coordinates (Lemma~\ref{priceclose}).
& \pageref{priceclose}\\
How are local restrictions represented? &
Keep two sets of recorded positions and sum the local losses
(Theorem~\ref{tworecord} and Lemma~\ref{multiscale}).
& \pageref{tworecord}\\
When does a recursive call reduce the search? &
Compare volumes at two tolerances and test whether a new integer
row or a restriction of the domain is needed.
& \pageref{bandslit}\\
How is an integer point recovered? &
Combine disjoint changes to correct the error of a fractional
solution, then search the original equations near a priced point.
& \pageref{pay}\\
Which steps are executed at a node? &
Section~\ref{executionorder} gives the complete procedure after
combining calls at different cost scales.
& \pageref{executionorder}\\
How do the row counts enter? &
For many local rows use bounded integer systems.
For many linking rows refine the estimates on the number of
recursive calls.
& \pageref{rsoracle}\\
How are finite variable bounds handled? &
Interpolate the objective or solve a binary problem at each
refinement of an integer grid.
& \pageref{grids}\\
Why are there two leading terms in the lower bounds? &
Use the linking and local rows to encode digits, then count the
additional information that can be stored in a lattice of linking
totals.
& \pageref{rslower}\\
Which lower bounds use satisfiability alone? &
Reduce satisfiability to Subset Sum and transfer the target to a
specified number of linking and local rows.
& \pageref{cnfbound}\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Scope of the results.}
Theorem~\ref{rsmain} allows different matrices and unrestricted brick
widths. Theorem~\ref{moddim} requires binary variables and a linear
objective. Section~\ref{grids} explains how to pass from the general
model to binary instances. The dimension in Theorem~\ref{moddim}
then refers to the resulting binary problem. Section~\ref{comparison}
compares the exponents and identifies where the extra logarithmic
factors enter.

\clearpage
\running{Contents}
\tableofcontents
\clearpage

\section{An exact algorithm using dimension and congruences}\label{dimproof}
\running{Dimension and congruences}

We prove Theorem~\ref{moddim}. Only the notation in the statement
and in~\eqref{input} is needed. Write $b=b_0$ in this section and
assume $N\ge1$, since an empty vector can be checked directly.
The \emph{Hamming distance} of binary vectors is the number of
positions where they differ. It equals $\|x-y\|_1$, where
$\|v\|_1=\sum_j|v_j|$. A price is a row $p\in\R^r$.
A \emph{priced point} for a cost row $c'$ minimizes $c'z-pAz$
over $Y$ for some price $p$. Such a minimization separates over bricks.

\subsection{Two bounds on the number of changed positions}
Put $G=(2s\Delta+1)^s$. The difference of any two points in $Y$
splits into changes on disjoint sets of positions, each within one
brick and of length at most $G$. Any subcollection can be applied
at the first point and reversed at the second point. To prove this,
take one signed column of $B_i$ per changed bit, with the sign of
the change. Their sum is zero. Partition into inclusion-minimal
nonempty lists of sum zero. We use the Steinitz lemma
\cite{Steinitz} in the following form. A zero-sum list of vectors
of maximum norm at most $\Delta$ in $s$ dimensions has an ordering
whose partial sums have maximum norm at most $s\Delta$. In a minimal
list the partial sums from the empty prefix to the penultimate
prefix are distinct. There are at most $G$ integer vectors in the
indicated box. This proves the assertion, including when some
positions have been fixed.

\begin{lemma}\label{powzero}
Let $q$ be a power of two, including one. Any list of more than
$r(q-1)$ vectors in $(\Z/q\Z)^r$ has a nonempty sublist of sum zero.
\end{lemma}
\begin{proof}
For $q=1$ use a single vector. Otherwise work over the field of
two elements in the polynomial ring with relations $X_i^q=1$ for
$i=1,\ldots,r$. A vector $v$ represents the monomial
$X^v=\prod_i X_i^{v_i}$, whose exponents are reduced modulo $q$.
Put $Z_i=X_i-1$. Then $Z_i^q=0$ since $q$ is a power of two.
In the $Z_i$ variables every factor $1+X^v$ has zero constant term.
The product of all the factors is therefore zero, since every term
has some exponent at least $q$. In the monomial basis in the $X_i$,
the coefficient of the identity counts sublists of sum zero modulo
two. The empty sublist contributes once, so another sublist exists.
\end{proof}

\begin{lemma}\label{distancebound}
Fix a set $F$ of positions at the values of $x\in Y_q$. If $x$
minimizes a linear row $w$ in the resulting subset of $Y_q$, some
minimizer in $Y$ is within distance $G(|F|+r(q-1))$ of $x$.
\end{lemma}
\begin{proof}
First remove only the congruence. Among the minimizers with the fixed
positions choose $v$ nearest to $x$. Split $v-x$ as above. If a
nonempty collection of its changes had total linking image zero
modulo $q$, its cost would be nonnegative by optimality at $x$ and
nonpositive by reversal at $v$. Reversing it at zero cost would
contradict the choice of $v$. Lemma~\ref{powzero} bounds the number
of changes by $r(q-1)$.

Now choose a minimizer $z$ on $Y$ nearest to $v$. Every part of
$z-v$ meets $F$, since otherwise the same exchange at $v$ and $z$
would contradict nearness. At most $|F|$ parts remain. Adding
the two distances proves the lemma.
\end{proof}

\subsection{How to obtain a priced point near an optimum}

We use a single objective perturbation for all slices.
A \emph{slice} at $t$ is the intersection with $Au=t$.
For any subset of the binary cube a vertex of a slice of its convex
hull at an integral $t$ has coordinates with a common denominator
at most
\[
             Q=(2+(r+1)(N+1)\Delta)^{2r+4}.
\]
Indeed, represent the vertex by a convex combination. A basic
representation for the normalization row and the image rows uses
at most $r+1$ columns. A nonzero basis minor bounds the denominator
by Cramer's rule, since the entries in these columns are bounded by
$1+N\Delta$. This also bounds the denominator of its integral linear
cost. Two distinct costs differ by at least $Q^{-2}$, as do
two different entries in the same position. With
$\delta=1/(100Q^2)$ put $c'_j=c_j+\delta^j$, $1\le j\le N$.
The perturbation preserves strict cost comparisons at vertices.
At equal costs the first differing entry dominates the remaining
tail. Thus minimizing $c'$ on each nonempty slice gives a unique
point and preserves the original optimum value in $c$.

\begin{lemma}\label{priceclose}
Let $x$ be an optimum and $d=\dim P_{\mathrm{OPT}}(q)$.
There is a priced point for $c'$ within distance
$G(d+r(q-1))$ of $x$.
\end{lemma}
\begin{proof}
Choose $d$ coordinate rows whose restrictions form a basis of the
dual of the space of differences of $P_{\mathrm{OPT}}(q)$. Such rows
exist since the coordinate rows span the ambient dual. Projection
onto these positions $F$ is injective on the affine hull. In the
convex hull of $\{u\in Y_q:u_F=x_F\}$, sliced at $b$, the unique
minimizer of $c$ is $x$. Indeed every competitor of cost at most
$cx$ belongs to $P_{\mathrm{OPT}}(q)$ and has the same projection.
The perturbation leaves $x$ optimal. LP duality
for the image equations now gives a row $p$ for which $x$ minimizes
$c'-pA$ in the fixed subset of $Y_q$. Lemma~\ref{distancebound}
gives the required priced point.
\end{proof}

\subsection{The search and its stopping rule}

For $k=1,2,4,\ldots$, capping the sequence at $N$, take $R=Gk$.
Enumerate integer totals $t$ in $b+[-\Delta R,\Delta R]^r$.
At each nonempty slice of $\conv Y$ minimize $c'$ and retain the
optimum $z$ if it is integral. A binary point in the convex hull of
binary points belongs to the generating set. Every priced point
within $R$ of a solution has a listed total, and is the unique
minimizer on its slice. This step therefore lists every center
needed in Lemma~\ref{priceclose} when $k\ge\rho$.

At each retained center $z$ make a table for each brick. The key
is a distance in $[0,R]$ and a displacement in
$[-\Delta R,\Delta R]^r\cap\Z^r$. The entry is the minimum original
cost of a local assignment at this distance from $z_i$ and with this
change in linking image. A missing entry has value $+\infty$.
Since $z_i$ is fixed, distance is affine in the candidate bits.
The local equations, the $r$ image rows and one distance equation
suffice. Combine the tables successively by adding keys and minimizing
the sum of the costs. A solution of distance at most $R$ stays in
the box at every intermediate step. Read the best entry for $b-Az$
over all distances, and store predecessors for reconstruction.

Let $C$ be the best feasible cost found so far, or $+\infty$ if
there is none. Write $a=C-1$ for finite $C$ and omit the cost
constraint otherwise. For each power of two with $r(q-1)\le k$
compute the dimension of $P_a(q)$. Stop if for some such $q$
\[
           P_a(q)=\varnothing
       \quad\text{or}\quad
           \dim P_a(q)+r(q-1)\le k .
\]
If a feasible point cheaper than $C$ existed, an optimum would be in every one of these
polytopes. Moreover $P_{\mathrm{OPT}}(q)\subseteq P_a(q)$,
so Lemma~\ref{priceclose} would have guaranteed recovery at this
iteration. This proves correctness, including an infeasibility
answer when $C=+\infty$. Conversely, at $k\ge\rho$ an existing optimum
is found and the dimension test passes for a modulus attaining
the minimum. Infeasibility is decided by $k=N$ using $q=1$.
Thus the largest tried $k$ is at most $2(1+\rho)$.

\subsection{Bit complexity}

For linear optimization on $Y_q$, tabulate each brick by its
$q^r$ possible residues and combine the keys by addition modulo $q$.
For a prescribed residue vector $\xi$ use
$A_i u_i-qv_i=\xi$ with integer quotient variables $v_i$.
The interval $[-1-N\Delta,1+N\Delta]$ suffices for each.
The same optimization without residues gives the oracle for $Y$.
By rational optimization and separation equivalence
\cite{GLS}, these oracles suffice for all the slice and threshold LPs.
The hulls have binary generating points. Their supporting inequalities
have polynomial bit length by minors, as do the added equations and
cost inequalities. To compute dimension, start at a feasible point.
Find a basis of rows vanishing on the span of the differences collected
so far. Maximizing and minimizing these rows either certifies the current
affine hull or supplies a new independent difference. Use vertices so
that the bit lengths remain polynomial.

For clarity, we use the following public few-row theorem
\cite[Theorem~1]{JS}. A bounded integer program with $m$ equality
rows, absolute entries at most $D\ge1$ and linear objective takes
$2^{O(m\log^2(2+m))}D^{2m}\poly(I)$ bit operations.
In the present local calls $m\le s+r+1$ and $D\le\Delta(1+k)$.
To avoid a power of $k$ proportional to $s$, use the following
digit expansion when $s>r$. For row bounds $D_i\ge1$ take
$B=\max(2,\lceil(\prod_i D_i)^{1/m}\rceil)$. Write each row in
base $B$ using signed digits and denote its digit forms by
$f_0,\ldots,f_l$. Replace the equation by
$f_0+Bz_1=b_i$ and $f_j+Bz_{j+1}=z_j$ for $1\le j\le l$,
where $z_{l+1}=0$. The higher digit sums bound the integer
carries using the variable bounds. Substitution proves equivalence.
There are at most $2m$ rows in total since the sum of the largest
digit indices is at most $m$. Only $r$ original rows require a
bound involving $q$. Consequently the coefficient contribution
is $\Delta^{O(r+s)}(1+k)^{O(r)}2^{O(r+s)}$.

All table sizes, the number of centers and the cost of pairing keys
are bounded by $(2+\Delta G k)^{O(r)}$ times a polynomial in $I$.
The logarithm of $G$ is $O(s\log(2+s)+s\log\Delta)$.
Combining these estimates and applying the additive conversion
in Section~\ref{intro} proves Theorem~\ref{moddim}.

\paragraph{Limit of the bound.}
For $q=1$, if the minimum fractional cost is strictly below
$\mathrm{OPT}$, then $P_{\mathrm{OPT}}(1)$ has the dimension of the
whole slice. Indeed a small positive homothetic copy of the slice
about a cheaper point satisfies the cost inequality. A congruence
can reduce that dimension, as in the example in Section~\ref{intro}.
There need not be a useful modulus. Independent bits with zero cost
and zero linking image preserve their full dimension for every $q$.

\subsection{Using one sublattice of large index}\label{largeindex}
We give a complementary test which does not require the modulus to
be small. A full rank \emph{sublattice} $\mathcal M$ of $\Z^r$ is
the set of all integer linear combinations of $r$ linearly independent
integer vectors. Its \emph{index} $m$ is the number of equivalence
classes for the relation $v-w\in\mathcal M$. It equals the absolute
determinant of a basis matrix.

\begin{proposition}\label{latticeprice}
Put $W=100(r+1)(2s\Delta+1)^s$. Given a full rank sublattice of
index $m\le W^{O(r)}$ by an integer basis, one can minimize $c$ over
\[
             Y_{\mathcal M}=\{y\in Y:Ay-b\in\mathcal M\}
\]
and over $\{u\in\conv Y_{\mathcal M}:Au=b\}$ within
\[
    2^{O((r+s)\log^2(2+r+s)+rs\log(2+s))}
                       \Delta^{O(rs)}+\poly(I)
\]
bit operations, counting the basis in the input. The two values
are lower bounds in nondecreasing order. If an integral minimizer
of the first problem meets the original equations, it solves the
original problem.
\end{proposition}
\begin{proof}
Smith normal form of the basis matrix gives congruences with moduli
$m_1,\ldots,m_r$ of product $m$. In detail, if multiplying the
basis on the left and right by unimodular matrices $U,V$ yields
the diagonal matrix of the $m_i$, membership of $Ay-b$ in the
lattice is equivalent to divisibility of coordinate $i$ of
$U(Ay-b)$ by $m_i$. A unimodular matrix has integer entries and
determinant $1$ or $-1$, so these operations preserve integer
coordinates.

Use the residue table above with at most $m$ possible keys.
Omit moduli equal to one. Reduce the entries of row $i$ modulo
$m_i$ before constructing the local equality. Quotients have
finite bounds obtained by summing the reduced coefficients.
The sum of logarithms of the row bounds is at most
$s\log(2+\Delta)+\log m$. The digit expansion and the same LP
oracle argument prove the running time. The inclusions of the
original feasible points prove the assertions about costs.
\end{proof}

\paragraph{Example with a cyclic quotient.}
Suppose the zero-cost linking columns span $\R^r$. Their integer
combinations form a lattice of index at most $r!\Delta^r$, since
any $r$ independent columns generate a sublattice of at most this
index. This is one choice for Proposition~\ref{latticeprice}.
For a concrete instance let $M\ge2$ be even, and let $e_i$ be
the $i$th unit vector. Take binary copies of both signs of
\[
              M e_i-e_{i+1}\quad(i<r),\qquad M e_r
\]
at zero cost. Take $M^r$ further copies of $e_1$ at cost one.
Use independent bits, zero local equations and target
$b=(M^r/2)e_1$. With sufficiently many zero-cost copies the
continuous relaxation has value zero, since
$e_1=\sum_{i=1}^r M^{-i}w_i$ for the displayed positive
columns $w_i$. However, the map
\[
         v\longmapsto \sum_{i=1}^r M^{i-1}v_i \pmod {M^r}
\]
vanishes on the zero-cost lattice and is onto. Its kernel is
exactly that lattice because the basis determinant is $M^r$.
The number of unit-cost bits selected must be $M^r/2$ modulo
$M^r$, and only that number is possible. Setting the zero-cost
bits to zero gives a feasible optimum. The table uses $M^r$
classes. The smallest positive integer annihilating the entire quotient,
called its exponent, is also $M^r$.
An estimate on the length of changes proportional to that exponent
would be expensive if used as the search radius in $r$ dimensions.

\paragraph{What remains for the general algorithm.}
The dimension argument gives a distance to an ordinary price
minimizer. The lattice test can supply a much better lower bound
without a small distance. Neither argument by itself ensures an
input-independent distance of order $(r+s+\Delta)^{O(s)}$.
The following sections instead change the local domains during
the search and analyze how the possible linking totals change.

\clearpage
\pdfbookmark[1]{Notation for the search}{readerkey}
\running{Notation}
\begingroup
\subsection*{Notation for the search}
\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}p{.222\linewidth}p{.628\linewidth}r@{}}
\toprule
Symbols& Meaning & Page\\
\midrule
$G,H$ & Bounds on a local kernel change and a full kernel change & \pageref{binary}\\
$F,F^+$ & Local recorded positions and an enlarged set for analysis & \pageref{guard}\\
$K,D_0$ & Diameter on records and maximum length of an edge & \pageref{linearheights}\\
$m(x_i),\bar b$ & Local error bound and total error bound & \pageref{budget}\\
$e,U,B,R$ & Resolution count, base, initial budget and search radius & \pageref{state}\\
$Y,Z,X$ & Ordinary product, auxiliary product and its restriction at $x$ & \pageref{captransfer}\\
$P,\Lambda,\Psi$ & Symmetric edge body, generated lattice and normalized volume & \pageref{counts}\\
$V,\pi,m$ & Subspace of unprescribed coordinates, quotient map and horizontal dimension & \pageref{horizontal}\\
$\mathcal K,S,\chi$ & Window, buffer and buffered volume in lattice units & \pageref{horizontal}\\
$d_p,G_X(p)$ & Price-adjusted cost and gap including the positive floor & \pageref{captransfer}\\
$f,F(q),\ell_q$ & Fractional cost, centered dual function and fractional loss & \pageref{bandslit}\\
$h,\tau_i,c_q,f_q$ & Trial scale, resolution and the coarse and fine fractions & \pageref{cells}\\
$p_i^0,p_i^*,q_i$ & Reference, smaller fine price and retained price at a stage & \pageref{kpath}\\
$D_\star,D'$ & Bases for the explicit search and for individual bounds & \pageref{highr}, \pageref{rssepbase}\\
$A,B_{\rm loc}$ & Sums of logarithms of the linking and local caps & \pageref{rsseparate}\\
$\mathcal L,\mathcal L_{\rm row}$ & Conditional thresholds for two caps and for individual caps & \pageref{rslower}, \pageref{rsrowlb}\\
\bottomrule
\end{tabular}

\paragraph{Reading the running time.}
In the basic implementation the local tables have exponent $O(s)$ in base $D$. The product of inverse buffered fractions has exponent $O(r)$ by~\eqref{productpad}. Grouping raises this product to a power $O(e)$. The search radius has size $D^{O(e)}$, so the recovery table with $r$ displacement coordinates also costs $D^{O(re)}$. When $r$ is large we need a smaller base. When $s$ is large we need a cheaper local algorithm.

\paragraph{Conventions.}
The scalar $V$ in the running times is distinct from the subspace of unprescribed coordinates $V$ in a search state. We use $b_i$ for a local right-hand side in~\eqref{input} and for a scalar row cap only in the discussion of separate caps. All volumes in subspaces use the induced measure, with the corresponding determinant in the same coordinates. Dimension-zero volumes of nonempty sets and dimension-zero lattice determinants equal one. Absolute constants in the powers used by the search are chosen for the estimates in the proofs.

\paragraph{Where to find the alternative implementations.}
\begin{center}
\begin{tabular}{@{}p{.17\linewidth}p{.62\linewidth}r@{}}
\toprule
Regime & Computation & Page\\
\midrule
$s\ge r$ & Witnesses for old prices and ordered quotient tests & \pageref{rsoracle}\\
$r\ge s$ & Local cut counts, profile counters and price directions & \pageref{highr}\\
$r\ge s$ & Volume estimates, grouping, centers and final recovery & \pageref{rsglobal}\\
All & Individual coefficient bounds and row balancing & \pageref{rsseparate}\\
\bottomrule
\end{tabular}
\end{center}

\endgroup
\clearpage
\phantomsection\addcontentsline{toc}{part}{Local changes and price restrictions}
\section{Reduction to binary variables}\label{binary}
\running{Binary reduction}
Put $G=(2s\Delta+1)^s$ and $H=G(2r\Delta G+1)^r$. The kernel of a matrix consists of vectors mapped to zero. Every difference of two integral solutions of the equations is a sum of sign-compatible integer kernel vectors of one-norm at most $H$. We use $\norm{\cdot}_1$ for the sum of absolute values and $\norm{\cdot}_\infty$ for the maximum absolute value. Here sign-compatible means coordinatewise between zero and the total difference. To see the bound, take signed unit columns of the difference in each brick and partition them into minimal nonempty zero sums for $B_i$. The classical Steinitz lemma~\cite{Steinitz} puts all partial sums in a box of radius $s\Delta$ after reordering. All prefixes before the last are distinct in a minimal zero sum, giving length at most $G$. Their linking images have norm at most $\Delta G$ in the maximum norm. Repeat with the linking equations, giving the asserted bound as in~\cite{EHK}.

\paragraph{Scaling a step.}
Start from a feasible point for a minimization problem. For every $\lambda\in\{1,2,4,8,\ldots\}$ up to the largest interval length, take positive and negative copies for each variable, up to $H$ copies per sign or fewer if required by the distance to the corresponding bound in units of $\lambda$. A copy has the corresponding signed columns. For the $j$th copy of sign $\sigma$ in a variable currently equal to $v$ let
\[
             d_j=f(v+\sigma j\lambda)-f(v+\sigma(j-1)\lambda)
\]
for that variable's objective. For linear costs give this copy the integer coefficient $d_j/\lambda$. For general discrete convex costs give it the integer coefficient
\[
                     \left\lceil 4H d_j/\lambda\right\rceil .
\]
In both cases let $C_*$ bound the absolute values of the coefficients. We may use $C_*=\max(1,C_f)$ for linear costs and $C_*=4H\max(1,C_f)+1$ in the convex case. If the starting bounds admit no nonzero scale, the feasible point is the unique point in its box.

Impose just the local and global zero sums on these bits. Minimize the sum of the displayed coefficients directly. In particular there is no extra linking equation to bound the cardinality of a selection. The bound $H$ is needed for the competing step and the number of copies of one variable. A selection of cost $q$ yields a feasible step with actual cost change at most $\lambda q$ in the linear case and at most $\lambda q/(4H)$ in the rounded case. Indeed one can first replace the selected copies by prefixes in each sign, using the monotonicity of the \emph{actual} differences $d_j$. Then cancelling opposite last copies cannot hurt by convexity. The unrounded sum of the originally selected differences was already at most the claimed bound, regardless of how many copies were selected. Conversely every permitted kernel step of length at most $H$ in units of $\lambda$ occurs by using the appropriate prefixes. In the rounded case their scaled-back sum exceeds their actual change by at most $\lambda/4$. Put $D=(2+r+s+\Delta)^{r+s}$. We have $\log(2+H)=O(r\log D)$ already for the original parameters.

\paragraph{Why the rounding is sufficient.}
Take a decomposition of the difference from the current point $z$ to an optimum with a minimum number $q_0$ of distinct summands. Two subsets of the distinct summands cannot have equal sum. Otherwise cancel the common terms, and replace one side by the other repeatedly until a type disappears. The signs remain compatible. Hence $2^{q_0}\le(q_0H+1)^N$ where $N$ is the number of original variables, giving $q_0=O(N\log(2+NH))$. For each type $g$ with multiplicity $m_g$ consider the gain $F(z)-F(z+m_g g)$, where $F$ denotes the whole objective. The sum of those gains is at least the objective gap by discrete convexity in the common orthant. If the gap is positive, one type has gain at least the gap divided by $q_0$.

Along this type the successive gains for steps of size $g$ are nonincreasing integers. Keep only the initial segment of strictly positive gains. Its total is at least the original gain, and each retained gain is at least one. Take the largest power of two $\lambda$ at most the length of this segment. The first $\lambda$ gains have sum $P$ at least half the total retained gain and at least $\lambda$. Thus the rounding loss $\lambda/4$ is at most $P/4$. The minimum coefficient sum at this scale gives an actual improvement of at least $3P/4$. This proves that the best improvement found in all trials closes at least an inverse-polynomial fraction of the current gap. Polynomial bit length gives a polynomial number of iterations. This argument uses integrality of the gains before division by the scale.

For feasibility, start at the lower bounds, adding signed unit slack columns for each equation, with upper bounds given by the absolute initial residual in that equation. Use local slack columns with zero linking part and put linking slacks in a separate brick with zero local columns. Minimize the sum of slack variables from the resulting feasible point. This uses $C_*=1$. The optimum is zero exactly when~\eqref{input} is feasible. The number $N$ of expanded binary positions is at most $(2N_{\rm orig}+1)H$ per scale up to the extra slack variables for initial feasibility. Here $N_{\rm orig}$ counts the original variables after that initial transformation. We use $C_b=C_*$ in the binary search below. In particular $\log(2+C_b)=O(L_f+r\log D)$, without a factor from the length of the variable intervals.

\subsection{An elementary subroutine for the local problems}\label{plain}
The explicit search uses the following elementary routine. For $m$ equality rows of entry bound $\Delta$ in a finite integer box and an arbitrary linear objective, a bound of
\[
           (2+m+\Delta)^{O(m^2)}\poly(I)
\]
suffices here. Indeed the first Steinitz decomposition in Section~\ref{binary}, with all $m$ rows in one block, gives $H_m=(2m\Delta+1)^m$ as a length bound. Use the same powers of two and impose the length bound $H_m$ on a step. Process the signed copies by a table with a counter for their number and $m$ row sums in $[-\Delta H_m,\Delta H_m]$. At every index keep the cheapest selection and a predecessor. The zero sum entries at the end give the required comparison against every short competitor. The proof of convergence in Section~\ref{binary} and its initial slack construction apply with this bound. This proves the claimed time. Rational linear objectives can be cleared of denominators, and lexicographic ties can be resolved by a single sufficiently small perturbation with polynomial bit length. In the case $m=0$ minimize independently on the coordinates.

We use this bound with $m=s$ and $m\le r+s+1$. The weighted inequalities used in constructing the local records have larger coefficients. They are handled by a separate table of bounded distance, as described in Section~\ref{guard}.

\section{Two simultaneous bounds for a local price restriction}\label{guard}
\running{Local restrictions}

In one brick write
\[
 X=\{x\in\{0,1\}^t: Bx=b\},\qquad A\in\Z^{r\times t}.
\]
Both matrices have entry bound $\Delta$, and $B$ has $s$ rows. Assume $X$ is nonempty. The fixed cost vector is $c$. A canonical point minimizes $(cx,x)$ in lexicographic order among the points of $X$ with the same $Ax$. A globally lexicographically first optimum is canonical in each brick by replacement. Subsequent prices are rational forms $d=c-pA$. The ordering of two positions with the same pair of columns of $(B,A)$ is therefore the same for all the prices. In a tie we prefer to put a one at the later position.

The algorithm constructs ordinary domains $Y\subseteq X$. Each is specified by a set $F$ of recorded positions and an explicit list of binary strings on $F$. All completions of a listed string satisfying the equations of $X$ are allowed. We also maintain a larger recorded set $F^+\supseteq F$. The additional positions in $F^+\setminus F$ carry no restrictions in the ordinary domain. They will be used to compare with points that failed an earlier price test.

For $J$ a set of positions and $x\in X$ define
\[
       X[J,x]=\{u\in X:u_J=x_J\}.
\]
Let $M\ge1$ be an integer. In each round one specifies a price $d$ as above and a rational tolerance $a>0$. An exceptional point is a point of $X$ used for comparison which may already lie outside $Y$. Its test is
\begin{equation}\label{exgap}
       dx-\min_{u\in X[F^+,x]}du\le Ma ,
\end{equation}
using the set $F^+$ \emph{before} the round. The exceptional points tested need never be supplied to the algorithm.

\begin{theorem}[Uniform and exceptional prescriptions]\label{tworecord}
For any $m$ successive rounds, with prices and tolerances chosen adaptively, there are nested nonempty ordinary domains, starting at $X$, and increasing sets $F\subseteq F^+$, both initially empty, with the following properties. Put
\[
    T=2(2\Delta+1)^{r+s},\qquad
    K=(m+1)^{O(1)}(2+s\Delta)^{O(s)},\qquad
    K^+=(1+T+M)K .
\]
The same sufficiently large choice of $K$ works throughout.
\begin{enumerate}
\item Every canonical $x$ in the old ordinary domain with $dx\le\min_Y d+a$ survives the round, where $\min_Y d$ denotes $\min_{u\in Y}du$.
\item The Hamming diameter on $F$ of the ordinary domain is at most $K$. For every price and tolerance used up to that time and any two points $v,w$ in the current ordinary domain,
\[
                     |d(v-w)|\le a(K+\norm{v-w}_1).
\]
There is a local row $\lambda$ for that price with $|d_j-\lambda B_j|\le a$ on all current unrecorded positions.
\item Allow a point to leave the ordinary domain in any round in which it passes~\eqref{exgap}, and to pass~\eqref{exgap} in each subsequent round. At each time the union of the current ordinary domain and all such exceptional points has Hamming diameter at most $K^+$ on $F^+$. There is no requirement that an exceptional point be canonical.
\item For $m\le(r+s+1)^{O(1)}$ the construction takes
\[
     (2+rs\Delta)^{O(s(r+s))}\,
       2^{O((r+s)\log^2(2+r+s))}\poly(I)
\]
bit operations with an absolute polynomial degree for a fixed polynomial bound on $m$. The input size here includes the supplied price and tolerance data, the binary brick and $\log(2+M)$.
\end{enumerate}
\end{theorem}

The important distinction is between the cost comparison in the first assertion and the comparison made after fixing the exceptional point's own bits in~\eqref{exgap}. The latter minimum may be arbitrarily more expensive. A direct exchange after changing a prescription can multiply a distance by $(2s\Delta+1)^s$. Repeating this payment in each of $m$ rounds would lose the desired dependence on $m$.

\subsection{Local geometry and bounds on the recorded positions}\label{widthbook}
For any remaining set $U$ write $S=\operatorname{span} B_U$ and let $S_0$ be the original column span. Take all projections $P:S_0\to S$ along complementary spans of original columns. For a form $q$ on $S$ set
\[
          N_S(q)=\max_{P,j}|qPB_j|.
\]
This is a norm on the dual of $S$. We use the zero convention on the zero space. It dominates the magnitude on any surviving column. For $q$ extended to the full row coordinates we have
\begin{equation}\label{normboundnew}
             N_S(q)\le s(s\Delta)^s\max_j |qB_j|.
\end{equation}
Indeed, write each column in a basis of $S$ extended by a column basis of the complementary space and use independent rows and Cramer's rule. If $P'$ projects $S$ to a smaller column span $S'$ along columns in $S$, then $P'P$ belongs to the family for $S'$. Its kernel is spanned by the union of the two complement bases. In particular $N_S(q'P')\le N_{S'}(q')$.

Use two separate bounds of the form
\begin{equation}\label{widthtwice}
        \max_{x,y}|qB_U(x_U-y_U)|\le H N_S(q)
                         \quad\text{for all }q.
\end{equation}
In the first, $U$ is the complement of $F$ and $x,y$ are ordinary. In the second, $U$ is the complement of $F^+$ and $x,y$ may also be exceptional. Denote the constants by $H$ and $H^+$ respectively. During a round the estimates need hold only for the points the algorithm still has to retain. Initially both constants are zero by the local equations. When a set of positions of Hamming diameter at most $h$ is removed from $U$, adding $h$ to the corresponding constant suffices. Project the old difference and the removed sum onto the new span along any complement in $S$ and use composition. This also covers fixing arbitrarily many positions at common values, when $h=0$.

Here is the second update we will use. Suppose an integral form $v$ cuts out a hyperplane of $S$ spanned by the columns it annihilates. Delete $J=\{j\in U:vB_j\ne0\}$. Assume, for a reference $z$ among the points under consideration, that
\begin{equation}\label{weightednew}
        \sum_{j\in J}|vB_j|\,|x_j-z_j|\le A_0(H+E_0)N_S(v).
\end{equation}
The new constant can be taken to be
\begin{equation}\label{update}
                    H+4A_0(H+E_0).
\end{equation}
In fact let $P_j$ project onto the hyperplane along $B_j$ and take $q=q'P_{j_0}$ for one $j_0\in J$. Then $q-q'P_j=(qB_j/vB_j)v$ and
\[
                   |qB_j/vB_j|N_S(v)\le 2N_{S'}(q').
\]
Apply~\eqref{weightednew} at both endpoints. The old sum contributes at most $H N_{S'}(q')$ by composition. The diameter on the deleted positions is at most $2A_0(H+E_0)N_S(v)$ since nonzero weights are integral. We will use integral $v$ with entries bounded by $(s\Delta)^s$. Then~\eqref{normboundnew} costs only $(2+s\Delta)^{O(s)}$ in the diameter, and enters no multiplicative update~\eqref{update}.

\subsection{One price and a computable dual test}

At the start of a round take a minimizer $z$ of $d$ on the ordinary domain. On each position not in $F$ use a bit $u_j=|x_j-z_j|$, column $D_j=(1-2z_j)B_j$ and price $d'_j=(1-2z_j)d_j$. Write
\[
           G=(2s\Delta+1)^s,\qquad E=G(2\Delta+1)^s.
\]
Among the positions of each signed local column put aside the $G$ cheapest in $d'$ or all of them if fewer, adding them to both recorded sets as necessary. This costs at most $E$ in either width estimate. The remaining positions admit a local price $\lambda$ with
\[
                           w_j=d'_j-\lambda D_j\ge0 .
\]
Otherwise there is a negative-cost nonnegative dependence by the alternative theorem. An extreme ray of the nonnegative kernel of negative cost has a primitive integer generator of one-norm at most $G$. Indeed a primitive extreme-ray generator is conformally minimal, and the classical Steinitz lemma applied to its column copies gives this bound by counting distinct partial sums. Supply the required bits at no larger cost from the positions just put aside. They were free at the start of the round, so this contradicts the choice of $z$.

In the rest of the round $z,\lambda,w$ stay the same. On either current remaining set $U$ use the fractional box value
\[
         f(b')=\min\{wv:D_Uv=b',\ 0\le v\le1\}.
\]
Suppose $x$ is within $\xi$ of the integral minimum of $d$ on its own prescription outside $U$. Then, on removing at most $E$ selected bits of $u$ on $U$, the remaining sum of $w$-prices is at most
\begin{equation}\label{stripout}
                         f(D_Uu)+\xi .
\end{equation}
This holds also when $x$ was compared with an earlier, less restricted domain, provided all completions of the current prescription were allowed there.

For completeness, group identical $D_j$ and use the convex, nondecreasing costs of the cheapest prefixes, interpolating the last bit fractionally. Let $v$ be optimal fractional group counts and let $q$ denote the actual integral group counts of $x$. Decompose $q-v$ conformally into at most $(2\Delta+1)^s$ nonnegative real multiples of primitive integer circuits by conic Carath\'eodory in its orthant. The same Steinitz bound applies to each signed circuit. Subtract the integer parts of the multiples from $q$. The resulting integral counts $q'$ lie between $q$ and $v$ coordinatewise and have the same right-hand side. Replacing the selected bits by the cheapest prefixes for $q'$ saves at most $\xi$. For each class where $q'_h>v_h$, the excess prefix cost over the fractional value is covered by the $\lceil q'_h-v_h\rceil$ largest prices among the originally selected bits of that class, since $q_h\ge q'_h$. The total number of these bits is at most $E$, as the fractional circuit sum is bounded coordinatewise in absolute value by the sum of the absolute integer generators. In all other classes monotonicity suffices. This proves~\eqref{stripout}.

Let $H_0$ denote the current bound in~\eqref{widthtwice} for $U$. Consider the quantity
\begin{equation}\label{dualscore}
      L_U=\max_{\norm{q}_\infty\le R}
           \{H_0N_S(q)-P(q)\},\qquad
      P(q)=\sum_{j\in U}(qD_j-w_j)_+.
\end{equation}
Use a rational box large enough to contain some dual optimum of $f(b')$ for every occurring integral $b'$. Such a bound of polynomial bit length follows also from the dual arrangement $qD_j=w_j$ on independent row coordinates. A finite optimum is attained at a vertex of one of its sign regions since the columns span there. The zero space needs only zero. By duality and~\eqref{widthtwice}, $f(D_U u)\le L_U$ whenever the width bound holds between $x$ and $z$. The test~\eqref{dualscore} is computable by maximizing a linear form minus $P$ for each sign and each projected column. This avoids having to list plausible auxiliary prescriptions.

If $L_U>\theta>0$, take a maximizing $q$. Decompose its restriction to $S$ into at most $s$ nonnegative multiples of extreme rays of its closed column sign cone, keeping zero signs zero. The cone is pointed in the dual of $S$. An extreme ray is represented by an integral $v$ of entry bound $(s\Delta)^s$ using cofactors on independent row coordinates. The annihilated columns span a hyperplane. By subadditivity one of the terms $\alpha v$ satisfies
\begin{equation}\label{largealpha}
       \alpha N_S(v)\ge N_S(q)/s,\qquad
       P(q)\le H_0N_S(q),\qquad
       \theta<H_0N_S(q).
\end{equation}
There is no sign cancellation on any column. We always use such a term. Two useful consequences are
\[
    \frac{P(q)}{\alpha}\le sH_0N_S(v),\qquad
    \frac{1}{\alpha}\le sH_0N_S(v)/\theta .
\]
For a point with $\xi\le\theta$, positive $vD_j$ on selected bits have total at most
\[
   \frac{L_U+\xi+P(q)}{\alpha}
                +E\max_{j\in U}|vD_j|
       \le (2sH_0+E)N_S(v).
\]
Here we used~\eqref{stripout}, sign conformity and $L_U+P(q)=H_0 N_S(q)$. The signed sum has absolute value at most $H_0N_S(v)$ by~\eqref{widthtwice}. Twice the positive sum minus the signed sum bounds the absolute sum as in~\eqref{weightednew}.

\subsection{Two passes using the same price}\label{protectbig}
The passes have the same $z$ and the same reduced prices. They start on their respective sets after putting aside the cheapest positions. No removal in the first pass changes the initial set of the second pass.

\paragraph{Planning the ordinary reduction.}
On the complement of $F$ use~\eqref{dualscore} with $H_0=H$ and $\theta=a$. As long as $L_U>a$, remove every position with $vD_j\ne0$ into the ordinary record. Impose~\eqref{weightednew} relative to $z$ on these positions with $A_0=6s$ and $E_0=E$. This is a linear inequality on the new record bits, valid for the ordinary points the round must retain, by the preceding estimate. Apply~\eqref{update}. The remaining rank drops at each such step. At termination,~\eqref{stripout} shows that all but at most $E+2$ changes on the remaining positions have $w_j\le a$. Record all positions with $w_j>a$ and impose this Hamming bound relative to $z$ on them. Add $2(E+2)$ to the ordinary width constant. Call the resulting provisional remaining set $U_0$.

For an ordinary point passing the test, the selected bits on $U_0$ have total $w$-price at most $2a$ after omitting at most $E$ bits. This is the same estimate from just before removing the high prices, since $w$ is nonnegative. Let $K_0$ bound the ordinary record diameter accumulated through this step, including the provisional inequalities. We will give a uniform bound below.

\paragraph{Protecting the larger prescription.}
Return to the complement of $F^+$ just after putting aside the cheapest positions. Use~\eqref{dualscore} with $H_0=H^+$ and $\theta=(T+M)a$. For a point passing~\eqref{exgap} take $\xi=Ma$. Further additions to $F^+$ within the same round preserve this conditional comparison. Unlike the points passing the price tests, arbitrary future completions of ordinary records need not be cheap. We must control these completions as well.

When $L_U>\theta$, take the term $\alpha v$ in~\eqref{largealpha}. Consider positions in $U\cap U_0$ with $vD_j>0$. For those with $w_j<qD_j/2$ the total weight $vD_j$ of all positions is at most $2P(q)/\alpha$. No constraint is needed there. Partition the other positive positions in $U\cap U_0$ by the joint columns $(B_j,A_j)$ and by $z_j$. In each class $J$ the common positive weight is $d_J=vD_j$. Allow changes at only the first
\begin{equation}\label{cap}
              E+\left\lceil\frac{4a}{\alpha d_J}\right\rceil
\end{equation}
positions in order of increasing signed price, taking the canonical tie order. Fix all later positions at $z_j$ in the ordinary domain. All the newly fixed positions are added to $F$ with a unique value. This does not affect the ordinary width constant.

To verify retention, each change in this class costs at least $\alpha d_J/2$ in $w$. The estimate on $U_0$ from the ordinary pass implies~\eqref{cap} for the number of changes. For a canonical point those changes form a prefix even within the specified subset of positions. Swapping one chosen and one unchosen bit with the same pair of columns preserves both equations and would otherwise improve the cost or the tie order. The order is reversed for bits being turned off. This argument uses only the canonical property in the original fiber.

We now bound the entire positive part for \emph{every} completion of an ordinary record after all these fixings, even when it fails the price test. There are at most $T$ classes. Changes outside $U_0$ count at most $K_0$ in the provisional ordinary prescription. Thus the positive part is at most
\begin{align*}
 \frac{2P(q)}{\alpha}+\frac{4Ta}{\alpha}
       +(T(E+1)+K_0)N_S(v)
 &\le (6sH^++T(E+1)+K_0)N_S(v).
\end{align*}
In this formula $S$ denotes the current span in the larger-prescription pass. The use of $T$ in the threshold avoids paying a factor $T$ on $H^+$ at each dimension drop. For an exceptional point the previous dual calculation directly bounds its positive part. Bound the signed sum by~\eqref{widthtwice} and remove all positions on which $vD_j$ is nonzero into $F^+$. Update by~\eqref{update} with $A_0=20s$ and $E_0=T(E+1)+K_0$. Continue in the smaller span. These arguments can be read inductively for the set consisting of all final ordinary points and the exceptional points. The reference $z$ obeys all the provisional inequalities and is unchanged by the fixings.

\paragraph{Reconciling the recorded sets.}
At termination let $U_+$ be the remaining set in the second pass. On it every exceptional point has total selected $w$-price at most $(T+2M)a$ after at most $E$ omissions. This bound holds also on every subsequent subset. We must still include in $F^+$ positions provisionally recorded in the ordinary pass. A plain use of the ordinary projection constants on the larger prescription would not suffice.

Process the ordinary hyperplane cuts in their order, ignoring positions already removed in the second pass. For one such cut use $q,\alpha,v,S$ from its \emph{ordinary} test. The bits to be removed are in its original test set. Among these with $vD_j>0$ the number selected by an exceptional point is at most
\begin{equation}\label{numplus}
           E+\frac{(T+2M)a+P(q)}{\alpha}.
\end{equation}
Indeed, on each such bit $qD_j\ge\alpha$ by integrality, and the sum of the excesses over $w_j$ is at most $P(q)$. The positive count in any retained ordinary record is at most $K_0$. By~\eqref{largealpha} and~\eqref{normboundnew}, a common upper bound for these counts is
\[
           E_1=K_0+E+(T+2M+1)(1+H_{\max})(2+s\Delta)^{O(s)},
\]
where $H_{\max}$ bounds the ordinary width constants over all rounds. This is an additive quantity independent of $H^+$.

If $v$ is nonzero on the surviving span in the second pass, choose any extreme ray $v'$ in the sign cone of its restriction there, keeping all zeros. Positive positions of $v'$ are among the positive positions just counted. Their weighted sum is at most $E_1 N_{S_+}(v')$, where $S_+$ is the current span. The signed sum has magnitude at most $H^+N_{S_+}(v')$. Hence~\eqref{weightednew} applies with $A_0=3$, $E_0=E_1$ and the large width constant. Remove the support of $v'$ and repeat until $v$ vanishes on all surviving columns. This splits a possible drop of several dimensions into genuine hyperplane steps. After processing the ordinary cuts, the remaining positions recorded by the high-price test have $w_j>a$. At most $E+T+2M$ of them change on an exceptional point, and at most $K_0$ on an ordinary one. Add twice the sum of these bounds to $H^+$. The sets are now nested. In particular every fixing made by~\eqref{cap} was already included in a deleted hyperplane of the second pass.

\subsection{Bounds, prices and implementation}
In each pass the ambient column span only decreases. There are at most $s$ hyperplane updates in each pass over the entire history, counting reconciliation in the second pass. The first constant begins at zero, receives additions $O(E+1)$ per round and the updates~\eqref{update} with $A_0=O(s)$. Thus $H_{\max}\le (m+1)(2+s\Delta)^{O(s)}$. The bound on a deleted diameter after~\eqref{update} and the sum over all removals give the same form of bound for $K_0$. The second constant receives additions $O(K_0+E+T+M)$ per round and at most $s$ updates with $A_0=O(s)$ and additive parameters bounded by
$(T+M+1)(m+1)(2+s\Delta)^{O(s)}$. Its maximum and the total deleted diameter are at most
\[
               (1+T+M)(m+1)^{O(1)}(2+s\Delta)^{O(s)}.
\]
Only the additive terms contain $T$ or $M$. The potential argument uses~\eqref{normboundnew} for final counts and to transfer from the first calculation to the second. It never uses this bound as a multiplier in a repeated width update.

On completing the record construction keep only records admitting a completion of price at most $dz+a$. Allow all completions of retained records. For each pair $(B_F f,A_F f)$ of recorded totals keep only a representative $f$ of smallest original cost, breaking ties lexicographically. At a fixed pair the remaining completion problem is identical and the order on record prices is the order on $c_F f$. Thus the minimum representative may be found before performing the completion test. A canonical point required to survive cannot lose its record, since a better record at equal totals could replace it in $X$. The record class of $z$ has a representative that passes the test. Even if $z$ itself is discarded in this last step, all width bounds were proved before discarding it.

Take two retained records $f,f'$. A cheapest completion at the current price for $f$ has a cheapest completion for $f'$ within Hamming distance $G\norm{f-f'}_1$. To prove this, choose a nearest such optimum. Decompose the difference conformally into local zero sums of size at most $G$. A summand missing the recorded positions could be exchanged in both directions. Optimality forces equality of prices, contradicting the nearest choice. All remaining summands use different changed record bits. The two chosen completions have price difference at most $a$. For arbitrary points of the two records subtract their difference from that of the chosen completions. The result is a kernel vector zero on $F$, and on those remaining coordinates $|d_j-\lambda B_j|\le a$. This gives the claimed price bound after increasing $K$ to cover $1+GK_0$. Earlier bounds persist by nesting.

The complements used for $N_S$ can be enumerated from the at most $(2\Delta+1)^s$ local column types, in $(2+s\Delta)^{O(s^2)}$ time. The sign-cone decompositions are obtained by listing extreme rays by independent annihilating columns and solving an LP for a basic conic representation. Use uniform rational upper estimates for the constants in the updates. Bit lengths are polynomial by the displayed recurrences and the determinant bounds. The prices and the LPs of a round use no iterated rational objectives from earlier rounds.

For the ordinary table, enumerate the old records. For each, the new positions have only fixings, at most $s$ weighted cuts and the final Hamming bound. Process the new positions relative to $z$ with a counter for the distance, discarding entries above $K_0$. Maintain the changes of the two totals for $B,A$ and of the left sides of these cuts. Each prefix sum of changes has magnitude at most $K_0$ times the maximum of one and the absolute coefficients, bounded by $(m+1)^{O(1)}(2+s\Delta)^{O(s)}$. Keep a least-cost witness with the prescribed tie order for each table entry. Test all inequalities and keep the best witness at each pair of totals. The distance bound loses no required representatives by the provisional diameter estimate. Testing the free completion and optimizing its price use only the original local rows, by Section~\ref{plain}. Thus even a product of the old and new table sizes is within the stated bound. This proves Theorem~\ref{tworecord}.
\section{Linear descriptions of additional integer rows}\label{linearheights}

A small error in an approximate linear relation on feasible changes need not give a small error on all columns. Some columns never move in the required direction. We give a reduction that distinguishes this issue from the volume of the linking images. It makes the extra rows linear on the free positions, with offsets depending on the record. In particular a price on these extra rows can be included in the preceding construction.

\subsection{Exposing the local kernel}
Call the ordinary domain \emph{prepared} at $z\in Y$ if the columns $D_j=(1-2z_j)B_j$ for $j\notin F$ positively span their linear span and each distinct such column occurs at least $10G^3$ times. The condition is vacuous for the empty set.

\begin{lemma}[Preparing a brick]\label{prepare}
Between any two price rounds an ordinary domain can be made prepared by extending the records. This can be done without losing any canonical point. The diameter and time bounds of Theorem~\ref{tworecord} hold, counting each preparation as a round. A prescribed feasible reference is allowed if the record table is not compressed. With compression a reference with the same free bits can be used.
\end{lemma}
\begin{proof}
Choose a reference $z$ and put aside every position in a signed column class of size less than $10G^3$, recording its bit. There are fewer than $10G^3(2\Delta+1)^s$ such positions. Add them to the larger prescription as well if necessary. Record all feasible values, without yet compressing. If the remaining cone is proper in its span, take an extreme ray of its dual cone there, nonnegative on every remaining signed column. It annihilates a spanning set of a hyperplane. This uses pointedness of the dual cone and does not require the primal cone to be pointed. The sum of the positive signed values on a difference from $z$ is the signed sum, bounded by~\eqref{widthtwice}. Remove its support into the record using~\eqref{weightednew} and~\eqref{update}. On the remaining positions of the larger prescription the signs remain nonnegative. Use the same restriction to extreme rays there as in reconciliation in Section~\ref{protectbig}. In particular this estimate applies to all exceptional points without a further price hypothesis. Repeat after any rank drop. The active rank and the larger-prescription rank drop at most $s$ times each over the whole history. The same additive updates for scarce classes and multiplicative updates for hyperplanes therefore give the bounds of Theorem~\ref{tworecord}. In fact a rank drop here removes entire signed classes, so it cannot make a surviving class scarce.

At the end compress the recorded strings by their two totals. All strings before compression were obtained by extending previous strings. At a fixed pair of totals the completion problem is unchanged. The coordinate bound on the new totals follows from the diameter estimate. To compute a representative, try each previous string and solve for the new positions at the specified totals, requiring that the remaining local right-hand side have a completion. There is no need to list the strings before compression. Even if the original reference string is replaced, its free bits are a valid completion in its cell. These are all the bits on which preparation depends.
\end{proof}

We give a useful form of the property. Orient the free variables at $z$. If a signed integral relation $h$ on the free positions has $\norm h_1\le G$ and $D h=0$, then it can be expressed as a sum and difference of at most $G^2+G$ nonnegative zero sums of size at most $G$, up to exchanges of identical columns. To see the point of this observation we give the more precise construction below.

\begin{lemma}[Realizing a free change]\label{edgeprepare}
On a prepared domain let $h$ have entries $-1,0,1$, be supported on free positions and satisfy $B h=0$, $\norm h_1\le G$. There are $y,y+h\in Y$ with the record of $z$. Moreover the free-bit difference of any two positions with the same signed local column, expressed in the oriented coordinates, is obtained in this way if its length is at most $G$.
\end{lemma}
\begin{proof}
In oriented coordinates include each position needed for the negative part of the change, and avoid every position in its positive part. Each required position can be extended to a nonnegative zero sum of at most $G$ positions. Indeed positive spanning supplies a nonnegative dependence using that column, and some extreme ray uses it. Its primitive integer generator has length at most $G$. Choose the other positions as fresh copies avoiding all specified positions. The available multiplicities suffice since at most $G$ such extensions are needed. Their disjoint union gives the starting subset, and applying the oriented change gives the ending subset. Both have zero sum. For an arbitrary integral relation of length at most $G$ one can first expand repeated entries to distinct positions in their signed classes. In this interpretation the two subsets, each splitting into nonnegative zero sums, also prove the preceding observation on sums and differences. The bound on their combined number of summands can be obtained by keeping the first at most $G$ extensions as individual summands and decomposing the second subset, whose size is at most $G^2+G$. If $n_-$ positions were required, the combined count is at most $n_-+n_-G-n_-+(G-n_-)\le G^2+G$.
\end{proof}

\subsection{The form of a linking map}
Allow a linking map on one brick of the form
\[
          L(x)=\ell(x_F)+L_O x_O,\qquad O=\overline F ,
\]
where the $d$ rows and the record offsets are integral. The original linking columns are included among its rows. Fix a positive integer $D_0\ge G(K+1)$, with $K$ a common upper bound on the ordinary diameters. Use as edges all pairs in $Y$ of distance at most $D_0$ in a single brick. To join two points of one brick by disjoint changes of this kind, decompose their difference into conformal short local moves and combine the moves meeting the record into just one change. Any subsum can be used from the first point and reversed at the second point. Besides the usual positions, charge one symbol for a change of record in that brick. The resulting changes have disjoint positions and symbols. For multiple bricks take the sum of the maps.

\begin{theorem}[Linearization on a prepared brick]\label{linlift}
Let $\theta$ be a rational row on the linking space, and assume
\[
  \operatorname{dist}\big(\theta(L(y)-L(x)),\Z\big)\le\delta
   \quad\text{on every edge},\qquad
             0<\delta<\frac{1}{100(D_0+1)^4}.
\]
On each prepared brick there is an integer row of the form
\[
                 h(x)=\eta(x_F)+h_O x_O
\]
whose increment on every edge is the nearest integer to the indicated prediction. In addition
\[
     h_O=\theta L_O+\lambda B_O+e,\qquad
                          \norm e_\infty\le\delta .
\]
If two free columns have the same $B$ and $L$ columns, their new coefficients agree. The integers can be chosen with
$\norm{h_O}_\infty\le \norm{\theta L_O}_\infty+s\Delta+1$.
For this display the infinity norm of a row is its largest absolute entry.
\end{theorem}

\begin{proof}
Let $w=\theta L_O$. On every actual square-free signed relation $g$ of length at most $G$, the nearest integer to $wg$ gives the required increment by Lemma~\ref{edgeprepare}. We first prove the same approximation on primitive basis relations that use a position more than once. We must account for the fact that their copies agree on $B$ but may have different $L$.

Use oriented columns and oriented prices, temporarily writing them again as $D_j$ and $w_j$. For any two copies $i,j$ of a signed local column, $w_i-w_j$ is within $\delta$ of an integer by the exchange in Lemma~\ref{edgeprepare}. Expand any integral relation of length at most $G$ to distinct copies as in that lemma. Its value before expansion is therefore within $(G+1)\delta$ of an integer. In particular this applies also to the original unoriented coordinates after reversing the necessary signs.

Take independent columns $J$ of $B_O$ spanning the free columns and independent rows, and let $m_0$ be the absolute basis determinant, using one in rank zero. For each nonbasic $j$ the relation $g^j$ with entry $m_0$ at $j$, the unique compensating coefficients on $J$, and zeros elsewhere is integral and has length at most $(s+1)(s\Delta)^s\le G$. Define a rational row $w'$ agreeing with $w$ on $J$ by requiring $w'g^j$ to be the nearest integer to $wg^j$. We have
\[
       \norm{w'-w}_\infty\le (G+1)\delta/m_0 .
\]
For every integral relation $g$ of length at most $G$, $m_0 w'g$ is integral by expanding $m_0g$ in the $g^j$. Also
\[
  \operatorname{dist}(w'g,\Z)\le (G+1)\delta+G(G+1)\delta/m_0
                                      <1/m_0 ,
\]
using $m_0\le G\le D_0$. Thus $w'g$ is integral. Conformal decomposition gives integrality on the full integer kernel of $B_O$.

An integer-valued homomorphism on this kernel extends to the ambient integer lattice because the kernel is saturated. Equivalently, choose a basis completion by integer normal forms. This gives an integral row $\widetilde h$ with $\widetilde h-w'$ in the real row space of $B_O$. For a nonzero relation of length $l\le G$ the copy argument in fact has error at most $l\delta$. At least one of the occurrences can keep its own position, so at most $l-1$ exchanges were needed. The estimate comparing $w'g$ to $wg$ shows that $w'g$ is the same nearest integer. Thus $|(\widetilde h-w)g|\le\delta\norm{g}_1$ on every primitive circuit. Decomposition of real vectors into sign-compatible circuit multiples gives the same inequality throughout the real kernel. By LP duality for the distance in infinity norm to the row space, there is a row $\lambda$ with $\norm{\widetilde h-w-\lambda B_O}_\infty\le\delta$. Subtract integer multiples of the independent rows of $B_O$ so that the new multipliers lie in $[0,1)$, giving $h_O$ with the asserted size. The equality for identical columns follows by integrality and $2\delta<1$.

It remains to set the offsets. Write $\lambda$ for the adjusted row. At each record $f$, choose a completion $v_f$ closest to a single reference $z$ in the domain. Its distance is at most $GK$ by conformal decomposition and the nearest choice. Set $h(z)=0$ and choose $\eta(f)$ so that
\[
           h(v_f)=\operatorname{round}\big(\theta(L(v_f)-L(z))\big).
\]
For the reference record this convention is consistent. If $x,y$ have records $f,f'$ and form an edge, then
$(y_O-x_O)-(v_{f',O}-v_{f,O})$ lies in the kernel of $B_O$ and has length at most $3D_0$. Consequently the error on $h(y)-h(x)$ is at most $2\delta+3D_0\delta<1/2$. Integrality proves it is the requested nearest integer. This also proves the same statement for an edge within one record.
\end{proof}

All parts of the construction are effective with polynomially many bit operations in the explicit local data besides the record and completion calls. Basis determinants, integer normal forms and the dual LP have polynomial bit length. In particular there is no need to guess a vector of local multipliers for each brick simultaneously.

\paragraph{Successive rows and price tests.}
To apply a price $c-pL$ after lifting, treat its value on the old record as an offset, and use its ordinary linear coefficients only on the free bits. All conditional comparisons in Section~\ref{guard} use the price on differences with the outside bits fixed. For an exceptional point only the linear coefficients on the complement of $F^+$ are needed. The ordinary reference calculation enumerates the old records. Original $(B,A)$ totals still suffice when retaining a canonical point since an improving replacement at those totals would contradict canonicity in the original problem.

For precision about record compression in this setting, the final price test of Section~\ref{guard} is performed \emph{before} selecting the representative at fixed original totals. Within one old record, two proposed new records at the same pair of totals have difference of length at most $K$ on the previously free positions and the old record offset cancels. Their new linear linking values agree for all rows obtained by the construction. Indeed the common completion at those totals makes an edge in the old domain. Its original linking difference is zero and each successive nearest integer of zero is zero. Thus one may first minimize the original cost separately for each old record and pair of totals, test that candidate for admissibility and only then compare the passing candidates over the old records. This also preserves a representative of the reference. The canonical prefix argument for~\eqref{cap} works by the assertion on equal columns, applied successively. On changing the record sets the old linear coefficients on newly recorded positions are incorporated into the new offsets.

When using only a linear number of additional rows, it is convenient to reduce the predictors modulo integer row combinations. In place of the integer rows use their residuals after subtracting their predictors and the local rows. This triangular change has ones on its diagonal, and only the linking totals acquire known translations from the local equations. Reduce the coefficients of a predictor in these coordinates into $[0,1)$, starting with the last coefficient, by subtracting integer combinations of the actual rows. On free positions a reduced predictor now has magnitude at most $d\Delta$ because the old residual coefficients have magnitude at most $\Delta$. The entry bound is therefore at most $(d+s)\Delta+1$. The appended height may have a separate additive constant on each local record. For any record it can be evaluated on the short completion used in the proof. Thus these offsets need only polynomially many bits, by summing the bounded integer increments from a reference and the free-column values. Recoding the origins of the maps only requires translating their totals. To see the bit bound for the triangular reductions, represent the initial predictor in the full list of actual rows by solving on an independent minor of edge images. Its denominator is bounded by the grid denominator and the size of that minor in the usual product bound. Subtraction of integer multiples of actual rows does not increase this denominator. Entries of the triangular inverse are sums of products along strictly ordered index paths, so the product of the individual row denominators clears all entries. The bit bound is polynomial in the list length and the bit sizes of its entries. The same calculation works after a rank loss by first representing a predictor on any independent rows and putting zeros elsewhere.

\section{Summing the local error bounds}\label{bands}

The maximum allowed gap in Theorem~\ref{tworecord} is useful for one brick. For a product we want to add the actual normalized gaps. Multiplying the largest gap by the number of bricks at every recursive step can give a much larger bound.

A prescription fixes a specified set of positions to given values.
We use two other operations besides changing the price. One is preparation, as in Lemma~\ref{prepare}. The other is prescribing any specified positions at their values in one feasible ordinary point, keeping the domain nonempty. A prescription of the entire old record is also allowed and is counted as one symbol. In that case the prescribed record has to be a listed one compatible with the other prescriptions. A prescribed free position goes into $F$ with a fixed value. These operations preserve every point which was in the ordinary domain and satisfies the prescriptions, subject to the canonical compression convention. In particular a canonical point cannot be discarded in a compression.

Let $D=(2+r+s+\Delta)^{r+s}$. We allow a fixed polynomial in $r+s+1$ operations, and constants in powers of $D$ may depend on that fixed polynomial. Fix an increasing geometric sequence of integers
\[
             M_j=U^j,\qquad 1\le j\le l,\qquad U\ge D^{C_1}.
\]
Here $C_1$ is a sufficiently large absolute constant. 

\subsection{Transferring a hyperplane cut to a smaller span}

A complication arises when the same cut is used at two different gap allowances. In a smaller span the columns surviving a cut need not span a hyperplane. Replacing the weight of the cut by a count of the changed positions would introduce a large determinant factor. The following lemma avoids this loss.

\begin{lemma}[Projection after a simultaneous deletion]\label{transfer}
Let $S$ be a span of original local columns, and $v$ a form on $S$ whose kernel $H_v$ there is spanned by original columns. Suppose that a remaining set $U$ has span $T_0\subseteq S$. Put $J=\{j\in U:vD_j\ne0\}$, and let $T_1$ be the span after deleting $J$. There is no assumption on the codimension of $T_1$ in $T_0$. Use the signed columns at a reference $z$ as in Section~\ref{guard}. Suppose~\eqref{widthtwice} holds with constant $H_0$ on $U$ and that for all points being compared with $z$,
\begin{equation}\label{positivebound}
       \sum_{j\in J}(vD_j)_+ |x_j-z_j|\le \rho N_S(v).
\end{equation}
Then after deleting $J$ the width bound holds with constant $2H_0+8\rho$. If $v$ is integral, the Hamming diameter on $J$ is at most
\[
          4\rho N_S(v)+2H_0 N_{T_0}(v|_{T_0}).
\]
\end{lemma}

\begin{proof}
Assume $J$ is nonempty. For one point $x$ put $u_j=|x_j-z_j|$,
$b=D_Uu$ and $b'=b-D_Ju_J\in T_1$. Work in the quotient $T_0/T_1$, with the quotient map denoted by $\pi$. The vector $u_J$ lies in the polyhedron
\[
                 \{y\ge0:\pi D_Jy=\pi b\}.
\]
It is a convex combination of vertices plus a nonnegative vector $w$ with $D_Jw\in T_1$. In particular $0\le w\le u_J$. This standard decomposition can also be obtained by splitting along dependent supports. A dependence with both signs gives a convex combination of two points with smaller support. A nonnegative dependence can be subtracted until a coordinate vanishes and the subtracted vector can be put in $w$.

At any vertex $y$ the used columns are independent in the quotient. Extend them to a basis of the quotient using deleted columns. Then $b-D_J y$ is the projection of $b$ onto $T_1$ along this column basis. By composition of the projections defining the norms, each such term evaluated at any form $q'$ on $T_1$ has magnitude at most $H_0 N_{T_1}(q')$. This uses the old width bound with $z$ as the second point.

For the remaining vector $w$, use a projection $P_2:H_v\to T_1$ along columns of $H_v$ and for each $j\in J$ the projection $P_j:S\to H_v$ along $D_j$. With $j_0\in J$ fixed, set $\bar q=q'P_2P_{j_0}$. Projection composition and the identity
\[
 \bar q-q'P_2P_j=\frac{\bar qD_j}{vD_j}v
\]
give $|\bar qD_j/vD_j| N_S(v)\le 2N_{T_1}(q')$. Since $vD_Jw=0$, the total absolute weight in $w$ is twice its positive weight. By~\eqref{positivebound} this gives
\[
     |q'D_J w|=|\bar qD_Jw|\le 4\rho N_{T_1}(q').
\]
Combining the two parts bounds $|q'b'|$. Comparing two points through $z$ gives the asserted width. The diameter estimate follows by subtracting the signed weight $vb$ from twice the positive weight and using $|vD_j|\ge1$ on $J$. 
\end{proof}

For an example of a drop by two, work in $\R^4$ with original columns $e_1,e_2,e_3,e_4,e_2-e_3+e_4$ and form $v=(0,1,1,0)$. Its kernel is spanned by the three annihilated columns. On the remaining set $\{e_1,e_2,e_3\}$ the surviving columns span just the line $\R e_1$, even though the intersection of the old three-space with the kernel has dimension two. Applying only the hyperplane argument within that three-space would leave a spurious direction $e_2-e_3$.

The proof uses two different projections. The projection of the old right-hand side uses a basis in $T_0/T_1$. Only the summand with zero image in this quotient is estimated using the larger space $S$. This separation is what permits a bound independent of the number of gap levels.

\subsection{A common ordinary domain}
The following result uses crucially that a point being protected is canonical in the \emph{original} problem.

\begin{lemma}[Several allowances in the same computation]\label{multiscale}
One can use the same ordinary domain for all $l$ allowances. It has the ordinary conclusions of Theorem~\ref{tworecord} and Lemma~\ref{prepare}. For any canonical $x$ put
\[
  m(x)=1+J+\sum_{\text{price operations}}
       \frac{dx-\min_{u\in X[F,x]}du}{a},
\]
where $J$ is the total number of prescribed positions and symbols in this brick. In each summand $F$ is taken immediately before that operation. For prices on added rows the numerator means the maximum price saving on the free positions with that prescription. If $m(x)\le M_j$, then at the end, for every ordinary $y$,
\[
                 \norm{x_F-y_F}_1\le D^{C_2} M_j .
\]
The bound holds at every intermediate time with the corresponding partial sum. The constant $C_2$ is independent of $l,U$. The work besides ordinary computation is polynomial in $l$, the bit lengths and the number of operations, times $D^{O(s+1)}$.
\end{lemma}

\begin{proof}
Use one ordinary calculation. For each active level $i$ keep a separate larger record $F^+_i$, containing $F$, and arrange that
\[
              F^+_i\subseteq F^+_j \quad(i<j)
\]
after each operation. All records start empty. A level can be abandoned when the number of prescriptions exceeds $M_i$. The remaining active levels form a suffix. A price gap conditional on $F$ suffices for every comparison conditional on a larger record. At level $i$ protect all canonical points for which the current partial sum $m(x)$ is at most $M_i$. Such a point was also protected at every earlier operation at this level. We bound widths and diameters for these points together with all ordinary completions, including the reference used before compression.

Write $H_i$ for the current width constant at level $i$, and put $A_i=D^{C_2} M_i$ for $i\ge1$, $A_0=0$, $M_0=1$. The intended bound for the diameter on $F_i^+$ is $A_i$. In choosing constants below we first derive a uniform upper bound for $C_2$ under the inequality $A_{i-1}\le M_i$. Then we take $C_1>C_2$ large enough to ensure this inequality and $U\ge16T$.

\paragraph{Independent provisional passes.}
Run the ordinary pass as in Section~\ref{protectbig}. Put aside the same cheapest positions in every larger record. Use the same $z$ and the same reduced prices at all levels. Starting on its own remaining set, each level $i$ makes its own hyperplane cuts by~\eqref{dualscore} with threshold $\theta_i=M_i a$. Use the construction of Section~\ref{protectbig} with one change. In each positive class of weight $d_J$ on which a fixing is proposed, allow the first
\begin{equation}\label{longcap}
  E+2+A_{i-1}+
    \left\lceil\frac{8(1+M_{i-1})a}{\alpha d_J}\right\rceil
\end{equation}
positions and propose fixing the later ones at $z$. Use integer upper bounds, truncated at the class size. The classes are taken on the provisional sets of the individual passes before making any of these simultaneous fixings. Their union is consistent since all use $z$.

The proof of retention in~\eqref{cap} still applies. For an ordinary completion obeying these proposed fixings, the price-dependent term in the estimate of its positive weight is now at most $8T(1+M_{i-1})a/\alpha$. By $U\ge16T$ and~\eqref{largealpha} this is at most $sH_i N_S(v)$. The extra count terms are bounded by $T(E+3+A_{i-1})+K_0$, at most $D^{O(1)} M_i$. For protected points use $\xi\le M_i a$ exactly as in Section~\ref{guard}. Thus the positive weight bound at this cut, in the notation of~\eqref{positivebound}, uses
\begin{equation}\label{ownrho}
            \rho\le O(s)H_i+D^{O(1)}M_i .
\end{equation}
Here and below the exponents hidden in $D^{O(1)}$ are independent of $C_1,C_2,U,l$. Each cut chosen at this level strictly reduces the rank. On termination, for a protected point the selected $w$-price still remaining is at most $2M_i a$ after at most $E$ omissions. This bound persists on all subsequent subsets of these positions.

Reconcile each level with the ordinary hyperplane cuts and high-price removals, as in Section~\ref{protectbig}, replacing $(T+2M)a$ by $2M_i a$. The charge for one such hyperplane is a multiplier $O(1)$ on the level's old width and an addition at most $D^{O(1)} M_i$ when the rank drops. The last high-price removal costs at most $D^{O(1)}M_i$ additively. These operations need no further fixings.

\paragraph{Inheriting the cuts of smaller allowances.}
At each level $j$ process the provisional hyperplane cuts of every active $i<j$, in their order within each such $i$. For a cut of level $i$ delete its \emph{whole} support still remaining at $j$, even if very few positions there were fixed. Before processing this cut the remaining set at $j$ is a subset of the set on which level $i$ made the cut. This follows from nesting at the previous operation, the common initial removal and the order within level $i$.

Let $q,\alpha,v,S,H_i$ refer to the provisional cut at $i$, just before its rank drop. For any protected point at $j$, the positive weight on the positions to be deleted is at most
\[
         E N_S(v)+\frac{2M_j a+P(q)}{\alpha}
          \ \le\ \bigl(E+3s H_i M_j/M_i\bigr)N_S(v).
\]
Indeed the surviving positions have the price estimate of level $j$, while $qD_t\ge\alpha vD_t$ on the positive positions of the cut at $i$. The last inequality uses~\eqref{largealpha} with $\theta_i=M_i a$. Ordinary completions satisfy~\eqref{ownrho} for this cut. Lemma~\ref{transfer} therefore gives the update
\begin{equation}\label{crossupdate}
         \frac{H_j^{\rm new}}{M_j}
           \le 2\frac{H_j^{\rm old}}{M_j}
                 +O(s)\frac{H_i}{M_i}+D^{O(1)}
\end{equation}
whenever the deletion is nonempty. Both old constants on the right are taken at ranks strictly larger than the new rank on the left. The lemma also bounds the diameter on the deleted positions. In particular no determinant factor occurs in~\eqref{crossupdate}.

\paragraph{Completing the prescriptions.}
All the proposed fixings are imposed on the ordinary domain. They have zero ordinary diameter. Fixings of levels $i\le j$ are already in the enlarged record at level $j$. For a fixing proposed at level $i>j$, consider the class used in~\eqref{longcap}. A protected point at $j$ changes at most $A_j$ positions of the class inside its provisional larger record compared with $z$. Outside this record the price estimate of level $j$ allows at most $E+4M_j a/(\alpha d_J)$ changes in the class, using the data of level $i$, since $w_t\ge\alpha d_J/2$ there. The canonical prefix property implies that~\eqref{longcap} includes all these changes. Thus these higher-level fixings cost zero diameter at level $j$. This argument uses the pre-compression reference, which satisfied the old and provisional ordinary conditions. After adding all the fixed positions to every level the larger records are nested. The only removals specific to a level other than the common removals are supports of hyperplane cuts, which have been inherited by all larger levels.

\paragraph{Uniform constants.}
Here is a precise way to close the induction. First calculate upper estimates through all provisional and inherited cuts, treating the higher-level fixings in prior rounds as having zero diameter. This is the induction hypothesis, and does not yet assume that these fixings are free in the current round. At each rank, updates without a rank drop increase a given normalized width $H_j/M_j$ by at most $D^{O(1)}$ in total over its history. Indeed preparations cost the common scarce classes, free prescriptions cost at most $M_j$ at this level, and imposing a record symbol extends no set of positions. The common removals in a price round have the stated additive bounds. The number of operations is polynomially bounded. Any nonempty hyperplane deletion strictly drops rank, including preparation and reconciliation. At a drop the new normalized width is at most $O(s+1)$ times the maximum normalized width at strictly higher ranks, plus $D^{O(1)}$, by~\eqref{ownrho},~\eqref{crossupdate} and the one-level updates. Hence descending induction on the at most $s+1$ ranks bounds every normalized width by
\[
                  (O(s+1))^{s+1}D^{O(1)}=D^{O(1)}.
\]
Every such deletion has normalized diameter $D^{O(1)}$ by Lemma~\ref{transfer} or~\eqref{weightednew} and~\eqref{normboundnew}. The cofactor bounds apply to $v$ also when evaluated on a smaller span. These diameter terms are only added, with at most $s$ nonempty hyperplane deletions per level over its history. Thus the provisional diameter divided by $M_j$ is at most $D^{O(1)}$. Take $C_2$ larger than this absolute exponent. The provisional estimates now justify the zero-diameter assertions for higher-level fixings in the current round, completing induction over operations. All bounds hold before discarding the reference in any compression.

The extra work uses the same LPs and projection enumeration as before, and at most quadratically many comparisons of levels in a round. This proves the lemma.
\end{proof}

Here is the form used for the search. Mark a brick the first time its point would fail an ordinary price guarantee or the first time the algorithm prescribes positions or a symbol in it. It stays marked. The marks are only part of the proof. A canonical unmarked point stays in the ordinary domain. On a marked brick use the full local fiber with just the bits on $F$ fixed to the unknown point. Denote the resulting product by $Z$, and the known ordinary product by $Y$. The two products have the same free columns on marked bricks, and their record offsets there need not be compared. A useful budget is
\begin{equation}\label{budget}
   b=1+\sum J_i+
       \sum_{\text{price operations}}
       \frac{\sum_i \rho_{Z_i}(d,x_i)}{a},
       \qquad
       \rho_{Z_i}(d,x_i)=\max_{v\in Z_i}d(x_i-v).
\end{equation}
Use the product just before each operation. On an unmarked brick the ordinary gap dominates the gap conditional on its own record. The number of marks is at most $b$. Thus $\sum_{\rm marked} m(x_i)\le 2b$ (using the entire past in computing each summand). Whenever $2b\le M_l$, summation at the first adequate level separately for each mark gives
\begin{equation}\label{totaldamage}
   \sum_{\rm marked}\norm{x_{i,F_i}-y_{i,F_i}}_1
             \le 2b\,U D^{C_2}\qquad (y\in Y).
\end{equation}
This bound is linear in the accumulated budget. Neither the levels used in this summation nor the identities of the marked bricks need to be guessed.
\subsection{Conditional price tests with auxiliary fixings}\label{extrafix}

The cost argument will at times ignore some moves meeting an additional set of positions fixed at $x$. These fixings may be different in different tests. The algorithm is given no list of them. We give the precise change to the preceding construction.

\begin{lemma}\label{hiddenpin}
In any price operation allow the gap conditional on the old record in Lemma~\ref{multiscale} to be calculated after also fixing an arbitrary set of $j_*$ further positions at $x$. Charge $j_*$ in $m(x)$ in addition to the resulting normalized gap. The statement of the lemma continues to hold with this new charge. The algorithm need not know these positions or their numbers. The same holds for the conclusions on the larger records.
\end{lemma}
\begin{proof}
Only the estimates on a protected point in a larger-record pass require attention. At level $i$ there are at most $M_i$ extra positions. In the dual score~\eqref{dualscore} of that pass use $H_i+2M_i$ in place of $H_i$. Continue to use the ordinary score without modification in the ordinary pass.

On a current remaining set $U$ temporarily omit those extra positions $J$ from the fractional box problem in~\eqref{stripout}. The actual selection on $U\setminus J$ has an attainable right-hand side. On evaluation by $q$, its magnitude is bounded by $(H_i+M_i)N_S(q)$ by subtracting the selected contribution on $J$. The dual penalty $P$ decreases by at most $M_i N_S(q)$ since all reduced prices are nonnegative. Thus the modified score bounds the restricted fractional minimum. One common dual box suffices. Indeed one can bound the size of a basic dual optimum on independent column coordinates for every subcollection by the same determinant and price bit bounds, using zero on a complementary space. Equivalently, on each sign region with these extra positions absent, extend the annihilator of the lineality space by independent coordinate equations to select a basic point. This calculation is only for the size of the box.

Apply~\eqref{stripout} on the restricted box. There are now at most $E+M_i$ omissions in the estimate of the selected prices when viewed on $U$. In the positive-weight calculation they contribute at most $(E+M_i)N_S(v)$. The two changes add only $O(s+1)M_i$ to the right of~\eqref{ownrho}. At termination the $2M_i a$ bound holds with $E+M_i$ omissions. The inheritance proof can use this larger number, increasing its normalized additive term by a constant. For the zero-diameter proof of higher-level fixings use $E+M_{i-1}$ in place of $E$ in~\eqref{longcap}. This covers the $E+M_j$ omissions at every smaller level $j<i$. For $i=1$ the harmless extra allowance is one. The extra count in each class has the same bound as the earlier additive terms. The descending-rank induction is unchanged. No extra fixing here needs to be imposed on the ordinary domain.
\end{proof}

At a given node of the search a prohibition means that a bit or a record symbol is fixed to its value at $x$ in $Z$. With a set $J_*$ of prohibitions write $Z[J_*]$ for the resulting product. Charging a symbol costs one. On unmarked bricks touching a prohibition, use the actual record of $x$ when computing a gap conditional on that record. Fixing a symbol is then automatic. Consequently the sum of the charges of Lemma~\ref{hiddenpin} is bounded by the gap in $Z[J_*]$ divided by the tolerance, plus $|J_*|$. In making this price test mark all bricks touching $J_*$ as well as the usual failures. The same proof of~\eqref{totaldamage} applies, with $|J_*|$ counted in the budget. The auxiliary product for analysis of this particular price can keep these prohibitions. In the child they may all be released except for the usual rule for records in the auxiliary product. The conditional estimates for later tests are always applied at their own times.

\section{Disjoint local changes and the error bound}\label{profiles}
\running{Reservations}

We give the modification of the local construction needed to keep the total budget small. The simplest way to ensure that a large set of switches avoids unknown changes would be to reserve many more positions than the possible Hamming discrepancy. Paying for all those positions in the budget would multiply it repeatedly by a power of $D$. We instead charge for how many times a brick was used.

\subsection{Nested restrictions of a brick}
For an ordinary domain prepared at $z$ construct a family of nested subsets, called profiles here. The profile of index zero is the domain itself. Use the first level whose allowance is at least $1+J$ as a lower limit on levels for positive indices. A positive integer index $a_0$ uses the first such level $j$ with $M_j\ge a_0$. This operation, when committed, has the following rules.
\begin{enumerate}
\item Add $a_0$ to the prescription count $J$ in the definition of $m(x)$ and in~\eqref{budget}, and mark the brick. Do not separately charge the positions of the profile.
\item Fix the record and certain other positions at $z$, with all completions allowed on the remaining positions. The resulting domain is prepared and has one record. At index zero there is no charge and no change of the domain.
\item The bounds of Lemma~\ref{multiscale} and~\eqref{totaldamage} persist, with possibly larger absolute constants. Use the same polynomial bound on the number of operations, counting the whole family as one operation.
\end{enumerate}
The following property is used \emph{before} committing the operation. Let $x$ be a canonical point in the original local fiber with $m(x)\le a_0$. Prescribe the old ordinary record at $x$, and at most $a_0$ other positions at $x$. Every edge image of the positive-index profile can be realized by a pair at distance at most $D_0$ with these prescriptions, using the free linear columns. Record offsets are irrelevant on such a pair.

\begin{proof}[Construction and proof of the properties]
Use temporary copies of the larger records at all levels. For this application the larger records must be available even when the algorithm cannot decide which levels have already been exceeded by auxiliary price costs. The original discard rule was based only on the known prescription count. One can equivalently keep the sets at all levels and require the estimates only at levels still active. To avoid any need for an estimate at an abandoned level, start the positive profiles at the first level with $M_j\ge 1+J$ for the old known $J$. Round every positive index up to at least that level. All subsequent active levels include that starting level or a larger one.

Use the orientation at $z$. In increasing order of the levels do the following, inheriting all previous removals. On the remaining positions put aside every class of size less than
\[
                        20(G+1)^3+2D_0+2M_j
\]
with a common original $(B,A)$ column and a common reference bit. Their number of positions is at most $D^{O(1)}M_j$. Use the enlarged ordinary row list only for computing edge images. Its free columns agree on each class by Theorem~\ref{linlift}. For each current span $S$, test the primitive hyperplane forms $v$ given by the sign cones of its columns. If one satisfies
\begin{equation}\label{scarceplane}
     \sum_{t\ \mathrm{remaining}}(vD_t)_+
         \le (H_j+C_0 M_j) N_S(v),
\end{equation}
remove its entire support and continue. Here $H_j$ is the current width bound for the larger record at level $j$, adjusted after each removal. Choose $C_0=D^{O(1)}$ greater than $10(1+D_0+G(2\Delta+1)^s+G^2)$. These cuts do not split a class. Test both signs and stop when no such cut exists, or when the rank is zero. Fix all removed positions and the entire temporary larger record at $z$ for the ordinary profile of this level. Positive spanning follows from failure of~\eqref{scarceplane}, since otherwise a nonzero functional nonpositive on all columns exists, and one extreme ray with this property suffices. The multiplicities imply preparation.

For clarity about inheritance, at level $j$ first take its old larger record. Then replay the removals of all preceding active levels in order, ignoring positions already removed. A class removal is inherited by adding the same positions, even if the remaining portion has a different size. At a hyperplane deletion the positive bound~\eqref{scarceplane} is valid on every subset. Apply Lemma~\ref{transfer} in the current span. The update of the normalized width is bounded by~\eqref{crossupdate}, since $M_i\le M_j$ at a source level $i\le j$. All inherited class counts together sum to $D^{O(1)}M_j$ by geometric growth. The descending-rank argument in Lemma~\ref{multiscale} applies verbatim, also for the temporary larger records. If a level is selected, keep these enlarged records at that and all higher levels. All lower levels for which the new known count exceeds the allowance may be discarded. Indeed if the selected level is above the first active one, $a_0$ already exceeds the preceding allowance. The ordinary recorded set is the selected temporary set. Its newly recorded bits are fixed, so the ordinary width estimate persists. If the index is zero just discard the temporary computation. These arguments prove the bounds and nesting, including for varying references at different operations.

We prove the edge assertion. On the final remaining set $O$ at the selected level use the signed variables at $z$. Their needed right-hand side when fixing the complementary bits at $x$ is $b'=B_O(x_O-z_O)$, and
\[
                 |q b'|\le H_j N_S(q)
\]
for every form on $S$, by the temporary width estimate. Group positions by their signed local column. A fractional choice attaining $b'$ can be made with every group count between $m_0$ and its size minus $m_0$, where
\[
                 m_0=M_j+D_0+G(2\Delta+1)^s+1.
\]
For this assertion increase $C_0$ above, if needed, to exceed $10(2\Delta+1)^s(2+D_0+G(2\Delta+1)^s)$. The support function of the full signed box at $q$ is $\sum(qD_t)_+$. Shrinking the group intervals loses at most $(2\Delta+1)^s m_0 N_S(q)$. The desired support inequalities follow on every sign-cone ray by failure of~\eqref{scarceplane}. They extend to each cone by linearity of the shrunk box support on it. The group intervals are nonempty by the multiplicity threshold above, using $(2\Delta+1)^s\le G$. This proof includes the zero space.

An integral solution at the original counts of $x$ exists. Decompose the difference between it and the fractional counts into conformal circuit multiples as in~\eqref{stripout}, subtracting their integer parts from the integral counts. The resulting integral counts are within $G(2\Delta+1)^s$ of the fractional ones in one-norm. Each group can therefore accommodate the values of the additionally prescribed bits and another $D_0$ specified bits, with either orientation.

Take the free change of the profile edge. If it uses prescribed positions, replace them by unused copies in their joint classes, avoiding all prescriptions. There are enough copies by the threshold. Force the starting values on the resulting support, which has size at most $D_0$, using the integral counts just obtained. Applying the change preserves the local equations and realizes exactly the original edge image. All positions outside $O$ may stay at $x$. This proves the assertion. If the old ordinary domain is used on the auxiliary side, $x$ belongs to that domain, so its record is permitted. For a symbol fixed at $x$ the construction already leaves that record unchanged.
\end{proof}

All profile computations use the projection and hyperplane enumerations of Section~\ref{guard}. To enumerate sign-cone rays one only needs the independent annihilating columns and the two orientations. No enumeration of sign patterns on all positions is required.

\parttitle{The recursive algorithm}
\section{The search and its auxiliary product}\label{state}
\running{The price search}

From now on consider a binary problem, with linear integral cost $c$. The letter $r$ counts all linking equations. No objective equation is included. In an affirmative instance choose $x$ to be a minimum-cost solution, breaking ties lexicographically. All marks, as well as $x$, are used only in the proof. The search takes the cheapest actual solution it finds. The same procedure detects infeasibility.
 
\subsection{Parameters}
Choose $e$ to be the least integer $e\ge4$ with
\begin{equation}\label{resolutionnumber}
                 e^e\ge10^6(r+1)(e+1).
\end{equation}
Thus $e=\Theta(\log(2+r)/\log\log(4+r))$, by taking logarithms. We compare volumes after adding a fixed centrally symmetric set
to the sets being measured. We call the added set the buffer, and
the volume of the sum the buffered volume. A ratio of these volumes
will occur to the power $O(e)$. The use of a buffer is explained in Sections~\ref{horizontal} and~\ref{cells}. Write
\[
 U=2^{\lceil C\log_2 D\rceil},\quad L=U,\quad
 B=U^{100000e},\]
\[R=U^{50}B,\qquad W=R U^{-5000e},\quad \omega=R U^{-2000e}.
\]
Take $C$ a sufficiently large absolute integer. A factor $D^{O(1)}$ for lengths, basis estimates or any fixed polynomial in the dimensions can be absorbed in $U$. In Lemma~\ref{multiscale} use $l=10^6 e$, $D^{C_2}\le U$, and the bound $(10^4(1+r+s))^{10}$ on the number of local operations. The ordinary bound $K$, $D_0=G(K+1)$ and the lengths of local changes are independent of $C$. A node has a bound $\bar b$ on~\eqref{budget}, initially $B$. We will have $\bar b\le U^{10}B$ throughout the tree. The radius $R$ is fixed throughout.

A node carries a prepared ordinary domain $Y$, possibly with added linking rows as in Section~\ref{linearheights}. Its difference lattice $\Lambda$ is generated by the linking images of all edges (as defined there), on all bricks. Write $P$ for their convex hull, using both signs and zero. We use coordinates of this lattice in its span, of dimension $d$. Affine origins are translated as necessary. One may equivalently use the full list of actual linking rows and restrict forms to the span in all geometric calculations. We retain all the original rows. For an ordinary assignment $y$ write $a(y)$ for the sum of its linking values.

The auxiliary product $Z$ is as in Section~\ref{bands}. On a marked brick use the ordinary free columns, with arbitrary additive constants to define differences in $Z$. We use the same notation $a$ there, initially taking differences within that product. Each difference within either product splits into disjoint changes of length at most $D_0$ with linking images in $P\cap\Lambda$. For $Z$ on a marked brick these are just the ordinary local kernel changes avoiding the recorded positions. They occur as actual edges of $Y$ by Lemma~\ref{edgeprepare}. This is why preparation is used.

\paragraph{Convention on auxiliary edges.}
In $Z$ and every restriction of $Z$ within this node use only pairs at distance at most $D_0$ in one brick \emph{whose linking difference is actually an edge image of the current $Y$}. The decompositions just given meet this convention. On a marked brick a longer change of length between $G$ and $D_0$ might split into several available images without itself occurring in $Y$. We do not include it merely on the strength of that decomposition. In particular every auxiliary edge body below is contained in $P$, and its lattice is a sublattice of $\Lambda$.
 Choices of endpoints of disjoint changes based at the same point are independent, with one symbol charged for any record change.

\begin{lemma}[Comparison at a common price]\label{compare}
Assume that $x$ is represented as above, with budget at most $\bar b$. There is an ordinary point $y$ within Hamming distance $U^4\bar b$ of $x$. Moreover, for every linear functional $p$ on the linking space a maximizer in either product has a maximizer in the other product within that same bound. The assertion holds also with an arbitrary common linear objective on the bits added to the price, provided differences within one record on each side use the same free coefficients.
\end{lemma}
\begin{proof}
On the marked bricks compare two records, one on each side. Their total distance on the recorded sets is at most $2U^2\bar b$ by~\eqref{totaldamage}. Take a nearest point of the other product, or a nearest maximizer there in the price assertion. A short conformal local move in the difference avoiding the recorded positions could be exchanged in both directions. In the price assertion its price must be zero by the two optimalities. Removing it would contradict nearness. The other moves number at most the recorded distance, each of length at most $G$. On unmarked bricks one can use identical points. This proves both estimates.
\end{proof}

\subsection{An approximate center and a support function}\label{center}
For the correct path there is a known center $t$ in the affine span of ordinary sums such that one ordinary $y$ as in Lemma~\ref{compare}, taken equal to $x$ on the unmarked bricks, has $a(y)-t\in RP$. We call such a point a filling. The root center is the given target. When there are free additional totals, the center assertions in this paragraph and in~\eqref{lipschitz} refer to the horizontal projection defined in Section~\ref{horizontal}. If a local fiber is empty, or the target is outside the affine span of the prepared root sums, return infeasibility. One can also reject a target outside their affine lattice. At the root preparation and compression keep the canonical solution. At any node any two fillings within the stated distance of $x$ differ by at most $2U^4\bar b$ in the norm of $P$, by disjoint decomposition. Write
\[
  \|p\|_*=\max_{v\in P}p v,\quad
  F(p)=\max_{y\in Y}\{p(a(y)-t)-cy\},\quad
  F_x(p)=\max_{z\in Z}\{p(a(z)-a(x))-c(z-x)\}.
\]
In particular $F_x$ is a nonnegative function. For every pair of prices we claim that
\begin{equation}\label{lipschitz}
  |(F-F_x)(p)-(F-F_x)(q)|\le 3R\|p-q\|_* .
\end{equation}
Indeed, on a segment of prices the functions are piecewise affine. On each open piece match maximizers by Lemma~\ref{compare}. To bound the discrepancy of their slopes, compare each with its own base point (the filling and $x$). One can take identical maximizers on the unmarked bricks. On a marked brick first remove from the difference between the two base points and also from the difference between the two maximizers the recorded coordinates. The difference of the two remaining discrepancies is a local kernel vector if the ordinary records agree. For different ordinary records the following argument bounds the discrepancy as well.

Fix the record of the ordinary maximizer, and take a nearest ordinary completion at that record to the filling on each marked brick. The total additional distance is at most $GK$ times the number of marks. Its linking displacement from the filling is in $GK\bar b P$. Now the two discrepancies, formed using this completion in place of the filling, agree on the recorded positions. Their free difference is a kernel vector of length at most $2U^4\bar b+GK\bar b$. Split it into short conformal integer kernel vectors. The entries of this difference may have magnitude two. We justify the bound in $P$ for that case just below. Including $a(y)-t$ gives the bound $3R$ on the discrepancy in the primal norm, hence~\eqref{lipschitz} by integration.

Here and subsequently, an integral free kernel vector of length $q_0$ has linking image in $3q_0 P$. In a short summand expand repeated positions in distinct copies of the same signed local column as in Lemma~\ref{edgeprepare}. Its image is an actual edge image plus at most the length of the summand in signed differences of copies. These differences are themselves edge images. All added rows are linear there, so the equality holds for all the linking coordinates. This proves the claimed bound, with slack.

\subsection{Volume and lattice conventions}\label{counts}
Define
\[
                  \Psi(P,\Lambda)=\frac{d!\vol_d(P)}{2^d\det\Lambda}.
\]
Use one in rank zero. Volumes and determinants are computed in the same span. A crosspolytope of independent edge images gives $\Psi\ge1$. Initially $\Psi\le r!(\Delta D_0)^r\le D^{O(r)}$ by projection to independent original coordinates. Restricting the ordinary domain does not increase $\Psi$. Every child edge is a parent edge in the parent coordinates. When rank drops, join the new body successively to opposite pairs of independent old vectors. Double cones give the claimed inequality since an extended lattice basis of the smaller lattice spans a sublattice of the old one. In particular the ratio also pays for the index in the saturated child span. A rank-increasing integer row with errors at most $\epsilon$ about a linear prediction on every edge multiplies $\Psi$ by at most $(d+1)\epsilon$. Shear off the prediction, use containment in the product with $[-\epsilon,\epsilon]$, and use the fact that the new vertical lattice spacing is at least one.

For a spanning set of vectors, we call a basis selected from that set
a \emph{spanner} if every vector in the set has coordinates of absolute
value at most two in the basis. We construct such a basis as follows. For a finite vector set of rank $d$, choose independent members and replace a column when the absolute value of some coordinate of another member in this basis exceeds two. Each replacement at least doubles the determinant. If $V$ is the resulting basis, then
\[
        d^{-1}V[-1,1]^d\subset P\subset 2V[-1,1]^d .
\]
The same argument works by LP on rational polytopes, using vertices. The number of iterations is polynomial in the bit bounds. Volume comparisons via these boxes have errors at most $(10d)^{O(d)}$. A lattice generated by the members has a fundamental region inside $dP$, by reduction modulo the basis and subdivision into cosets. A translate of $aP$ contains at most $(C_3(a+d))^d\Psi$ lattice points, by adding the region and comparing volumes. To list them one can enumerate cosets of the spanner lattice and then the grid in each coset. The same bounds up to $d^{O(d)}$ suffice.

The only type of child that adds a row will reduce $\Psi$ by at least $L$. Therefore the total number of additions is at most $(\log\Psi_{\rm root})/\log L\le r$ by increasing $C$. In particular $d\le 2r$. One can apply this argument at a putative first excess, since the rank estimate for a single addition uses only the preceding dimension. All absolute size estimates using $d$ below use this bound.
\subsection{Horizontal coordinates and windows}\label{horizontal}
The algorithm uses a rational subspace $V$ of the full difference space. Its elements have zero original linking coordinates. Initially $V=0$. They describe the additional linking coordinates whose values have been left free. We call the quotient by $V$ the horizontal space, and write $\pi$ for the quotient map, $m$ for its dimension, $P_h=\pi P$, $\Lambda_h=\pi\Lambda$, $\Psi_h=\Psi(P_h,\Lambda_h)$. It is a lattice in the quotient by rationality. Use the same quotient on affine totals. At a restriction take the intersection of $V$ with the new difference space. At a row addition also include the new vertical line. Thus the previous horizontal coordinates still suffice, restricted to the new affine span. Another operation will reduce $V$ by a hyperplane, increasing $m$ by one.

The center $t$ and its guarantee are only in the horizontal space. Use $\pi a(y)$ in place of $a(y)$ and $P_h$ in place of $P$ there. In particular~\eqref{lipschitz} holds for horizontal prices. In the full space, translate the auxiliary totals so that $a(x)=a(y)$ for a filling $y$. Then
\begin{equation}\label{haus}
       \left|\max_{z\in Z}p a(z)-\max_{w\in Y}p a(w)\right|
                       \le U^{10}\bar b\|p\|_*
\end{equation}
for every full price, by the same discrepancy proof, with no center error. These translated totals are used only in the proof. A displacement from $x$ in $V$ preserves all original linking equations.

Carry a window of convex constraints on horizontal totals, each represented by linear inequalities with auxiliary variables. Intersect it at every node with the box about $t$ of spanner coordinates of magnitude at most $4R$, using a spanner from the horizontal edges. Intersect also with $t+2RP_h$, using its linear projection description. It lies in the preceding box. Inherit all earlier inequalities by the natural projections and translations. At price restrictions also add the slab specified below. Use
\[
  \mathcal K=\conv\pi a(Y)\cap\{\text{window inequalities}\}.
\]
Discard empty windows. The following invariant will be justified below. On a correct path every ordinary point within $R/U^{10}$ bits of $x$ lies in every current window, with slack in the box tests. Indeed for any ancestor compare it to the ancestor filling using the ancestor edge decomposition, since ordinary domains are nested. The extra slab tests are verified in Section~\ref{bandslit}. Thus in positive horizontal rank the window contains the filling and endpoints of nearby realizations of all horizontal edges by the construction of pairs below. Its difference body contains $P_h$. Test this by LP at every node and discard on failure. In particular every surviving window has full relative dimension. We will also use the elementary estimate that a convex body contains a translate of $1/(2m+2)$ times its difference body, by centering at the barycenter of a maximum-volume inscribed simplex and using barycentric coordinates.

\paragraph{A volume with a fixed buffer.}
For a set $A$ of horizontal totals and the current node define
\[
        S=R U^{-2000}P_h,\qquad A^{\rm b}=A+S,\qquad
        \chi=\frac{m!\vol_m(\mathcal K^{\rm b})}{(2R)^m\det\Lambda_h}.
\]
In dimension zero use one for a nonempty point. The buffer is used only for estimating volumes. In all membership and cost tests the actual sets remain unchanged. As $\mathcal K\subseteq t+2RP_h$, we have at every surviving node
\begin{equation}\label{padlimits}
              U^{-2000m}\Psi_h\le \chi\le 3^m\Psi_h .
\end{equation}
In particular the possible range is $D^{O(r)}$ independently of the size of $e$. A small width in a direction that has already become thinner than the buffer will have little further effect on the count.
\subsection{Comparison after temporary fixings and with a cost budget}\label{captransfer}
Set $\delta_0=1/16$. At a node write $X=Z[J_*]$ for any set of at most $U^{1100}$ prohibitions at $x$. This $X$ denotes the whole product at the node, as distinct from the notation for one local fiber in Section~\ref{guard}. Translate as above so that $y_*:=a(x)$ is the total of an ordinary filling. For any full price $p$ use
\[
 d_p(w)=cw-pa(w),\quad
 H_X(p)=\min_{w\in X}d_p(w),\qquad
 G_X(p)=\delta_0+d_p(x)-H_X(p).
\]
Use the analogous minimum $H_Y$. A horizontal price always means its pullback by $\pi$. All comparisons of costs use the actual bits. For $D'=X,Y$ and $l\ge0$ put
\[
 {\cal A}_{D'}(p,l)=
 \{v:\ (w,v)\in\conv\{(z,a(z)):z\in D'\},\
                     cw-pv\le H_{D'}(p)+l\}.
\]
Translating the linking coordinates has no effect on a price gap.

\begin{lemma}[Transferring near-optimal totals]\label{capdistance}
The following estimates are uniform in the price and the cost coefficients. For horizontal prices,
\[
 |(F-G_X)(p)-(F-G_X)(q)|\le 3R\|p-q\|_{h,*},
       \qquad \|p\|_{h,*}=\max_{v\in P_h}pv .
\]
For every full price $p$ and $l\ge0$, each of $\mathcal A_X(p,l)$ and $\mathcal A_Y(p,l)$ is contained in the other plus $(R/U^{20})P$. Also there is an ordinary point within $R/U^{20}$ bits of $x$ whose loss at $p$ on $Y$ is at most $G_X(p)-\delta_0$.
\end{lemma}
\begin{proof}
A nearest minimizer in $Z$ to a minimizer in $X$ differs by at most $D_0|J_*|$ bits. Indeed a disjoint change missing all prohibitions could be exchanged and then omitted by optimality and the nearest choice. The same argument works from $Z$ to $X$. It also works in the presence of any extra common linear objective. Combining with Lemma~\ref{compare} proves the assertion about minimizers needed for~\eqref{lipschitz}. In the full translated coordinates, for any two prices,
\begin{equation}\label{fulllip}
 |(H_X-H_Y)(p)-(H_X-H_Y)(q)|
                  \le (R/U^{20})\|p-q\|_* .
\end{equation}
This follows by the same integration of slopes as in~\eqref{haus}, with the additional distance $D_0 |J_*|$ measured in $P$. The difference between $\pi y_*$ and $t$ accounts for at most $R$ in the horizontal assertion.

For the second assertion take the epigraph above the joint convex hull, using height $cw-pv-H_{D'}(p)$. Its support in direction $(q,-1)$ is $H_{D'}(p)-H_{D'}(p+q)$. Equation~\eqref{fulllip}, homogeneity and passage to the limit at last coordinate zero bound the difference of these supports by the support of $(R/U^{20})P\times\{0\}$. Positive final coordinates have infinite support. Separation gives both inclusions, and slicing at height $l$ proves the assertion.

For the last statement consider a brick where a record is fixed in $Z$ or a prohibition occurs. Take a minimizing point of $Y$ for the price. Split its difference from $x$ into conformal short local moves on the original bits. Apply to $x$ exactly those meeting the record or a prohibited position. The result has the minimizing record and is an ordinary point. The remaining changes can be applied together at $x$ in $X$, with the same free price differences. On untouched bricks use $x$ itself, with all possible improvement available in $X$. Thus the loss of the ordinary point is at most the price improvement in $X$. The number of changed bits is at most $G$ times the sum of the record distances and the number of prohibited positions. Use~\eqref{totaldamage} on the marked bricks and $K$ on the other touched bricks. This proves the claimed bit bound.
\end{proof}

\section{Disjoint changes and detection of a new row}\label{rounding}
We first describe an elementary construction used both in our search and in the existence proof.

\subsection{Disjoint changes based at a prescribed point}\label{gadgets}
Work first in either product, with reference $w$. Prohibiting a position or record symbol means fixing it at $w$. At a marked brick of $Z$ no symbol is needed. To realize an edge difference we use two alternatives to $w$ in the same brick whose difference is the given edge. Both alternatives together use at most $D_1=10(D_0+1)^2$ positions and symbols, counted by the union of the changes from $w$.

Such a pair is available for every edge of the product with the already prohibited coordinates fixed. Indeed, for the edge $u,u+g$ decompose $u-w$ disjointly and keep just the changes meeting $\supp g$ and the one changing its record, if any. At most $D_0+1$ changes remain. Their sum applied to $w$ agrees with $u$ on $\supp g$ and on its record. It can therefore also be used with $g$ applied. The two alternatives have the required linking difference, including record offsets, and respect all prohibitions. Disjoint pairs based at $w$ permit independent endpoint choices. A pair using a record symbol is the only one in that brick allowed to change the record.

In one round successively select an available edge whose image is not a signed sum of the images already selected in that round, with coefficients $-1,0,1$. Take its pair and prohibit all the positions and symbols it uses, also for future rounds. Stop the round when no such edge remains. The number of selected images in a round is at most
\[
           j_0=100(1+2r+\lceil\log_2(2+\Psi_{\max})\rceil)^2,
\]
where $\Psi_{\max}=1+r!(\Delta D_0)^r$. Indeed their subset sums are all distinct, and for $q$ selected images their number is at most $(C_3(q+2r))^{2r}\Psi_{\max}$ after increasing the harmless absolute constant in $j_0$ if necessary. We have $(10d j_0)^{O(d)}\le D^{O(1)}$ for any fixed absolute exponent in this estimate. Each edge remaining after all rounds is a signed sum of the images of \emph{each} round. This holds also after further restriction. We use the actual edge for the signed sum test and its pair only for the prohibition. This distinction avoids a loss of $D_1$ in every direction.

\section{Price cells and two resolutions}\label{bandslit}
\running{Price cells}
For readability we use the letters $p,q$ only for horizontal prices in this section. Put
\[
  \sigma(q)=\max_{y\in Y}\{q\pi a(y)-cy\},\qquad F(q)=\sigma(q)-qt.
\]
Write $f(u)$ for the minimum of the linear cost on the joint convex hull of bits and linking totals in $Y$ at horizontal total $u$. In particular
\[
                 \ell_q(u)= f(u)-qu+\sigma(q)\ \ge0 .
\]
This loss is computed in the parent and retained as a function of its horizontal coordinates. It uses no price information at descendants.

\subsection{Ensuring width of the window}
Perform $\lceil R/U^{100}\rceil$ ordinary disjoint rounds at any reference by the construction of pairs of Section~\ref{gadgets}. Provisionally fix their positions and symbols and prepare. If the horizontal rank drops or $\Psi_h$ decreases by a factor at least $U$, take this restriction alone as the child, charging the prescriptions. As throughout the proof use spanner estimates so the volume test always accepts a decrease by $U^3$ and only accepts a decrease by at least $U$. The new budget bound may be $\bar b+B/U$. If neither happens discard the provisional restriction. We may take this test also on a temporarily price-restricted domain below. In the first application at a node, on a correct path we then have
\begin{equation}\label{widthwindow}
     (R/U^{120})P_h\ \subseteq\ \mathcal K-\mathcal K
                        \ \subseteq\ 8mR P_h.
\end{equation}

Indeed, the provisional horizontal body contains $U^{-5}P_h$ by the volume ratio and symmetry (see~\eqref{robustbounds}). At each price, each round has a signed sum attaining at least the support of the provisional body. Choose the two endpoints of its pairs according to the signs, with common choices on zero coefficients. Simultaneous choices over the rounds give two ordinary points with this difference summed over all rounds. They differ on at most $D_1j_0\lceil R/U^{100}\rceil$ positions and symbols, in the notation of Section~\ref{gadgets}. The difference can be realized near a filling. In the disjoint decomposition from the filling to the first point, keep only changes meeting the difference support or changing a record which differs between the two points. One can now switch to the second point on that support, including whole differing records. The linking difference is unchanged. The two new points are within $R/U^{10}$ of $x$ by $D_0,D_1,j_0\le U$ and the filling bound. The window invariant proves the first inclusion by support functions. The second follows from the box. Before counting prices, test $(R/U^{121})P_h\subseteq\mathcal K-\mathcal K$ by LP on all horizontal edge images. Discard the node on failure. Thus the bound needed for the packing count holds even on paths with no represented solution.

\subsection{Which cells to inspect}\label{cells}
For $p$ and a positive number $h$ let
\[
           K(p,h)=\{v\in{\cal K}:\ell_p(v)\le Rh\}.
\]
Fix a dyadic scale $h$. The proof will use prices satisfying
\begin{equation}\label{keyprice}
 G_X(p)\le\omega h,\qquad
       K(p,h)-K(p,h)\supseteq (R/U^{160})P_h .
\end{equation}
The algorithm does not know $X$ or $p$. In the notation $P_h$ the subscript always indicates horizontal projection and is independent of the scale.

In horizontal spanner coordinates for points and the dual evaluation coordinates for prices put
\[
            \tau_i=h U^{-1000(i+1)},\qquad 0\le i\le e.
\]
At each $0\le i<e$ use closed cells on the origin-based grid of mesh $\beta_i=\tau_i U^{-200}$ in price space. In each inspected cell choose a price $q$ minimizing $F$ there by LP. Inside the cell use a finer grid with mesh $\tau_i U^{-900}$, also choosing a minimizer $q'$ of $F$ in each fine cell. Use both neighboring cells on boundaries. A complete grid in the original price range could require time polynomial in the numerical costs. The following enumeration avoids this.

For a price as in~\eqref{keyprice}, $K(p,h)$ contains a translate of $(R/U^{165})P_h$ by the inscribed simplex estimate. Grid the spanner box of the window in point coordinates with mesh $R/U^{170}$. At some grid point $v$ we have $v+(R/U^{168})P_h\subset K(p,h)$. At every grid point where $f$ is finite, find a supporting price $p_v$ for $f$ by LP. Since $0\le\ell_p\le Rh$ on that translate of the smaller body, the subgradient inequality gives
\[
                      \|p_v-p\|_{h,*}\le U^{168}h
\]
at the selected point. Inspect all the specified price cells meeting the box of this radius in evaluation coordinates around each $p_v$, eliminating duplicates. This takes at most $U^{O((m+1)e)}$ cells and LP calls per scale including fine cells. In dimension zero there is one price zero, and one cell at each resolution. Unless stated otherwise the zero-dimensional volume fraction of a nonempty slice is one.

\subsection{Accepting cells}
Use the coarse set $C_q=K(q,\tau_i/4)$ and take the largest by estimated volume of the sets $K(q',\tau_i U^{-700})$ in its fine cells. Write $A_q$ for this selected fine set and use two different fractions
\[
                c_q=\frac{\vol C_q^{\rm b}}{\vol{\cal K}^{\rm b}},
          \qquad f_q=\frac{\vol A_q}{\vol{\cal K}}.
\]
Only the coarse fraction uses the buffer. Require both actual sets to have full dimension, and require $C_q$ to contain a translate of $P_h$. Use the test
\begin{equation}\label{twovol}
                         f_q\ge U^{-1000e}c_q^{100e},
\end{equation}
with slack so every $f_q\ge U^{-500e}c_q^{100e}$ passes the numerical test. For instance compare the estimated fractions using exponent $-750e$ on $U$, taking the separate estimation errors at most $U^{1/2}$ by the choice of constants. A price operation for this option uses the linear form $c-q\pi a$ with tolerance $\tau_i/U^{10}$. Prepare afterwards. The option includes the horizontal window constraint $v\in C_q$.

\begin{lemma}[A cell containing the required price]\label{choice}
For any $p,h$ satisfying~\eqref{keyprice}, one of the accepted cells has $p$ in it and its representative $q$ satisfies
\[
    \|q-p\|_{h,*}\le 2m\tau_i U^{-200},\qquad
                 G_X(q)\le R\tau_i U^{-190}.
\]
The cost of this operation in the budget including any temporary prohibitions is at most $B/U$. Every ordinary point of the price restriction within $R/U^{10}$ bits of $x$ has \emph{actual} parent price loss at $q$ at most $R\tau_i/4$. Its horizontal total also belongs to $K(p,h/2)$.
\end{lemma}
\begin{proof}
For the cells containing $p$, the first inequality follows from the mesh. Since $F(q)\le F(p)$, Lemma~\ref{capdistance} gives $G_X(q)\le\omega h+3R\|p-q\|_{h,*}$. The stated bound follows, as does its analogue with the finer mesh. The normalized price charge is at most $RU^{-180}$, and the extra $U^{1100}$ prohibitions are affordable. For every $v\in{\cal K}$,
\[
 |\ell_q(v)-\ell_p(v)|
              \le \omega h+(3+4m)R\|p-q\|_{h,*}.
\]
Indeed $F(q)\le F(p)$ and $F(p)-F(q)\le G_X(p)+3R\|p-q\|_{h,*}$, using nonnegativity. The same estimate holds for the fine cell containing $p$. These estimates also compare actual losses at one and the same ordinary point projecting into the window.

Write $K_i=K(p,\tau_i)$, and define the logarithmic losses
\[
   a_i=\log_U\frac{\vol\mathcal K}{\vol K_i},\qquad
   v_i=\log_U\frac{\vol\mathcal K^{\rm b}}{\vol K_i^{\rm b}}.
\]
The case $m=0$ uses zero losses. The minimum loss on the window is at most $\omega h$ by Lemma~\ref{capdistance} and the window invariant. By homothety about this point and~\eqref{keyprice}, a copy of $K(p,h)$ of ratio $\tau_i/(2h)$ fits in $K_i$. As the window is contained in $t+2RP_h$, the simplex estimate gives
\begin{equation}\label{crudevol}
                           a_i\le m(1000(i+1)+170).
\end{equation}

The main estimate is
\begin{equation}\label{padincrements}
           a_0\le v_0+1,\qquad a_{i+1}-a_i\le v_{i+1}+1 .
\end{equation}
For consecutive sets write $A=K_i$, $B'=K_{i+1}$, or $A=K(p,h)$ and $B'=K_0$ for the initial pair. The smaller set contains a translate $J$ of $\lambda A$ for $\lambda=U^{-1000}/2$, by homothety about the same point. For positive dimension use the volume inequality
\[
           \vol J \, \vol(B'+S)
                 \le \vol(B'-J)\,\vol(J+S).
\]
Indeed for each $u=b+s$ in $B'+S$ the intersection of $B'-J$ with $u-(J+S)$ contains $b-J$. Integrate its volume in $u$ and use Fubini. As $J\subseteq B'$, the first factor on the right is at most $(2m+2)^m\vol B'$. Also $S/\lambda$ has a translate in $\mathcal K$ by~\eqref{keyprice} and the simplex bound. Consequently
\[
          \frac{\vol(B'+S)}{\vol B'}
          \le (2m+2)^m\frac{\vol(A+S/\lambda)}{\vol A}
          \le (4m+4)^m\frac{\vol\mathcal K}{\vol A}.
\]
Taking logarithms proves the successive bound of~\eqref{padincrements}. For the initial pair $A=K(p,h)$ itself contains a translate of $S/\lambda$. In the initial pair we therefore have $\vol(A+S/\lambda)\le 2^m\vol A$ by convexity. Consequently the ratio on the left is at most $(4m+4)^m$, independently of $\vol\mathcal K/\vol A$. This proves the initial bound as well.

The $v_i$ are nondecreasing. Hence $a_i\le(i+1)(v_i+1)$. For some $i<e$ we must have
\[
                    a_{i+1}\le100e(v_i+1).
\]
Otherwise~\eqref{padincrements} gives $v_{i+1}+1>99e(v_i+1)$ for each $i<e$. This contradicts~\eqref{resolutionnumber} and~\eqref{crudevol}, since $\vol\mathcal K^{\rm b}\le 2^m\vol\mathcal K$ and $v_e\le a_e+1$. For this $i$ we have $C_q\subseteq K_i$ and the fine set of the cell containing $p$ contains $K_{i+1}$ by the loss estimates above. In particular $c_q\le U^{-v_i}$. Estimation loses at most a factor $U$ in selecting a fine set, so $f_q\ge U^{-1-100e}c_q^{100e}$, implying acceptance. The translate test follows by the same homothety with ratio $\tau_i/(10h)$ and $R=U^{100000e+50}$.

For the loss bound at $q$ mark every brick touched by a prohibition, in addition to the stated rules. On untouched unmarked bricks compare the given ordinary point with $x$, which survived the restriction. Their disjoint changes have price magnitudes at most $\tau_i/U^8$ by Theorem~\ref{tworecord}, enlarging $C$ in $U=D^C$ if needed. On each marked brick take a completion of the given record immediately after the price operation with gap at most $\tau_i/U^{10}$. It exists by the final record test. Decompose the difference to it from the given point on the free bits. All changes avoiding the disagreements with $x$ and all prohibited positions can be used simultaneously from $x$ in $X$. This is true also for a newly marked brick, since they avoid the parent record. Their price gains, together with the original gaps on the remaining unmarked bricks, sum to at most $G_X(q)$. The changes left out are disjoint, and the same edge bound applies before preparation. The total loss is at most
\[
 G_X(q)+(\bar b+B/U)\tau_i/U^{10}
                +(2R/U^{10}+U^{1100})\tau_i/U^8 <R\tau_i/4 .
\]
This proves the slab invariant. The preceding gap comparison yields the last assertion of the lemma.
\end{proof}

\subsection{Counting at a fixed scale}\label{packing}
At fixed $h,i$ group options by dyadic ranges $c_0\le c_q<2c_0$ up to spanner estimation factors. Then the number in a group is at most
\begin{equation}\label{pricepacking}
                              D^{O(e)}c_0^{-200e}.
\end{equation}
The case $m=0$ is immediate. For each option take the half-size homothetic copy of its fine set about the barycenter of a maximum-volume simplex in that set. Each copy occupies at least $2^{-m}U^{-1000e}c_0^{100e}$ of the window volume up to the estimation factors. Consider a point $v$ common to several copies. Choose one participating fine set $A$. For any other participating fine price $q'$ we have
\[
   (q'-q_A)(w-v)\le \ell_{q_A}(w)-\ell_{q'}(w)
                             +\ell_{q'}(v)-\ell_{q_A}(v)
                       \le 2R\tau_i U^{-700}\quad(w\in A),
\]
where $q_A$ is the fine price defining $A$. The equality underlying this calculation is cancellation of the same $f$ in the two losses. Since $v+(A-A)/(4m+4)\subseteq A$ by barycentric coordinates on a maximum simplex, this bounds the absolute values of $q'-q_A$ on $A-A$ by $(8m+8)R\tau_i U^{-700}$.

Color coarse cells by their indices modulo three in each coordinate. In one color the selected fine prices are separated by $\beta_i$ in dual norm. Around them take disjoint dual $P_h$ balls of radius $\beta_i/3$. Put $Q={\cal K}-{\cal K}$ and $Q_1=A-A$. Make a linear change of coordinates putting $Q$ between the Euclidean unit ball and the ball of radius $(10m)^2$ by a spanner. Take an ellipsoid inside $Q_1$ whose dilation by $(10m)^2$ contains $Q_1$, also by a spanner, and use its principal axes. Let their radii be $\lambda_j$. Relative to $q_A$, the centers have $j$th coordinate bounded by $(8m+8)R\tau_i U^{-700}/\lambda_j$. The disjoint balls each contain a Euclidean ball of radius $\beta_i R U^{-121}/(30m)^2$ by the width test. Packing these smaller balls in a box gives at most
\[
      (10m)^{O(m)}\prod_{j=1}^m\max(1,1/\lambda_j)
          \le (10m)^{O(m)}\frac{\vol Q}{\vol Q_1}
          \le (10m)^{O(m)}\frac{\vol{\cal K}}{\vol A}
\]
centers per color. Here $\lambda_j\le (10m)^2$, and the last bound uses the simplex estimate. Integrating the overlap bound on the half-size copies proves~\eqref{pricepacking}. This proof by itself counts prices only within a single scale.

\section{Testing a candidate and constructing a reserve}\label{reserve}
\running{Reserving changes}

Here are the operations for each accepted price. All tests are performed separately at the parent. A child always retains the price restriction and the slab constraint of its option. The algorithm also searches for solutions at the parent as described below, even when other options gave children. Write $Y^+$ for the prepared price restriction, and $b^+=\bar b+B/U$ for the budget after the price. All rank and volume comparisons in the following tests are to the \emph{parent}, with spanner tolerances as before.
\begin{enumerate}
\item If the horizontal rank drops or the horizontal volume decreases sufficiently at $Y^+$, use this child. Otherwise perform the provisional width test of Section~\ref{bandslit} on $Y^+$ when $m>0$. Use its additional restriction if the horizontal rank drops or the horizontal volume decreases sufficiently. Charge at most $B/U$ more in that case.
\item In the absence of such a child undo the provisional width test. Use the computed profile rounds below on $Y^+$. If they give a child use that child.
\item Otherwise undo the profiles. Test the section in Section~\ref{vertical}. Use a child with a smaller vertical space in its first alternative. In its other alternative use the list of totals for recovery. No price restriction is needed in the actual recovery at the parent.
\end{enumerate}
Throughout, a sufficient decrease means at least a factor $U$, with every decrease by $U^3$ detected.

One consequence of the first test is worth recording. Suppose the option comes from Lemma~\ref{choice}, and gives no child. Then
\begin{equation}\label{widebig}
               K(p,h/2)-K(p,h/2)\supseteq (R/U^{160})P_h .
\end{equation}
Indeed, use the signed sums of the provisional width test on $Y^+$ and move the difference to a filling in $Y^+$, as in the proof of~\eqref{widthwindow}. The two resulting points are within $R/U^{10}$ bits of $x$. The domain before the provisional fixings is sufficient for this calculation. Lemma~\ref{choice} puts both points in the indicated set, and the final provisional body contains $U^{-5}P_h$ by the failed volume test. Use support functions. When $m=0$ the assertion holds with the nonempty point from Lemma~\ref{capdistance}.

\subsection{The computed procedure}\label{knownpass}
Build a product $Y_1$ by further restriction of $Y^+$ as follows. In every brick use Section~\ref{profiles} with a prepared reference. Begin with all indices zero. Perform $10 b^+$ rounds of the following kind. Select a current profile edge image not expressible as a signed sum of the images already selected in this round. Increase the index of its brick by \emph{one} immediately. Continue until no such image exists. Start a fresh list in the next round, keeping the indices. These lists also have length at most $j_0$ by the same subset sum argument. No disjointness of these computed lists is asserted or needed. The profiles are nested. Every final edge image is a signed sum from each round. The sum of the final indices is at most $10j_0 b^+$. Use the product of those profiles as $Y_1$, with body $P_1$, lattice $\Lambda_1$ and normalized volume $\Psi_1$.

If the full rank drops, or the full normalized volume decreases by at least $L$ (always accepting a decrease by $L^3$), create a child at $Y_1$. Otherwise run the following character test at $Y_1$. Put $\epsilon=L^{-40}$. Search for a character, represented by a rational form $\theta$, for which all edge evaluations have distance at most $\epsilon$ from the integers and their nearest integers are not the restriction of one real linear form on the edge images. The test must succeed if such a character exists with bound $\epsilon/4$. If successful, add its integer row to $Y_1$ by Theorem~\ref{linlift} and create this child, leaving its total free in $V$. Rank increases by one relative to $Y_1$, because linearity on the edge images failed. The new normalized volume is at most $(d+1)\epsilon\Psi_1\le\Psi/L$. For either child take the budget bound $(1+10j_0)b^+$, committing the profile operation. If neither test succeeds, discard the provisional profile restrictions and proceed to the vertical test. The full rank zero case uses just the direct terminal search.

For the character test work modulo the forms integral on $\Lambda_1$. Grid the dual coordinates of an actual spanner basis modulo one, with mesh at most $\epsilon/(20(d+1))$, and add representatives of the dual of the spanner lattice modulo the dual of $\Lambda_1$. Their number is the spanner index, at most $\Psi_{\max}$. Up to a dual lattice form, a grid point approximates any form to within $\epsilon/4$ on $P_1$. The nearest integers for a character satisfying the stronger test change only by that lattice form. Test by linear equations on the finite edge set. Thus the grid has the required guarantee and uses at most $\Psi_{\max}(100(d+1)/\epsilon)^{2r}$ points.

\subsection{The collection used only in the proof}
Suppose neither test succeeded. Suppose the option is supplied by Lemma~\ref{choice} for a particular $X$. Form the auxiliary product for $Y^+$ according to Section~\ref{extrafix} and keep the additional prohibitions $J_*$. This product $Z^+$ is contained in $X$. Indeed a newly marked brick prescribes the old record of $x$ too. On every such brick the old free increments give the differences. No old record offsets are changed on an unmarked brick. On $Z^+$ run $\lceil R/U^{100}\rceil$ rounds of disjoint pairs at $v=x$ and denote by $Z_2$ the product with the selected positions and symbols fixed at $x$. Use no further compression there and use the auxiliary edge convention of Section~\ref{state} throughout these rounds. Write $P_2,\Lambda_2,\Psi_2$ for the convex hull of its edge images, their lattice and their normalized volume. Including $J_*$ the number of these temporary prohibitions is at most $R/U^{95}\le B/U$.

For a marked brick, or any brick touched by these prohibitions, set its requirement to the ceiling of $m(x_i)$ plus the number of its prohibitions. Else set the requirement to zero. The sum of these requirements is at most $5b^+$. Indeed the sum of all nonconstant terms of $m(x_i)$ over any set of bricks is at most $b^+$ by~\eqref{budget}, and the number with positive requirement is at most $b^++B/U$. Their unit terms and ceilings cost at most twice that number, and the total additional prohibitions cost at most $B/U$.

Whenever a selected image in a computed round uses a brick whose current index is at least its requirement, that image is an actual edge image of $Z_2$. For a positive requirement this follows from Section~\ref{profiles}. A zero requirement means the original ordinary domain is still present on the auxiliary side with no new prohibitions. Each selection below its requirement spends one unit of the sum of requirements, since its index increases immediately. Thus at least one full computed round uses only images of $Z_2$. A final edge image of $Y_1$ is a signed sum from this round. In particular $P_2$ has full rank, since $P_1$ does. By the convention on auxiliary edges, applied with $Y^+$ and then by nesting in $Y$, $P_2\subseteq P$ and $\Lambda_2\subseteq\Lambda$. We obtain
\begin{equation}\label{transferreserve}
    P_1\subseteq j_0 P_2,\qquad
    \Lambda_1\subseteq\Lambda_2,\qquad
    \Psi_2\ge \Psi_1/j_0^d>\Psi/L^4 .
\end{equation}
Both bodies now have full rank. For the volume comparison, use the smaller body $P_1/j_0$ and its \emph{unscaled} lattice $\Lambda_1$, then use double cones with edges of $P_2$. Scaling only the body is legitimate in that volume calculation, which requires lattice membership of the extending vectors and the sublattice inclusion. We deduce
\begin{equation}\label{robustbounds}
   [\Lambda:\Lambda_2]\le L^4,\qquad P\subseteq L^5P_2.
\end{equation}
Indeed both the volume ratio and the index are at most $L^4$. For symmetric bodies $K\subseteq M$, one has $M\subseteq d(\vol M/\vol K)K$. Use a form supporting $K$, the maximal central section parallel to its kernel and the two cones to the extremes of $M$. The maximality follows from symmetry and the Brunn--Minkowski inequality.

Put $\delta=L^{-45}$. For any character within $\delta$ of an integer on all edge images of $Z_2$, its nearest integers are linear there. Otherwise append the nearest integers to those images just as vectors, without constructing a new domain. The lifted body and its generated lattice have rank $d+1$ and normalized volume at most $(d+1)\delta\Psi_2$. On the images of $Y_1$ the same character has distance at most $j_0\delta<\epsilon/4$ by the signed sums above. Its nearest integers are linear there by failure of the grid test. Each such lifted image is the corresponding signed sum of lifted images from $Z_2$, since $j_0\delta<1/2$. Apply precisely the inclusion argument of~\eqref{transferreserve} in the lifted space. The lift on $Y_1$ is a linear graph, hence has unchanged normalized volume. The larger lifted body therefore has normalized volume at least $\Psi_1/j_0^d>\Psi/L^4$, a contradiction. This proves the assertion.

\subsection{An interval of attainable corrections}\label{fourier}
After removal of any $L^5$ positions or symbols interfering with the second collection, at least $\lfloor L^{180}\rfloor$ of its rounds remain undamaged. Use that many intact rounds. Choose either endpoint of each pair independently with probability $1/2$. Write $\mu$ for the distribution of their total image displacement from $v$. These displacements are in $\Lambda$. At a mode $z_0$ all of
\begin{equation}\label{correction}
                     z_0+(L^{12}P_2\cap\Lambda_2)
\end{equation}
are attainable. It is important that the distribution itself need not be supported on a single coset of $\Lambda_2$.

Here are details. Each alternative uses at most $D_1$ bits and decomposes into changes in $P$. Thus the support lies in $L^{183}P\cap\Lambda$. It has size at most $L^{600r}$ by lattice counting, since $d\le 2r$ and $\Psi\le\Psi_{\max}\le L^r$. We use the original row parameter $r$ in this bound even after losses of rank. On the dual torus of $\Lambda$, if some edge of $Z_2$ has evaluation at distance greater than $\delta$ from the integers, each intact round expresses it as a signed sum of at most $j_0$ pair differences. The product formula for the Fourier transform, Cauchy--Schwarz and $|\cos(\pi u)|\le \exp(-2\operatorname{dist}(u,\Z)^2)$ give
\[
    |\widehat\mu(\theta)|
       \le \exp(-2\lfloor L^{180}\rfloor\delta^2/j_0)
       < L^{-1200r}.
\]
In the other case the linearity just proved means that one may subtract a form integral on $\Lambda_2$ and have magnitude at most $\delta$ on $P_2$. Thus the phase modulo one of any $q\in L^{12}P_2\cap\Lambda_2$ has distance at most $L^{12}\delta$ from zero.

For completeness take a continuous periodic function $\chi_0$ on the circle equal to one for $|u|\le\alpha=L^{-5}$, zero for $|u|\ge2\alpha$, linear between, with absolute values measured modulo one. The Fourier coefficients of $(\exp(2\pi i u)-1)\chi_0(u)$ have sum of absolute values $O(\alpha)$. Each has magnitude $O(\alpha^2)$ by integration, and the nonzero frequencies $k$ have bound $O(k^{-2})$ since the derivative has bounded total variation. Split at $1/\alpha$. In Fourier inversion for $\mu(z_0+q)-\mu(z_0)$ insert the cutoff at $\theta q$ (or its negative according to the transform convention). The removed part has absolute value at most $2L^{-1200r}$ by the first estimate. Each Fourier term of the part retained uses the value of $\mu$ at a translate of $z_0$ by an integer multiple of $q$, hence at most $\mu(z_0)$. We obtain an absolute difference at most
$O(\alpha)\mu(z_0)+2L^{-1200r}<\mu(z_0)$. This proves~\eqref{correction}.
\section{Looking for narrow sections in the auxiliary coordinates}\label{vertical}
\running{Auxiliary coordinates}

For an option that has reached the last test put
\[
  S_t=(\mathcal A_Y(q,Rh)+10RP)\cap\pi^{-1}(t),\qquad
                  T=U^{10000e},\qquad \Gamma=\Lambda\cap V .
\]
Use the parent $Y,P,\Lambda,V$. The first summand has a point projecting into $t+2RP_h$ by the coarse set test. Thus $S_t$ contains a translate of $8R(P\cap V)$, where $P\cap V$ denotes the central section in the difference space. The following two alternatives suffice when $V\ne0$.
\begin{enumerate}
\item Find a primitive form $n$ on $\Gamma$ with width on $S_t$ at most $U T$.
\item Certify that all nonzero integral forms on $\Gamma$ have width on $S_t$ greater than $T$.
\end{enumerate}
When both are available either is sufficient. Apply a spanner to $S_t-S_t$ and use the Euclidean norm of evaluations on the spanner. This norm and width approximate one another within $O(d)$, and the lattice basis reduction algorithm of Lenstra, Lenstra and Lov\'asz (LLL)~\cite{LLL} approximates the shortest vector within $2^{O(d)}$, absorbed by $U$. Divide by any common factor. The second alternative is automatic for $V=0$.

\paragraph{First alternative.}
Replace $V$ by $V\cap\ker n$ and make the new horizontal coordinate observable. First do this geometrically on the parent. Let $\nu$ be the norm of $n$ on $P\cap V$. Choose an extension of $n$ of dual norm $\nu$ on $P$ by LP. We have $16R\nu\le UT$. The horizontal lattice in the new space has vertical spacing one over the old horizontal lattice by primitivity. Write $P_h^\uparrow,\Psi_h^\uparrow$ for the projected data before imposing the price restriction. Then
\begin{equation}\label{verticalrise}
                \Psi_h^\uparrow\le(m+1)\nu\Psi_h
\end{equation}
by enclosing the new body in the old one times $[-\nu,\nu]$. This decreases horizontal volume by at least $U$. Now pass to $Y^+$ keeping this new coordinate. Its difference space still has full relative dimension by the profile test. Its projected body is contained in $P_h^\uparrow$, with lattice a sublattice.

The new window projects into $C_q$. It also requires that its new horizontal vector admit a full lift in $\mathcal A_Y(q,Rh)$. This is an LP condition. Lemma~\ref{choice} proves the invariant, because the point of any descendant close to $x$ already satisfies this test using its actual parent linking total. The new coordinate lies in the range of $n$ on $S_t$ enlarged by $2R\nu$ at each end. Indeed a lifting of the old horizontal discrepancy in $2RP$ takes the full point into the section. For the volume estimate include the new buffer. Its old projection is contained in $S=RU^{-2000}P_h$ and its new coordinate has magnitude at most $RU^{-2000}\nu$. This follows by the extension of $n$ and containment of the new edge body in $P_h^\uparrow$. The projected buffered window is thus contained in $C_q^{\rm b}$. The lattice spacing calculation and the normalization by $2R$ per dimension give
\begin{equation}\label{chirise}
        \chi'\le (m+1)\frac{UT+6R\nu}{2R}c_q\chi
                        \le (m+1)c_q\chi .
\end{equation}
Here $16R\nu\le UT$ and $UT<R$.
Discretize this enlarged interval in units $R\nu$, lifting the old center with the grid values. Each possible new projected filling is within $6R P_h^\uparrow$ of one of these lifts, since $P_h^\uparrow$ contains a vertical interval of radius $\nu$ at zero and the horizontal discrepancy can be lifted in $2RP_h^\uparrow$. The number of initial lifts is at most
\[
       O(1+UT/(R\nu))\le D^{O(1)}\Psi_h/\Psi_h^\uparrow .
\]
Cover the resulting neighborhoods with the grid for the restricted projected body at radius $R$, as in Section~\ref{account}. This costs at most $D^{O(1)}\Psi_h^\uparrow/\Psi'_h$ more per neighborhood. There is no charge to the budget beyond the price restriction.

\paragraph{Second alternative.}
No further child is made for this option. Section~\ref{interior} gives the list of trials for the parent. The enlargement by $10RP$ in the definition of $S_t$ will be useful when the cheap sets in the two products have different projections.

\section{A test for two separated prices}\label{alternative}
\running{Separated prices}
All the arguments in this section are for one fixed correct node of positive full rank which passed the first mandatory width test. Fix any temporary $X=Z[J_*]$ allowed in Section~\ref{captransfer}. Say that an option works for the proof if it is obtained as in Lemma~\ref{choice} and gives a child. Such a child permits the same $x$ in the proof, with the new budget. The set $J_*$ used for this conclusion is never needed by the algorithm.

\begin{lemma}\label{trial}
For a horizontal price $p$ use the least dyadic $h\ge G_X(p)/\omega$ such that
$K(p,h)-K(p,h)$ contains $(R/U^{160})P_h$. It exists. Either an option works or $h<2G_X(p)/\omega$ and at this scale all the conclusions for a failed option in Sections~\ref{reserve} and~\ref{vertical} hold for the option of Lemma~\ref{choice}.
\end{lemma}
\begin{proof}
For sufficiently large $h$ the whole window occurs, so existence follows by~\eqref{widthwindow} or its zero-dimensional convention. If there is no child,~\eqref{widebig} gives the width property also at $h/2$. By minimality $h/2<G_X(p)/\omega$.
\end{proof}

We describe a consequence of the failed option. The disjoint pairs at $x$ in $Z^+$ of Section~\ref{knownpass} are also available in $X$. All joint endpoint choices of these pairs have total displacement in $(R/U^{95})P$, and satisfy
\begin{equation}\label{switchcost}
                  |d_p(w)-d_p(x)| \le R\tau_i/U^{90}.
\end{equation}
Indeed, on a marked brick the differences are on free positions of the priced domain, so each local short move has $q$-price magnitude at most $G\tau_i/U^{10}$ after local row subtraction. On the other bricks use the edge estimate at $q$, and then $\|p-q\|_{h,*}$ from Lemma~\ref{choice}. On moving at most $b$ bits with these disjoint choices one may use the more precise bound $b\tau_i/U^6$. The convex hull of all their simultaneous endpoint totals contains a translate of
\begin{equation}\label{hullswitch}
                                (R/U^{112})P .
\end{equation}
Each round gives a centrally symmetric sum of segments whose difference body contains $P_2$ by its signed representations. Add the translates of $P_2/2$ and use~\eqref{robustbounds}. The same bound holds after discarding up to $U^{300}$ rounds.

\begin{lemma}[Two separated prices]\label{twoprice}
If two distinct horizontal prices $p_1,p_2$ satisfy
\begin{equation}\label{thinprice}
           \max(G_X(p_1),G_X(p_2))
                    \le W\|p_1-p_2\|_{h,*},
\end{equation}
some option works.
\end{lemma}
\begin{proof}
Use their midpoint $p$ in Lemma~\ref{trial}, and put $a=\|p_1-p_2\|_{h,*}$. Convexity gives $G_X(p)\le W a$. If the option failed, it would have $h<2Wa/\omega$. For every joint endpoint $w$ in~\eqref{hullswitch} use
$d_{p_j}(w)-d_{p_j}(x)\ge-Wa$ for both $j$, together with~\eqref{switchcost}. This gives
\[
 |(p_1-p_2)\pi(a(w)-y_*)|
             \le 2Wa+2R\tau_i/U^{90}< (R/U^{113})a .
\]
This contradicts the width in~\eqref{hullswitch}. In this display $a(w)$ is the linking map, while the scalar $a$ denotes the distance of the prices.
\end{proof}

Henceforth suppose no option works for any of the permitted $X$. For each of them choose a horizontal minimizer $p$ of $G_X$ and put $\gamma=G_X(p)$. This minimum exists by bounded LP duality since $x$ is feasible at its own horizontal total. Then
\begin{equation}\label{linearbound}
     \gamma\ge\delta_0,\qquad
             G_X(p')\ge\max\{\gamma,W\|p'-p\|_{h,*}\}
                          \quad\text{for all horizontal }p'.
\end{equation}
The second estimate is the contrapositive of Lemma~\ref{twoprice}. The positive floor $\delta_0$ is needed even when there is no LP integrality gap.

\paragraph{Finite scale range.}\label{scales}
For clarity the algorithm needs only test a finite dyadic interval. Put $N$ equal to the number of binary positions at this stage and $C_b=\max(1,\max_j |c_j|)$. Its cardinality is bounded by
\begin{equation}\label{scalesize}
       (\log(2+C_b)+\log(2+N)+\log R)\,(r+s+\log D)^{O(1)} .
\end{equation}
Indeed $G_X\ge\delta_0$, so no exponent below $\lfloor\log(\delta_0/\omega)\rfloor$ is needed. A minimizing price and a witnessing pair for~\eqref{thinprice}, if present, can always be chosen by LP. For the pair take a signed edge realizing the dual distance and impose the two inequalities of~\eqref{thinprice} with its evaluation on the right. Positivity is automatic by the floor. All slopes of $G_X$ have spanner coordinates bounded by $2N$, with a common denominator at most $\Psi_{\max}$ by the spanner index. The costs occur only on right-hand sides, of magnitude at most $NC_b+1$ before clearing denominators. For a minimizing price include a single variable for the epigraph. One can choose solutions by imposing a closed orthant and taking a basic feasible point, using a basic optimum for minimization. For example all coordinates in such choices are bounded by
\[
       Q=(10+NC_b)\bigl(100(r+1)(N+1)(R+1)\Psi_{\max}\bigr)^{10(r+1)} .
\]
This follows by expansion of determinants on at most $2m+1\le4r+1$ variables, using the common denominator for all rows, with $16$ for the floor. It also bounds the midpoint coordinates. Testing up to the first dyadic number above $100(r+1)(N+1)(Q+C_b)$ suffices for the entire window at these prices, and for $G_X(p)/\omega$. Strictly speaking, when applying Lemma~\ref{twoprice} to exclude a pair of arbitrary size, it is the LP witness that is used first. After exclusion,~\eqref{linearbound} holds without a bound on $p'$.

\section{Bounding the cost of an integer correction}\label{pay}
\running{Integer correction}

The remainder of the proof concerns a node where no option works in the preceding sense. A calculation with the unknown optimum selects one of the price trials already made by the algorithm. There is no recursive call for this calculation.

\subsection{Fixing large improvements at the unknown solution}
Start with $X_0=Z$. At step $j$ choose a minimizing horizontal price $p_j$ for $G_{X_j}$ as above and put $\gamma_j=G_{X_j}(p_j)$. Use the short disjoint changes of Section~\ref{linearheights} available at $x$ in $X_j$, with the convention on auxiliary edges. If some such change $g_j$ saves more than $\gamma_j/U^{400}$ under $d_{p_j}$, put aside its support, including its record symbol if used, and fix that support at $x$ to obtain $X_{j+1}$. In particular $g_j$ can be applied at every point of $X_{j+1}$. The maps may have record offsets. By the symbol rule its displacement and cost difference are independent of every later choice. Stop if no such change exists, or when $U^{500}$ changes have been put aside. The number of fixed positions and symbols is less than $U^{503}$. Call the two stopping cases A and B respectively, using case B when the limit is reached.

Let $X=X_k$, $p=p_k$ and $\gamma=\gamma_k$ at the end. Use Lemma~\ref{trial} for this $p$, writing $q,i,h$ for its accepted trial. Thus
\begin{equation}\label{goodscale}
              \gamma/\omega\le h<2\gamma/\omega .
\end{equation}
All statements about the auxiliary rounds and $\Lambda_2$ refer from now on to this single trial. As $X_{j+1}\subseteq X_j$, we have $\gamma_{j+1}\le\gamma_j$ and
\[
       W\|p_{j+1}-p_j\|_{h,*}
              \le G_{X_{j+1}}(p_j)\le\gamma_j
\]
by~\eqref{linearbound}. Therefore the price change through the last step has norm at most $U^{500}\gamma_j/W$ starting from $p_j$. Each stored change still saves at least $\gamma/(2U^{400})$ at $p$ because its linking image lies in $P$.

In case A we use none of the stored changes. In case B use a subset whose combined image belongs to $\Lambda_2$ and which omits fewer than $U^4$ changes. In a finite group of order $b$ any sequence has a subsequence of length less than $b$ with the same sum, by repeated deletion of nonempty zero subsums found among partial sums. Apply this to $\Lambda/\Lambda_2$ and omit that short subsequence. The chosen changes are disjoint, and their saving at $p$ in case B is at least $10\gamma$.
Write $v_{\rm gain}$ for their total image, zero in case A. In both cases $\|v_{\rm gain}\|_P\le U^{500}$, where $\|\cdot\|_P$ is the gauge of $P$.

\subsection{Choices with zero residue}
Partition the first $U^4 U^{180}$ disjoint auxiliary rounds into $U^4$ groups of $U^{180}$ rounds each. From each group take a mode at $x$ as in~\eqref{correction}. By partial sums in $\Lambda/\Lambda_2$, a nonempty subsequence of these modes has total displacement $v_{\rm mode}\in\Lambda_2$. Keep all the pairs of just those groups. Let $J$ be the union of their positions and symbols, using the supports of both alternatives.

Here we interpret a support in the parent product $X$. If the record grew from $F$ to $F'$ during the trial, include every changed position of $F'\setminus F$ as an individual bit. Include the old symbol when an endpoint changes the old record. At most one pair per brick can do this, since it must also change the new record. An endpoint leaving the old record unchanged has a free kernel difference that works at any parent record with the required bits. An endpoint changing that record installs its entire new value on $F$, and the parent offsets therefore give the same increment as at $x$. This rule also establishes independence from the gains reserved earlier. A fixed old symbol cannot be changed in the more restricted product. We have
\[
   |J|\le U^{190},\qquad \|v_{\rm mode}\|_P\le U^{190}.
\]
Fix $J$ at $x$ in $X$ and denote this final product by $X^0$. This convention reserves the modes without installing them yet. At any point of $X^0$ their choices can be installed and one selected group can supply \emph{any} correction in $U^{12}P_2\cap\Lambda_2$. The modes with this correction use endpoint choices of the original pairs. Thus their combined change in $d_p$ has magnitude at most
\[
                    U^{190}\tau_i/U^6 <\gamma/100
\]
by~\eqref{switchcost} and~\eqref{goodscale}. This assertion uses the cost of the final choices. It does not sum a bound for one correction per dimension. The previously selected gains can be applied independently because the pairs respect all the prohibitions defining $X$.

\subsection{A cheap horizontal neighborhood}
We claim that for every horizontal displacement $b$ in $(W/8)P_h$, the convex hull of $X^0$ contains a fractional point of horizontal total $\pi y_*+b$ and adjusted cost $d_p$ at most
\begin{equation}\label{hcheap}
  \begin{cases}
     d_p(x)+\delta_0-4\gamma/5&\text{in case A},\\
     d_p(x)+\gamma&\text{in case B}.
  \end{cases}
\end{equation}
All convexifications throughout this argument retain both the bit vector and the full linking vector.

For any horizontal $\lambda$, take a minimizer of $d_{p+\lambda}$ on $X$. Decompose its difference from $x$ into disjoint changes and omit those meeting $J$. Their $p$-saving is at most $\gamma-\delta_0$ in total, since they could be made together from $x$. In case A it is at most $|J|\gamma/U^{400}$ by the stopping condition. The contribution from $\lambda$ has magnitude at most $|J|\|\lambda\|_{h,*}$. If $\Phi(\lambda)$ denotes the maximum of
\[
             d_p(x)-d_p(w)+\lambda\pi(a(w)-y_*)\qquad(w\in X^0),
\]
we have by~\eqref{linearbound}
\[
 \Phi(\lambda)\ge
  \max\{\gamma,W\|\lambda\|_{h,*}\}
        -\delta_0-|J|\|\lambda\|_{h,*}
        -\begin{cases}
           |J|\gamma/U^{400}&\text{in A},\\
           \gamma-\delta_0&\text{in B}.
         \end{cases}
\]
The LP dual expression for the maximum saving at horizontal displacement $b$ is $\inf_\lambda(\Phi(\lambda)-\lambda b)$. A finite lower bound on this expression also proves feasibility by separation. The displayed lower bound is minimized after subtracting the possible loss $\|\lambda\|_{h,*} W/8$ at $\|\lambda\|_{h,*}=\gamma/W$. Since $|J|\ll W$, this proves~\eqref{hcheap}.

\subsection{From projected depth to a full ball}\label{interior}
The horizontal neighborhood does not by itself give an interior ball in the full space. Use the auxiliary rounds other than those meeting $J$, discarding also the other groups initially set aside. The remaining endpoint sums of~\eqref{hullswitch} belong to $X^0$. They give a translate of $(R/U^{112})P$ within $(R/U^{95})P$ of $y_*$, at adjusted costs at most $d_p(x)+R\tau_i/U^{90}$ by~\eqref{switchcost}. Give this translated ball weight $\theta=W/(100R)$. Choose the other point of the mixture by~\eqref{hcheap} so that the new center $c_0$ projects to $\pi y_*$. The needed horizontal correction is in $(W/8)P_h$. Since $\theta R\tau_i/U^{90}<\gamma/100$ by~\eqref{goodscale}, we have
\begin{equation}\label{coreball}
      c_0+(W/U^{115})P\ \subseteq\
       \{a(w):w\in\conv X^0,\ d_p(w)\le d_p(x)+b_0\},
       \quad
       b_0=\begin{cases}
           \delta_0-3\gamma/4 &\text{in A},\\
           2\gamma &\text{in B}.
            \end{cases}
\end{equation}
The notation on the right means a projection of the joint convex hull. In particular it does not assert that a record map is affine on fractional bits.

\paragraph{Using the known section.}
Enumerate the horizontal affine lattice points $t'$ in $t+RP_h$, using Section~\ref{counts}. Lift $t'-t$ by any $b'\in RP$ and take $S=S_t+b'$. For the correct $t'=\pi y_*$ we claim
\begin{equation}\label{costsand}
             c_0\in S,\qquad
             S\ \subseteq\ \{a(w):w\in\conv X^0,\
                    d_p(w)\le d_p(x)+4Rh\}+12RP .
\end{equation}
Indeed, for any total $v$ within horizontal distance $20R$ of $\pi y_*$ the difference between the two adjusted costs relative to $x$ is at most $20R\|p-q\|_{h,*}$. The point at $c_0$ has $q$-loss on $X$ at most $2\gamma+G_X(q)$, since it is exactly over $\pi y_*$. This is less than $Rh$. Lemma~\ref{capdistance} gives a corresponding point in $\mathcal A_Y(q,Rh)$ within $(R/U^{20})P$, so $c_0-b'\in S_t$.

Conversely every point of $S$ is within $11RP$ of a point in $\mathcal A_Y(q,Rh)$. By Lemma~\ref{capdistance} the latter can be replaced by a convex combination in $X$ within a further $(R/U^{20})P$, with the same loss bound. Its horizontal distance to $\pi y_*$ is less than $12R$, so its adjusted cost at $p$ is at most $d_p(x)+2Rh$. For each term of this combination, start at $x$ and omit the disjoint changes meeting $J$. Their total $p$-saving is at most $\gamma$ and their image is in $|J|P$. This gives the second inclusion.

Put $\alpha=U^{-6000e}$. Convexity,~\eqref{coreball} and~\eqref{costsand} show that
\begin{equation}\label{mixroom}
 (1-\alpha)c_0+\alpha S+(W/(2U^{115}))P
   \ \subseteq\ \{a(w):w\in\conv X^0,\
                       d_p(w)\le d_p(x)+b_1\},
\end{equation}
where $b_1=\delta_0-2\gamma/3$ in A and $b_1=3\gamma$ in B. In fact $\alpha\,12R<W/(10U^{115})$ and $4\alpha Rh<\gamma/100$ by~\eqref{goodscale}. This use of a full ball also covers a tilted section.

\paragraph{Enumerating centers.}
If $V=0$ take $u_*=t'$ directly. Otherwise use the second alternative of Section~\ref{vertical}. We give details of the discretization in the affine space parallel to $V$. Put $Q=S-S$. Take a spanner of $Q$ and use its coordinates. The body $S$ contains a translate of a box of radius $(10d+10)^{-3}$, by the simplex estimate, and lies in a box of radius four after translation. Use a grid of mesh $\alpha/(100(d+1))^5$ covering the latter box, enlarging it by one mesh on each side. For the correct projection one entire grid cell lies in $(1-\alpha)c_0+\alpha S$. For every integer $1\le n_0\le L^4$ and every coset of $n_0\Gamma$ in the affine lattice fiber, list one lattice point in each nonempty grid cell for that coset. Cells are rational boxes in spanner coordinates, so integer programming in dimension at most $2r$ suffices. For precision, one can also enumerate the cells and use lattice reduction directly as below.

In fact every such cell contains a point of every such coset. Since $S$ has width greater than $T$ in every integral direction on $\Gamma$, the shortest nonzero dual vector in these coordinates has Euclidean norm at least $T/(8(d+1))$. For the lattice $n_0\Gamma$ divide this lower bound by $n_0$. In a reduced basis of the primal lattice the last Gram--Schmidt length is the reciprocal of the norm of the last dual basis vector. Every earlier length is at most $2^{d/2}$ times that length by the successive Gram--Schmidt inequalities for LLL reduction with parameter $3/4$. Thus rounding successively in the orthogonalized basis gives an error at most $2^{O(d)} n_0/T$, strictly smaller than half the cell mesh. Round from the center after translating by a representative of the coset. This proves the claimed enumeration by elementary lattice operations. There are $D^{O(re)}$ trials, including the horizontal candidates.

Take $n_0=[\Lambda:\Lambda_2]$ and the coset containing $y_*$. With~\eqref{mixroom} this gives a trial $u_*$ for which
\[
 u_*-y_*\in n_0\Gamma\subseteq\Lambda_2,\qquad
             t_*=u_*-v_{\rm gain}-v_{\rm mode}
\]
is feasible on the right of~\eqref{mixroom}. Indeed both displacement vectors together are in $2U^{500}P$, much less than the radius there, and both are in $\Lambda_2$. With $V=0$ the same conclusion follows from~\eqref{coreball} because $c_0=y_*$. Only $u_*$ needs to occur in the algorithm's list.

\subsection{Rounding and paying the residue}\label{residue}
Take the LP over the joint convex hull of $X^0$ sliced at $t_*$. Minimize the perturbed objective $c'$ of Section~\ref{terminal}, which changes any cost by at most $\delta_0/8$. Use a vertex optimum of the slice. The point has adjusted cost at $p$ at most $d_p(x)+b_1+\delta_0/8$ by~\eqref{mixroom}. The minimal face of the unsliced convex hull containing this point has dimension at most $d$. Otherwise one could move in both directions at constant total. Every vertex of that face minimizes the same objective $c'-p'a$ over $X^0$ for a full supporting price $p'$ by LP duality.

Between two vertices of the face take the disjoint decomposition. Exchanging any one of its pieces preserves the midpoint including the linking values, since the record is changed only as a whole. Hence all the piece directions belong to the direction space of the face. They are independent on the bits and number at most $d$. By convex combination any vertex $(z,a(z))$ of that face therefore has $a(z)-t_*\in dP$. Choose one with
\[
                     d_p(z)\le d_p(x)+b_1+\delta_0/8.
\]
It exists by averaging on the face. This choice concerns $p$, which need not equal $p'$.

Decompose $z-x$ in $X^0$. Undo fewer than $U^4$ changes with the same sum modulo $\Lambda_2$ as the whole difference. This preserves $J$ at $x$. The adjusted cost increase is bounded by $U^4\gamma/U^{400}$ in A since these pieces were available at $x$ in $X$. It is at most $\gamma$ in B since the pieces could be made together at $x$. Write $z'$ for the result. Then
\[
        t_*-a(z')\in (d+U^4)P\cap\Lambda_2
                              \ \subseteq\ U^{12}P_2\cap\Lambda_2 .
\]
This follows from~\eqref{robustbounds} and $t_*-y_*\in\Lambda_2$. Install the selected modes with this correction, and apply the chosen stored gains. This gives a point $w$ in $Z$ of full total $u_*$. All original linking equations hold since the difference from $y_*$ lies in $V$. In particular the unadjusted cost difference equals the adjusted one since $p$ is horizontal. Thus
\[
 c(w)-c(x)\le b_1+\delta_0/8+\gamma/100+
 \begin{cases}
           U^{-396}\gamma &\text{in A},\\
           \gamma-10\gamma &\text{in B}.
 \end{cases}
\]
In both cases the right side is strictly below one. Integrality and optimality give $c(w)=c(x)$. The distance from $z$ is at most $U^{510}$ bits. This calculation requires the modes and the selected gains to have zero residue. Merely knowing that some nearby integer point occurs in the required affine lattice would not give the cost estimate.

\paragraph{A price minimizer in the product used by the algorithm.}
The point $z$ minimizes $c'-p'a$ in $X^0$. A nearest minimum of the same price in $Z$ differs by at most $D_0(U^{1100}+U^{190})$ bits. Every disjoint change meets a fixed position or symbol, as otherwise it could be exchanged in both directions. By Lemma~\ref{compare}, a minimum on $Y$ is within a further $U^4\bar b$ bits. Its full total belongs to $u_*+RP$. Indeed the first comparison is within $Z$ and uses its edge decomposition. For the second use the discrepancy calculation of Section~\ref{center} with the bases $x$ and its filling. It applies to any such paired minimizers, also with the common perturbed bit cost. The discrepancy is at most $U^{10}\bar b P$. Finally $a(z)-u_*\in(d+2U^{500})P$. We have shown
\begin{equation}\label{terminalclaim}
 \begin{gathered}
  \text{Some priced minimum in $Y$ has full total in $u_*+RP$}\\
  \text{and is within $R$ bits of an original optimum.}
 \end{gathered}
\end{equation}
Only this last assertion is needed to implement the rounding part of the proof.

\section{Finding the optimum near a priced point}\label{terminal}
\running{Recovery}
Run this search for each listed trial on the parent. Also run it directly in full rank zero. In that case all ordinary points have the same linking total and all auxiliary changes have zero linking increment. Thus $x$ is the lexicographically first cost minimizer on $Z$. Lemma~\ref{compare} transfers this minimum to $Y$ for the same perturbed objective. This proves~\eqref{terminalclaim} also in rank zero.

The integer coordinates can be bounded independently of the number of earlier price operations. We give details, since enumerating even one unrestricted input-size range at each added row would not be a fixed-parameter bound. In each brick translate the entire ordinary map to zero at a feasible reference, taking a point of smallest Hamming weight there. Recompute origins as needed. Free columns have magnitude at most $(2r+s)\Delta+1$ by the triangular reduction in Section~\ref{linearheights}. A record can be completed within $GK$ changes of that reference. On any current edge all actual rows have evaluations bounded by $D^{O(1)}$. Indeed on the original rows the bound is $\Delta D_0$. Each additional row is a reduced prediction on the old residual rows, plus error of magnitude at most one. On an edge these old residuals are bounded by one for previous added rows and by $\Delta D_0$ for original rows. This works since every subsequent edge was an edge at the time of the addition. Consequently the translated offsets can be computed with differences of magnitude $D^{O(1)}$ on short completions. A change of $q$ bits in the product changes each linking coordinate by at most $qD^{O(1)}$ by disjoint decomposition.

For each listed $u_*$ enumerate the affine lattice points in $u_*+RP$ by Section~\ref{counts}. In full rank zero take the sole ordinary total. Including the list, the trial count is at most
\begin{equation}\label{termcost}
                            D^{O(re)}.
\end{equation}
All searches at candidate centers below may reject a trial by direct infeasibility.
At each candidate joint total, minimize $c'$ over the joint ordinary convex hull at that total, by rational LP with a local optimization oracle. Use a single lexicographic perturbation guaranteeing uniqueness there. For detail, if all product totals have magnitude at most $Q_*$, basic combinations of points sliced at an integral total have denominator bounded by
\[
          J_*=(2r+1)!(2+2Q_*)^{2r+1}.
\]
This follows by Cramer's rule using at most $2r+1$ points. We may use the total number of binary positions times the edge bound for $Q_*$. Distinct bit vectors of such combinations differ in a first coordinate by at least $1/J_*^2$. Take $c'_i=c_i+M_*^{-i}$. Costs of distinct values at such vertices differ by at least $1/J_*^2$ before perturbation. The added coefficients $M_*^{-i}$ on the consecutively ordered bits, with integer $M_*>4J_*^2+1000$, enforce lexicographic order and uniqueness of the bit vector of an optimum. The linking totals themselves are fixed. This is the objective $c'$ used in Section~\ref{residue}. At the enumerated total of a priced minimum the latter is optimal in the sliced LP, so it is found. If necessary test the resulting bit vector for ordinary membership and recompute its linking values.

Around each resulting integral center use the original equations, with no price or mark constraints. In each brick tabulate all possible distances $q\le R$ and original linking differences in $[-\Delta R,\Delta R]^r$ with a cheapest original witness for each entry, using the original cost as objective. Hamming distance to a binary center is a linear form plus a constant. These are bounded integer programs with $s+r+1$ rows. A product table adds distances and displacements, discarding entries of distance greater than $R$. Keep only the least cost at fixed counters, adding the two costs at each merge. Every partial displacement then remains in the same box. Store predecessors and check the recovered solution in the original problem. This takes $D^{O(r+s)}R^{O(r)}\poly(I)$ by the bound of Section~\ref{plain}, even by trying all pairs of table entries. All radii can be rounded up when enumerating integer boxes. No rounding of a price inequality is needed.
\section{Accounting for the search}\label{account}
\running{Running time}

\subsection{Recentering and volume comparisons}
Upon an ordinary restriction or a row addition, take the new horizontal directions as in Section~\ref{horizontal}. The new projection in the old horizontal space has edge body $P'_h\subseteq P_h$ and lattice $\Lambda'_h\subseteq\Lambda_h$. On a correct path a new filling exists by Lemma~\ref{compare}, and the new and old fillings differ by at most $U^4(\bar b'+\bar b)$ bits. Both points belong to the old ordinary product. The new projected total therefore lies in $t+2RP_h$, with known translations of origins understood. Intersect this region with the new affine horizontal span. In a spanner basis of $P'_h$ cover the section by grid cubes of side $R/(2(m'+1))$. Their centers have the required precision, by the spanner inclusions. Take a single point in dimension zero. The number of choices is at most
\begin{equation}\label{centercount}
                 (10(m+1))^{O(m+1)}\,\Psi_h/\Psi'_h .
\end{equation}
Indeed the cubes lie in the same section with $2R$ increased to $3R$. Its volume is bounded by the central section by Brunn--Minkowski. Join the unit central section to independent opposite edge pairs as in Section~\ref{counts} using the saturated lattice in the child direction space. The determinant of the child lattice is at least that of the saturated lattice. A cell has volume at least $R^{m'}\vol_{m'}P'_h/(10(m'+1))^{O(m')}$, giving~\eqref{centercount}. For a vertical test use the construction in Section~\ref{vertical} instead. The cells can be enumerated by choosing each coordinate interval in turn. Two LPs give the possible range at a prefix. Every nonempty prefix extends to a cell. On a grid boundary both incident cells can be used.

For an ordinary restriction let $\mathcal C=C_q$ in a regular price step and $\mathcal C=\mathcal K$ otherwise. Write $b=m-m'\ge0$. We have
\begin{equation}\label{chicompare}
            \chi'\le D^{O(1)} U^{2000b}
             \frac{\vol_m\mathcal C^{\rm b}}{\vol_m\mathcal K^{\rm b}}\,\chi .
\end{equation}
The new buffered window projects into $\mathcal C^{\rm b}$ because the edge bodies are nested after projection. In unchanged dimension use lattice inclusion. For a dimension drop put $Z_0=\mathcal C^{\rm b}$. Its difference body contains a translate of the buffered child window in the new direction space and contains $RU^{-2000}P_h$. Extend that translated window by opposite pairs of $b$ independent old edge images scaled by $R U^{-2000}$. Choose them successively independent modulo the preceding span. With lattice units on both sides, the double-cone estimate gives
\[
 \frac{m!\vol_m(Z_0-Z_0)}{\det\Lambda_h}
 \ \ge\ (2R U^{-2000})^b
        \frac{m'!\vol_{m'}((\mathcal K')^{\rm b})}{\det\Lambda'_h}.
\]
Indeed a basis of the child lattice together with the unscaled extending edges generates a sublattice of the parent lattice. Apply the simplex estimate and divide by $(2R)^m$. This proves~\eqref{chicompare} also for a restriction followed by a row addition, since that addition leaves the horizontal directions and images unchanged.

\subsection{Order of operations and depth}
At a node the algorithm knows the product, its edge images, the affine coordinate maps, the window, the center and the budget bound. Fix all tie choices deterministically. At full rank zero perform the direct terminal search. Otherwise if $m>0$ run the mandatory width test of Section~\ref{bandslit}, using its child alone if it prescribes one. In the remaining case use the options of Sections~\ref{bandslit} and~\ref{reserve} for the dyadic range in~\eqref{scalesize}. For each resulting child keep the window tests and enumerate centers. For an option giving no child, perform the recovery search of Sections~\ref{interior} and~\ref{terminal}. In case of any failed trial continue with the other trials. Return the best feasible answer found after checking all answers in the original binary problem. Empty local domains or an empty list of trials contribute no answer.

If a node represents the chosen optimum, a mandatory child permits that same optimum in the proof. If some option works, its child also permits the optimum, by Lemmas~\ref{hiddenpin} and~\ref{choice}, the profile properties and the vertical test. In both cases one of the new centers and its window pass. Otherwise~\eqref{terminalclaim} proves recovery at the node itself. This proves completeness by induction subject to the budget and depth estimates below. The choices in the proof of Section~\ref{pay} have no effect on enumeration. In particular there is no search over the $U^{500}$ unknown changes.

Initially both $\Psi$ and $\Psi_h$ are at most $D^{C_5r}$ for an absolute $C_5$. Both are nonincreasing under restrictions. New free rows cost a factor at least $U$ in full normalized volume and do not increase horizontal volume. The number of such rows is at most $r$ for sufficiently large $C$, so $d\le 2r$ throughout. A vertical test changing the quotient increases $m$ by one and costs a factor at least $U$ in horizontal volume by~\eqref{verticalrise}. It leaves the full body unchanged. Thus there are at most $r$ such tests that create children. The sum of rank losses in either space is at most $2r$. Every remaining restriction loses rank in one space or costs a factor at least $U$ in one of the two volumes. There are at most $10r$ steps, including on branches unrelated to any solution. In particular the number of local operations fits the fixed polynomial specified earlier.

We use a sharper bound on the number of steps. A restriction lowering horizontal rank must lower full rank as well, since it restricts a fixed linear projection to the child direction space. The number of steps paying a factor $U$ in at least one potential, including both kinds of increases of dimension, is at most $2C_5r/C$. Here $C_5$ is independent of $C$, since $K$ and $D_0$ were chosen first. Full rank can only increase at a row addition. Counting even those additions twice gives at most $r+4C_5r/C$ steps altogether. Take $C\ge4C_5/\varepsilon$, as well as meeting the earlier lower bounds. Write $a_r=\lfloor(1+\varepsilon)r\rfloor$.

Each committed step increases the budget bound by at most $2B/U$ followed by a multiplier of at most $1+10j_0$. Thus
\[
           \bar b\le (1+20r/U)B(1+10j_0)^{10r}
                        \le U^{10}B.
\]
Indeed $r\log(2+r\log D)=O(\log D)$, since $\log D\ge(r+s)\log(2+r+s)$. This justifies $2\bar b\le M_l$, including the indices used in provisional profile computations. The charge in Section~\ref{profiles} is essential for this estimate.

\subsection{Bounding the branching}
By~\eqref{padlimits}, all values of $\chi$ are between $D^{-O(r)}$ and $D^{O(r)}$. The sum of the drops $b$ in~\eqref{chicompare} is at most $2r$. The vertical increases satisfy~\eqref{chirise}. Multiplying these inequalities gives
\begin{equation}\label{productpad}
                      \prod_{\rm regular\ price\ steps} c_q^{-1}
                                  \le D^{O(r)}
\end{equation}
on every surviving path. Use only children passing the tests, allowing an extra level of work at a rejected child. Classify price options by the scale $h$, the index $i$ and the dyadic range of the estimated fraction $c_q$. Estimation errors are $D^{O(1)}$ and are harmless in~\eqref{pricepacking}. The buffer gives $c_q\ge (U^{2000}3)^{-m}$ by the window box. Thus there are $O(1+m\log(mR))$ ranges. The sequences of step types, scales and ranges over at most $a_r$ steps number at most
\[
         D^{O(r)}(1+\log(2+N)+\log(2+C_b))^{a_r}
\]
by~\eqref{scalesize}. For each sequence~\eqref{pricepacking} and the preceding product bound give at most $D^{O(re)}$ as a pathwise product of price counts. The recentering counts telescope by~\eqref{centercount} and its vertical counterpart, costing another $D^{O(r)}$. These pathwise bounds are valid even with different sibling potentials. In a fixed sequence choose uniformly among eligible price options and then uniformly among eligible centers. The reciprocal probability of each surviving path is its product of counts, and the probabilities sum to at most one. Apply the argument also to prefixes. An empty option class ends that comparison. Thus the number of nodes is at most $D^{O(re)}(1+\log(2+N)+\log(2+C_b))^{a_r}$. This count is for nodes that passed the local tests. In generating the next nodes one may scan the entire inspected list of $U^{O((m+1)e)}$ cells per scale at each surviving node, including cells that will be rejected. For any one price, the number of center trials is at most $D^{O(r)}$ since $\Psi_h\le D^{O(r)}$ and the new potential is at least one. Thus even the cost of generating and rejecting unsuccessful candidates is covered by the same asymptotic bound, allowing one more scan of the scale list in the polynomial factor.

\subsection{Rational implementation}
To estimate volumes of any nonsymmetric window, slab or buffered set $Q$, take a spanner of $Q-Q$. The spanner determinant estimates volume to a factor $(10(d+1))^{O(d+1)}$ by the simplex estimate and the box bounds. Linear optimization on each difference body takes two optimizations. All such windows are intersections of a projection of a product convex hull with explicit linear tests or polytope membership conditions. They admit polynomial time LP calculations by separation over the individual factors. Full dimension and containment of a translate of an explicit edge body use ordinary LPs. The maximum simplex and principal axes in the packing proof are not needed in the algorithm. The grid sizes per node, even scanning all fine cells of Section~\ref{cells} at one scale, are at most $D^{O(re)}$.

Here are details on bit lengths when changing horizontal coordinates. Use actual integral linking rows in the full space. At each node choose a new horizontal spanner from projected edges as coordinates, translating the origin by an actual ordinary reference. Every projected edge has rational spanner coordinates whose numerators and denominators in reduced form have magnitude at most $\Psi_h$ up to a constant factor. This is Cramer's rule, since each independent projected-edge determinant in horizontal lattice units is a positive integer in absolute value bounded by $\Psi_h$. Consequently the horizontal map on the full span can be written afresh with polynomial bit length by solving on a full edge basis, independently of previous coordinate choices. The resulting kernel describes $V$. Maps to ancestor horizontal coordinates on a restricted product can likewise be written directly by evaluating ancestor maps on current basis changes, dropping later rows, with origins at actual reference points. No chain of LP descriptions needs to be substituted into the next LP.

Grid centers may be taken on grids based at actual reference totals, with the indicated mesh or half that mesh. In the vertical case first cover the indicated interval by the stated neighborhoods and then use the new spanner grid based at the new reference. Retain only cells meeting the a priori total bounds enlarged by the radius, using LP intersection during enumeration. Actual totals have bit lengths bounded by the number of explicit positions and the short-change bounds in Section~\ref{terminal}. Price cell LPs depend only on the current center, spanner and ordinary product. An optimal basic choice has polynomial bit length using the finite inequalities from the product points. The resulting slab inequalities are stored in their original coordinates. Windows are built from these inequalities and center boxes. The price boxes are anchored at dual points for the unrestricted current $f$, independently of past windows. For $S_t$ we use only a current price and the current product. The newly computed lattice forms in Section~\ref{vertical} are therefore independent of the old slab inequalities, and the new quotient is again represented afresh as above. These facts give a polynomial bit bound uniform in the depth.
\subsection{Implementing the local computations}
All local records and the coefficients of the maps are explicit. The LPs over products can be solved by optimization and separation~\cite{GLS}. To optimize on one factor, enumerate its records and optimize the free coordinates with the original $s$ rows by Section~\ref{plain}. This also gives separation for the epigraph of the support function. Joint bit and linking polytopes have explicit bounds on vertex bit length. Projection to the spans, basis changes and saturation use rational elimination and integer normal forms.

The finite list of all distinct edge images can be computed without enumerating the domain. Use the pair observation of Section~\ref{rounding} at any feasible reference respecting the current prohibitions. Enumerate the brick and the two records. On the other positions allow the four assignments of the two bits, respecting any already prescribed values. By a table along the positions record the two local right-hand-side differences from the reference, the linking difference of the two endpoints, their mutual distance and their two distances from the reference. Include the contributions of the records, and retain only the mutual distance at most $D_0$ and the other distances at most $D_1$. Each complete edge has such a realization by the pair argument. In a successful entry each partial local and free linking sum has magnitude at most $2D_1$ times the respective column bound, since positions agreeing with the reference contribute zero. Offset differences at the chosen records are known constants. Store witnesses, or recover by predecessors. If the two bit differences from the reference have union larger than the stated pair bound, use the union count as one further counter and require it plus the symbol charge to be at most $D_1$. Only $D^{O(r+s)}$ operations times a polynomial in the expanded input are needed. Signed sum tests on one round use tables over a box of radius $j_0D^{O(1)}$ in the actual linking coordinates. The kernel splitting used to prove existence of a pair is thus not needed as a search oracle.

All price operations and preparation use the constructions of Sections~\ref{guard}--\ref{bands}. The proof of Lemma~\ref{multiscale} applies to a price on a row with record offsets via the free comparisons of Section~\ref{linearheights}. Prescribing any number of positions at one reference is treated as one operation for the number of rounds, and charged individually for the budget. At an ordinary symbol prescription only the chosen record is kept. Old rows are restricted by substituting the newly recorded bits. At compression the free bits are unaffected. Current maps and the edge bounds determine all new LPs, so that binary price denominators from earlier operations do not accumulate. For a volume comparison the ratio from spanner estimates differs by at most $D^{O(1)}$, less than $U^{1/2}$ by choice of constants. The tests with gaps between exponents one and three can thus use a cutoff at exponent two. Grid tests, LPs, signed sums, record strings, perturbations and their encodings have polynomial bit length in the expanded data and the parameter bounds. In particular there is no factor with one power of the input length per level of the tree.

\subsection{Total cost of the algorithm}
All the local calls and the enumerations apart from the scale choices take at most $D^{O(r+s+re)}\poly(I)$ bit operations per node. In particular the displacement box in the final table has only $r$ linking counters and one distance counter. The term in $\log(2+N)$ in the node bound is harmless. By Section~\ref{binary}, $\log(2+N)=O(\log(2+I)+r\log D)$. For any fixed constant $a$, $(\log(2+I))^{ar}\le (O(1)r)^{O(r)}(2+I)$ by maximizing $t^{ar}2^{-t}$. The term in $\log(2+C_b)$ contributes at most an additional $D^{O(r)}L_f^{a_r}$. The single additional scan of the scales at a node is covered by $D^{O(1)}\poly(I)$ since $L_f$ is polynomial in the input length. Since $e=O(\log(2+r)/\log\log(4+r))$ this proves Theorem~\ref{main}.

\paragraph{Why the estimate is intermediate.}
The cost of a candidate solution is never used as a table index. All determinants used to bound the number of lattice trials concern linking increments and approximate integer rows on those increments. The dependence on $L_f$ beyond the ordinary bit complexity arises in counting a sequence of choices of $h$. The fixed-scale packing argument compares different prices of similar precision. Its separation estimate need not hold at the larger of two mesh sizes when one price is on a much finer grid. Section~\ref{sharing} supplies the extra comparison across different scales.

\addtocontents{toc}{\protect\newpage}
\parttitle{Sharing computations between cost scales}
\section{Sharing branches across cost scales}\label{sharing}
\running{Sharing price scales}

We next eliminate the factor $L_f^{(1+\varepsilon)r}$ in Theorem~\ref{main}. Use $\varepsilon=1$. The search will group price options across all scales, retaining at most one child from each group before recentering. We shall keep an explicit set of \emph{listed bricks} whose cardinality is bounded solely in terms of the parameters. Listing a brick only affects comparisons between options. It neither fixes any positions nor makes any change to the domain. The marks in Section~\ref{bands} remain unknown.

This section proves the comparison conditional on a bound for an extra set of fixed positions. Section~\ref{kpath} gives the rule for listing bricks and the estimates on a path of the modified search. Section~\ref{klocal} then proves a local bound that will control the extra positions. The induction joining the estimates is given in Section~\ref{kfinish}.

We first reduce a comparison between two prices on the auxiliary product to a comparison on short changes. It is essential that the comparison of the two prices uses the \emph{same} ordinary reference for all the scales in a group.

\subsection{A short list of intervals for linear combinations}
\begin{lemma}[Dyadic intervals for short combinations]\label{dyads}
For $u\in\mathbb Q^b$ and integer $M\ge2$ one can compute a set of $\poly(b,\log M)$ dyadic intervals $[2^j,2^{j+1}]$ covering every positive $|u z|$ with $z\in\Z^b$, $\|z\|_1\le M$. The algorithm is polynomial in the data bit length. The positions of the intervals can depend on the input precision.
\end{lemma}
\begin{proof}
We include the algorithm to distinguish counting the intervals from finding them. The simultaneous approximation argument is the one used in weight reduction~\cite{FT}. Start with $T=\R^b$ and let $v$ be the orthogonal projection of $u$ onto $T$, identifying rows and vectors. If $v=0$, stop. Normalize $v'=v/\|v\|_\infty$. Compute integers $q\ge1$ and $a\in\Z^b$ with
\[
   \|qv'-a\|_\infty<1/(4M),\qquad \log q=O(b^2+b\log(2bM)).
\]
For example, set $N_1=2^{2b+5}(b+1)M$ and $S=N_1^{b+1}$. On the lattice of vectors $(q,S(qv'-a))$ use the first vector of an LLL-reduced basis~\cite{LLL}, clearing a common denominator and then restoring the scale. By pigeonholing multiples $0,\ldots,N_1^b$ in the unit cube divided into $N_1^b$ boxes there is a vector of length at most $\sqrt{b+1}N_1^b$. The LLL factor $2^{b/2}$ gives the claimed approximation, and $q$ cannot be zero since a nonzero vector with zero first coordinate has length at least $S$. Change sign if required.

For $z\in T\cap\Z^b$ with $\|z\|_1\le M$ and $az\ne0$, integrality gives
\[
              \|v\|_\infty/(2q)\le |uz|\le M\|v\|_\infty.
\]
Include every dyadic interval meeting this range. Continue with $T\cap\ker a$. The dimension decreases because $a v$ is positive, by the approximation, $\|v'\|_\infty=1$ and Cauchy--Schwarz, using the stronger error bound $2^{b/2}\sqrt{b+1}/N_1$ above. The new subspace is always specified by the short integer rows already found. Recompute the projection of the original $u$ by solving on these rows. Bit lengths are polynomial by determinants. There are at most $b$ iterations.
\end{proof}

\subsection{Points meeting many fine sets}\label{stab}
Group all accepted options \emph{before} testing for children. Keep every recovery computation for options without a child. Use the same index $i$ and a common dyadic volume class $c_0$ as in Section~\ref{packing}, allowing all scales $h$. For each option use its selected fine price, denoted by $q'$ as before. In selecting the largest fine set, now require it to contain a translate of
\[
                         \rho P_h,\qquad \rho=R U^{-2000e}.
\]
This test still permits the fine set in the proof of Lemma~\ref{choice}, by the same homothety applied to $K(p,\tau_{i+1})$. All the tests are by LP.

For a fine set $A$ in positive dimension take a spanner of $A-A$ with columns $b_j=x_j-y_j$, $x_j,y_j\in A$. Put $v_A=\sum_j(x_j+y_j)/(2m)$. Then
$v_A+(A-A)/(4m)\subset A$ by the spanner box and convex combinations of the endpoints. Write $A^\circ=(v_A+A)/2$ for the inner half used here. Every $v\in A^\circ$ satisfies
\[
                        v+(A-A)/(8m)\subset A.
\]
We can meet all the inner halves with at most
\begin{equation}\label{stabcount}
               D^{O(e)} c_0^{-100e} (1+\log(2+I))
\end{equation}
points of the window. Indeed, grid the window box in horizontal spanner coordinates with mesh $\rho/(400(m+1))$ and retain grid points of the window. Enlarge the box by one mesh on its boundary. The cells of retained points lie in $\mathcal K+(\rho/10)P_h$, of volume at most $2^m\vol\mathcal K$ since the window contains one of the indicated translates. Each $A^\circ$ contains a translate of $(\rho/2)P_h$. The cells centered in $A^\circ$ cover its half-size copy about the center of this translate, since rounding to the grid costs at most $\rho/10$ in $P_h$ norm. Thus every inner half has grid density at least $8^{-m} f_q$. Greedily choose a grid point meeting the largest number of remaining inner halves. Each choice removes at least the minimum density fraction by averaging. This proves~\eqref{stabcount} by~\eqref{twovol}, since the logarithm of the number of options is at most $D^{O(1)}(1+\log(2+I))$. Assign each option to one of the selected points in its inner half. The grid and all incidences can be scanned within $D^{O(re)}\poly(I)$ operations. Use one point in dimension zero.

Fix a selected point $v$ and compute a supporting price $p_0$ of $f$ there. Write $\tau=\tau_i$ for the individual option and
\[
                         \lambda=(q'-p_0)/\tau .
\]
There is a common ordinary minimizer $z_0$ at $p_0$ such that
\begin{equation}\label{attainz}
 \pi a(z_0)-v\in mP_h,\qquad
             d_{q'}(z_0)-H_Y(q')\le(m+1)R\tau U^{-700}
\end{equation}
for every option assigned to $v$. To find it take an optimal vertex of the joint LP sliced at $v$ in the horizontal coordinates. As in Section~\ref{residue}, the minimal product face containing it has dimension at most $m$. All vertices on this face are priced minimizers at $p_0$, and their horizontal totals differ by elements of $mP_h$ by disjoint exchange. Express the sliced point as a convex combination of at most $m+1$ such vertices and take one of largest weight. Its weight is at least $1/(m+1)$. The average loss at $q'$ is at most $R\tau U^{-700}$ since $v$ belongs to the fine set, proving~\eqref{attainz}. Such a representation is available by the usual LP column generation consequence of optimization and separation~\cite{GLS}. More explicitly, solve for a convex combination using a separation oracle for the dual, retaining the polynomial list of columns certifying feasibility. A basic representation from that list has the asserted support by the face dimension. The point can be sorted on free positions of equal original joint column by cost and the usual tie order, since every linking row agrees there.

The following directional count is also uniform in the number of scales. Use the fine set $A_*$ of an assigned option of \emph{smallest} $\tau$. For $w\in A_*$ the affine support loss satisfies
\[
 0\le \ell_{p_0}(w)
   =f(w)-f(v)-p_0(w-v).
\]
Since $v$ was chosen in the inner half, we obtain for $Q_*=A_*-A_*$
\begin{equation}\label{directional}
 \max_{z\in Q_*}|\lambda z|\le (100m+100)^3 R U^{-700},
                 \qquad \|\lambda\|_{h,*}\le U^{3000e}.
\end{equation}
Indeed, if $v\pm t\in A_*$, the two nonnegative losses at $p_0$ sum to the corresponding sum at the price of $A_*$ minus twice the loss at $v$ at that price. Their sum is therefore no larger. Each is at most $2R\tau_{\min}U^{-700}$. For any assigned option, use $\ell_{q'}(v)\le R\tau U^{-700}$ and nonnegativity at $v\pm t$ to bound $|(q'-p_0)t|$ by $3R\tau U^{-700}$. This gives the first estimate by taking $t$ in $Q_* /(8m)$ for $m>0$ and the second by the translate test.

Group the normalized directions by grid cubes of side $U^{-150}/(10(m+1))$ in dual evaluation coordinates. Each group has diameter at most $U^{-150}$ in the horizontal dual norm. There are at most $D^{O(e)}c_0^{-100e}$ groups. To see it, take the ellipsoid comparison of Section~\ref{packing} with $A=A_*$, and color the cubes there as before. The bound on the centers in each principal coordinate follows from~\eqref{directional}. The cube separation is larger than $U^{-200}$ within a color. The disjoint-ball argument of that section applies with the factor $\tau_i$ canceled everywhere. The resulting bound is $(10m)^{O(m)}\vol\mathcal K/\vol A_*$ times the number of colors, hence the claim.

\subsection{Which price changes are visible only in the auxiliary product?}
Keep $v,p_0,z_0$ fixed. For any permitted $X=Z[J_*]$ take a paired minimizer $\bar z$ in $X$ at $p_0$ corresponding to $z_0$, using the free tie order in each class when possible. The paired minimizer proof gives
\[
  \|\bar z-z_0\|_1\le R/U^{20},\qquad
                \pi(a(\bar z)-y_*)\in 4R P_h .
\]
For the second assertion use the discrepancy proof of~\eqref{fulllip} for a paired choice,~\eqref{attainz}, and the two center bounds. More precisely, we may first match $z_0$ in $Z$ and then in $X$, using nearest choices in those two comparisons. This is the choice intended here. On free positions of equal joint column in $X$ not subject to a prohibition we may sort without increasing the distance to $z_0$, since the latter is sorted too. All linking values stay the same.

At any assigned fine price $q'$, split a change from $\bar z$ to a minimizer on $X$ into disjoint changes. Retain only those meeting disagreements between $\bar z$ and $z_0$, or changing a record whose value differs. Every omitted change can be applied jointly with all the other omitted changes at $z_0$ in $Y$. On a marked brick the difference is free, even if the two records differ. On an unmarked brick the product $X$ is a restriction of the ordinary product by prohibitions. The increments on the omitted changes are the same in both products. By~\eqref{attainz} their total saving is at most $(m+1)R\tau U^{-700}$. At most twice the disagreement count changes are retained. Apply them at $\bar z$, obtaining $w\in X$ with
\begin{equation}\label{shortpriced}
      \|w-\bar z\|_1\le R,\qquad
          d_{q'}(w)\le H_X(q')+(m+1)R\tau U^{-700}.
\end{equation}
Sort $w$ on the unpinned free classes of $X$ as for $\bar z$. This preserves the bound on distance to $\bar z$ and cannot increase the price.

Write $L_j$ for the loss of $w$ relative to $\bar z$ at price $p_0$ in brick $j$. These losses are nonnegative individually. We claim that per brick, a list of $D^{O(e)}$ dyadic intervals covers every possible positive $L_j$, for all the unknown products, without knowing any of them.

First, the number of record positions at which any two ordinary records can differ in one brick is $D^{O(1)}$, even taking the union over all pairs. Here use the explicit compression of Sections~\ref{guard} and~\ref{linearheights}. When new bits are recorded in a price test, group them by original joint column, reference bit and the step in that test where they entered the record. In each group exclude all bits fixed at a single value. The weighted and Hamming inequalities have identical coefficients within a group, and the previous record is specified separately. Swapping two bits there leaves both totals unchanged. It leaves the linking increment unchanged by the free-column rule, and the completion cost can only improve under sorting. Thus the cheapest representative is sorted on that group, with the fixed tie order. At preparation the same conclusion holds just by the two totals. All strings considered after compression differ from the then reference on at most $K$ bits on the new part, including when that reference was subsequently replaced. In a group with constant reference bit only the first or the last $K$ positions can therefore vary. The number of groups over the history is $D^{O(1)}$. Later operations only restrict the earlier strings. At prescriptions and profile commitments the new positions fixed at one point do not vary. In the modification below one further string can be preserved in a compression. It adds at most $K$ exceptional new positions per operation, by the same diameter. This proves the claim on record positions. In a marked brick the values of the auxiliary record can be arbitrary but are identical in $\bar z$ and $w$.

Second, for each joint column sort its free bits in the parent and take the $4R$ positions on either side of the prefix boundary in $z_0$, or all available if fewer. On this class the two auxiliary points can differ only within this list. Indeed at most $U^{1100}$ free positions are pinned. Deleting these leaves sorted prefixes in both auxiliary points and in $z_0$. Their lengths differ by at most $2R$ from the reference length after deletion by~\eqref{shortpriced}. Restoring the deleted positions shifts the boundaries by at most $U^{1100}$. This proves the assertion, including at the ends of the list.

Use the costs of these two collections of positions in brick $j$ together with the at most $2r$ entries of an extension of $p_0\pi$ on the actual full rows as the vector of Lemma~\ref{dyads}. Its length is $D^{O(e)}$. Each loss $L_j$ is a scalar product with an integer vector of one-norm at most $R^2$, by the actual increment bounds of Section~\ref{terminal}, since the positions differing are at distance at most $R$. This works also for record offsets because their differences are included in the integer linking increment. Lemma~\ref{dyads} now gives the claimed list.

\subsection{Retaining a trial and its reference}\label{kretain}
We call these options regular. For the group assigned to one $v$ use $z_0$ of~\eqref{attainz} as the common reference. For each option of scale $\tau$ with actual price $q$ we have
\begin{equation}\label{ordinaryloss}
               d_q(z_0)-H_Y(q)\le R\tau U^{-190}.
\end{equation}
Indeed $F(q)\le F(q')$ by construction, and $\pi a(z_0)-t\in(2R+m)P_h$. Use~\eqref{attainz} and the coarse cell diameter. Call a brick exceptional for this operation if its individual loss here exceeds $\tau/U^{80}$. There are at most $R U^{-110}$ such bricks.

Preserve $z_0$ in every other brick through this price operation and the immediately following preparation. This can be done without changing the bounds. Its gap is within the tolerance $\tau/U^{10}$. It is sorted on previously free positions of equal original joint column. Thus it has the prefix property needed for every fixing in that round, including the larger-level fixings. All the inequalities of the ordinary pass hold for any such low-gap point. In addition to the compressed representatives carry its own passing string through the two compressions, and prepare at this point. It is sufficient to carry one such extra string at each compression. All width estimates were proved before compression. In the two-record price estimate use the passed completion of the extra string just as for any other. This also explains why the price minimizer of a subsequent operation need not be the same reference. Between operations an already prepared brick unchanged by prescriptions, profiles or prices needs no further preparation. Use this convention throughout the modified search. If an operation commits a prescription or a positive profile in a brick, the reference need no longer be preserved there.

For each group take the lists of dyadic intervals only for its listed bricks, including the additions at $v$ described in Section~\ref{kpath}. The exceptional bricks of the chosen operation will be added for future steps. Put $M'=U^{300000e}$. Isolate as individual scale classes all dyadic $\tau$ for which $[\tau/M',M'\tau]$ meets one of the listed intervals. Use the remaining consecutive runs of the full dyadic grid as further classes, including missing indices when determining adjacency. With $D^{O(e)}$ listed bricks the number of classes is $D^{O(e)}$. In each direction group and scale class, retain one option with largest $\tau$ among those giving a child before recentering, if any. Determine this by running the ordinary tests on all options with the preceding choice of reference.

For a proof option giving a child let $s$ denote this option and $l$ the retained option in its class. Subscripts $s,l$ here label smaller and larger scales. Write $q'_s,q_s$ and $q'_l,q_l$ for their fine and coarse prices. At the smaller scale we have
\begin{equation}\label{transferprice}
                       G_X(q'_s)\le R\tau_s U^{-180}.
\end{equation}
Compare $q'_s$ to $q_s$ within the coarse cell. At $v$ the fine price has loss at most $R\tau_s U^{-700}$ and the coarse price has nonnegative loss. Hence
\[
 F(q'_s)-F(q_s)\le R\tau_s U^{-700}
                     +2R\|q'_s-q_s\|_{h,*}.
\]
Use Lemmas~\ref{capdistance} and~\ref{choice}.

\begin{lemma}[Fixing discrepancies for one price]\label{pinpair}
For a brick $j$ not listed in this group let $S_j$ consist of the positions where $\bar z$ and $z_0$ disagree. Include a record symbol if their records differ and the symbol can change in $X$. Choose identical minimizers on any brick with identical domains. There are extra prohibitions $J^+$ at $x$ on the unlisted bricks only, with
\[
 |J^+_j|\le (D_0+2)|S_j| .
\]
If their total number is at most $B/U^2$, then with $X^+=X[J^+]$ we have
\begin{equation}\label{actualgap}
                         G_{X^+}(q_l)\le R\tau_l U^{-130}.
\end{equation}
\end{lemma}
\begin{proof}
Call the unlisted bricks affected, and on each take $S=S_j$.
Decompose $x-\bar z$ in $X$ into disjoint changes. Take the entire changes meeting $S$, including their record symbols when used, and denote their sum by $\delta_j$ on this brick. Put into $J^+_j$ the set $S$ and the supports and symbols of these changes, with values prescribed at $x$. Its size is at most $(D_0+2)|S|$ as claimed. On unaffected bricks put $\delta_j=0$ and make no extra prescription.

The point $\bar z^+=\bar z+\sum_j\delta_j$ belongs to $X^+$ and minimizes $d_{p_0}$ there. In fact one can reverse the chosen changes at every point of $X^+$, with the same price difference, obtaining a point in $X$. The symbol prescription ensures this also for nonlinear record offsets. On each affected brick \emph{every} change from $\bar z^+$ to another point of $X^+$ can be applied at $z_0$ in $Y$ with identical linking and cost differences. Indeed it avoids all the changed positions and the old disagreements. If the record initially differed or was switched by $\delta_j$, the change is free with the record held fixed. Otherwise the ordinary starting records agree. The local equations hold after adding the change because its local sum is zero.

Now repeat the proof of~\eqref{shortpriced} in $X^+$, starting at $\bar z^+$. On the affected bricks omit the whole change to a minimizer at $q'_l$. On the other bricks keep only the changes meeting discrepancies as before. All omitted changes still apply together at $z_0$, so their saving is bounded by~\eqref{attainz}. The resulting $w$ has $L_j=0$ on the affected bricks, with losses now measured from $\bar z^+$. On the other bricks use exactly the same interval lists as before. Also $\pi(a(w)-y_*)\in 6R P_h$, since the extra change to $\bar z^+$ is in $|J^+|P$. Sorting and the interval argument are needed only on the unaffected bricks, where $X^+$ is unchanged. For a listed brick the original interval list covers its positive loss $L_j$ at $p_0$. For an unlisted brick the loss is zero. When $\tau_s<\tau_l$ we have
\[
          L_j\le\tau_l/M'\quad\text{or}\quad L_j\ge M'\tau_l
\]
for every positive loss. The latter is impossible. Indeed the total loss is bounded by
\[
 d_{p_0}(w)-d_{p_0}(\bar z^+)
       \le 2R\tau_l U^{3000e}+(m+1)R\tau_l U^{-700}<M'\tau_l
\]
by~\eqref{directional},~\eqref{shortpriced} and optimality of $\bar z^+$ at $p_0$ (use $\bar z^+$ as a competitor at $q'_l$). Since the entire dyadic run avoids the listed intervals, each positive $L_j$ is actually at most $\tau_s/M'$. There are at most $R$ nonzero brick losses. Put $L_w=\sum_j L_j$. For $\tau_s<\tau_l$ we thus have $L_w\le R\tau_s/M'$. At equal scales we need no estimate on $L_w$.

To compare the two gaps use $w$ as a competitor at the smaller scale. The quantity $D_x=\delta_0+d_{p_0}(x)-d_{p_0}(\bar z^+)$ is positive, and
\[
  \frac{\delta_0+d_{q'_j}(x)-d_{q'_j}(w)}{\tau_j}
    =\frac{D_x-L_w}{\tau_j}
                       +\lambda_j\pi(a(w)-y_*)\quad(j=s,l).
\]
The contribution from $D_x$ to the larger normalized gap minus the smaller one is nonpositive. Before bounding $L_w$ we obtain
\begin{align*}
 \frac{G_{X^+}(q'_l)}{\tau_l}-\frac{G_{X^+}(q'_s)}{\tau_s}
 &\le L_w\left(\frac1{\tau_s}-\frac1{\tau_l}\right)
   +(\lambda_l-\lambda_s)\pi(a(w)-y_*)+(m+1)RU^{-700}.
\end{align*}
Indeed at the smaller price the expression using $w$ is a lower bound for the gap, while at the larger price the error is bounded by~\eqref{shortpriced}. Since $\pi(a(w)-y_*)\in6R P_h$, the estimate on $L_w$ and the group diameter give
\[
 \frac{G_{X^+}(q'_l)}{\tau_l}
   \le \frac{G_{X^+}(q'_s)}{\tau_s}
      +R/M'+6RU^{-150}+(m+1)R U^{-700}.
\]
Finally $F(q_l)\le F(q'_l)$, so Lemma~\ref{capdistance} and the coarse mesh give~\eqref{actualgap}, since $G_{X^+}(q'_s)\le G_X(q'_s)$ by restriction. The Lipschitz proof of that lemma permits this many additional prohibitions because $D_0 B/U^2$ is smaller than $R/U^{20}$ with slack.
\end{proof}

The proof of the slab in Lemma~\ref{choice} uses just~\eqref{actualgap} on $X^+$, with the extra $B/U^2$ added to the count of avoided positions. The normalized price charge is at most $RU^{-120}$ besides the prohibitions. The auxiliary product after this price can drop $J^+$ once the conditional charge has been made and the touched bricks marked. All failed trials used for recovery or for the two-price argument still use their original $X$ and have no such extra prohibitions.

\section{Earlier prices and the choice of listed bricks}\label{kpath}
\running{Earlier prices}

The proof requires two estimates at many stages simultaneously. The first is a bound on the movement of prices on the surviving edges. The second controls the losses of later ordinary references at earlier prices. This section proves both estimates under the inductive assumption that past transfers have been paid for. All stages in the following discussion are price operations on a single path. Mandatory steps without a price do not receive indices.

\subsection{Data kept at a regular stage}

At stage $i$ let $Y_i$ be the ordinary product immediately before the price. Use the notation
\[
\begin{array}{c|c|c}
 \text{reference}& \text{smaller option in the proof}&\text{retained option}\\
 p_i^0=p_0,\ z_i=z_0 &p_i^*=q'_s,\ \sigma_i=\tau_s
                             &q_i=q_l,\ \tau_i^L=\tau_l .
\end{array}
\]
The superscript $*$ here denotes the fine price of the smaller option, not a minimizer of $G_X$. The first and last columns are known to the algorithm. It stores them, the reference point and the ordinary minimum costs at $p_i^0,q_i$ separately for each brick. The middle column is used only in the proof.

Keep in the proof all the prohibitions $J_*$ used to select the smaller option, including those inherited from earlier price stages. At subsequent nodes start with these prohibitions and allow up to $U^{503}$ further positions and symbols, as needed in Section~\ref{pay}. This gives fewer than $U^{1100}$ in total, since there are at most $10r$ steps. A symbol fixed this way is automatic after marking, since the record then stays fixed at $x$ and can only grow. Repeated charges for this whole small set are allowed. The extra set $J^+$ of Lemma~\ref{pinpair} is used only for the actual price charge in that lemma. It is not inherited.

Write $X_i$ for the proof product just before the extra set $J^+$ at a regular step. Every later proof product with the inherited prohibitions is a subset of $X_i$. Indeed every already marked record grows by fixing further positions to $x$. A newly marked record uses the old record of $x$ on a brick where it still belonged to the old ordinary domain. All ordinary restrictions are nested. The old linking differences on the subset are unchanged, including on bricks becoming marked where only free differences are subsequently used. Old horizontal prices act on later horizontal spaces by the natural maps of Section~\ref{horizontal}. The pullback cannot increase the dual norm, since the earlier components of every later ordinary edge give a former ordinary edge. Write $\|\cdot\|_{t,*}$ for the dual norm tested on the horizontal edge body at stage $t$.

By~\eqref{transferprice} and~\eqref{directional},
\begin{equation}\label{oldcheap}
 G_{X_i}(p_i^*)\le R\sigma_i U^{-180},\quad
 \|p_i^*-p_i^0\|_{i,*}\le U^{3000e}\sigma_i,\quad
 G_{X_i}(p_i^0)\le R U^{4000e}\sigma_i .
\end{equation}
For the last estimate, $p_i^0$ supports $f$ at $v$ and
$F(p_i^0)-F(p_i^*)\le 2R\|p_i^0-p_i^*\|_{i,*}$. Use Lemma~\ref{capdistance}. The gap bounds remain valid on all the subsequent proof products by inclusion. In contrast, the estimate for $q_i$ from Lemma~\ref{pinpair} is only used on $X_i^+=X_i[J^+]$.

\subsection{An additional test at an old price}\label{kaux}
At a node with positive horizontal rank, after the mandatory test, do the following for every earlier regular reference price $p_i^0$. Use its restriction $p^0$ to the present horizontal space. For each dyadic $h$ in the range below, run just the first test of Section~\ref{reserve} at $p^0$, with tolerance $h/U^{10}$. This includes the provisional horizontal width test when needed. For each price keep a child for the largest $h$ giving such a child before recentering, if any. In these tests the child inherits the window without adding a slab. Its horizontal volume comparison and charge are exactly as for that first test. We call such a price stage auxiliary.

Use as its reference $z_t$ a sorted ordinary vertex obtained as follows. Minimize $\ell_{p^0}$ on the current window. At an attaining total take a largest-weight vertex of a basic representation of an optimal sliced point, as in~\eqref{attainz}. Denote by $t_c$ the current center. Then
\begin{equation}\label{auxref}
 \pi a(z_t)-t_c\in(2R+m)P_h,\qquad
 d_{p^0}(z_t)-H_Y(p^0)\le(m+1)G_X(p^0)
\end{equation}
for every permitted $X$ on a correct path, by the last part of Lemma~\ref{capdistance} and the window invariant. If the total loss exceeds $RhU^{-190}$, discard this auxiliary option. Otherwise flag as exceptional each brick with individual loss exceeding $h/U^{80}$. There are at most $RU^{-110}$ of these. On every other brick preserve the point and prepare at it as in Section~\ref{kretain}. Add the exceptional bricks to the list on committing the operation. For this auxiliary stage take $p_t^0=p_t^*=q_t=p^0$ and $\sigma_t=\tau_t^L=h$.

\begin{lemma}[Choice of nearby prices]\label{neartrial}
Once a regular stage exists, let $\sigma$ be the smallest earlier regular $\sigma_i$, attained at $i=a$, and put $p^\dagger=p_a^*$. On every correct path one can use only the following choices in proving completeness, conditional on the transfer of a regular child.
\begin{enumerate}
\item An auxiliary child at $p_a^0$ with $h\ge U^{20000e}\sigma$.
\item A regular trial at a price $p$ with
\[
    \|p-p^\dagger\|_{h,*}\le 3R\sigma/W,\quad
    G_X(p)\le 2R\sigma,\quad h\le U^{20000e}\sigma .
\]
\item Recovery at the parent.
\end{enumerate}
At the first kind of step the charge uses the small inherited and current prohibitions only. The proof may use the first kind of step even if a different option would otherwise have yielded recovery.
\end{lemma}
\begin{proof}
Fix a permitted $X$ including the inherited prohibitions and put $E_0=R\sigma$. By~\eqref{oldcheap}, $G_X(p^\dagger)\le E_0$. We first explain the bound on $p$. Take a minimizer $p'$ of $G_X$. If its distance from $p^\dagger$ exceeds $E_0/W$, take $p^\dagger$ and the point at distance $E_0/W$ towards $p'$. Both gaps are at most $E_0$. The midpoint argument of Lemma~\ref{twoprice} therefore gives a working trial. Otherwise, if~\eqref{linearbound} fails at some $z$, let $b=\|z-p'\|_{h,*}$. For $b\le E_0/W$ use the pair $p',z$. For $b>E_0/W$ take $p'$ and the point a fraction $E_0/(bW)$ along that segment. By convexity the second gap is at most $2E_0$. The proof of Lemma~\ref{twoprice} allows $2W$ in place of $W$ since the upper bound in its last display is strict even after doubling both terms. In every case the midpoint is within the stated distance and gap. Thus if none of these trials gives progress,~\eqref{linearbound} holds and the minimizing price itself is also within the stated bounds. These conclusions apply to every product needed in Section~\ref{pay} by starting its sequence at $Z$ with the inherited prohibitions. The reserve, gain and recovery arguments use exactly these minimizing prices and the growth conclusion.

For any price $p$ needed this way take the least $h$ of Lemma~\ref{trial}. Suppose $h>U^{20000e}\sigma$. At the old price $p^0=p_a^0$ we have
\[
      G_X(p^0)\le R U^{4000e}\sigma,\qquad
      \|p-p^0\|_{h,*}\le U^{6000e}\sigma .
\]
At scale $h$ the total reference loss in~\eqref{auxref} is at most $(m+1)RhU^{-16000e}\le RhU^{-190}$. Thus the total test passes, and the normalized price charge is less than $B/U^2$. The stronger individual test is only required on the bricks that remain unlisted. If an auxiliary child exists, the selected scale is at least as large, with all the same gap and charge bounds. No new slab is needed.

If there is no such child, use the provisional width construction in the proof of~\eqref{widebig}. The price restriction at $p^0$ is affordable, and the proof of the actual loss estimate in Lemma~\ref{choice}, with $\tau_i=h$, puts every constructed nearby point in $K(p^0,h/4)$. On the window the loss at $p$ is at most the loss at $p^0$ plus
\[
                    G_X(p)+5R\|p-p^0\|_{h,*}<Rh/4
\]
by Lemma~\ref{capdistance} and the definition of $F$. Thus $K(p,h/2)$ already has the required width. Also $h/2\ge G_X(p)/\omega$. This contradicts minimality. In horizontal rank zero the width condition is automatic once the window point is included, which follows from Lemma~\ref{capdistance} at $p$ for $h/2$. This proves the alternatives.
\end{proof}

\subsection{Comparing the earlier prices}
Before the first regular price use the original argument of Section~\ref{alternative}. Afterwards always choose the path of Lemma~\ref{neartrial}. For every earlier regular $i$ and every later stage $t$, including the reference for the trial chosen by the proof at the present node, we have
\begin{equation}\label{oldnorm}
 \|p_t^0-p_i^0\|_{t,*}\le U^{30000e}\sigma_i,\qquad
 \|p_t^0-q_i\|_{t,*}\le U^{30000e}\tau_i^L .
\end{equation}
Indeed, at the present regular step the fine price of the smaller trial is in the cell containing the required $p$. Their distance is at most $2m\tau_s U^{-200}$. Its distance to the reference price is bounded by~\eqref{directional}. Thus $p_t^0$ is within $U^{25000e}\sigma$ of the preceding minimum-scale fine price. Whenever the minimum scale decreases, the new minimum-scale fine price differs from the preceding one by at most $U^{25000e}\sigma$, measured at the new stage. For an auxiliary stage use the old reference of the minimum-scale option. From stage $i$ on all the minima are at most $\sigma_i$. If $i$ itself did not become a minimum, the older minimum was already at most $\sigma_i$, so the bound for the step into $i$ applies as well. Summing over at most $10r$ changes proves the first inequality. To obtain the second add the distance of $q_i$ from $p_i^0$, at most $2U^{3000e}\tau_i^L$ by~\eqref{directional} and the cell diameter.

For completeness fix a finite upper endpoint for all scans. Take $H$ to be the original upper dyadic endpoint in Section~\ref{alternative} from $Q$, with $N,C_b$ for the current binary problem throughout its tree. The first regular $\sigma_i$ is at most $H$. Subsequent minima are at most $H$. Thus it suffices to extend the endpoint to the next dyadic number above $H U^{40000e}$. Indeed before the first regular stage the original proof applies, and later the test at the old price needs to reach only the first dyadic number above $U^{20000e}\sigma$. Take the first dyadic number strictly above that threshold. If the auxiliary test at this number gives no child, the argument of Lemma~\ref{neartrial} puts the least $h$ for $p$ at most at half that number. Thus there is no need to have scanned any larger $h$ in order to apply the lemma. The lower endpoint remains the original one. This extension preserves~\eqref{scalesize} up to an absolute polynomial in the indicated parameters. No enumeration of the unknown prices is required.

\subsection{The listing rule}
Initially the list is empty. Permanently add a brick when a prescription or a positive profile is committed in it, or when it is exceptional under~\eqref{ordinaryloss} at a retained regular operation or under the corresponding individual test of Section~\ref{kaux} at a retained auxiliary operation. Internal fixings of the price procedure do not constitute prescriptions here. For a current reference $z_t$ also make the following additions, before separating the scale classes at that reference. For each earlier regular $i$ and for each $p_i^0,q_i$ separately take the
\[
                        Q_{\rm list}=U^{200000e}
\]
largest losses of $z_t$ on the still unlisted bricks at that price over the original product $Y_i$. If fewer bricks remain, take all. Take the union, with ties resolved deterministically. These losses are nonnegative by nesting. Their computation uses ordinary points and the stored ordinary minima. Apply the same rule for an auxiliary reference. The list is local to the branch and is inherited by a child. In particular at a regular group these additions depend only on $v$ and its reference. The exceptional set based on the retained $q_t$ is added only after the group comparison. The size of the list is $D^{O(e)}$ by the depth, the budget bound on prescriptions,~\eqref{ordinaryloss} and the displayed choice of $Q_{\rm list}$.

\begin{lemma}[Loss at an earlier price]\label{oldloss}
For a correct path as above, let $j$ be still unlisted after the additions at a current reference $z_t$. For any earlier stage $i$ the individual losses of $z_t$ over $Y_i$ in brick $j$ at prices $p_i^0$ and $q_i$ are at most $\sigma_i U^{-60}$ and $\tau_i^L U^{-60}$, respectively. The same bounds hold for $z_i$ itself.
\end{lemma}
\begin{proof}
First take $i$ regular. Fix one of the prices $p_i^0,q_i$ and denote it by $p_b$, with scale $b=\sigma_i,\tau_i^L$, respectively. Let $X_b$ be $X_i,X_i^+$, respectively. In either case
\[
             G_{X_b}(p_b)\le RU^{4000e}b.
\]
Use~\eqref{oldcheap} or~\eqref{actualgap}. Every brick touched by a prohibition for $X_b$ was marked by the end of stage $i$. They need not remain prohibited later. For $z_i$ the conclusion holds individually by optimality at $p_i^0$ and by the exceptional set in~\eqref{ordinaryloss} at $q_i$.

We bound the sum of the individual losses of $z_t$ over the set $A$ of unlisted bricks just \emph{before} the additions at $z_t$. We will show that this sum is at most the corresponding sum for the preceding chronological price reference $z_{t-1}$ on $A$, plus $R U^{35000e}b$. When $t=i+1$, the initial sum at $z_i$ is at most $Rb$ by~\eqref{ordinaryloss}. Later sums can only decrease when some bricks leave the list of those under consideration.

Make an ordinary comparison point $y$ in $Y_t$ as follows. On $A$ start at $z_{t-1}$, and on its complement at $z_t$. This is feasible because on $A$ there was no intervening commitment and the preceding reference was retained and prepared. On unmarked bricks move to $x$ itself. On marked bricks decompose the bit difference to $x$ into conformal local zero sums of size at most $G$. Execute all summands avoiding the current record and the prohibitions for $X_b$. Fixing the current record makes a symbol prohibition automatic. The resulting point belongs to $Y_t$ and is within $R/U^{10}$ bits of $x$ by~\eqref{totaldamage}, Lemma~\ref{hiddenpin}, the past budget bounds and the at most $U^{1100}+B/U^2$ prohibited positions. Indeed each omitted change meets a disagreement in the record or a prohibition.

The executed differences can all be reversed at $x$ in $X_b$. On unmarked bricks the starting point belongs to $Y_i$ and no prohibition was present. On marked bricks the executed changes use only current free positions, avoiding the earlier record and prohibitions. The increments are the same in the old price comparison. Thus the total increase at $d_{p_b}$ in passing from the starting point to $y$ is at most $G_{X_b}(p_b)$. This uses the prohibitions from stage $i$ in the comparison even if they have long since been released.

Both $y$ and $z_t$ have horizontal totals within $3R P_h$ of the current center, by the window invariant and~\eqref{attainz} or~\eqref{auxref}. Therefore
\[
 d_{p_b}(z_t)-d_{p_b}(y)
 \le d_{p_t^0}(z_t)-H_{Y_t}(p_t^0)+6R\|p_t^0-p_b\|_{t,*}
 \le R U^{34000e}b .
\]
For a regular $t$ the first term is zero. For an auxiliary $t$ use~\eqref{auxref} and~\eqref{oldcheap} at the preceding minimum scale which is at most $b$. The second term uses~\eqref{oldnorm}. Adding the two comparisons cancels the starting $z_t$ on the complement of $A$ and proves the recursion, since the individual minima on $Y_i$ cancel as well.

After at most $10r$ steps the sum on $A$ is at most $RU^{40000e}b$. Removing its $Q_{\rm list}$ largest entries leaves each remaining entry at most $b U^{-60}$, by $R=U^{100000e+50}$. This proves the claim at a regular $i$. At an auxiliary $i$ the price is the restriction of the reference price at an earlier regular minimum $a$. The loss relative to $Y_i$ cannot exceed the loss relative to $Y_a$ by nesting. Also $\sigma_a\le h_i$, so the same estimate suffices. For $z_i$ itself use the individual test on the unlisted brick at the auxiliary stage.
\end{proof}

\section{A local estimate using the earlier reference points}\label{klocal}
\running{Local comparison}

We give the local argument separately. It is the reason for keeping a point through one price operation and for excluding the largest losses in Section~\ref{kpath}. The additional records in this section are used only to prove a bound. In particular the algorithm never runs a local test at an unknown price.

Fix a brick which is still unlisted at a current reference $z_t$. Consider all the earlier price stages on its path, in chronological order. Write $Y_i,F_i$ for the ordinary domain and recorded set just before stage $i$ and use $z_i$ for its reference. In this section all these points are restricted to our one brick. On this brick there were no ordinary prescriptions or positive profiles. It was prepared at the beginning. After each price operation it was prepared at $z_i$, which was retained. Preparation on an unchanged, already prepared brick can be omitted. Later references belong to all the earlier ordinary domains. For clarity write
\[
 c_i^0=d_{p_i^0},\qquad c_i^*=d_{p_i^*},\qquad c_i^L=d_{q_i}.
\]
The three prices refer to the reference, the smaller trial used in the proof and the retained trial. The actual tolerance is $a_i^L=\tau_i^L/U^{10}$. Set $\sigma_i=\tau_i^*$ and $\theta_i=\sigma_i/\tau_i^L\le1$. We use the following facts.
\begin{enumerate}
\item On $Y_i$, the loss of $z_i$ at $c_i^L$ is at most $\tau_i^L/U^{80}$. At $c_i^0$ the losses of $z_i$ and of every later reference up to and including $z_t$ are at most $\sigma_i/U^{60}$. Every later reference also has loss at most $\tau_i^L/U^{60}$ at $c_i^L$.
\item On the free positions of $Y_i$, up to a row of $B$, we have
\begin{equation}\label{kinterpolate}
 c_i^*=(1-\theta_i)c_i^0+\theta_i c_i^L+\varepsilon_i,\qquad
                   \|\varepsilon_i\|_\infty\le \sigma_i U^{-130}.
\end{equation}
All these assertions concern differences when a record is fixed. For an auxiliary stage the three prices agree and $\theta_i=1$.
\end{enumerate}
The first fact follows from the listing rule, including the convention there for auxiliary stages. To see the second one in a regular stage, subtract the normalized directions in~\eqref{directional}. They are in the same grid cube, and changing the retained fine price to its coarse price costs at most $2m U^{-200}$ in normalized dual norm. Thus on a free kernel vector of length at most $G$ the error is at most $3G\sigma_i U^{-140}$, by the signed-copy argument in Section~\ref{center}. Interpolate the error row on an independent basis of the free local columns by a row of $B$. Each remaining coefficient is controlled by one integral basis relation of length at most $G$ after division by the absolute basis determinant, as in Theorem~\ref{linlift}. This proves~\eqref{kinterpolate}.

Let $J_i$ denote any extra positions fixed at $x$ for the smaller trial at time $i$, and use
\[
   \xi_i=\max\{c_i^*(x-u): Bu=b,\ u\in\{0,1\}^{t_{\rm loc}},
                          \ u_{F_i\cup J_i}=x_{F_i\cup J_i}\}.
\]
Here $t_{\rm loc}$ is the number of bits in this brick. In this expression and below a difference supported on free positions uses their linear coefficients. A symbol fixing is automatic on fixing $F_i$. Put
\begin{equation}\label{realaccount}
                  M=1+\sum_{i<t}(|J_i|+\xi_i/\sigma_i).
\end{equation}
The large sets of extra fixings used to justify discarding a trial do not occur in this formula.

\begin{lemma}[Distance at the current reference]\label{retrospect}
With the two facts above,
\[
                     \|(x-z_t)_{F_t}\|_1\le U^{20}M .
\]
This holds for sufficiently large absolute $C$ in $U=2^{\lceil C\log_2 D\rceil}$. It does not depend on the number of changes from a smaller to a larger scale except through the polynomial bound on the number of stages.
\end{lemma}

We first give three details used in the proof.

\subsection{Which positions can the actual operation record?}\label{actualtypes}
Suppress the subscript $i$ on the data for one stage, and write $z=z_i$. Let $\tilde z$ be the exact minimizer at $c^L$ used in Section~\ref{guard}. Write $\tilde w$ for the nonnegative reduced prices in its orientation after setting aside the first $G$ positions per signed class. The positions added by the price operation are covered by the following list.
\begin{enumerate}
\item The initial set of size at most $E$.
\item The successive whole supports of the ordinary hyperplane cuts. For each such cut with form $v$, all but $D^{O(1)}$ of its positive positions in the orientation at $\tilde z$ have
\begin{equation}\label{bigactual}
                     \tilde w_j\ge \tau^L/U^{11}.
\end{equation}
\item Positions satisfying~\eqref{bigactual}.
\end{enumerate}
Indeed, for the ordinary cut the positions with $0<vD_j$ and $\tilde w_j<\alpha vD_j/2$ have total weight at most $2P(q)/\alpha\le D^{O(1)}$ in the notation of~\eqref{largealpha}. For the rest, $\alpha\ge a^L/D^{O(1)}$ by the same estimate, using the ordinary width bound and the bound on $N_S(v)$. The final high-price removal satisfies~\eqref{bigactual} as well. A fixing proposed by a larger-record pass outside these ordinary removals requires $\tilde w_j\ge\alpha vD_j/2$ at a positive position. Here the threshold is $M_j a^L$, and the width constant including the supplement of Lemma~\ref{hiddenpin} is at most $D^{O(1)}M_j$. This gives the same lower bound on $\alpha$. The cancellation of $M_j$ is important. In all these estimates the fixed powers of $D$ are independent of $C$. Preparation is treated separately.

\subsection{Nonnegative weights at an approximate minimizer}\label{orientation}
Orient the free positions at $z$, with signed columns $D_j=(1-2z_j)B_j$. We may set aside a total of $D^{O(1)}$ positions in the proof and find nonnegative reduced weights $w^0,w^L$ in this orientation. More precisely, for $a=0,L$ the signed coefficient of $c^a$ on the remaining positions is
\[
                       \lambda_a D_j + w^a_j - e^a_j ,
\qquad e^a_j\ge0,\quad \sum_j e^a_j
     \le c^a(z)-\min_{Y_i}c^a .
\]
For $a=L$ we also have $w^L_j=\tilde w_j$ at every remaining position satisfying~\eqref{bigactual}, and at these positions the orientation has not changed.

For either price take an exact ordinary minimizer and its nonnegative reduced weights after the removal of the cheapest $G$ copies. For $L$ use the actual minimizer and its actual removal. Decompose the difference to $z$ into the disjoint ordinary changes. Set aside the supports of the changes meeting that removal or changing the old record, in addition to the removal. There are at most $E+1$ such changes, each of length at most $D_0$. The total cost of the other changes is at most the loss of $z$, since each change is individually nonnegative at the minimizer. They use just the free positions with nonnegative reduced weights. Reorienting at $z$ reverses the sign on the changed positions. The sum of magnitudes of negative entries remaining is at most the loss just bounded. Take positive and negative parts and use the union of the two sets put aside. The loss at $c^L$ is below the threshold in~\eqref{bigactual}, proving the last assertion when the position was not set aside.

On these positions define $w=(1-\theta)w^0+\theta w^L\ge0$. The signed coefficients of $c^*$ are, modulo a row of $B$,
\begin{equation}\label{weightedlatent}
        w_j-e_j+\varepsilon'_j,\qquad e_j\ge0,\quad
          \sum e_j\le2\sigma U^{-60},\qquad
                 |\varepsilon'_j|\le\sigma U^{-130}
\end{equation}
by~\eqref{kinterpolate}. In particular a remaining position satisfying~\eqref{bigactual} has $w_j\ge\sigma/U^{11}$.

For any later reference $z'$ all but $D^{O(1)}$ of its changes from $z$ on these positions have
\begin{equation}\label{laterlight}
                             w_j\le\sigma/U^{50} .
\end{equation}
To verify this, decompose $z'-z$ in the ordinary domain before the price operation. Both points belong to it. Ignore the changes meeting the set just put aside and the one changing its record. These involve only $D^{O(1)}$ bits. Each other change has $c^L$-cost at most $\tau^L/U^{60}$ by undoing it at $z'$ in $Y_i$. Its $c^0$-cost is at most $\sigma/U^{60}$, since it can be undone at $z'$ in $Y_i$ and $z'$ has at most that loss. In either case the sum of the corresponding nonnegative weights on this change is at most its cost plus the total negative correction $e^a$. Taking the convex combination and using $D_0\le U$ proves~\eqref{laterlight}. Thus large total motion at the later reference causes no problem on these positions.

\subsection{A fractional estimate with small errors on individual bits}\label{robuststrip}
Let $O$ be any remaining set of these positions avoiding $J_i$ and let $u$ be the selection $|x-z|$ on $O$. Put $f=\min\{wv:D_Ov=D_Ou,\ 0\le v\le1\}$. After omitting at most $E$ selected bits we have
\begin{equation}\label{onlylarge}
        \sum_{\substack{j\in O\ {\rm selected,\ not\ omitted}\\
                         w_j\ge\sigma/U^{20}}}w_j
                             \ \le\ 2(f+\xi_i+2\sigma U^{-60}).
\end{equation}
To see this, use the integer counts $q'$ in the proof of~\eqref{stripout} for the nonnegative weights $w$. They only use feasibility of the selection. Let $v'$ be the resulting integral choice of cheapest prefixes. There is a set of at most $E$ selected bits of $u$ whose combined weight covers the excess of $wv'$ over $f$, as shown there. Write $J$ for these bits.

Let $H$ be the selected bits with $w_j\ge\sigma/U^{20}$, including any such bits of $J$. Decompose the change from $u$ to $v'$ into disjoint local changes of length at most $G$. Execute just those touching $H\cup J$. The resulting selection agrees with $v'$ on $H\cup J$. Denote it by $u'$. On the executed changes the total $w$-saving is at least
\[
                 \sum_{j\in H\cup J} w_j-wv'
                    \ \ge\ \sum_{j\in H\setminus J}w_j-f .
\]
For the first inequality, the weight inherited from $v'$ on the executed supports together with that on the untouched bits of $H\cup J$ is bounded by $wv'$. The change is available at $x$ under the original conditional comparison. By~\eqref{weightedlatent} its saving is at most
\[
                 \xi_i+2\sigma U^{-60}+
                   G (|H\setminus J|+E)\sigma U^{-130}.
\]
Absorb the first count term using the lower bound on the heavy weights. The term $GE\sigma U^{-130}$ also fits with the slack in~\eqref{onlylarge}, for sufficiently large $U$. This argument limits the error by the number of costly changes and never by the full width of a brick.

\subsection{The proof using a larger recorded set}
\begin{proof}[Proof of Lemma~\ref{retrospect}]
In the proof keep a set containing the actual recorded set. At the start of stage $i$ we compare $x,z_i,z_{i+1},\ldots,z_t$. We may drop $z_i$ when the stage is finished. We keep the width~\eqref{widthtwice} with constant $H_0$ on the complement, and add up the diameters of the successive deletions. The initial preparation is handled as below starting with zero width and including its own reference. At stage $i$ first delete the positions set aside in Section~\ref{orientation} and the extra positions $J_i$ if still present. This increases the width by at most $D^{O(1)}+|J_i|$.

Apply the score~\eqref{dualscore} on the remaining positions with weights $w$ and threshold $M\sigma$, using $z_i$ as origin. This score is purely for analysis. As a bootstrap suppose $H_0\le U^{14}M$, as will follow from the updates. Whenever $L_O>M\sigma$, take the term $\alpha v$ as in~\eqref{largealpha}. Then
\[
        \alpha\ge\sigma/U^{15},\qquad
        P(q)/\alpha\le sH_0N_S(v),\qquad
        L_O/\alpha\le sH_0N_S(v).
\]
Here and below the fixed factors from the cofactors and the projection norms have been absorbed by taking $C$ sufficiently large.

For $x$ use~\eqref{onlylarge} and $f\le L_O$, $\xi_i\le M\sigma$. On the positive positions $qD_j\ge\alpha vD_j$. Where $w_j<\sigma/U^{20}$, at least half the latter amount is paid by the penalty $P(q)$, since $vD_j$ is a positive integer. On all other selected positive positions except the omissions, charge the sum of their weights plus the penalty. The positive sum of $vD_j$ on the selected positions is thus at most
\[
             \frac{2P(q)+2(L_O+\xi_i+2\sigma U^{-60})}{\alpha}
                     + E N_S(v)
        \le \bigl(8sH_0+E\bigr)N_S(v).
\]
For each later reference use~\eqref{laterlight} and charge the penalty, with $D^{O(1)}$ exceptions. Delete the whole support of $v$. Lemma~\ref{transfer} updates the width to at most $O(s+1)H_0+D^{O(1)}$ and bounds the diameter on this deletion by $D^{O(1)}(H_0+1)$. The rank drops. Repeat the score until it is at most $M\sigma$.

By~\eqref{onlylarge}, $x$ now changes at most $E+5U^{11}M$ of the remaining positions satisfying~\eqref{bigactual}. This count continues to hold on subsets. A later reference changes at most $D^{O(1)}$ such positions by~\eqref{laterlight}. Reconcile with the actual ordinary hyperplane cuts in their order. The remaining set is a subset of the set on which each next cut was made. The orientation on a negative position of an actual cut might have reversed when moving to $z_i$. To deal with this, use the fact that the entire support of each ordinary cut was recorded. The actual minimizer $\tilde z$ and the retained point $z_i$ have distance at most $K$ on the union of those supports before compression. Delete all their differing positions in this union at the beginning of the reconciliation, increasing the width by at most $K$. Thus on each remaining support the number of positive changes for any comparison is at most $D^{O(1)}+5U^{11}M$, by Section~\ref{actualtypes}. Each contributes at most $N_S(v)$ for the original span of the cut. Lemma~\ref{transfer} gives a width update of at most
\[
                 2H_0+D^{O(1)}U^{11}M .
\]
Every nonempty such deletion drops rank. All still uncovered actual recordings at this stage before preparation satisfy~\eqref{bigactual}, so their deletion has diameter at most $D^{O(1)}U^{11}M$. Add this amount to the width.

The following preparation uses $z_i$. Delete scarce classes at additive cost $D^{O(1)}$. On a remaining preparation cut all signs are nonnegative. For clarity, if its restriction is not extreme on the current span, decompose this restriction in its sign cone there. Delete the supports of the extreme forms successively, decomposing again in the smaller span if necessary. Every nonempty deletion reduces rank, lies in the intended support and has positive sum bounded by the signed sum, at most $H_0N_S(v)$ in its own span. This covers the full support and costs at most a constant multiplier per rank by Lemma~\ref{transfer}. The same argument applies at the root.

Over the entire history the updates without a drop add at most $D^{O(1)}U^{11}M$. At each of at most $s$ drops the multiplier is $O(s+1)$ and the additive term at most $D^{O(1)}U^{11}M$. Thus the width is at most $D^{O(1)}U^{11}M\le U^{14}M$, also through every prefix. This verifies the bootstrap by induction. Diameters are added, and each drop costs at most $D^{O(1)}$ times the width plus $D^{O(1)}U^{11}M$. Their sum is at most $U^{20}M$, as asserted.
\end{proof}

\section{Completeness and running time with shared calls}\label{kfinish}
\running{Completeness}

\subsection{The complete procedure at a node}\label{executionorder}
Here is an order of computation for the unrestricted algorithm. For every binary problem of Section~\ref{binary}, begin with the prepared local fibers, the original rows, the given target as center, $V=0$, initial budget $B$, and empty history and list. At a node retain the following information in addition to the data of Section~\ref{account}. Keep the inherited list and, for each regular price step on its path, the known columns of the table in Section~\ref{kpath} and the two arrays of local minimum values. Use the same tie order throughout.

\begin{enumerate}
\item Check the ordinary domains and window of Sections~\ref{state} and~\ref{horizontal}. Apply the target lattice test only at the root. In horizontal rank zero use the direct recovery below and return. Otherwise run the mandatory width test in positive horizontal rank. If this gives a child go directly to the last step with only that restriction. If it gives no child restore the product and check the window width.
\item In positive horizontal rank try each earlier regular reference price, restricted to the current space. For its auxiliary reference test the total loss against $RhU^{-190}$ at each scale. For a passing trial use the individual threshold $hU^{-80}$ and run just the first child test of Section~\ref{reserve}. For each earlier price keep a successful trial with largest $h$, if one exists. Put these children aside for the last step. They have no new price slab.
\item Enumerate the regular cells for the extended dyadic range of Section~\ref{kpath}. Use the two fractions of Section~\ref{cells} and the translate condition of Section~\ref{stab}. For each index and volume class together, choose the points meeting the inner halves by the greedy procedure. Assign each accepted option to one such point. All these operations precede the regular child tests.
\item At a selected point compute its common reference price and ordinary vertex. Extend a copy of the inherited list by the largest individual losses at both earlier prices for each earlier regular step. Use the intervals on this extended list and the direction cubes to finish constructing the groups, as in Section~\ref{kretain}.
\item For every regular option use the actual price $q$ and tolerance $\tau_i/U^{10}$. Preserve the common vertex in the bricks passing the individual test. Apply the three tests of Section~\ref{reserve} in order, undoing unsuccessful provisional restrictions. For every option giving no child, perform all the recovery searches at the parent. For each group keep one successful option of greatest $\tau_i$ if there is any. Success for this comparison means producing a child \emph{before} recentering.
\item For each retained child update the list, adding the exceptional bricks of that operation and the bricks where prescriptions or positive profiles are committed. Use the largest-loss additions also at an auxiliary reference. For a regular step store the new history data using the minima \emph{before} restriction. Update the budget and the window, enumerate the centers, and recurse on every surviving choice. At the node return the cheapest verified feasible result from the recoveries and the recursive calls, reporting failure if there is none.
\end{enumerate}

In particular the terminal computations are made even if another option gives a child. No step computes an auxiliary product, chooses an unknown small scale, or enumerates the auxiliary prohibitions used to justify a replacement. A provisional trial which cannot be formed on a branch contributes no answer. The estimates below guarantee that the trials used in the proof can be formed.

\paragraph{Direct recovery when the horizontal rank is zero.}
This small simplification also works if the full rank is still positive. All differences in the auxiliary product then have image in $V$, so all of them preserve the original equations. The point $x$ is the first cost minimizer on $Z$. Use the perturbed bit cost of Section~\ref{terminal} on the unconstrained product $Y$, omitting all linking equations for this minimization. Its unique minimizer is within $U^4\bar b$ bits of $x$ by Lemma~\ref{compare}. Apply the final distance table of Section~\ref{terminal} directly at that binary point. There is no need to enumerate full totals in the unprescribed directions.

\subsection{The charge for a retained trial}
Here is the induction order. Use the ordinary computations in Sections~\ref{state}--\ref{account} with the references and group choices in Section~\ref{sharing}, the auxiliary tests and the listing rule of Section~\ref{kpath}. The proof of a correct path keeps the earlier price data and small prohibitions of Section~\ref{kpath}. At a node assume that the ordinary budget was respected at every previous step and that the smaller and actual estimates were proved at those steps. This is vacuous at the root.

A mandatory child requires no new price and every committed brick is listed. Otherwise the proof uses the trial argument, restricted by Lemma~\ref{neartrial} once a regular step has occurred. The auxiliary success case is immediate by the charge there. If there is no success, the proof of Sections~\ref{pay}--\ref{terminal} supplies recovery, starting with the inherited prohibitions. The argument for failed trials is unchanged. For the last transfer in Section~\ref{residue}, the distance bound there already allows $U^{1100}$ prohibited positions and symbols, including the inherited ones. The retained low-loss reference may enlarge an ordinary table by one passing string. The estimates on failed tests use just the ordinary properties proved for this convention. In particular neither an interval comparison nor $J^+$ is used on a failed test.

It remains to consider a successful regular option, before accounting for its replacement. By construction its reference $z_t$ and the reference of the proposed replacement coincide. The smaller fine price satisfies~\eqref{transferprice}. The estimate~\eqref{oldnorm} for $z_t$ uses just this smaller option and the old path. Lemma~\ref{oldloss} therefore applies before bounding any new extra prohibitions. In particular on a brick still unlisted the hypotheses of Section~\ref{klocal} hold through the current reference.

Let $T$ consist of the still unlisted bricks marked in the past or touched by a current small prohibition. On the other unlisted bricks the paired minimizer agrees with $z_t$. For $j\in T$ let $M(j)$ be~\eqref{realaccount} with $J_i$ the positions of the small prohibitions of the comparison at stage $i$, and append the current count of small prohibitions in that brick, counting symbols as well. Then
\begin{equation}\label{freshsum}
                        \sum_{j\in T}M(j)\le B/U^{60}.
\end{equation}
To check this, at a past regular step $\sum_j\xi_i(j)$ is at most $G_{X_i}(p_i^*)$ by fixing the old records. This is at most $R\sigma_i U^{-180}$. At an auxiliary step use~\eqref{oldcheap} and $h_i\ge U^{20000e}\sigma_a$ to get the same bound. The total small prohibitions per step are at most $U^{1100}$. It remains to count the initial units. A first mark from a prescription or profile makes the brick listed. A first mark from a small prohibition is already counted up to a factor two. A first mark from $J^+$ alone is impossible, since in the absence of a prior mark or a current small prohibition its set $S_j$ is empty. Every remaining first mark requires an ordinary loss exceeding the actual tolerance on a previously unmarked brick without prohibitions there. The sum of the actual normalized gaps at each past stage was at most $RU^{-120}$ by~\eqref{actualgap} or the auxiliary charge. Thus $|T|\le(10r+1)(U^{1100}+RU^{-120})$. Use $R=U^{50}B$ to obtain~\eqref{freshsum}. The count uses past gaps only.

Lemma~\ref{retrospect} bounds the present record distance to $z_t$ on each such brick by $U^{20}M(j)$. Compare the paired minimizers first without current prohibitions, then with them as in Lemma~\ref{capdistance}. The first comparison costs at most $G$ bits per unit of record distance and the second at most $D_0$ bits per small prohibition. Including the symbol, $|S_j|\le U^{23}M(j)$. Hence the set of Lemma~\ref{pinpair} satisfies
\[
           |J^+|\le (D_0+2)U^{23}\sum_{j\in T}M(j)
                   \le B/U^2 .
\]
This proves~\eqref{actualgap} at the retained option. Its actual normalized gap, the small prohibitions and these extra positions together cost at most $B/U$. Charge them all using Lemma~\ref{hiddenpin}. The ordinary multilevel bound and the profile accounting apply with exactly the original budget. All tests yielding a child at the retained option are now valid for the chosen optimum. Only the smaller option needed the proof that a suitable child-producing member of the class existed. Recenter the retained child as before, keep the small prohibitions for the next comparison, and release $J^+$. This closes the induction.

\subsection{Counting the calls}
For each volume class $c_0$ and each index of the price test, the count~\eqref{stabcount}, the direction groups and the interval classes give at most
\[
              D^{O(e)}(1+\log(2+I))c_0^{-200e}
\]
regular children before recentering. To see the logarithmic factor in~\eqref{stabcount} here, the number of individual options is bounded by $D^{O(re)}$ times the size of the dyadic scan, which satisfies~\eqref{scalesize}. There are at most $10r$ additional auxiliary children, one per old regular stage. Their restrictions satisfy the old recentering estimates, and the window estimate with price fraction one because no slab is added. Neither these restrictions nor the listed sets add any further branching on unknown choices.

Thus in the sequence count of Section~\ref{account} remove individual scales and include the auxiliary type with price fraction one. By~\eqref{productpad} the product of $c_q^{-1}$ is $D^{O(r)}$. Raising this to $200e$ gives $D^{O(re)}$, including the dyadic rounding losses. Apply the same path count and absorption of $(1+\log(2+I))^{O(r)}$. The number of surviving calls is $D^{O(re)}$ times an absolute polynomial in $I$. One full scan of all the scales, the grids, LPs, the dyadic interval construction, and all pairwise comparisons needed for grouping cost $D^{O(re+s)}\poly(I)$ at each node, including rejected attempts. The old prices are stored in their original coordinates, with restrictions computed afresh as in Section~\ref{account}. The reference prices come from basic supports at specified grid points of the current window box using the unrestricted current $f$. No previous price is inserted into the LP defining a later regular reference price. Auxiliary references reuse one stored price and add no slab. Sorting, keeping a further string at a compression and computing individual losses use polynomial bit length as well.

This proves Theorem~\ref{firstresult} after the reduction of Section~\ref{binary}. In particular the proof uses no bound on the number of bricks in terms of the parameters and has no power of $L_f$ with a parameter-dependent exponent.

\clearpage

\parttitle{Dependence on the two row counts}
\section{Testing prices with bounded coefficients}\label{rsoracle}
\running{Implicit local domains}
The basic algorithm uses explicit tables in every brick. When $s$ is large, the elementary solver of Section~\ref{plain} incurs a quadratic exponent in $s$. Here we represent membership in an ordinary local domain by a bounded integer system. Each price restriction adds witnesses for a possible completion of the record and one test of its value. The coefficient size of the test would depend on the objective. We separate off its quotient in the objective, keeping only a bounded remainder in the equations. Section~\ref{highr} returns to explicit records for the opposite regime.

We use the following result of Jansen and Schumacher~\cite[Theorem~1]{JS} with $\eta=1$. A bounded integer program with $m\ge1$ equality rows, absolute constraint entries at most $N\ge1$, and a linear objective can be optimized in
\[
  2^{O(m\log^2(2+m))}N^{2m}\poly(I)
\]
deterministic bit operations. The cost coefficients enter through the encoding length. Below the input to this routine includes the witness variables, bounds and mixed-radix objective. We account for their lengths as well as the number of equations.

A local price test asks whether the loss of a chosen witness is above a threshold. The threshold may be very small and the price may have arbitrary precision. We first give a general way of using bounded coefficients for these tests.

\begin{lemma}[Ordered checks of integer expressions]\label{orderedcheck}
Let $\mathcal B$ be a bounded integral system with integral variables, and let $E_i$ be integer affine expressions in these variables, $1\le i\le t$. We want the simultaneous inequalities $0\le E_i\le H_i$ with $H_i$ nonnegative integers. Suppose that on the points of $\mathcal B$ obeying the first $i-1$ tests one has
\[
                            E_i>-P_i+H_i
\]
for a specified integer $P_i>H_i$. The expressions may otherwise have arbitrarily large coefficients of polynomial bit length. One can optimize a final linear objective subject to these tests using one bounded integer optimization with one additional equality per test, of coefficient bound $P_i$ on that equality. All new data have polynomial bit length.
\end{lemma}
\begin{proof}
Write $E_i=P_i B_i+C_i$ by Euclidean division of each coefficient and the constant separately, with residues in $[0,P_i-1]$. Impose
\[
                C_i=P_i u_i+v_i,\qquad 0\le v_i\le H_i.
\]
Use the interval bounds of the variables to bound $u_i$ above and below. Set $Q_i=B_i+u_i$. Lexicographically minimize $(Q_1,\ldots,Q_t)$ followed by the required objective. This can be done by clearing denominators and giving the objectives successive mixed-radix weights using one plus the range of each later objective. The bit lengths add. Only the objective involves the large coefficients of $B_i$.

Every valid point lifts with all $Q_i=0$. At an invalid point, at the first nonzero quotient all earlier tests are true. A negative quotient would give $E_i\le -P_i+H_i$, which is excluded. Thus the first nonzero quotient is positive, irrespective of how negative a later quotient might be. Reject infeasibility or an optimum with a nonzero quotient vector. Otherwise the optimum solves the required problem.
\end{proof}

For example, with $P_1=P_2=16$ and $H_1=H_2=4$, expressions $(1,2)$ and $(17,-1599)$ have admissible remainders. The quotient vectors are $(0,0)$ and $(1,-100)$. Adding the two quotients as a penalty would choose the wrong point. Their order is essential.

\subsection{Local description for the optimization search}\label{rsimplicit}
We use the products and restrictions of Sections~\ref{guard}--\ref{state} and the reference prices of Sections~\ref{sharing}--\ref{kfinish}. Write $\mathcal D=D=(2+r+s+\Delta)^{r+s}$. We will bound the number of local equations independently of the resolution count $e$.

A brick has local equations $By=b$ on bits and original linking matrix $A$. At any stage its allowed strings on a set $F$ of recorded positions admit all locally feasible completions on the other positions. In a product of the bricks the unknown optimum is chosen lexicographically first. Consequently at each fixed original joint column $(B_j,A_j)$ it uses a cheapest prefix, ties favoring later positions. A price has the form $d(y)=cy-pL(y)$, where $L$ comprises original and added linking rows. On each record $L$ has an offset plus a linear map on the remaining positions, with common free coefficients. Equal original joint columns have identical free linking columns. Each added row is defined on short differences by rounding a linear prediction on the preceding rows to the nearest integer. The integer $G=(2s\Delta+1)^s$ bounds the length of a conformally minimal local change. Write $K$ for a uniform bound on record diameter and $D_0=G(K+1)$ for the short-change bound. These are $\mathcal D^{O(1)}$.

Use no compression by local right-hand sides. At a price operation $i$ let $Y_i$ be the old domain, $F_i^-$ its recorded set, $z_i$ an exact ordinary minimizer of $d_i=c-p_iL_i$ on $Y_i$, and $a_i>0$ its tolerance. Here $z_i$ denotes the minimizer used in the ordinary cut construction, which may differ from the reference shared by several price options. Carry out the local cuts of Section~\ref{guard} with tolerance $2a_i$. Keep the proposed individual fixings and denote the resulting recorded set by $F_i$. Replace the provisional weighted inequalities and the record completion test by a witness for a proposed record of $y$ satisfying
\begin{equation}\label{rswit}
 Bv_i=b,\qquad (v_i)_{F_i}=y_{F_i},\qquad
             \|v_i-z_i\|_1\le D_0,\qquad 0\le E_i(v_i)\le 2M .
\end{equation}
We impose the new literal fixings on $y$ and identify every shared bit by substitution. The expression below implements an approximate test with a gap between $a_i$ and $2a_i$.

Take a common bound $J$ on $\|L_i(v)-L_i(z_i)\|_1$ for pairs at distance at most $D_0$ in the old domain. One may use $\mathcal D^{O(1)}$ by the actual row bounds of Section~\ref{terminal}. In particular the predictor reduction there is essential when several rows are added. Put $M=8(1+D_0+J)$, rounding the bounds to integers, and define the integer coefficient rows
\[
      c^i=\operatorname{round}(Mc/a_i),\qquad
      p^i=\operatorname{round}(Mp_i/a_i).
\]
Here the price is expressed on actual integer linking coordinates. Put
\[
 E_i(v)=c^i(v-z_i)-p^i(L_i(v)-L_i(z_i))+\lfloor M/4\rfloor .
\]
On a short pair the rounding error before the shift is at most $(D_0+J)/2\le M/16$. For $v\in Y_i$ the true loss is nonnegative. Hence $E_i\ge0$, true loss at most $a_i$ implies $E_i\le2M$, and $E_i\le2M$ implies true loss at most $2a_i$. The integer shift is chosen so that a very small true loss never gives a negative expression.

For a proposed point in $Y_i$ the witness is in $Y_i$ by agreement on $F_i^-$. It therefore satisfies all the provisional width bounds on the new record, proved for every point passing the doubled loss test. Conversely a required canonical point of loss at most $a_i$ obeys the fixings. A nearest cheapest completion at its new record is within $GK$ bits of $z_i$. Indeed partition the difference into conformal changes of length at most $G$. A change avoiding the record could be exchanged in both directions, so optimality makes its price zero and nearness excludes it. The resulting completion gives the required witness. The same proof applies to the low-loss shared reference, sorted on the free joint columns. Marking and charging use $a_i$. For the edge estimate, the two completing witnesses have losses in $[0,2a_i]$ and the remaining coefficients after subtraction of a local row have magnitude at most $2a_i$. The proof of Theorem~\ref{tworecord} thus gives $2a_i(K+\|v-w\|_1)$ for a pair $v,w$, with the same enlargement of $K$ for a nearest completion. In Lemma~\ref{choice} the marked-brick term consequently becomes $2(\bar b+B/U)\tau_i/U^{10}$. For a short pair, even of length $2J_1$ as defined below, the price difference is at most $\tau_i/U^8$ once $2(K+2J_1)\le U^2$. Both inequalities retain the required slack because these length bounds are fixed before the constant in $U$. The ordinary individual loss threshold for keeping the shared reference is unchanged.

\paragraph{Bounded variation of recorded positions.}
In the absence of compression one must justify the small lists of cost coefficients in Section~\ref{sharing}. At each operation split the newly recorded positions by original joint column and by the bit of the local reference used in bounding the diameter. On each class permit a departure from that reference only on the first $K$ positions in the order of changes to the cheapest prefix. For changing a one to a zero use the reverse order. Fix every later position at the reference. These are fixings on the newly recorded set only. The diameter estimate before this restriction and the prefix property prove retention. In preparation use its prescribed reference and the same rule. A reference required for subsequent comparisons is sorted on the previously free joint columns, and therefore passes this rule even when the ordinary minimizer is different. A reference used just to prepare a domain agrees with itself. For literal commitments all newly specified values already agree. These restrictions only shrink the domains after the bounds have been proved. They do not impose new prescriptions at the unknown point.

At most $2K(2\Delta+1)^{r+s}$ new positions per operation can vary in records. The union over the ordinary history is $\mathcal D^{O(1)}$. This is precisely the recorded-position bound needed for the lists. Sorting on positions that are still free needs no extra inequalities. It preserves all earlier records and linking totals. Thus the common reference at a price group can still be obtained by sorting a vertex of the optimal face. The individual loss test for an auxiliary reference is made separately from its total loss test, as in Section~\ref{kpath}.

\subsection{One representative for all old tests}
Fix a feasible reference $z$ in the current domain, whose record set is $F$. For each proposed point $y$ include a single binary representative $y_0$ with
\[
        By_0=b,\qquad (y_0)_F=y_F,\qquad
                             \|y_0-z\|_1\le D_0.
\]
At a feasible record choose a closest completion. Removing disjoint moves that miss the record proves existence. Enumerate the single vector $A(y_0-z)$ in $[-\Delta D_0,\Delta D_0]^r$. For each guess calculate its linking extensions in chronological order by the nearest-integer rules. Let $g_i$ be the resulting vector through the rows at operation $i$. For a short feasible pair this calculation is exact. For other guesses we initially use the calculated numbers just as formal constants.

In the integer expressions of~\eqref{rswit} substitute
\begin{equation}\label{rsaff}
 L_i(v_i)-L_i(z_i)
    = L_i(z)-L_i(z_i)+g_i+
               L_{i,O_i}(v_i-y_0)_{O_i},
           \qquad O_i=\overline{F_i^-}.
\end{equation}
This holds on the valid prefix of the history. The first term is known, the second is guessed through the single vector, and the last uses the old linear free coefficients since $v_i$ and $y_0$ agree on $F_i$. In particular the expression is integer affine. Reference values can be updated by the short representative and the free difference on changing references. For an independently supplied feasible point the representative at its own record can be obtained by minimizing distance subject to $B$ and its prescribed coordinates. This uses only the original local rows.

Use as base system the local equations, the guess, all literal fixings and the distance and agreement conditions, without any loss tests. Process the substituted tests in chronological order. Suppose all previous tests hold. Then $y$ and $y_0$ have passed every previous restriction because they agree on every preceding record, each witness certifies that record, and all intervening fixings have been imposed. This invariant starts with the local equations. At each earlier lift the short pair $y_0,z$ was feasible, so its increment really is the predicted one. Now $v_i\in Y_i$ by agreement with $y$ on $F_i^-$. Equation~\eqref{rsaff} is therefore exact and the expression is nonnegative, regardless of the validity of later witnesses. If this test passes, the current record is permitted. Preparations, restrictions by symbols and restrictions by bits preserve the induction by direct substitution. This proves both the prefix condition of Lemma~\ref{orderedcheck} and exactness of the description. In particular assuming all guessed offsets correct on all assignments of the base system would be unnecessary and unjustified.

Apply Lemma~\ref{orderedcheck} with $P_i=4M$ and $H_i=2M$. For a final objective involving the current linking map express its value at $y$ by the known value at $z$, the full guessed extension and the linear free difference $y-y_0$. This computation is needed only when all quotients vanish. It handles arbitrary linear functions of the bits and linking values. It consequently supplies local optimization, and hence separation for the convex hulls used by the search.

\paragraph{Sizes of numbers.}
The prices used to form $c^i,p^i$ have polynomial bit length by the rational implementation in Section~\ref{account}. The computations of new supporting prices use the convex hulls of actual integer points and linking totals. Basic LP certificates for these hulls depend on their vertex bounds, independently of the bit length of the objectives used by the separation oracle. Thus mixed-radix weights do not enter the next price as new matrix entries. For an invalid guess in~\eqref{rsaff}, the formal predictor expressions also have polynomial bit length by the triangular row construction. One can discard a guess when an extension exceeds the a priori edge bounds. No valid short representative is lost.

\paragraph{Why the single guess is sufficient.}
At stage $i$ the variables of $y_0$ and $v_i$ on $F_i$ are literally the corresponding variables of $y$. This identifies them without an equality for each position. The constants $g_i$ in~\eqref{rsaff} are prefixes of a single computed sequence of increments. In particular we never make an independent guess for each $v_i$. The equations imposing its own local feasibility and distance have $s+1$ rows. The only other new row per test is the remainder row of Lemma~\ref{orderedcheck}, before expansion into digits. This explains the linear dependence on the number of earlier price tests.

\subsection{A norm using just one column basis}\label{rsindexed}
In the original local column space of dimension $s_0\le s$ choose a spanner basis $E$ of actual columns, so each actual column has coefficients of magnitude at most two in $E$. Use the lattice $\mathcal L$ generated by all original columns. For a current span $S$, write $\mathcal L_S=\mathcal L\cap S$. For an ordered tuple $J$ of $s_0-\dim S$ original columns complementary to $S$, put
\[
        i_S(J)=[\mathcal L:\mathcal L_S+\Z J],
        \qquad P_{S,J}=\text{projection onto }S\text{ along }J.
\]
Use the norm
\begin{equation}\label{indexnorm}
        N^*_S(q)=\max_{J\subseteq E,\,t}
                   i_S(J)|qP_{S,J}B_t|
\end{equation}
where the maximum uses complementary subsets, and $t$ runs over all original positions. Use the zero convention as before. This norm dominates the absolute value on every original column in $S$. The index is at most $(s\Delta)^{O(s)}$, by extending $J$ with independent original columns in $S$ and projecting to independent coordinates. Thus~the projection bound of Section~\ref{guard} holds with an enlarged $(2+s\Delta)^{O(s)}$ factor. The number of complementary subsets tested is at most $2^s$.

For a projection $P':S\to S'$ along $b=\dim S-\dim S'$ original columns of $S$ we have
\begin{equation}\label{indexedcomposition}
             N^*_S(q'P')\le (2s)^b N^*_{S'}(q').
\end{equation}
Indeed, append these $b$ columns to $J$. Their additional index is
$[\mathcal L_S:\mathcal L_{S'}+\Z J']\ge1$ for the appended tuple $J'$. The full index is the product by taking successive quotients. The composed projection uses this full tuple. Up to determinant sign, the index times the evaluation of the projected column is an alternating multilinear function of the complementary tuple. To see it, append a basis of $\mathcal L_{S'}$ and evaluate the determinant in a basis of $\mathcal L$. Multiplication by the determinant clears the projection denominator. Cramer's rule replaces one of the $\mathcal L_{S'}$ basis columns by $B_t$ in each summand, with coefficients given by $q'$ on that basis. This expression vanishes for dependent tuples modulo $S'$. Expand only the $b$ appended columns in $E$. The sum of absolute coefficients is at most $(2s)^b$, proving~\eqref{indexedcomposition}.

Replace $N$ by $N^*$ throughout the local calculations. Whenever a projected term comes from a span of dimension $d_1$ and is estimated in dimension $d_2$, allow the additional factor $(2s)^{d_1-d_2}$ in that term. For example in the transfer lemma of Section~\ref{bands} the vertex term uses the dimension of $T_0$ as source, and the term for $w$ uses the dimension of $S$ as source. Both comparisons use~\eqref{indexedcomposition}. The new constants in the width recurrences still have the required bounds. For a direct verification divide each normalized width at rank $d_1$ by $(2s)^{s_0-d_1}$. Its recurrence now has the original multipliers or smaller ones. Additions for Hamming deletions are treated in the same way, projecting both terms. Restoring the factor costs at most $(2s)^s$ once. All uses of widths as final counts still cost $(2+s\Delta)^{O(s)}$. The choice of the constants in the simultaneous proof is made after this adjustment.

There is also no need to list sign-cone rays. To decompose a given $q$ in its sign cone take an extreme ray of the face containing it, obtained by LP with a normalization summing the signed evaluations to one, keeping zero evaluations zero. Subtract the largest multiple retaining the signs. The dimension drops, so at most $s$ rays suffice. The integral representatives follow from cofactors. To test~the scarcity inequality of Section~\ref{profiles}, minimize the sum of positive evaluations with one signed norm functional in~\eqref{indexnorm} set to one. Try all such functionals. If the bound holds for some form, one of these LPs finds a form satisfying it, by normalizing at the maximizing functional. A conformal decomposition of a successful form has a successful ray since the positive sum is additive there and the norm is subadditive. The other ray tests have fixed signs or the same decomposition. Thus the local geometric work takes $\mathcal D^{O(1)}\poly(I)$ beyond the ordinary domain oracle. All necessary sublattice indices can be evaluated by integer normal forms.
\subsection{Listing images without a row at every position}\label{independentpairs}
There is a subtle issue in using the preceding oracle for the search. Hamming distance to a fixed reference is one linear expression. An exact distance constraint between two unknown binary strings would ordinarily need a separate comparison at each position. We give the changes to the edge convention that avoid those comparisons.

Keep $D_0=G(K+1)$ for short changes and put
\[
           J_1=10(D_0+1)^2,\qquad J_2=100(J_1+1)^2 .
\]
In each ordinary brick keep a prepared reference $z$. In the root use as images the linking differences of any two points of that brick each within $J_1$ of $z$. In each subsequent restricted brick compute that same list at its new reference and intersect the image list with the previous one, in the previous coordinates. Store the lists separately by brick. At a row addition extend each remaining image with the nearest predicted integer. Take the union of the current lists with both signs and zero for the global body. The following invariant replaces the original edge convention.
\begin{enumerate}
\item Every short change of length at most $D_0$ in a current brick has its actual image in the current list for that brick.
\item Every listed image is realized by a pair of distance at most $2J_1$ in the brick, and every restriction has a sublist in parent coordinates.
\end{enumerate}
For the first assertion the pair at the current reference for a short pair has endpoints within $J_1$ and the same image, including record offsets. The original short pair was a short pair in every ancestor as well. This proves passage through every intersection. The second assertion follows directly from the definition at restrictions. For a row addition use the lifting theorem of Section~\ref{linearheights} on the short pairs. Its constructed offsets also give the nearest increment on every listed pair, since their old image is tested and the approximation error in the last step of its proof is now at most $2\delta+(2J_1+2D_0)\delta<1/2$. This uses the same $L^{-40}$ test and the freedom in the absolute constant $C$. Here $\delta$ denotes the actual edge error of the lift. The two assertions follow by induction. A reference can be kept through preparation, and can be chosen to be the retained shared point where required. On an exceptional brick it can be chosen to be the minimizer used in the ordinary construction.

For computation, enumerate the attainable \emph{single} endpoint increments from the specified reference up to distance $J_1$. Guess its original linking difference, and separately the difference for its short representative $y_0$. The current full increment is determined by the latter guess and the free difference $y-y_0$. To avoid adding many large-coefficient rows to test its value, observe that an endpoint at distance $J_1$ from the reference has every earlier lifted increment determined by its own original difference by successive nearest rounding. Indeed in each earlier lift the offset construction bounds the error from the predictor for any pair of that distance by $2\delta+(J_1+2D_0)\delta<1/2$. This estimate before rounding uses only distance and the reference completions for the offsets, even if the pair itself was not tested. Consequently the original guess suffices, and taking all differences of the resulting list and intersecting as prescribed is exact. Alternatively one can evaluate the increment from the returned witness itself. Store a witness for each entry. Prescriptions of a record at the reference and arbitrary bit fixings are linear substitutions.

We verify that the two properties suffice in the remaining arguments.
\begin{itemize}
\item Every disjoint decomposition and every signed-copy calculation uses short pairs. The lattice generated by the lists remains the difference lattice. Price restrictions control all the listed pairs by the ordinary price estimate with length $2J_1$. The upper estimates for the initial body and $j_0$ use $2J_1$ in place of $D_0$ in $\Psi_{\max}$. These changes are absorbed in $U$.
\item In the preliminary width test use the current references for the ordinary rounds. Keep these references at every provisional restriction, including the final preparation. A restriction by positions or symbols takes a subset of the two single-endpoint lists at that reference. The corresponding differences passing the old image filter form nested sets. A listed difference is already given by a pair, using the two endpoints, with at most $2J_1+1$ positions and symbols. Prohibit their union of differences from the reference and the symbol if either endpoint changes its record. Such pairs are independent as before. The final provisional body uses only a subset of these images, and allows all short changes as required. The argument moving their combined difference to a filling uses only the union size and the disjoint decomposition.
\item In the computed profile rounds keep those same references and the old image filter. The lists again shrink. Raise the multiplicity threshold in Section~\ref{profiles} by replacing the support bound $D_0$ there by $2J_1$, including in $C_0$ and $m_0$. Each selected image is realized by a pair of length at most $2J_1$. The auxiliary edge convention now uses this length and requires a listed ordinary image. The realization proof transfers every sufficiently protected selection. In the auxiliary rounds use the elementary pair argument at $x$ with support size at most $2J_1$ and decomposition length $D_0$. Its union size is at most $J_2$. These rounds are existential so there is no need to test the distance between two unknown strings there.
\item In all remaining estimates use $J_2$ as the upper bound on pair size. It is $\mathcal D^{O(1)}$. In particular the prohibitions, window inclusion, count of successful rounds, Fourier bounds and correction argument use the original estimates after increasing $C$. The bounds in the profile proof affect the larger diameters only. They do not enter the ordinary bound $K$. Thus there is no circular choice of $D_0$.
\end{itemize}

\subsection{The cost of the local oracle}
Use the same variable for a bit shared by copies on a prescribed set. The distances to fixed references are linear forms with a constant. For $t\le10r$ previous tests the local equalities of $y,y_0,v_1,\ldots,v_t$ use $(t+2)s$ rows. Distances, linking guesses and the remainder equations use $O(r)$ additional rows. The last equations have entry bound $4M=\mathcal D^{O(1)}$. All earlier large coefficients occur in the objective only.

Let $B_*=2+r+s+\Delta$. One remainder equation with signed variable coefficients $a_j$ is expanded in base $B_*$ using $p=O(r+s)$ places. Write the signed digit rows as $f_0,\ldots,f_{p-1}$. With the constant moved to the right, introduce integral carries by
\[
 f_0 x-B_*u_1=b,\qquad
 f_j x+u_j-B_*u_{j+1}=0\quad(1\le j<p),\qquad u_p=0 .
\]
Use the original equality if one digit suffices. Telescoping gives the equality. Conversely the higher digit sums give integral carries with computable finite bounds from the variable intervals. In particular there is no expansion in the bit length of the objective or right-hand side. The resulting row count is $O(r(r+s))$ with entry bound $B_*$. The choices for the one or two original linking guesses cost $\mathcal D^{O(r)}$. The counters in the recovery table of Section~\ref{terminal} use the few-row algorithm directly on the original brick, with $s+r+1$ rows. Thus, by Theorem 1 of \cite{JS} with parameter one, the cost of the local work at a node, apart from the number of trials, is at most
\[
  2^{O(r(r+s)\log^2(2+r+s))}\,
                   (2+\Delta)^{O(r(r+s))}\poly(I).
\]
Here and below $\poly(I)$ means an absolute power independent of both row counts. The bounds on coefficients after rounding concern the equations only.

The remaining trials and tree count in Section~\ref{kfinish} give $\mathcal D^{O(re)}\poly(I)$. Indeed all operations on the ordinary domains have just been implemented, the price comparison still uses the bounded sets of variable record positions, and the change to the width norm also applies in the retrospective proof of Section~\ref{klocal}, using the rank rescaling above. All absolute powers of $\mathcal D$ are fixed before the choice of the base $U$ in that proof. Since $e=O(\log(2+r+s))$, we obtain
\begin{equation}\label{rslarge}
     2^{O(r(r+s)\log^2(2+r+s))}
        (2+\Delta)^{O(r(r+s)e)}\poly(I).
\end{equation}
For $s\ge r$ this replaces $r(r+s)$ by $O(rs)$. We can always take the faster of this calculation and the explicit algorithm of Theorem~\ref{firstresult}. For example the explicit row-only dependence is better in the balanced case. The large coefficient part of~\eqref{rslarge} comes from the geometric search. There is no numerical factor in the costs.

\section{When the linking dimension is large}\label{highr}
\running{Many linking rows}
For $r\ge s$ we give a different implementation. In this section put
\[
  V=2+r+s+\Delta,\qquad
  D_\star=(2+r+s)^{r+s} V^{s e},\qquad l=10^6 e.
\]
We return to explicit records. Counting joint column types would cost $(2\Delta+1)^{r+s}$, which can exceed every fixed power of $D_\star$. We replace each use of this count in the local analysis before reducing the base of the global search.

\subsection{An elementary bound for a history of cuts}\label{rshistory}
Let $S$ be a subspace spanned by local columns, and write $\gamma(S)$ for the Euclidean covolume of $S\cap\Z^s$ in $S$, with $\gamma(0)=1$. Set $h=s\Delta$. In place of the norm in Section~\ref{rsindexed} and the projection norms used in Section~\ref{bands}, represent a form $q$ by the unique vector of $S$ giving it by scalar product. Use
\[
              N_S(q)=h\|q\|_\infty.
\]
This is rational on rational data by orthogonal projection. It dominates the magnitude on each local column in $S$. Use the following stronger, simple invariant for a remaining set $O$, with a specified comparison family $\mathcal X$:
\begin{equation}\label{directH}
 \| B_O(x_O-y_O)\|_1\le h H
                    \qquad(x,y\in\mathcal X).
\end{equation}
It gives the required dual estimate $|qB_O(x_O-y_O)|\le HN_S(q)$. A deletion of Hamming diameter $a'$ increases $H$ by at most $a'$, even if the dimension drops. The following accounting will allow this crude update at every step.

\begin{lemma}[Cost of a cut]\label{rscut}
Suppose $S'$ is a hyperplane of $S$ spanned by surviving columns, cut out by $v$ on $S$. Let
\[
       \eta=\min_{vB_t\ne0,\ t\in O}|vB_t|,\qquad
       \mu=N_S(v)/\eta.
\]
Then
\[
          1\le\mu\le h\,\frac{\gamma(S')}{\gamma(S)}.
\]
The product of $\mu$ over any history of such cuts on one decreasing set of positions, allowing intervening arbitrary deletions, is at most $h^s$.
\end{lemma}
\begin{proof}
The lattice of $S'$ is saturated in that of $S$. Extend its basis by one vector to a basis of the latter. The perpendicular component of this vector has length $\gamma(S)/\gamma(S')$. Every integer column of $S$ outside $S'$ has a nonzero integral multiple of this component. Thus $\eta\ge\|v\|_2\gamma(S)/\gamma(S')$. The lower bound on $\mu$ follows from the individual column bound. For an intervening drop of $b$ dimensions, extend a basis of the new saturated lattice by $b$ old columns of length at most $h$. This generates a sublattice of the old one and proves $\gamma(S_{\rm old})\le h^b\gamma(S_{\rm new})$. Insert these factors, all at least one, in the product and if necessary append a drop to zero. The ratios cancel and the initial covolume is at least one.
\end{proof}

For the orientation at a reference $z$ write $D_t=(1-2z_t)B_t$. Suppose $\sum_{vD_t>0}|x_t-z_t|\le A$ on $O$ for every point being compared, including $z$. If a cut deletes the support of $v$, then
\begin{equation}\label{rsdiam}
            \sum_{vD_t\ne0}|x_t-z_t|\le (2A+H)\mu.
\end{equation}
Indeed, twice the positive weight minus the signed sum bounds the absolute weight, and each nonzero weight has magnitude at least $\eta$. For a positive \emph{weight} bound $A N_S(v)$ the same formula holds. The diameter is at most twice the right-hand side. On inheriting only part of a support into a smaller remaining set, it is the \emph{count} bound $A$ that we transfer. Restrict the form, keep its signs and its zeros, and take an extreme ray of that sign cone on the current span. Its positive positions are among the counted ones. Delete its support and repeat on the smaller span until the given form vanishes there. Each step uses its own $\mu$ in~\eqref{rsdiam}. This deletes exactly the desired subset. No quotient of covolumes in two unrelated subspaces has been used.

\subsection{Recording positions selected by different allowances}\label{rsprices}
Here are full details of the modification of the simultaneous passes of Sections~\ref{guard} and \ref{bands}. The allowances are $M_i=U^i$ for $1\le i\le l$, where $U$ is the dyadic rounding up of $D_\star^C$. Index zero is the ordinary calculation and $M_0=1$. The ordinary family is the retained product in the brick. Level $i>0$ compares ordinary points and every protected point $x$ with current charge
\[
       m(x)=1+J+\sum_{\rm prices}
                  (j_*+\xi/a)\le M_i .
\]
Here $J$ counts known prescriptions, $j_*$ counts the extra auxiliary positions of that price, $\xi$ is the gap on the full fiber at $x$ fixing the then ordinary record and those extra positions, and $a$ is the tolerance. Costs on such a fiber use the free coefficients. The family of protected points can only shrink. Each level maintains its own recorded set containing the ordinary recorded set, nested in order of increasing allowance at the end of each operation. A level may be discarded once $1+J>M_i$. Start the widths and the accumulated record diameters at zero.

At each price take the same exact ordinary minimizer $z$ for all passes. Keep aside the cheapest $G$ positions per signed local column as in Section~\ref{guard}, using all if fewer. Their total number is at most $E=G(2\Delta+1)^s$. Use the nonnegative reduced prices $w$ on the rest from the ordinary minimizer. Compute on a current remaining set $O$ of level $i$ the score
\[
   L=\max_q \{H' N_S(q)-P(q)\},\qquad
   P(q)=\sum_{t\in O}(qD_t-w_t)_+,
\]
where $H'=H_i+2M_i$ for $i>0$, $H'=H_0$ otherwise. Use a sufficiently large rational box on $S$ as in Section~\ref{guard}. A common box follows by projecting dual basic solutions onto $S$ and enlarging the coordinate bounds by $s$. Maximization uses $2s$ LPs. The fractional comparison of Section~\ref{guard} gives on $O$ for a protected selection
\begin{equation}\label{rssum}
      \sum_{\text{selected except omissions}} w_t\le L+M_i a
\end{equation}
with at most $E+M_i$ omissions. The proof uses only the dual estimate from~\eqref{directH}. Removing the auxiliary positions changes the tested right-hand side and penalty each by at most $M_i N_S(q)$. On the ordinary pass use the same estimate with $E$ omissions for every point with loss at most $a$. The price comparison remains valid as more positions are prescribed to their values in the selection.

When $L>M_i a$, choose a sign-conformal term $\alpha v$ in a decomposition of $q$ into at most $s$ rays with $\alpha N_S(v)\ge N_S(q)/s$. Set $\eta,\mu$ as in Lemma~\ref{rscut}. Then
\begin{equation}\label{rsalpha}
      \frac{P(q)}{\alpha\eta}\le sH'\mu,\qquad
      \frac{a}{\alpha\eta}\le s H'\mu/M_i .
\end{equation}
For the selection in~\eqref{rssum} the positive weight is at most $(2sH'+E+M_i)N_S(v)$, using $L+P(q)=H'N_S(q)$. Delete the entire support, updating by~\eqref{rsdiam}. The procedure stops with total remaining selected price at most $2M_i a$ apart from the omissions, also on every subsequent subset.

\paragraph{The ordinary pass.}
First run index zero. Record the supports of its cuts. At termination record all remaining positions of price $w_t>a$. For every low-loss point at most $E+2$ of these last positions change. Write $O_0$ for the remaining positions, and $K_{\rm pr}$ for the current ordinary diameter estimate through this step, before any additions from positive levels. The estimate applies to the low-loss points. At the end we will require a low-loss completion of each retained record. Hence the same estimates on recorded positions apply to all its completions. No assumption on their price is required.

\paragraph{The positive passes.}
Run each active positive level separately starting just after the common cheapest positions were put aside. At each of its cuts store the set
\begin{equation}\label{highset}
     H(v)=\{t\in O\cap O_0:vD_t>0,\quad
                                 w_t\ge\alpha vD_t/2\}.
\end{equation}
Add the union of all these sets to the ordinary record. This replaces the joint-column prefix fixings of Section~\ref{guard}. For every retained ordinary point, the number of changes on $H(v)$ is at most $E+4a/(\alpha\eta)$, by the terminal estimate on $O_0$ applied to its low-loss completion. On the other positive positions of $O\cap O_0$, the total weight over \emph{all} such positions is at most $2P(q)/\alpha$. Outside $O_0$ there are at most $K_{\rm pr}$ changes on $O$ for an ordinary comparison, since $O$ excludes the old ordinary record. Consequently the positive \emph{count} for every ordinary completion at this cut is at most
\[
           K_{\rm pr}+E+4a/(\alpha\eta)+2P(q)/(\alpha\eta).
\]
Use this in~\eqref{rsdiam} together with the protected estimate above. A factor $\mu^2$ per cut is allowed. All computations use bounds obtained so far. Formally one may assume that the family being estimated at a provisional step agrees on the positions already designated for recording with some ordinary low-loss point. The next step further reduces this family. Thus the argument needs no knowledge of the final surviving records. The original minimizer $z$ is always available until compression.

\paragraph{Reconciliation.}
At a positive level $j$, replay the ordinary cuts and all cuts from active positive levels $i<j$, in their own orders, deleting their entire remaining supports. The remaining set is a subset of the source set at each such step, by the nesting at the previous operation and the replay order. At a cut from $i$ the number of positive changes for a protected point at $j$ is bounded by
\begin{equation}\label{transfercounts}
            E+M_j+(2M_j a+P(q))/(\alpha\eta).
\end{equation}
This follows from the terminal price bound at $j$ and $qD_t\ge\alpha\eta$ on those positions. For an ordinary completion use the count at the source cut, bounded by the diameter estimate there with $z$ included. Transfer by successive extreme rays as described after~\eqref{rsdiam}. Record also the remaining positions of the ordinary test $w_t>a$. The count here is at most $E+3M_j$ for protected points and $E+2$ for ordinary points.

Finally include the union in~\eqref{highset} in every level, including zero. If nonempty, use $\beta=\min\alpha\eta$ over its source cuts. On the part still to be included the number of changes is at most
\[
 \begin{cases}
       E+4a/\beta&\text{for ordinary points},\\
       E+M_j+4M_j a/\beta&\text{for protected points of level }j.
 \end{cases}
\]
Again the first estimate follows on $O_0$ using the final low-loss completion. The second follows on the terminal subset at $j$. Add twice the maximum applicable count to the width and diameter. This step does not use a projection. Nesting holds because the common additions were made at every level and each earlier support was inherited in full. At a price keep each ordinary record with a completion of loss at most $a$, allowing all completions thereafter, with the representative convention below. Every canonical low-loss point passes.

\paragraph{Bounding all histories together.}
The following accounting detail matters when $l$ grows. Use the maximum of one, the widths and accumulated diameters divided by the respective $M_j$, and the following two numbers for each source cut already made:
\[
         a/(\alpha\eta),\qquad P(q)/(\alpha\eta M_i).
\]
Call the running maximum $Z$. Here a source is the pass that initially made a cut. At a source cut both stored numbers are bounded by $3s Z\mu$ by~\eqref{rsalpha}. Equations~\eqref{rsdiam} and~\eqref{transfercounts} show that a source or replay drop increases the bound at most according to
\begin{equation}\label{zdrop}
       Z_{\rm new}\le c(s+1)\mu_{\rm current}^2
                         (Z_{\rm old}+E+1)
\end{equation}
for an absolute $c$. Indeed the source diameter divided by $M_j$ is at most its stored normalized diameter since $M_i\le M_j$. When replaying, use the stored numbers, so the source $\mu$ is never applied again. The same holds for the union deletion. When nonempty it costs a factor at most an absolute constant on $Z+E+1$ for the whole simultaneous update, and occurs only in a round with a source drop. All ordinary high price deletions, cheapest positions, and known bit prescriptions have additive cost bounded by $O(E+1)$ per operation after normalization. A symbol restriction adds no positions. For preparation use the original scarce signed local classes and the nonnegative ray cuts of Section~\ref{guard}. The classes cost $10G^3(2\Delta+1)^s$ additively. Orient the ray with no positive positions for~\eqref{rsdiam} and decompose its restriction in the same manner for each larger record.

The same calculation below covers the committed profile operations. Temporarily assume their stated bounds. There are at most $s(l+1)$ drops, counting all histories, and the product of \emph{all} current factors $\mu$ is at most $h^{s(l+1)}$ by Lemma~\ref{rscut}. The sum of additive terms over the polynomially many operations is $V^{O(s)}$. Iterating~\eqref{zdrop} gives
\begin{equation}\label{zclose}
       Z\le V^{O(s)}(c'(s+1)h^2)^{s(l+1)}
                              =V^{O(se)} .
\end{equation}
This includes every prefix. Temporary profile computations can be estimated by extending the committed prefix with that single operation, throwing away the extension if unused. The constants are independent of $C$. Choose the ordinary diameter bound $K$ with room for the two-record price bound of Section~\ref{bands}, which uses at most another factor $O(G+1)$, and put $D_0=G(K+1)$. Both are $V^{O(se)}$. Then take $C$ sufficiently large. The charge at the first adequate level for each marked brick is as before, at most $U$ times its actual charge before multiplication by the bound in~\eqref{zclose}.

\paragraph{Implementation.}
After constructing the sets, simply enumerate by dynamic programming the new recorded totals relative to $z$ within the proved diameter, for each old record. Track the local and original linking sums and the distance. For a fixed old record retain the best new string in each cell with the prescribed cost and tie order. For two short completions with identical original increments, all lifted increments agree by successive nearest rounding. To use this fact, compare two new strings with the same old record and the same new totals by taking identical free completions. Their distance is at most $2K$, which is within $D_0$ for the chosen bound, so the zero original increment lifts to zero. Between different old records compare only candidates that passed the completion test. They have total recorded distance at most $K$, so at equal totals and with a common completion the same zero-increment argument applies. Thus it suffices to keep the cheapest representative at fixed totals and test its best completion. Carry the one specified reference separately when required by Section~\ref{sharing}. No auxiliary inequality is needed on completions once a passing record is known. Every new position of~\eqref{highset} has $w_t\ge a/V^{O(se)}$ by~\eqref{rsalpha} and~\eqref{zclose}. Hence the threshold $\tau/U^{11}$ in the retrospective proof of Section~\ref{klocal} still holds. In the ordinary cuts the number of positive positions below that threshold is bounded by $2P(q)/(\alpha\eta)$, also $V^{O(se)}$. The retrospective proof itself may continue to use its original projection norm, since it is an independent analysis of a single history.

\subsection{Reserving a change on the original positions}\label{rsprof}
The profiles of Section~\ref{profiles} use common linking columns to replace a selected change that hits a prescribed position. We allow a small number of spoiled rounds instead. The extra fixings described here are made by the algorithm, with no information on which positions are prohibited in the proof.

Use the same index $a_0$ in a brick. Index zero leaves the domain alone. For a positive index take the first active level $j$ with $M_j\ge\max\{a_0,1+J\}$. In increasing order of active levels, with the original nesting, construct the following base restrictions at the prepared reference $z$.
\begin{enumerate}
\item Begin on the complement of the old larger record at that level. Replay the deletions of preceding active levels. Remove the classes of a single signed \emph{local} column of size below $20(G+1)^3+2D_0+2M_j$. This removes $V^{O(s)}M_j$ positions, since $D_0\le U\le M_j$. The same bound holds in total for the inherited class removals, by geometric growth.
\item With $p=(2\Delta+1)^s$, take $C_0=100(p+1)(4+Gp)$ and test for an extreme ray satisfying
\[
           \sum_{t\ {\rm remaining}}(vD_t)_+
                    \le (H_j+C_0 M_j) N_S(v).
\]
Use the norm of Section~\ref{rshistory}. Delete its whole support when found. Repeat until failure or rank zero. A test can enumerate annihilating columns in $V^{O(s^2)}$ time here. On replay at a larger level the \emph{entire} positive count is at most $(H_j+C_0M_j)\mu$ at the source. Store this number divided by $M_j$. Use it as in~\eqref{transfercounts} and split the inherited support into extreme ray deletions. The recurrence~\eqref{zdrop} holds with $C_0$ added to the additive terms. Neither this constant nor the normalized class count depends on $K$.
\item Fix the complement of the resulting set $O_j$ at $z$ in the ordinary domain. Keep all feasible completions. A commitment charges $a_0$ to $J$ and marks the brick. Keep the temporary enlarged records for the selected and higher active levels, discarding those exceeded. Every active lower level skipped by the index has $M_i<a_0$. Ordinary diameter on newly fixed positions is zero.
\end{enumerate}
These base profiles are nested. The surviving classes still have their full size from the last class test because any later ray removes an entire class. Their columns positively span by failure of the ray test. Empty sets and zero columns cause no difficulty.

For each brick keep a counter at each position, initially zero for the present computed selection procedure. Whenever an image is selected at \emph{positive} index, keep a realizing pair and increment the counters on the support of its difference. Upon reaching $D_0$ fix that position at $z$ for all subsequent profiles of this procedure, including the final one. Continue to increase the index by one on every selection, also on the first selection at index zero. These fixings are imposed on top of the base profile of the current index. At index $a_0$ there have been at most $a_0D_0$ counter increments and hence at most $a_0$ fixings. Every surviving class still has the preparation multiplicity, and the set of column types is unchanged. Record the extra fixed positions also in the selected and higher larger records upon commitment. Their normalized additive charge to each such width and diameter is at most one. These updates preserve~\eqref{zclose}. The final profiles depend on the actual selections. Only nesting along that computation is used.

\begin{lemma}[Transferring an unspoiled selection]\label{rsreal}
At positive index $a_0$, let $m(x)\le a_0$ and let at most $a_0$ extra bit positions be prescribed at $x$. If the selected support avoids the extra positions, its actual linking image occurs with the record held at $x$ and all the prescriptions respected.
\end{lemma}
\begin{proof}
Work on the base set $O_j$ before counter fixings. Outside it keep the bits at $x$. In signed coordinates about $z$ the required right-hand side is $b'=B_{O_j}(x-z)_{O_j}$ with $|qb'|\le H_j N_S(q)$. The group box of signed local counts still contains this right-hand side after shrinking both ends of each interval by
\[
                       m_0=M_j+D_0+Gp+1.
\]
Indeed the shrinkage loses at most $p m_0 N_S(q)$ in each support value, covered by $C_0 M_j N_S(q)$ on every ray. The support function of the smaller box is linear in each column sign cone. Its intervals are nonempty by the class threshold. An integral solution exists before shrinking, namely the counts at $x$. Subtract integer parts of a conformal circuit decomposition toward the shrunken solution as in Section~\ref{guard}. This yields integral counts at distance at most $Gp$ from the fractional counts. Each group can therefore meet the extra prescriptions and force the starting values on the disjoint selected support. Applying the change on exactly those positions preserves the local equations and gives the same linking increment on the free coordinates. Counter fixings constrain only the known domain. They need no prescription in this construction.
\end{proof}

Use the $10b^+$ computed rounds in Section~\ref{reserve}, with the same requirements for the auxiliary product $Z_2$. The total of the requirements is at most $5b^+$ and each selection below requirement consumes one unit. An index-zero selection meeting its requirement is already valid, as the domains there agree. At positive index the only remaining obstruction in Lemma~\ref{rsreal} is an intersection with an extra prohibited position. Each such position can spoil at most $D_0$ selections, even if the corresponding prohibition is chosen after all rounds. Their total number is at most $R/U^{95}=B/U^{45}$. Since $D_0\le U$ and $B\le b^+$, fewer than $b^+$ further rounds are spoiled. At least one entire round is valid and spans every final image by signed sums. The inclusion and character arguments of Section~\ref{reserve} therefore use the same $j_0$ and the same budget multiplier as before. No equality of linking columns was used in the transfer.

\subsection{Which costs have to enter the interval lists?}\label{rsangle}
It remains to avoid a dependence on the number of joint column types when sharing recursive calls. We use the notation of Sections~\ref{sharing}--\ref{kfinish}. A group of prices has common ordinary reference point $z_0$ and price $p_0$. An option has scale $\tau$ and fine price $q'$, with normalized direction $\lambda=(q'-p_0)/\tau$. The dual norm on the projected edge body is denoted by $\|\cdot\|_{h,*}$. Work within one direction cube, where
\[
           \|\lambda\|_{h,*}\le U^{3000e},\qquad
           \|\lambda-\lambda'\|_{h,*}\le U^{-150}.
\]
The following replaces the small lists of varying recorded positions and the lists around the joint-column prefix boundaries. It uses no estimate on the total number of positions that can vary in a record.

First, in the proof of transfer of a successful trial only, on any listed unmarked brick touched by a small prohibition, prescribe also its record symbol at $x$. This decreases the smaller gap. It adds at most one symbol per such brick, within the $U^{1100}$ allowance since there are at most $10r$ batches of size at most $U^{503}$. These bricks are marked at the operation anyway. Such symbols need no later additional prescriptions. Take the paired minimizer $\bar z$ after imposing these prescriptions. A listed brick now either has the ordinary domain, in which case take $\bar z=z_0$ and omit its entire change, or has a fixed record in the auxiliary domain. Only the latter needs attention. This choice concerns no failed trial.

On each listed brick orient the free positions at $z_0$. For a direction $\lambda$ write $b_\lambda$ for its evaluation on the oriented free linking columns, including projection. Subtract a local row agreeing on an independent basis of the signed local columns. Call the residual $u_\lambda$. The basis is fixed throughout the cube. Then
\begin{equation}\label{rsang}
    \|u_\lambda\|_\infty\le 2G U^{3000e},\qquad
    \|u_\lambda-u_{\lambda'}\|_\infty\le 2G U^{-150}.
\end{equation}
Indeed, use the primitive relation of a nonbasis column to this basis, of length at most $G$, dividing by the nonzero integer coefficient of the column. A relation with repeated positions is expanded to distinct copies in the orientation at the prepared point, changing signs if necessary. Its image is one ordinary short change plus at most $G$ exchanges of identical signed local columns. Each exchange is an ordinary edge by preparation. This gives~\eqref{rsang}, also when $z_0$ need not be the point of preparation.

Choose one direction in the cube. Group by signed local column and by the integer part of its residual divided by $U^{-145}$. The number of groups on a listed brick is $U^{O(e)}$. Within each group, for every direction of the cube, the residual variation is at most $U^{-143}$. Order the positions by increasing signed cost at $p_0$ of changing from $z_0$. Ties use a fixed order. In the proof omit pinned positions from this order. A set of flips can be replaced by its prefix of the same size without changing the local sum or the fixed record. This never increases its cost at $p_0$. At price $q'$ it increases cost by at most
\[
                   t'\tau U^{-143}
\]
for $t'$ moved flips, because the local row cancels. All flips here are relative to $z_0$, regardless of the record in the auxiliary domain.

Sort $\bar z$ this way on the listed bricks with a fixed record. It stays optimal at $p_0$, and its distance to $z_0$ is unchanged. The change from the original paired minimizer uses at most $2R/U^{20}$ positions and is feasible in the same auxiliary fiber. Thus it changes the bound $4RP_h$ on projected displacement by at most $(2R/U^{20})P_h$. Now perform the disjoint truncation of Section~\ref{sharing} from this minimizer. As in that proof, omitted changes avoiding discrepancies apply together at $z_0$. The retained changes use at most $2D_0 R/U^{20}$ positions. On unlisted bricks the proof with the extra prescriptions $J^+$ is unchanged and the retained change there is zero. Sort the resulting $w$ in the same groups. Its distance from $\bar z$ cannot increase because two prefixes are nested. At most $2R$ flips need moving over all listed bricks, since both strings are within $2R$ in total of $z_0$ there. Thus the loss over the minimum at the larger fine price is at most
\[
       (m+1)R\tau U^{-700}+2R\tau U^{-143}.
\]
Here $m$ is the horizontal dimension. The projected displacement bound $6RP_h$ still holds by the triangle inequality, using the distance after sorting, the small change in the paired point and $|J^+|\le B/U^2$. No preservation of the original linking total is assumed for this sorting.

For the known list take the first $4R+U^{1100}$ positions in each group before omitting pins. These cover every difference of the two sorted free strings. They agree on the record. Use their original costs and the entries of the price on the actual rows in the dyadic interval lemma of Section~\ref{sharing}. There are $U^{O(e)}$ numbers. Each individual loss $L_j$ at $p_0$ is still nonnegative and represented by an integer vector of one-norm at most $R^2$. The interval lists therefore have size $U^{O(e)}$ per listed brick. They are computed once for the cube, before separating its scales. With $M'=U^{300000e}$ the upper bound on the total loss stays below $M'\tau_l$. Hence at unequal scales $\tau_s<\tau_l$ in one unseparated run every positive loss is at most $\tau_s/M'$. There are at most $R$ such losses. In the comparison of the normalized gaps the error bound becomes
\[
           R/M'+6RU^{-150}+(m+1)RU^{-700}+2RU^{-143}.
\]
At equal scales omit the first term. This is within the slack for the conclusion $G_{X^+}(q_l)\le R\tau_l U^{-130}$ after moving to the coarse price. Thus charging, the slab and the retrospective analysis use their original tolerances.

\subsection{Counting the work}\label{rswork}
For $r\ge s$, substitute $D_\star$ for the base in the search of Section~\ref{state}. We give the checks for this substitution.
\begin{itemize}
\item All local length and diameter constants and actual short linking changes are $D_\star^{O(1)}$. There are $D_\star^{O(r)}$ entries in the explicit local calculations, including the table on two endpoints with the local and linking sums. The local LP and ray work fits too, since $s^2\le rs$. For unrestricted free completions use the elementary solver of Section~\ref{plain} with $s$ rows, also within this bound.
\item In the last distance table use a direct binary dynamic program within each brick, starting from the binary reference of the recovery. Track local and linking differences and the number of flips. All sums are bounded by the allowed distance times $\Delta$. The distance is $U^{O(e)}$ and the table takes $U^{O(re)}\poly(I)$ including the merging of bricks. Using a generic algorithm with an exponent quadratic in $r+s$ on $\Delta$ at this point could forfeit the improvement.
\item The initial volume bound is $r!(\Delta D_0)^r\le D_\star^{O(r)}$ before choosing $C$. Its logarithm gives $j_0=O((1+r\log D_\star)^2)$. In particular $(1+10j_0)^{10r}\le D_\star^{O(1)}$ since $r\log(2+\log D_\star)=O(r\log(2+r)+\log D_\star)$. The factors $(10r)^{O(r)}$ per stage for spanners, dimension changes and volume estimates are $D_\star^{O(1)}$. The bound on the binary expansion is $V^{O(rs)}\poly(I)$, using the local and then global Steinitz bounds. Only logarithms of this expanded dimension occur in the branching calculation.
\item The number of listed bricks and the interval count are $U^{O(e)}$. The remaining packing and buffered volume calculations of Sections~\ref{bandslit}, \ref{account}--\ref{kfinish} therefore have the same accounting with $D_\star$. In particular the product of inverse buffered fractions is $D_\star^{O(r)}$, and the exponent paid on this product is $O(e)$. The number of price trials at a node and the entire tree cost $D_\star^{O(re)}\poly(I)$, with the polynomial incurred once.
\end{itemize}
This gives the intermediate estimate
\begin{equation}\label{rshigh}
      2^{O(r^2 e\log(2+r))}
                  (2+\Delta)^{O(rs e^2)}\poly(I)
                            \qquad(r\ge s).
\end{equation}
For $s$ close to $r$ the earlier explicit bound can give a smaller exponent of $\Delta$. The $r^2$ in the row-only exponent of this intermediate estimate comes from the power of $(2+r)^r$ in $U$. We next remove it.

\section{Removing the quadratic dependence on the linking dimension}\label{rsglobal}
\running{Branching and volume}
We now use the smaller base
\[
           D_\circ=V^{se},\qquad U=2^{\lceil C\log D_\circ\rceil}
\]
and all the other powers of $U$ in Section~\ref{state} as before. In particular $L=U$, $B=U^{100000e}$, $R=U^{50}B$, $W=R U^{-5000e}$, $\omega=R U^{-2000e}$. The previous local arguments are unchanged. A factor $(10r)^{O(r)}$ is affordable in the work at a node. It would be too expensive as a factor in the number of children at every node. The same issue arises for errors of volume estimates, and for the budget multiplier applied along a path. We give the changes for these issues in turn. No list of candidate price scales is raised to a parameter-dependent power.

\subsection{Charging only uncertainty in computed rounds}\label{rsbudget}
Let $J_i$ be the known cumulative count of prescribed positions, symbols and paid profile indices in brick $i$. Use a lower limit $2+J_i$ on active allowances, discarding levels below this. In the summation over marked bricks use $\max(2+J_i,m(x_i))$ in place of $m(x_i)$. This increases the comparison bound by at most a factor two. Let $g_i$ be the remaining term in $m(x_i)=1+J_i+g_i$, namely the normalized price gaps conditional on the old records, including the auxiliary charges of the price steps. Define
\[
 b_{\rm price}=1+\sum_{\rm prices}\bigl(|J_*^{\rm charged}|+
                             G_{\rm charged}/a\bigr)
\]
where the gap term is any of the original upper bounds covering the summed conditional gaps, with the prohibitions actually used for that price. In particular $\sum_i g_i\le b_{\rm price}$ and the number of marks on bricks with $J_i=0$ is at most $b_{\rm price}$. The latter uses that every marking without a known prescription is due to an ordinary loss above tolerance or to a charged prohibition. Use the actual price charge in the successful replacement and count the small prohibitions again whenever needed. The bound $B/U$ per price in Section~\ref{kfinish} gives $b_{\rm price}\le B$ throughout because there are at most $10r$ prices. This uses the original tolerances, regardless of earlier known charges.

For the provisional computation at a price use the following rules.
\begin{itemize}
\item In a brick with $J_i>0$ begin at index zero with the \emph{base profile} of the first level $M_j\ge 2+J_i$. This brick has already been marked by a known prescription. In a brick with $J_i=0$ index zero is the unchanged ordinary domain.
\item At a positive index $a_0$ use the first level with $M_j\ge 2+J_i+a_0$. Build all these base restrictions in increasing level order as in Section~\ref{rsprof}. On commitment add only $a_0$ to $J_i$. The new active suffix begins precisely at the chosen level. Committing a base restriction at index zero in an already prescribed brick is legitimate since the proof of its diameter uses just that first active level. It is also already listed.
\item Use $40B$ rounds. Increment counters only at positive index, as before. Increase the index immediately on each selection. The sum of new indices is at most $40Bj_0$.
\end{itemize}
If $t_i$ positions or symbols have been prohibited in forming $Z_2$ in the proof, give a brick with $J_i>0$ requirement
\[
                   t_i+\lfloor g_i\rfloor .
\]
An index meeting it has $M_j\ge 1+J_i+g_i$ and $M_j\ge t_i$. At zero index meeting the requirement there are no prohibitions and Lemma~\ref{rsreal} applies directly with these two inequalities in place of $m(x)\le a_0$. At positive index the same two inequalities suffice, since the width estimate uses $m(x_i)\le M_j$ and the group slack covers $t_i\le M_j$. In a brick with $J_i=0$ give requirement zero if unmarked and untouched, and $1+t_i+\lceil g_i\rceil$ otherwise. Here a requirement of zero still means the unchanged domain. The sum of all requirements is at most $6B$, since $\sum t_i\le B/U^{45}$ and the extra rounded charges occur only on marked or touched bricks. Selections below requirement spoil at most this many rounds. All other spoiling costs at most $D_0\sum t_i<B$ by the counters. Thus a full clean round exists.

The new cumulative estimate for the entire known and unknown charge is
\begin{equation}\label{rsbudgetbound}
       b_{\rm price}+\sum_i J_i\le
                   B+10r(B/U+40Bj_0)\le U^{10}B.
\end{equation}
Use the displayed deterministic upper estimate through the current depth, also bounding temporary indices by one further step. A harmless extra $B/U$ per step may be included for separate width tests. Here $j_0=100(1+2r+\lceil\log_2(2+\Psi_{\max})\rceil)^2\le U$ by the original short-change bound. The factor $j_0$ is now paid once. Positive profiles or explicit prescriptions are added to the list as previously. Counts of listed bricks remain $U^{O(e)}$. The only change in the comparison lemma is the constant for the new active suffix, absorbed within $U^4$. Thus the induction uses exactly the small-gap estimates at the current stage to obtain~\eqref{rsbudgetbound} for the next one.

\subsection{An index argument for transferring characters}\label{rscharacter}
We avoid the factor $j_0^d$ in Section~\ref{reserve}. Write $P,\Lambda$ for the parent, $P_1,\Lambda_1$ for the computed restrictions, and $P_2,\Lambda_2$ for the auxiliary ones. A failed computed volume test implies full rank and $\Psi_1>\Psi/U^3$. By inclusion and the symmetric body estimate in that section,
\[
 [\Lambda:\Lambda_1]\le U^3,\qquad P\subseteq U^4P_1.
\]
Indeed each of the volume ratio and the index is bounded by the normalized volume ratio. For symmetric bodies $K\subseteq M$, the width ratio in any direction is at most $d\vol M/\vol K$, by comparing the cones from a maximal central section to the two extreme points with the cylinder bound for $K$. The clean round supplies $\Lambda_1\subseteq\Lambda_2\subseteq\Lambda$ and $P_1\subseteq j_0P_2$. Thus
\[
        [\Lambda:\Lambda_2]\le U^3,\qquad P\subseteq U^5 P_2 .
\]
These are the index and body estimates used for correction.

Suppose $\theta$ is within $\delta=U^{-45}$ of the integers on every auxiliary image. The signed sums give error at most $j_0\delta<U^{-40}/4$ on the computed images. By failure of the character test their nearest integers there are the restriction of one real linear form $f$. Consequently $|(\theta-f)y|\le U^4j_0\delta$ on $P$. As $f$ is integer-valued on $\Lambda_1$, its values on $\Lambda$ have denominators dividing $[\Lambda:\Lambda_1]$. At every auxiliary image the distance of $f$ to the nearest integer is at most $\delta+U^4j_0\delta<U^{-3}$. Thus $f$ is integral there and gives exactly the nearest integers. This proves the character assertion needed in Fourier inversion without estimating the volume of $P_2$ from below.

\subsection{Accuracy inside one node}\label{rsaccuracy}
Here and in the remaining subsections an LP description may use auxiliary variables or an optimization oracle as in Section~\ref{account}. For a bounded rational polytope in dimension $m\le 2r$ one can obtain deterministic factor-two volume estimates with $(2+m)^{O(m)}$ LP calls. Detect lower dimension first. For positive dimension choose a spanner of the difference body and use its basis coordinates. After translation the body is contained in $[-4,4]^m$ and contains a translate of $[-a,a]^m$ with $a=(10m+10)^{-3}$. Indeed the barycenter of the endpoints of the $m$ spanner differences gives a translate of their absolute convex hull scaled by $1/(2m)$. Count grid boxes of side $a/(10m)$ meeting the body by LP. Their union covers it and is contained in a translate of its dilation by $1+1/(10m)$. Transform volumes back using the determinant. All zero-dimensional nonempty volumes are one. This handles the tests with powers $U,U^3$ and the coarse and fine comparisons. In particular factors of two raised to $O(e)$ are still allowed. If an algorithmic test requires a particular constant closer to one, decrease the mesh by a corresponding absolute constant.

Use the same spanners in the vertical test of Section~\ref{vertical}. For the Euclidean lattice problem in these coordinates use the deterministic exact algorithm of Micciancio and Voulgaris~\cite{MV}. The norm comparison with the width of the section costs only a polynomial in $d$, absorbed by $U$. In the grid calculation of Section~\ref{pay} use the Euclidean closest point algorithm of the same reference on each translated grid center. Indeed in the wide case every nonzero dual vector for $n_0\Gamma$ has length at least $T/(8(d+1)n_0)$ in the spanner coordinates, $n_0\le U^4$. For a full Euclidean lattice $L$ in dimension $j$ the covering radius satisfies $\mu(L)\lambda_1(L^*)=O(j)$ by Banaszczyk's transference theorem~\cite{RR}. Applying this to $L=n_0\Gamma$ in these coordinates gives $\mu(L)=O((d+1)^2n_0/T)$, smaller than half the cell mesh. Thus every ball of this radius about a grid center meets the indicated coset. Here $T=U^{10000e}$, $\alpha=U^{-6000e}$, and the mesh in that calculation is $\alpha/(100(d+1))^5$. The argument uses only the much weaker polynomial-dimensional flatness estimate. These calls cost $2^{O(r)}$ times a polynomial in the bit lengths and are internal to the node. The separate dyadic interval lemma uses reduction in its original dimension with its original bit bounds. It charges a polynomial in the length of the list and the logarithm of its coefficient bound.

The resulting rank and normalized volume tests still give at most $10r$ steps. In fact $\Psi_{\max}=1+r!(\Delta D_0)^r\le D_\circ^{O(r)}$ with an absolute constant independent of $C$. Both potentials start below that bound, every new row or new observed coordinate costs a factor at least $U$, and losses of rank are limited by the initial rank and these increases. This verifies the depth used in the budget estimate.

\subsection{Two volume estimates without exponential losses per stage}\label{rsvolume}
We give two local estimates used in different parts of the count. Write $m$ for the current horizontal dimension. All volumes are relative to the indicated spaces. The case $m=0$ uses unit volumes.

First consider the resolution comparison of Section~\ref{bandslit}. Its consecutive sets $A,B'$ have $B'\subseteq A\subseteq\mathcal K$ and $B'$ contains a translate of $\lambda_0 A$ for $\lambda_0=U^{-1000}/2$. Write $S=RU^{-2000}P_h$ for the buffer. Set $\lambda=\lambda_0/(100(m+1)^3)$ and take a translate $J$ of $\lambda A$ in $B'$. Then
\[
             \vol J\,\vol(B'+S)
                     \le\vol(B'-J)\,\vol(J+S).
\]
For $u=b+s$ the intersection of $B'-J$ with $u-(J+S)$ contains $b-J$. Integrate in $u$ to get the estimate. Because $J$ is a translate of a copy of a subset of $B'$ scaled by $\lambda/\lambda_0$, the body $B'-J$ is contained up to translation in $(1+1/(10m))B'$. Here one uses a translate of $(B'-B')/(2m+2)$ in $B'$. Moreover $S/\lambda$ has a translate in $\mathcal K/(10m)$ by the original width condition on $K(p,h)$, even for the first pair where one may use $A=K(p,h)$ in place of $\mathcal K$. Thus
\[
          \frac{\vol(B'+S)}{\vol B'}
                  \le 2\frac{\vol\mathcal K}{\vol A}
\]
and the right side is at most two with that replacement for the first pair. In particular with $a_i=\log_U(\vol\mathcal K/\vol K_i)$ and $v_i=\log_U(\vol(\mathcal K+S)/\vol(K_i+S))$, this gives $a_0\le v_0+1$ and $a_{i+1}-a_i\le v_{i+1}+1$. The upper bound $a_i\le m(1000(i+1)+170)$ retains its slack. Also $v_e\le a_e+1$, since $S$ fits up to translation into $\mathcal K/(10m)$ and the buffered window has volume at most twice that of $\mathcal K$. This last constant matters for the smaller base used here. If $a_{i+1}>100e(v_i+1)$ for every $i<e$, then $a_i\le(i+1)(v_i+1)$ and the increment inequality give $v_{i+1}+1>99e(v_i+1)$ throughout, contradicting $v_e\le a_e+1$ and the crude bound on $a_e$. Hence the same choice of $e$ and the same acceptance tests work.

Second, let $C$ be a full-dimensional convex body in the horizontal space containing a translate of $\rho P_h$. Let $H$ be an affine subspace of codimension $b$ with direction spanned by lattice vectors. For a body in a $j$-dimensional affine space equipped with lattice $\Gamma$ put
\[
            \mathcal V_j(C,\Gamma)
                       =\frac{j!\vol_j C}{(2R)^j\det\Gamma}.
\]
Suppose $\Gamma'$ is a full-rank sublattice of the parent lattice $\Gamma$ in the direction of $H$, and $P_h$ is generated by lattice vectors spanning the parent space. Then
\begin{equation}\label{rssection}
   \mathcal V_{m-b}(C\cap H,\Gamma')
                  \le (2R/\rho)^b\mathcal V_m(C,\Gamma).
\end{equation}
Project along $H$ onto its orthogonal complement. The projection of $C$ contains the translate of the crosspolytope of the $b$ projected edge vectors scaled by $\rho$. For any base point $u$ in the projection, at fraction $t$ of the segment from the projection of $H$ to $u$, the parallel section contains a translate of $(1-t)(C\cap H)$. Integrating along rays from the projection of $H$ yields
\[
       \vol_m C\ \ge\
             \binom mb^{-1}\vol_{m-b}(C\cap H)\,
                               \vol_b(\operatorname{proj} C).
\]
Indeed the radial integral relative to that of the projection is $b\int_0^1t^{b-1}(1-t)^{m-b}\,dt=1/\binom mb$. This also works for a boundary point. The projected edge determinant times $\det\Gamma'$ is at least $\det\Gamma$, by adjoining the original edges to a basis of $\Gamma'$. This actually gives $(R/\rho)^b$ in~\eqref{rssection}. The zero codimension case follows directly by inclusion.

For $\chi=\mathcal V_m(\mathcal K+S,\Lambda_h)$, use $C=C_q+S$ for a price restriction or $C=\mathcal K+S$ otherwise. The child buffered window lies in the relevant section, since the edge images project into the old body. Thus
\begin{equation}\label{rschi}
             \chi'\le (2U^{2000})^b c_q\chi
\end{equation}
with $c_q=1$ without a price slab. For a vertical increase the original height estimate gives $\chi'\le (m+1)c_q\chi$ since the new interval length including the buffer is at most $UT+6R\nu$, where $16R\nu\le UT<R$. The product of inverse fractions is consequently $U^{O(r)}$ by telescoping. Indeed $U^{-2000m}\Psi_h\le\chi\le3^m\Psi_h$, and the sum of codimension losses is at most $2r$.

\subsection{Grouping directions by the thin axes of a fine set}\label{rsdirection}
We count only the options used for recursive calls. The entire grid and all unsuccessful trials are affordable within each node. In particular the fixed-scale packing bound of Section~\ref{bandslit} is unnecessary for this count.

Fix a resolution and a class of estimated fractions with actual coarse fractions within a constant factor of $c_0$. Every accepted fine set $A$ has volume fraction $f\ge U^{-1000e}c_q^{100e}$ and contains a translate of $\rho P_h$ for $\rho=RU^{-2000e}$, as in the translate test of Section~\ref{sharing}. Use the same spanner center $v_A$, with $v_A+(A-A)/(4m)\subset A$. Replace the inner half by
\[
       A^\circ=\delta v_A+(1-\delta)A,\qquad
                  \delta=1/(10(m+1)).
\]
Every point $v$ there has $v+\delta(A-A)/(4m)\subset A$. Use a grid of mesh $\rho/(100(m+1))^5$ in horizontal spanner coordinates, retaining the points of the window. Their boxes have total volume at most $2\vol\mathcal K$, since the window contains a translate of $\rho P_h$. The boxes with centers in $A^\circ$ cover a copy of $A^\circ$ of ratio $1-\delta$ about the center of its translate of $(1-\delta)\rho P_h$. Indeed the rounding error lies in $\delta(1-\delta)\rho P_h$. Thus the fraction of grid points in each $A^\circ$ is at least $f/4$. The same greedy selection by incidence gives
\[
             U^{O(e)}c_0^{-100e}(1+\log(2+I))
\]
common points. Here the logarithm of the number of options is bounded by $U^{O(1)}(1+\log(2+I))$, using the size of the full grid per scale. The individual LP reference and loss estimates of Section~\ref{sharing} are unchanged.

At a common point choose the fine set $A_*$ of the smallest assigned scale. Normalize each direction by its own scale, as in Section~\ref{rsangle}. The two-sided estimate using $v\pm t\in A_*$ gives
\begin{equation}\label{rstiny}
     \max_{z\in A_*-A_*}|\lambda z|
              \le (100m+100)^4 R U^{-700}.
\end{equation}
Indeed one takes $t\in\delta(A_*-A_*)/(4m)$, and each of the two losses at $p_0$ is bounded by twice the loss bound at the smallest scale. The other normalized directions use scales no smaller than this one. The translate test gives $\|\lambda\|_{h,*}\le U^{3000e}$ as before.

Replace cubes by a greedy maximal set of directions separated by more than $U^{-150}/2$ in the horizontal dual norm. Assign each direction to a nearby chosen one. This is computable by comparing evaluations on the edge list. The groups have diameter at most $U^{-150}$ as required for Section~\ref{rsangle}. We claim that the number of chosen directions is at most
\begin{equation}\label{rsanglescount}
                     4\,\vol\mathcal K/\vol A_* .
\end{equation}
In spanner coordinates for $P_h$ take an ellipsoid inside $A_*-A_*$ with its $p_m$-dilate covering this difference body, $p_m=(10m+10)^2$. A spanner of the difference body suffices. Use its orthogonal principal axes of radii $\ell_j$. All chosen directions have absolute coordinate at most $(100m+100)^4 R U^{-700}/\ell_j$ on axis $j$. Divide each such interval into intervals of length $U^{-150}/(100(m+1)^2)$, using just one if it fits. A pair in the same box has dual distance at most $U^{-150}/2$ since $P_h\subset[-2,2]^m$. If $J$ consists of the $k$ axes requiring more than one interval, the number of chosen directions is at most
\[
                    \prod_{j\in J}\frac{R U^{-540}}{\ell_j}
\]
for sufficiently large $C$. There is no factor per other axis.

For $k>0$, the window contains a translate of a ball of radius $R U^{-125}$ in these coordinates by the window width test and the simplex bound. It also contains $A_*$. Take the convex combination of $A_*$ with weight $1-\delta$ and a $k$-dimensional central disk of that ball in the axes $J$ with weight $\delta$. By projecting onto the other axes its volume is at least
\[
 (1-\delta)^{m-k}\vol_{m-k}(\operatorname{proj}_{J^\perp}A_*)
               \left(\frac{\delta R U^{-125}}{m+1}\right)^k .
\]
Each fiber of $A_*$ has volume at most $\prod_{j\in J}2p_m\ell_j$. The ratio of volumes therefore dominates $\frac12\prod_{j\in J}(R U^{-130}/\ell_j)$. This proves~\eqref{rsanglescount}, including $k=0$ by the single box bound. It avoids any exponential cost just for boundary colors. The resulting direction and interval count before recentering is $U^{O(e)}c_0^{-200e}(1+\log(2+I))$ together with the common-point count.

\subsection{Recentering by the sum of child volumes}\label{rscent}
There is one more possible exponential loss. Covering the old uncertainty region by boxes in the new spanner coordinates separately at every node could cost $m^{O(m)}$ for each step. We carry an additional convex set $A$ of possible projected filling totals. This set is used only for recentering. It is not intersected into the price window. The maintained property on a correct path is that at least one filling has its projection in $A$, where $A\subseteq t+RP_h$. Initially $A$ is the singleton target. Use the weight
\[
            Z(A)=\mathcal V_m(A+\zeta R P_h,\Lambda_h),
             \qquad \zeta=U^{-5},\quad \epsilon=U^{-20}.
\]
It lies between $\zeta^m\Psi_h$ and $2^m\Psi_h$ for each nonempty $A$. All translations in this calculation are made in the current affine coordinates with the known changes of origin.

For an ordinary restriction or an added row, let $H$ be the new affine horizontal span in the old space and set
\[
                   A_0=(A+\epsilon R P_h)\cap H .
\]
This covers the projected new filling on the correct path. The old and new fillings are within $U^4(\bar b+\bar b')$ bits and both belong to the old ordinary product. By~\eqref{rsbudgetbound} this distance is at most $\epsilon R$. The new edge body $P'_h$ maps into $P_h$. Consequently~\eqref{rssection} with $\rho=\zeta R$ gives, writing $b=m-m'$,
\begin{equation}\label{rspre}
       \mathcal V_{m'}(A_0+\zeta R P'_h,\Lambda'_h)
        \le 2(2/\zeta)^b Z(A).
\end{equation}
Indeed enlarging the old buffer by $\epsilon R P_h$ multiplies volume by at most $(1+\epsilon/\zeta)^m\le 2$, by homothety about any point of $A$.

For a new observed coordinate, use instead all points in the new space projecting into $A+\epsilon R P_h$ whose additional coordinate lies in the interval given by the first alternative of Section~\ref{vertical}. This interval, obtained from the section $S_t$ by enlarging by $2R\nu$ at each end, contains the new filling by the slab guarantee. Denote the resulting set by $A_0$. With the new buffer its height is at most $UT+6R\nu$ and the enlarged old projection is bounded as before. The projected lattice spacing is one before restriction and the lattice after restriction is a sublattice. Fubini with the normalized volumes therefore gives
\[
       \mathcal V_{m+1}(A_0+\zeta R P'_h,\Lambda'_h)
                          \le 2(m+1) Z(A).
\]
There is no need to divide the height by a possibly very small $\nu$.

Here is a deterministic way to cover $A_0$ retaining this estimate up to an absolute constant. If empty, give no children. In dimension $k=m'>0$ use spanner coordinates of $P'_h$ and closed grid cubes of side $a=R/(4(k+1))$. Use an offset chosen from the $N^k$ vectors with coordinates $0,a/N,\ldots,(N-1)a/N$, where $N=100(k+1)$. For every cube $C'$ meeting $A_0$ take $A'=C'\cap A_0$ and use the cube center as the new $t'$. The spanner inclusion gives $A'\subseteq t'+RP'_h$. For a fixed offset sum the weights $Z(A')$ over these cubes. Their buffered sets are all contained in $A_0+\zeta R P'_h$. A point there is counted only in cubes enlarged by $2\zeta R$ on both sides in each coordinate. In one coordinate it belongs on average to at most $1+4\zeta R/a+2/N$ enlarged intervals, including endpoints, by counting equally spaced grid origins. Independence of offsets and integration give average multiplicity at most
\[
                      (1+4\zeta R/a+2/N)^k\le2 .
\]
Minimize the sum of the factor-two volume estimates over the offsets. Thus the sum of actual weights is bounded by eight times the pre-cover estimate. For $k=0$ use a single point if nonempty. Every offset covers $A_0$, so choosing one by this criterion is safe.

For any one offset each point is counted at most $2^k$ times. Since each nonempty child's weight is at least $\zeta^k$, the number of cubes per offset is $U^{O(r)}$ even before choosing the offset. They can be enumerated by LP on prefixes of the coordinate intervals, using all closed intervals meeting the projected range. Every retained prefix has a completion. The defining inequalities of $A$ can be kept as a chain of existential LP descriptions, with one new copy of the previous variables per \emph{step}, without expanding all projections. Centers of the grids are taken relative to a current integral reference as in Section~\ref{account}. The surviving offsets and integer grid indices are of polynomial bit length since all candidate points lie in the bounded region given by the preceding set, the current section and buffer. More explicitly, on restriction the coordinates are obtained by solving on an edge basis with determinants bounded in lattice units by the initial volume bound. At a vertical increase the endpoints are computed from the current product, price and center only. Translating a previous center enters these LPs in the right-hand sides, so determinant bounds add its bit length to the new bound. The common denominators of a center in the current spanner grid depend only on the current grid and reference, independently of previous centers. These representations also allow the same tests on branches unrelated to a solution.

\subsection{Summing the revised tree}\label{rstree}
For a fixed resolution, dyadic fraction class and type of child, choose uniformly among the retained options before recentering. For each such option choose a center with probability proportional to the weight of its buffered set. Use the actual volumes for this counting argument alone. The total weight estimate gives a bound for the reciprocal conditional probability of an individual center of
\[
             O(m+1)(2/\zeta)^b\, Z(A)/Z(A'),
\]
using $b=0$ for an increase. Thus the product of these reciprocals on any path is $U^{O(r)}$ by telescoping. This remains true if some centers are discarded by the window tests. No distribution is sampled by the algorithm.

There are at most $10r$ steps, at most $O(1+r\log U)$ fraction classes by the buffer, and at most $10r$ possible earlier reference choices for an auxiliary step. The sequences of these labels and resolution indices cost $U^{O(r)}$. By~\eqref{rschi} the product of inverse fractions is $U^{O(r)}$ including constant rounding errors, and hence by Section~\ref{rsdirection} the product of option counts for such a sequence is at most
\[
      U^{O(re)}(1+\log(2+I))^{O(r)}.
\]
Path probabilities for a fixed sequence sum to at most one. This bounds the number of paths, also for every prefix. Use $(1+\log(2+I))^{O(r)}\le (2+r)^{O(r)}(2+I)$, by maximizing a polynomial times an exponential decay. The powers in the input length remain absolute.

All new work within a node takes $U^{O(re)}\poly(I)$. This includes the gridded estimates, the deterministic lattice subroutines, candidate selection, all unsuccessful trials and the recovery at the parent. The explicit local calculation of Section~\ref{rswork} remains within this bound for $r\ge s$. In particular the real change from~\eqref{rshigh} is the reduction of the base of $U$. This yields
\begin{equation}\label{rsnew}
                 V^{O(rs e^2)}\poly(I)\qquad(r\ge s).
\end{equation}
The two factors $e$ have different origins. One comes from the number of active allowance histories in~\eqref{zclose}. The other comes from the resolution count, the volume comparison exponent and the radius in the search. These costs should not be interpreted as lower bounds.

\subsection{Recovering an integer solution}\label{rsrecover}
We spell out the end of the argument to clarify why the new lists and changed centers suffice. We follow Sections~\ref{alternative}--\ref{terminal} and \ref{kfinish}. Here $V_{\rm free}$ denotes the space of unobserved auxiliary coordinates. Write $a$ for the full map, translating the auxiliary totals so $y_*=a(x)$ is the ordinary filling total. Apply the two-price and interior arguments to an option for which all tests fail to produce a child. Those arguments give the following data in the proof.
\begin{itemize}
\item There is a horizontal price $p$, gap $\gamma\ge\delta_0=1/16$, and a restricted auxiliary product $X^0$ fixing positions and symbols at $x$. At most $U^{1100}+U^{190}$ of these additional prohibitions are used.
\item The auxiliary lattice $\Lambda_2$ has index at most $U^4$ and $P\subseteq U^5 P_2$, by Section~\ref{rscharacter}. Reserved gains and modes have total displacements $v_g,v_m\in\Lambda_2$ in $U^{500}P$ each. The mode choices can add any correction in $U^{12}P_2\cap\Lambda_2$ with absolute price cost at most $\gamma/100$. They are disjoint from the gains. The gains are empty in case A and save at least $10\gamma$ in case B. The retained groups of modes and the gains together change at most $U^{190}+U^{500}D_0$ bits. These properties use the signed sums, character assertion, and Fourier argument of Section~\ref{pay}. In the version of Section~\ref{independentpairs} the additional fixed supports are bounded using $J_2$ instead of the original pair bound, still smaller than $U$.
\item The known list of totals contains a $u_*$ with $u_*-y_*\in \Lambda_2\cap V_{\rm free}$ such that at $t_*=u_*-v_g-v_m$ the convex hull of bits and full totals in $X^0$ has a point of price cost at most $d_p(x)+b_1$. Here $b_1=\delta_0-2\gamma/3$ in A and $3\gamma$ in B. This is the use of the grid inside the vertical section. The correct horizontal total is still in $t+RP_h$, since the filling set in Section~\ref{rscent} is contained in that translate. The enumeration includes all cosets of $n_0(\Lambda\cap V_{\rm free})$ for $n_0=[\Lambda:\Lambda_2]$. Thus the particular coset through the filling is available. If $V_{\rm free}=0$, the horizontal enumeration itself suffices.
\end{itemize}
Only the list of $u_*$'s is computed. All the preceding conclusions concern a single failed trial before temporary price restrictions have been committed. The larger prohibition set used for replacing a successful option plays no role here.

Take a vertex optimum of the slice at $t_*$ with the lexicographically perturbed bit cost $c'$ of Section~\ref{terminal}. The perturbation is positive and at most $\delta_0/8$ on the whole box. Since $t_*$ is fixed, this gives price cost at most $d_p(x)+b_1+\delta_0/8$. The minimal unsliced face through this vertex has dimension at most $d$, because otherwise a nonzero direction of that face would preserve all $d$ total coordinates. Its vertices minimize $c'-p'a$ at some common full price $p'$ by LP duality. They have pairwise total differences in $dP$. Indeed a disjoint decomposition between two such vertices has at most $d$ pieces. Exchanging a piece between the endpoints preserves their midpoint in the joint space, so its direction belongs to the face, and the nonempty bit supports of the pieces are disjoint. This argument uses actual short differences, all still present in the new lists. By averaging take a vertex $z$ with
\[
             a(z)-t_*\in dP,\qquad
             d_p(z)-d_p(x)\le b_1+\delta_0/8 .
\]

Undo a subcollection of fewer than $U^4$ disjoint changes of $z-x$ matching its total residue in $\Lambda/\Lambda_2$. Such a subcollection exists by deleting nonempty zero subsums among partial sums. The increase in price cost is at most $U^{-396}\gamma$ in A by the individual stopping rule at $x$ and at most $\gamma$ in B by availability of all the undone changes together at $x$. The new point $z'$ satisfies
\[
     t_*-a(z')\in (d+U^4)P\cap\Lambda_2
                   \subseteq U^{12}P_2\cap\Lambda_2.
\]
Use that correction with the modes and add the gains. This gives a point $w$ in $Z$ at total $u_*$. It satisfies the original linking equations because the total displacement from $x$ lies in $V_{\rm free}$. The horizontal price cancels in the cost difference. Consequently
\[
     c(w)-c(x)\le b_1+\delta_0/8+\gamma/100+
          \begin{cases}U^{-396}\gamma&\text{in A},\\-9\gamma&\text{in B}.\end{cases}
\]
Both bounds are strictly below one, so $w$ is optimal by integrality. Its distance from $z$ is at most $U^{510}$.

To see why an algorithm can find such an optimum, transfer the minimum of $c'-p'a$ from $z$ to a nearest one in $Z$, then to a paired minimum $z_Y$ in the ordinary product $Y$. The first distance is at most $D_0(U^{1100}+U^{190})$, since each disjoint change must touch a prohibition or it could be exchanged in both directions. The second is bounded by $U^4\bar b$ by the ordinary record comparison. Thus $\|w-z_Y\|_1<R$. For the totals, the first displacement is bounded in $P$ by the same number of changes. For the second, compare the two priced minima relative to $x$ and the ordinary filling, as in Section~\ref{state}. Align the ordinary records with the priced minima using at most $GK$ changes per marked brick. The remaining discrepancy is a free kernel vector, whose image is in three times its length times $P$ by signed-copy expansion. This bounds the second displacement after translation by $U^{10}\bar b P$. Together with $a(z)-u_*\in (d+2U^{500})P$ this gives
\[
                          a(z_Y)\in u_*+RP .
\]
All these estimates use $U^{10}B$ as an upper bound on $\bar b$.

Enumerate the ordinary affine lattice in $u_*+RP$ and minimize $c'$ on the ordinary joint LP at each total. At $a(z_Y)$ the price term is constant and $z_Y$ is optimal on that slice. The single perturbation in Section~\ref{terminal} makes its bit vector unique there by the denominator bound for sliced vertices. Therefore it is recovered without knowing $p'$ or $x$. At integral centers tabulate distances and original linking differences as in Section~\ref{rswork}, using the original equations and prices $c$ with no temporary restrictions. The entry corresponding to $w$ is included. This explains why auxiliary prohibitions, residues and positions needing correction need never be guessed.

\paragraph{Combining the two regimes.}
For $r\ge s$, Theorem~\ref{firstresult} gives an exponent $O(r^2e)$ in $V$, while~\eqref{rsnew} gives $O(rs e^2)$. Their minimum is $O(rs\,e\min\{1+r/s,e\})$. For $s\ge r$, substitute $r+s\le2s$ in~\eqref{rslarge}. This proves the first case and the separated coefficient bound of Theorem~\ref{rsmain}. The single-base alternative for $s\ge r$ follows at the end of Section~\ref{rsseparate} by applying the explicit algorithm to an ordinary bounded integer program. The choice of algorithm can be made from the parameters, or one can run the algorithms in interleaved steps and stop as soon as either finishes.

\section{Individual row bounds}\label{rsseparate}
\running{Individual row bounds}
We refine the accounting so that a single very large coefficient is not charged in every row. Let $a_j\ge1$ bound the linking entries of row $j$ and let $b_i\ge1$ bound local row $i$ uniformly over all bricks. Write
\[
  A=\sum_{j=1}^r\log a_j,\qquad
  B_{\rm loc}=\sum_{i=1}^s\log b_i,\qquad
  L_s=s\log(2+s)+B_{\rm loc}.
\]
The following bound is useful, for example, if the linking columns have large entries but all local equations have small entries.
\begin{theorem}[Refined accounting]\label{rssepthm}
Time $2^{O(E)}\poly(I)$ suffices with
\begin{equation}\label{rssepbound}
 E=e\bigl(r\log(2+r)+A\bigr)+r e^2 L_s+
 \begin{cases}
 0,&r\ge s,\\
 rs\log^2(2+s),& r<s.
 \end{cases}
\end{equation}
Theorem~\ref{rsmain} also applies with the largest of the caps. In particular with $s$ and the local entries bounded absolutely, this gives $(2+r+\Delta)^{O(re)}\poly(I)$ even if the linking entries grow arbitrarily.
\end{theorem}

\subsection{Two uniform caps}
First use linking cap $a$ and local cap $b$. We give the changes for
\begin{equation}\label{rssepbase}
              D'=(2+r+a)(2+s+b)^{se}.
\end{equation}
In the local estimates $G=(2sb+1)^s$, $h=sb$ and $E$ in the omission bound is $G(2b+1)^s$. In~\eqref{zclose} the additive terms are bounded in total by
$(2+r+s)^{O(1)}(2+s+b)^{O(s)}$. Only the number of operations and levels uses $r$ in this factor. At a drop the multiplier besides $\mu^2$ is $O(s+1)$ and the product of the $\mu$'s is at most $(sb)^{s(l+1)}$. Thus the width and length bounds are
\[
               (2+r)^{O(1)}(2+s+b)^{O(se)}.
\]
Use these enlarged absolute bounds for the proof with earlier reference prices in Section~\ref{klocal} as well. The original linking bound in a short change is $aD_0$. The bound for an added free coefficient is at most $2r\max(a,1)+sb+1$ by triangular reduction. The original binary expansion length uses $G(2raG+1)^r$. Hence short linking estimates, the initial volume, and the expanded length are respectively $(D')^{O(1)},(D')^{O(r)}$ and $(D')^{O(r)}\poly(I)$. Take $U$ to be the dyadic rounding up of $(D')^C$. Section~\ref{rsglobal} now applies without change. For $r\ge s$ the explicit local work is within $(D')^{O(re)}\poly(I)$.

For $s>r$ use the same cuts of Sections~\ref{rsprices} and~\ref{rsprof}, but with the implicit price implementation of Section~\ref{rsoracle}. We specify the interface since the joint-column count in the first version of that implementation may now be too large.
\begin{enumerate}
\item Use no record compression and no additional prefix restrictions. Run the price passes with doubled tolerance and use the witness~\eqref{rswit}. The only use of a low-loss completion on a recorded set in Section~\ref{rsprices} is that one exists with loss at most the tolerance used in forming the cuts. The rounded witness gives precisely that. Conversely every required low-loss point has such a witness by the short completion argument. Ordinary record diameters and the larger estimates change only by absolute factors in their recurrences. Charge and mark using the undoubled tolerance. In particular all comparisons of auxiliary charges with $M_i$ remain valid. The norm in Section~\ref{rshistory} has $2s$ LP tests. For the sign cones and the scarcity test use the LP ray procedure of Section~\ref{rsoracle} with this norm. Neither its indexed norm nor enumeration of complementary bases is needed here.
\item Use the two lists of single endpoints of Section~\ref{independentpairs}, keeping the same reference for provisional restrictions. In the actual profile computation use a support bound $2J_1$ for counters and group slack in place of $D_0$. This is at most $U$ by choice of $C$. The constant $C_0$ of Section~\ref{rsprof} still suffices since the support bound divided by $M_j$ is at most one. Every selected pair at a positive profile, and at a paid brick's initial base restriction, has the old record fixed. Unspoiled transfer therefore uses the exact same support. Any auxiliary transferred image is on the old list by the intersection rule. For width tests and auxiliary rounds use $J_2$ as the pair bound. This proves the required nesting, clean round and character claims, including for the larger lists.
\item Use Section~\ref{rsangle} for interval lists. It is independent of the number of positions varying in records. The remaining free classes used there have at most $(2b+1)^s$ signed local columns. At a fixed record the price error arguments again use only their free coefficients. The new width estimate on all extra high positions gives the threshold in the retrospective proof as before.
\item Take a digit base
\[
           B_0=(2+r+s+b)^{c_1 e}\max(2,\lceil a^{1/s}\rceil)
\]
for a sufficiently large absolute integer $c_1$. The residue bound $4M$ of Section~\ref{rsoracle} is at most $(D')^{O(1)}$, hence has $O(s)$ digits. Expand also the $O(r)$ original linking guess equations, each with at most $s+1$ digits. Keep all local witness equations directly. This gives $O(rs)$ equations of bound $B_0$. In the terminal table apply the same expansion to the linking equations in the local oracle with the additional distance row. Only the $r$ original linking differences and one distance are needed to combine bricks. The terminal table has $(D')^{O(re)}$ entries. Each few-row call, by \cite[Theorem 1]{JS}, takes at most
\[
     2^{O(rs\log^2(2+s))}\,
            (2+s+b)^{O(rs e)}(2+a)^{O(r)}\poly(I).
\]
Here $r<s$ is used in the row factor. All guesses and calls together give at most this bound times $(D')^{O(re)}\poly(I)$.
\end{enumerate}
Thus~\eqref{rssepbound} follows for the two uniform caps.

\subsection{Balancing each family of rows}
Use
\[
        a'=\max(2,\lceil(\prod_j a_j)^{1/r}\rceil),
        \qquad b'=\max(2,\lceil(\prod_i b_i)^{1/s}\rceil).
\]
These integers are found by exact root comparisons. Split each linking equation into signed digit equations of base $a'$ with at most $1+\lfloor\log_{a'}a_j\rfloor$ rows by the carry construction in Section~\ref{rsoracle}. The first digit keeps the entire right-hand side. Higher digit sums bound the signed carries with polynomial bit length. The sum of the row counts is at most $2r$. Put the linking carries in an extra brick with no nonzero local coefficients. In each original brick apply the same procedure with the common local bases and digit counts for the $s$ local rows, giving at most $2s$ rows. Local carries have no linking entries. All auxiliary variables have zero cost. Telescoping and the reverse construction by the higher sums give exact equivalence with finite bounds. Padding to $2r,2s$ maintains the regime, and the resolution parameter changes by at most a constant factor. The logarithms of $2+a'$ and $2+b'$ are $O(1+A/r)$ and $O(1+B_{\rm loc}/s)$ respectively. This proves Theorem~\ref{rssepthm}.

\paragraph{Example of row balancing.}
Let $r=3$ and $s=2$, with linking caps $2^{12},1,1$ and local caps $2^2,2^6$. The quantity $A+rB_{\rm loc}$ is $12+3(2+6)=36$. Replacing every cap by the maximum would give $3(2+1)12=108$. For the linking rows use radix $16$. A coefficient $4096=16^3$ uses four positions, and each of the two small rows needs one. Thus there are six new linking rows. Write $f_0,\dots,f_3$ for the four signed digit evaluations of the first row and $\beta$ for its right-hand side. Its equations become
\[
  f_0-16u_1=\beta,\quad f_1+u_1-16u_2=0,\quad
      f_2+u_2-16u_3=0,\quad f_3+u_3=0 .
\]
For each original solution the last equation fixes $u_3=-f_3$, and the two preceding equations fix $u_2$ and $u_1$. The first equation then holds for any integer $\beta$ satisfying the original equation. The numbers 36 and 108 compare the coefficient terms of~\eqref{rsrowinfo}.

\paragraph{A consequence for a single matrix.}
An $m$-row bounded integer program with linear cost can use one brick per variable with a single zero local row. Taking $r=m$, $s=1$, $b=1$ gives the running time
\[
     2^{O(e_m(m\log(2+m)+\sum_j\log a_j))}\poly(I),
       \qquad e_m=\Theta(\log(2+m)/\log\log(4+m)).
\]
This derivation uses the explicit implementation only. Thus in Section~\ref{rsoracle} one could also use this result on the $O(rs)$ rows. Using the better of that approach and \cite{JS} permits an improved row factor for small entries. For example in~\eqref{rslarge} the alternative single-base bound for $s\ge r$ becomes $V^{O(rs e_{r+s})}\poly(I)$, since the base for the digit equations there is $V$. For clarity, let $m$ be the row count after digit expansion in Section~\ref{rsoracle}. We have $m=O(r(r+s))=O(rs)$ when $s\ge r$, with entry bound $V$. In the preceding single-matrix estimate we can use $\sum_j\log a_j\le m\log V$ and $\log(2+m)=O(\log V)$. Also $e_m=O(e_{r+s})$ since $m=O((r+s)^2)$. This gives the stated bound for every oracle call. The other work is $D^{O(re)}\poly(I)$, which fits the same bound. The single-matrix routine uses only the explicit case with one zero local row and the elementary algorithm of Section~\ref{plain}. Thus this use of the routine has no recursive dependence on the implicit implementation. This completes the proof of Theorem~\ref{rsmain}.

\parttitle{Convex costs and further applications}
\section{Reductions to binary optimization and Boolean convolution}\label{grids}
\running{Binary optimization}
\subsection{Successive grids}
We give a second reduction to the binary linear problem. It applies even
when an improvement can be an arbitrarily small rational number. The
number of linear optimizations depends only on the box. We first prove
the reduction for an arbitrary integer matrix $M$ with $N$ columns.
Write $F(x)=\sum_j f_j(x_j)$ on the finite integer box $[\ell,u]$.
Each summand has nondecreasing first differences. An exact rational
value oracle for $F$ on the whole box suffices. We include its evaluation
time and output length in the input bound $I$.

A circuit is a nonzero integer vector in $\ker M$ whose support is
minimal under inclusion and whose entries have greatest common divisor
one. Put $d=N-\rank M$ and let $C\ge1$ be an integer upper bound on
the absolute circuit entries. We only need a bound, not a circuit list.

\begin{theorem}[One binary optimization per scale]\label{gridresult}
Given a feasible point $x^0$ of $Mx=b$ in the box, one can minimize $F$
with at most $\lceil\log(1+\norm{u-\ell}_\infty)\rceil$ binary linear
optimizations. Each has the same equations with right-hand side zero
and at most $2N\max\{0,2dC-1\}$ signed copies of columns. Copies stay
in their original bricks. All additional work takes $\poly(I,C)$ bit
operations with absolute degree.
\end{theorem}

For a positive integer $\lambda$ write $X_\lambda$ for the feasible
points congruent to $x^0$ modulo $\lambda$ in every coordinate.
The following observation explains why it suffices to inspect a small
part of the finer grid.
\begin{lemma}\label{gridprox}
Suppose $d>0$. If $z$ minimizes $F$ on $X_{2\lambda}$ and $y$ minimizes
$F$ on $X_\lambda$ with least one-norm distance to $z$ among minimizers,
then $\norm{(y-z)/\lambda}_\infty<2dC$.
\end{lemma}
\begin{proof}
Put $w=(y-z)/\lambda$. Suppose a nonzero even integer vector $h$ in
the kernel lies coordinatewise between zero and $w$. The points
$z+\lambda h$ and $y-\lambda h$ belong to the coarse and fine grids,
respectively. In each coordinate the new values lie between the old
ones and have the same sum. Comparing successive differences from the
two ends gives
\[
 F(z+\lambda h)+F(y-\lambda h)\le F(z)+F(y).
\]
Optimality on each grid forces equality separately. The second point
is strictly nearer to $z$, a contradiction.

Intersect the real kernel with the closed orthant of $w$, fixing its
zero positions. This cone contains no line. Each extreme ray has
minimal support, since a kernel vector of smaller support would allow
a small perturbation in both directions. Conversely the kernel on such
a support is one-dimensional and rational, so its ray has a primitive
integer generator. By conic Carath\'eodory, $w$ is a nonnegative
combination of at most $d$ such circuits. A coefficient at least two
would give a forbidden $h$ by doubling that circuit. Summing the
coordinate bounds proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{gridresult}]
If $d=0$ the feasible point is unique. Otherwise set $R=2dC-1$.
Start at spacing $2^{\lceil\log(1+\norm{u-\ell}_\infty)\rceil}$, where
$x^0$ is the only point. Halve the spacing until it is one.
Given the preceding optimum $z$, at the new spacing $\lambda$ make
\[
 \min\{R,\lfloor(u_j-z_j)/\lambda\rfloor\},\qquad
 \min\{R,\lfloor(z_j-\ell_j)/\lambda\rfloor\}
\]
positive and negative copies of column $j$, respectively. Give copy
$t$ of sign $\sigma$ the cost
$f_j(z_j+\sigma t\lambda)-f_j(z_j+\sigma(t-1)\lambda)$.
Two evaluations of $F$ differing only at $j$ give this difference.
Clear the denominators within this call by their product. Its bit
length is at most the sum of their bit lengths.

Minimize the total copy cost subject to zero column sum. For selected
counts $p_j,q_j$ decode $x=z+\lambda(p-q)$. The copy limits put $x$
in the box and the equations put it in $X_\lambda$. For fixed counts,
prefixes in each sign are cheapest. In one coordinate, suppressing
indices and writing $v=z_j$, their combined cost satisfies
\[
 f(v+p\lambda)+f(v-q\lambda)-2f(v)
 \ \ge\ f(v+(p-q)\lambda)-f(v).
\]
This follows from the same interval comparison as in
Lemma~\ref{gridprox}. Conversely the nearest fine optimum $y$ uses
at most $R$ copies per coordinate by that lemma. Its one-sign prefixes
have exact cost $F(y)-F(z)$. Thus for the optimum copy cost $c^*$
in original units,
\[
 F(y)-F(z)\le F(x)-F(z)\le c^*\le F(y)-F(z).
\]
This proves optimality after every halving. The copy count and rational
arithmetic bounds prove the bit estimate. If no starting point is given,
first run this procedure on the signed unit slacks of Section~\ref{binary},
using the enlarged box and nullity. A zero slack optimum supplies $x^0$.
\end{proof}

\paragraph{Example.}
Minimize $(x-3)^2$ for integers $0\le x\le8$ starting at zero.
At spacing four the first two copies cost $-8$ and $24$. At spacing
two the move from four to two ties with staying at four. Either choice
leads to three on the last grid.
\begin{figure}[ht]
\centering
\setlength{\unitlength}{1mm}
\begin{picture}(112,32)
\multiput(26,5)(10,0){9}{\line(0,1){1}}
\multiput(26,13)(20,0){5}{\circle*{1.4}}
\multiput(26,21)(40,0){3}{\circle*{1.4}}
\multiput(26,5)(10,0){9}{\circle*{1.4}}
\put(66,21){\circle{4}}\put(66,13){\circle{4}}\put(56,5){\circle{4}}
\put(0,21){\makebox(21,0)[l]{$\lambda=4$}}
\put(0,13){\makebox(21,0)[l]{$\lambda=2$}}
\put(0,5){\makebox(21,0)[l]{$\lambda=1$}}
\put(26,28){\makebox(0,0){0}}\put(46,28){\makebox(0,0){2}}
\put(56,28){\makebox(0,0){3}}\put(66,28){\makebox(0,0){4}}
\put(86,28){\makebox(0,0){6}}\put(106,28){\makebox(0,0){8}}
\end{picture}
\caption{Dots are grid points. Circles show one sequence of optima,
keeping four when the two choices tie.}
\end{figure}

\begin{proposition}[A circuit bound with individual caps]\label{capcir}
Use the row caps of Section~\ref{rsseparate}. Put $L=(r+1)(s+1)$.
A valid bound for both phases is
\[
 C=\left\lceil 2^{A+(r+1)B_{\rm loc}}
 L^{r/2}(s+1)^{s(r+1)/2}\right\rceil .
\]
Consequently Theorems~\ref{rsmain} and~\ref{rssepthm} extend to the
rational oracle model above with the same asymptotic bounds.
\end{proposition}
\begin{proof}
Restrict to a circuit support. In each active brick let $t_i'$ be its
number of support columns and $q_i$ their local nullity. Each $q_i$
is positive. The linking equations leave dimension one, so
$\sum_i q_i\le r+1$. Thus $t_i'\le s+q_i$ and $\sum_i t_i'\le L$.
Choose independent rows on the support of rank $\sum_i t_i'-1$.
Their signed maximal minors give a kernel vector. Division by its
common divisor only decreases the entries. For a singleton support
the empty minor equals one.

Hadamard's inequality bounds the linking contribution by
$2^A L^{r/2}$ and each active local contribution by
$2^{B_{\rm loc}}(t_i')^{s/2}$. Pad the list of $q_i$ with zeros to
length $r+1$. The arithmetic mean of $s+q_i$ is at most $s+1$,
so the product of active $t_i'$ is at most $(s+1)^{r+1}$.
Unit slack columns satisfy the same caps. Finally
\[
 \log C=O(A+rB_{\rm loc}+r\log(2+r)+rs\log(2+s)).
\]
This is $O(E)$ in~\eqref{rssepbound}. For uniform caps it is
$O(rs\log V)$, and for $s\ge r$ it is also
$O(rs(\log(2+s)+\log(2+\Delta)))$. Hence the factor $C^{O(1)}$
from the size of the binary calls is absorbed in each claimed bound.
We use the final binary solver whose input polynomial has absolute
degree. This argument makes no assertion about preserving $L_f$ in
the intermediate bound of Theorem~\ref{main}.
\end{proof}

\subsection{One binary call after a continuous relaxation}\label{continuous}
The grid reduction uses only integer arguments and does not require
solving a continuous relaxation. We now give an alternative that
uses a single call, even if a feasible integer point is unknown.
The proximity argument follows the approach of~\cite{HS,HKW}.
Use the notation $M,N,d,C$ of Theorem~\ref{gridresult}.

\begin{proposition}\label{onecall}
With exact rational value access on the box, polynomial preprocessing
and at most one binary linear optimization on at most $2NdC$ columns
suffice, apart from the time to write that call and compute its costs,
which is $\poly(I,C)$. The row counts and entry caps are unchanged.
For feasibility the call has zero costs. For a linear objective the
copies inherit the original costs.
\end{proposition}
\begin{proof}
Interpolate each summand linearly between consecutive integers.
The resulting function $\bar F$ is convex. Minimize it on the real
box subject to $Mx=b$. For linear objectives this is ordinary linear
programming. For the oracle model subtract the value at the lower
endpoint from each summand. A difference of two evaluations of the
whole objective yields each needed normalized value. For each
nonsingleton coordinate the epigraph is the intersection of the upper
half-planes of its extended linear pieces, since their slopes are
nondecreasing. At a query inside the box it suffices to check a piece
containing the coordinate. Fix singleton coordinates directly.
All defining inequalities have polynomial bit length. To bound the
epigraph variables use the polynomial bound on oracle output lengths
and the fact that interpolation stays between endpoint values on each
unit interval. Rational separation and optimization~\cite{GLS} thus
give an exact optimum $z$ in polynomial time or certify infeasibility.

If an integer optimum exists, choose one, $y$, of minimum one-norm
distance to $z$. For $d>0$ write $y-z$ as a nonnegative combination
of at most $d$ conformal primitive circuits, as in
Lemma~\ref{gridprox}. If a multiplier is at least one, its circuit
$g$ gives a real feasible $z+g$ and an integer feasible $y-g$.
Their coordinates lie between those of $z,y$ and have the same
coordinatewise sums. Consequently
\[
  \bar F(z+g)+F(y-g)\le\bar F(z)+F(y).
\]
Optimality on the two domains forces equality in both comparisons.
This contradicts the choice of $y$. Thus $\|y-z\|_\infty<dC$.
If $d=0$ test the unique point for integrality directly.

Intersect the box with $[z-dC\mathbf 1,z+dC\mathbf 1]$ and round
the endpoints inward. Reject an empty interval. Denote the new lower
and upper vectors by $l',u'$. Replace coordinate $j$ by $l'_j$ plus
a sum of $u'_j-l'_j\le2dC$ bits with its original column, and change
the right-hand side to $b-Ml'$. The $t$th copy has cost
$f_j(l'_j+t)-f_j(l'_j+t-1)$. For a fixed number of copies a prefix
is cheapest and telescopes to the true cost difference. Thus the
binary optimum gives the original optimum after adding the constant
$F(l')$, and infeasibility transfers in both directions. Clearing
denominators as in Theorem~\ref{gridresult} completes the proof.
\end{proof}

The logarithm of the expansion factor is bounded in
Proposition~\ref{capcir}. Accordingly this conversion can reduce the
number of binary calls without improving the exponents in
Theorem~\ref{rsmain}. It also explains why a faster binary linear
solver would immediately improve the convex algorithm, subject to
the cost of this expansion.

\subsection{A separate algorithm for feasibility and small linear costs}
\label{boolsec}
For a specific comparison of coefficient powers, we now give a
second algorithm independent of the price search. It uses
$G=(2s\Delta+1)^s$, $H=G(2r\Delta G+1)^r$ from Section~\ref{binary}.
Put $R=\Delta H$ and fix $0<\eta\le1$.

\begin{proposition}[Boolean convolution]\label{boolprop}
Feasibility, including construction of a point, takes at most
\[
 (4R+1)^r\,2^{O_\eta((r+s)\log^2(2+r+s))}
          \Delta^{(1+\eta)(r+s)}\poly(I)
\]
bit operations. Integer linear optimization with costs $c$ takes
at most this bound multiplied by $1+H\|c\|_\infty$.
\end{proposition}
\begin{proof}
First find an integer point in each local box satisfying its local
equations by~\cite[Theorem~1]{JS}. Reject if a brick is infeasible.
Write $x$ for their concatenation and $\rho=b_0-\sum_i A_ix_i$.
Add a single brick of linking slacks $z$ with identity linking matrix,
zero local columns, $-|\rho|\le z\le|\rho|$ and initial value $\rho$.
Minimize $\|z\|_1$ subject to the augmented equations. This is a
separable convex problem with optimum zero precisely when the original
system is feasible. All absolute values in the box are coordinatewise.

At a current feasible point of the enlarged system and a positive
power of two $\lambda$, consider scaled moves $x_i+\lambda h_i$.
Use the box
\[
 l_i'=\max\{-H\mathbf 1,\lceil(\ell_i-x_i)/\lambda\rceil\},
 \qquad
 u_i'=\min\{ H\mathbf 1,\lfloor(u_i-x_i)/\lambda\rfloor\}.
\]
In the cube $Q=[-R,R]^r\cap\Z^r$ mark the set
\[
 S_i=\{v\in Q:\ B_ih_i=0,\ A_i h_i=v,\ l_i'\le h_i\le u_i'
                       \text{ for some integral }h_i\}.
\]
Each test has $r+s$ rows and entry bound $\Delta$.
Starting with $T_0=\{0\}$, compute $T_i=(T_{i-1}+S_i)\cap Q$.
For $v\in T_n$ check the slack box at $z-\lambda v$ and take a
minimum one-norm choice. Backtrack by finding a summand in $S_i$
whose subtraction gives a stored predecessor. Repeat the local
queries to recover the changes.

Every conformal comparison step of length at most $H$ before scaling
has each brick image and each partial sum in $Q$, by the triangle
inequality. Its slack move is forced by its final sum. Conversely
every retained decomposition gives an admissible move, even if it is
longer. The best move over the scales therefore attains at least
the comparison gain in Section~\ref{binary}, with no rounding loss.
The geometric decrease of the gap proved there gives polynomially
many iterations. Use all powers of two up to the largest width of
the enlarged box, treating a singleton box directly.

For the linear phase remove the slacks and start with the feasible
point just obtained. For each attainable $v$ minimize $c_i^\top h_i$
in the local query. Append this minimum as one more coordinate of
the marked vector. Its unscaled units suffice, since all moves in
this trial have the same $\lambda$. The absolute cost of every
partial combination is at most $J=NH\|c\|_\infty$, because each
coordinate changes by at most $H$ units. Use $Q\times[-J,J]$
with integral coordinates and select the smallest cost at final
linking sum zero. Replacing a comparison move in one brick by a
cheaper one at the same image preserves all partial linking sums.
Thus the same improvement proof applies.

For clarity, the Boolean sum of two marked arrays can be computed
by one integer multiplication. Shift each coordinate of radius $a$
by $a$ and use radix $4a+1$ for that coordinate in the mixed-radix
index. There is no carry between coordinates upon adding two indices.
Encode an array by $\sum_j u_j 2^{bj}$ with $u_j\in\{0,1\}$ and
$2^b$ larger than the number of array positions. No coefficient
of the product can reach $2^b$, because the first summand determines
the second. Decode nonzero digits with the doubled shift, retaining
only the desired box. Fast multiplication~\cite{mult} costs the
product of the radices times a polynomial in the input length, since
all index lengths are polynomial. The additional radix $4J+1$ in the
linear phase contributes at most $(1+H\|c\|_\infty)\poly(I)$.
The local queries have the cost in~\cite[Theorem~1]{JS}, giving the
claimed estimates.
\end{proof}

\paragraph{When the specialized bound helps.}
Suppressing row-only and polynomial input factors, the powers of
$\Delta$ in Proposition~\ref{boolprop} are
\[
\begin{array}{ll}
\text{feasibility}&r(r+1)(s+1)+(1+\eta)(r+s),\\
\text{linear with }\|c\|_\infty\le\Delta
 &(r+1)^2(s+1)+(1+\eta)(r+s).
\end{array}
\]
Indeed $H$ has coefficient power $rs+r+s$ and $R$ has power
$(r+1)(s+1)$. For $r=1$ the feasibility power is
$(3+\eta)(s+1)$, below $4(s+1)$ in~\cite[Theorem~2]{JS} for
$\eta<1$. For $r\ge2$ and $\eta=1/2$ the linear power is below
$2r(r+1)(s+1)$, since $(r^2-1)(s+1)>\tfrac32(r+s)$.
For example at $r=2$ these powers are $9(s+1)+\tfrac32(s+2)$
and $12(s+1)$. At balance both convolution bounds remain cubic.
Arbitrary binary costs can make the extra radix exponential in their
bit length. We use Theorem~\ref{rsmain} for such costs.

\section{Extensions beyond separable objectives}\label{extensions}
\running{Extensions}
\begin{theorem}[Convex functions of linear forms]\label{forms}
In addition to the objective in~\eqref{input}, allow a sum of univariate
convex functions of $p$ global integer forms $\sum_i D_i x_i$ and at
most $q$ local integer forms $E_i x_i$ per brick. Each form may have
an interval restriction. The bounds of Theorem~\ref{rsmain} apply with
$r'=r+p$, $s'=s+q$, and the largest absolute entry of the enlarged
matrices, at least one. Theorem~\ref{rssepthm} charges each new row
only its own cap. If an existing row already specifies the form by an
interval, evaluating its cost requires no additional row.
\end{theorem}
\begin{proof}
For each local value introduce an integer coordinate $y_i$ in its
brick and write $E_i x_i-y_i=0$. Put the global values $z$ in a single
new brick with zero local matrix and impose $\sum_i D_i x_i-z=0$.
Bound every value by minimizing and maximizing its linear form over
the box, choosing the appropriate endpoint in each coordinate. Intersect
with the prescribed interval and reject empty intersections. These
operations have polynomial bit cost. Each original point determines
exactly one extension, with the same objective. An existing interval
row is simply replaced by its value equation. The resulting objective
is separable, so Proposition~\ref{capcir} applies.
\end{proof}

\begin{figure}[ht]
\centering
$\displaystyle
\begin{array}{c|ccc|c}
 & (x_1,y_1)&(x_2,y_2)&(x_3,y_3)&z\\ \hline
 \text{linking}&(A_1,0)&(A_2,0)&(A_3,0)&0\\
 \text{global values}&(D_1,0)&(D_2,0)&(D_3,0)&-I_p\\ \hline
 \text{brick 1}&\begin{pmatrix} B_1&0\\E_1&-I_q\end{pmatrix}&0&0&0\\
 \text{brick 2}&0&\begin{pmatrix} B_2&0\\E_2&-I_q\end{pmatrix}&0&0\\
 \text{brick 3}&0&0&\begin{pmatrix} B_3&0\\E_3&-I_q\end{pmatrix}&0
\end{array}$ 
\caption{The enlarged matrix for three bricks. Each local value stays
in its own brick. The global values share the last brick.}
\end{figure}

\paragraph{Example of coupled costs.}
Two plants produce integer quantities $x_1,x_2\in[0,6]$. Minimize
$x_1^2+x_2^2+3(x_1+x_2-8)^2$. For total $t$ the least production cost
is $\lceil t^2/2\rceil$, attained by splitting as evenly as possible.
The totals six, seven and eight cost $30,28,32$, respectively.
Convexity proves that $(3,4)$ and $(4,3)$ are optimal. One global row
suffices for the cross term. In general a sum of squares of explicitly
given integer forms needs one row per form regardless of the number
of nonzero pairwise products.

\begin{corollary}[Continuous recourse with one scalar parameter per problem]\label{introrec}
For any of the values $t$ in Theorem~\ref{forms}, allow an independent
continuous minimization
\[
       \phi(t)=\min\{c^\top v: Pv\le h+gt,\quad l\le v\le u\}
\]
with explicit rational data and finite bounds. Any number of these
problems may use the same value. Their dimensions and coefficient
lengths enter only the polynomial factor.
\end{corollary}
\begin{proof}
Two linear programs give the endpoints of the feasible projection on
the real $t$ line, intersected with its box range. Convexity and
compactness give a closed interval unless the projection is empty.
Round the endpoints inward and intersect all restrictions on the same
value. Mixing optimal solutions proves convexity of $\phi$ on that
interval. Its restriction to integers therefore has nondecreasing
differences. Linear programming gives exact rational values of polynomial
bit length and recovers the continuous variables at the final point.
Sum the costs sharing a value before applying Theorem~\ref{forms}.
Independence is essential here. A joint recourse problem with several
parameters need not have a separable value function.
\end{proof}

\begin{corollary}[Fractional objectives]\label{frac}
Suppose the numerator $F$ and denominator $G$ are integer valued on
the feasible set, $F\ge0$, $G\ge1$, and both $F$ and $-G$ have the form
of Theorem~\ref{forms}. With known bounds $F,G\le 2^b$ there, minimizing
$F/G$ uses the union of the forms and only $O(1+b)$ optimization calls.
\end{corollary}
\begin{proof}
Test feasibility first. For a nonnegative rational $\alpha$, minimize
$F-\alpha G$. This objective is convex in each lifted coordinate.
A nonpositive minimum gives a witness of ratio at most $\alpha$.
Bisect $[0,2^b]$ and retain a witness for its upper endpoint, initially
any feasible point. After $3b+1$ bisections its width is less than
$2^{-2b}$. Two distinct feasible ratios differ by at least $2^{-2b}$
by cross multiplication. The retained witness is optimal. Every trial
has polynomial bit length in $b$.
\end{proof}

\paragraph{Size of the improvement.}
When $r=s=k$, $p,q=O(k)$ and the integer entries are polynomial in $k$,
the enlarged problem costs $2^{O(k^2\log^2 k/\log\log k)}\poly(I)$
for polynomial $b$. Applying~\cite[Theorem~2]{JS} to the same formulation
gives $2^{O(k^3\log k)}\poly(I)$ for integer costs. With rational costs
the grid reduction adds at most $2^{O(k^2\log k)}\poly(I)$ as a factor
to either binary solver. This comparison concerns these two algorithms
on the same formulation. It does not claim optimality among algorithms
specialized to a particular application.

\parttitle{Lower bounds and comparison}
\section{Conditional lower bounds}\label{rslower}
\running{Conditional lower bounds}
The reductions in this section are independent of the optimization algorithm. We first use uniform bounds within each of the two families of rows. We then allow a different bound on every row. In this section $n$ denotes the size of the Set Cover universe. The number of bricks in a constructed instance may differ from $n$.

\subsection{Separate bounds on linking and local coefficients}
Let $a$ bound the absolute linking entries and $b$ the absolute local entries, both positive integers. Put
\begin{equation}\label{rslambda}
       \mathcal L=r\left(\tfrac12\log r+
                \log a+s\log b+\tfrac12s\log s\right).
\end{equation}
\paragraph{Hypothesis.} We use the deterministic version of the logarithmic Set Cover conjecture of Krauthgamer and Trabelsi~\cite[Conjecture~1.2]{KT}. There is no fixed $\gamma>0$ giving a $2^{(1-\gamma)n}\poly(\text{input length})$ algorithm for every fixed width coefficient $C$ on an $n$-element universe with set sizes at most $C\log n$. The saving must be independent of $C$. Duplicate sets can be removed. The quantifiers matter. A bound for each fixed maximum set size alone does not give a common saving for set sizes up to $C\log n$.

\begin{theorem}[Four parameters]\label{rslb}
Let $(r,s,a,b)$ range along an efficiently enumerable sequence with $\mathcal L\to\infty$ and consecutive values of $\mathcal L$ in ratio $1+o(1)$. For clarity, assume that finding the first term with $\mathcal L\ge t$ takes polynomial time in $t$ for integer $t$. Under the stated hypothesis no deterministic feasibility algorithm on this sequence has time
\[
                        2^{(1-\varepsilon)\mathcal L}\poly(I)
\]
for a fixed $\varepsilon>0$. This holds even with common matrices of unrestricted width and zero local right-hand sides. Finite integer boxes suffice.
\end{theorem}
\begin{proof}
We detail the argument since the $r\log r$ term can dominate all other terms. Take an $n$-element instance with budget $t\le n$. Pass to the nonempty downward closure of the sets, in polynomial time for each fixed $C$. A cover within budget is now equivalent to a partition within budget, by giving each element to one of the chosen owners. Choose the first sequence term with $\mathcal L\ge\lceil(1+\eta)n\rceil$ for fixed rational $0<\eta<\varepsilon/4$, taking $\varepsilon<1$ without loss. Then $\mathcal L=(1+\eta+o(1))n$, and $r,s,\log(2a),\log(2b)=O(n)$.

\paragraph{Available digit size.}
For a positive integer $s$ write $\lfloor s/2\rfloor$ as a sum of distinct powers of two $h$. Put $P_s=\prod h^h$, $F=b^s P_s$, $M=aF$ and $D=\log a+s\log b+\tfrac12s\log s$. The empty product is one. Then $\log P_s=\tfrac12s\log s-O(s)$. Indeed for $2^k\le s<2^{k+1}$ the sum of $h\log(s/h)$ over the selected powers is bounded by $2^k\sum_{j\ge0}2^{-j}(j+1)=O(s)$, and $\sum h=\lfloor s/2\rfloor$. In $s$ local rows one can force output $Fx$ at input $x$. For each $h$ use the Sylvester sign matrix $H$ of order $h$, obtained from $(1)$ by iterating $H\mapsto\left(\begin{smallmatrix}H&H\\H&-H\end{smallmatrix}\right)$. It satisfies $H^\top H=hI$. Impose the $2h$ equations
\[
         w=bH(z_0,\ldots,z_{h-1})^\top,\qquad
         (z_1,\ldots,z_h)^\top=bH^\top w .
\]
They force $z_i=hb^2z_{i-1}$, and the argument also determines every auxiliary variable integrally. Concatenate the factors, appending one multiplication by $b$ if $s$ is odd. The output occurs only in the last equation. Absolute intermediate values are at most $F|x|$.

For a bit $x$ we can therefore realize \emph{any} vector of $r$ entries in $[0,M]\cap\Z$ times $x$. Write the entries as $q_iF+d_i$, with $0\le d_i<F$. Partition $[0,F)$ at the $d_i$ and replace the output by a sum of variables with upper bounds equal to the respective interval lengths and lower bounds zero. Every variable is forced to be its upper bound times $x$. Read the output intervals with coefficient $q_i+1$ before $d_i$ and $q_i$ after it, using only $a$ for the endpoint $M$. This needs at most $r+1$ output columns. For a signed integer input one can separately supply $M$ times a zero-one column by reading the unpartitioned output with coefficient $a$ in its nonzero positions.

\paragraph{When $D>(\log n)^2$.}
Here $\log M=(1-o(1))D$ and $\log r=o(D)$. Encode a portion $P$ of the downward closure as an item of size
\[
    A+|P|2^n+\operatorname{mask}(P),\qquad A=(n+1)^2 2^n,
\]
adding $t$ empty portions. The target is $tA+n2^n+2^n-1$. Any solution has at most $t$ items and the sum of their lower fields is less than $A$, hence it has exactly $t$. The size field gives at most $n$ element occurrences. The mask sum has its bottom $n$ bits all one and needs at least $n$ occurrences. Every binary carry would reduce the number of powers of two, so equality gives exactly a partition. Conversely pad a partition by empty portions.

The target has $n+O(\log n)$ bits, below $\log M^r$. Use $r$ radix-$M$ digits per item. One brick realizes all its digits on one bit by the interval construction. For each adjacent pair of digits add a brick with integral input $c$ between zero and the number of items, contributing $-Mc$ to the lower digit and $c$ to the upper. The linking right-hand side is the target digit vector. Addition supplies such carries for any solution, and the weighted sum of the equations recovers the subset sum equality.

\paragraph{When $D\le(\log n)^2$.}
Here $r=\Omega(n/\log^2 n)$. Round $a,b$ down separately to powers of two $a_0,b_0$ and use $M_0=a_0 b_0^s P_s$. We have $\log M_0=D-O(s)$ with $s=o(D+\log r)$. We give the block construction for the remaining term. Take the largest power $h=2^d\le n/(\log n)^{12}$. For rows indexed by $x\in\{0,1\}^d$, the vectors $m_S(x)=\prod_{i\in S}x_i$ form an integral basis by triangularity. Let $V$ consist of the all-ones vector and the odd-parity vectors on each nonempty subset $S$. The latter have expansion
\[
         \sum_{\emptyset\ne A\subseteq S}(-2)^{|A|-1}m_A .
\]
Subtracting the proper-subset columns in increasing degree shows that $M_0V\Z^h$ is diagonal in the monomial basis, with moduli $D_S=M_0 2^{\max(0,|S|-1)}$.

For $j=0,\ldots,b_S-1$, where $b_S=\log D_S$, construct an integer column $v_{S,j}$ in $[0,M_0]^h$ depending only on the bits of $S$, with top monomial coefficient $2^j$. On the $2^{|S|-1}$ patterns of positive sign in the alternating finite difference for this coefficient distribute $2^j$ units with capacity $M_0$ per pattern, and use zero on the others. For the empty set use the constant $2^j$. All other monomials have lower degree. There are
\[
                 B_h=\sum_S b_S=h(\log M_0+d/2-1)+1
\]
available positions.

For nonnegative integer multiplicities $c_{S,j}$ impose
\[
    \sum_{S,j}(c_{S,j}-1)v_{S,j}\in M_0 V\Z^h,\qquad
    \sum_{|S|=u,j} c_{S,j}=\sum_{|S|=u}b_S\quad(0\le u\le d).
\]
These tests force every multiplicity to be one. Work downwards by degree. Once higher terms cancel, the coefficient at $m_S$ gives $\sum_j c_{S,j}2^j\equiv 2^{b_S}-1\bmod 2^{b_S}$. This needs at least $b_S$ occurrences. The degree count forces equality separately at every $S$, so no carry can have occurred. Unused positions are taken as fixed ones on both sides, cancelling their contributions.

To ensure one column per selected set per block, color the elements with $g=2^{\lceil6\log\log n\rceil}$ colors. Enumerate a pairwise independent family using binary affine maps on $\lceil\log n\rceil$ bits with independent uniformly chosen rows and constant terms. Enumerating these matrices costs $2^{O(\log n\log\log n)}$, which is also sufficient. For a fixed witness partition the expected number of equal-color pairs in the same part is at most $Cn\log n/(2g)$. Enumerate the coloring and an exceptional set of at most $Cn\log n/g$ endpoints in $2^{o(n)}$ time. Give exceptional elements individual equations. Discard sets with two remaining elements of the same color. In at least one branch every witness part survives.

Split each color into blocks of size at most $B_h$. Assign each element to one position and let its multiplicity be its number of coverings. Each selectable portion now needs at most one column $v_{S,j}$ per block and one unit in its appropriate degree count, also its exceptional entries and a budget bit. All such vectors are realized by the interval construction. Use unit slack bits in the budget. The lattice membership is implemented by signed input bricks for $M_0 V$ with polynomial-bit bounds from Cramer's rule, since $V$ is nonsingular. The right-hand sides encode each occupied position once. There is no false partition in any branch.

Since $\log h=\log r+O(\log\log n)$, the row count is at most
\[
     (n/B_h+g)(h+d+1)+O_C(n/\log^5 n)+1
              \le (1+o(1))\,\frac{n}{D+\tfrac12\log r}<r .
\]
Pad unused rows by zero. In either construction concatenate the column groups of all bricks into common matrices, fixing all foreign groups in each brick to zero. This increases the input size only polynomially here. All local right-hand sides remain zero. Zero-fixed padding can attain the entry caps if necessary. The assumed solver gives $2^{((1-\varepsilon)(1+\eta)+o(1))n}$ times an input polynomial for each fixed $C$, a uniform saving in contradiction to the hypothesis.
\end{proof}

\begin{corollary}[Common width for a single growing bound]\label{rscommon}
For fixed positive $r,s$ no deterministic feasibility algorithm under the same hypothesis has running time $\Delta^{(1-\varepsilon)r(s+1)}\poly(I)$ even with common matrices of width $s+O(r)$, as the common cap $\Delta$ grows.
\end{corollary}
\begin{proof}
Use the first case above with $a=b=\Delta$ and $\Delta=2^z$ for increasing integers $z$. For large $\Delta$ put
\[
           q=\lfloor\Delta/(2r)\rfloor,\qquad
           q'=\lfloor q/(2r)\rfloor,\qquad M'=q'F .
\]
Use radix $M'$ in place of $M$. The loss in $\log M$ is only $O(\log(2r))$. In the common item multiplier provide two output wires for each row, with linking coefficients $q,1$ there, and one unused output wire of zero linking vector. For a required digit $d<M'$ the enabled upper bounds on these two wires are $\lfloor d/q\rfloor$ and $d\bmod q$. Their sum over all rows is at most
\[
            r(F/(2r)+q)\le F,
\]
because $F\ge\Delta$. Give the unused wire the remaining capacity. Saturation again forces all digits. The carry multiplier uses the same $s$ internal rows, with a choice of input wire to link to the next digit and output wire of coefficient $-q'$ in the previous one. Enable only the intended pair in a carry brick. One may concatenate the item and carry groups once, with shared matrices and total width $2s+O(r)$, or use one multiplier with all these input and output wires for width $s+O(r)$. For the latter, replace its single input by the sum of the enabled inputs and its single output by the sum of all outputs. In every brick exactly one input wire is enabled. All other wires are fixed to zero as appropriate. This gives the same exponent since $r,s$ are fixed.
\end{proof}

\begin{proposition}[A direct consequence for Subset Sum]\label{ssimplies}
Fix positive $r,s$ and $0<\varepsilon<1$. A deterministic feasibility algorithm in time
\[
  f(r,s)\Delta^{(1-\varepsilon)r(s+1)}\poly(I)
\]
for the common-matrix instances of Corollary~\ref{rscommon} gives a deterministic algorithm for Subset Sum on $N$ positive integers with positive target $T$ in time
\[
     O_{r,s}\bigl((T+1)^{1-\varepsilon}
                              \poly(N,\log(2+T))\bigr)
\]
after removing inputs larger than $T$. The implication also holds with an additive input polynomial in the assumed bound.
\end{proposition}
\begin{proof}
Set $z=\lceil(T+1)^{1/(r(s+1))}\rceil$ and choose $\Delta=8r^2z$. In the common-width construction, $q'=2z$ and $F\ge\Delta^s$, so $(M')^r>T$. Use the digits of the input numbers and of $T$ directly, without the Set Cover encoding. The $N$ item bricks and $r-1$ carry bricks have common matrices, with each carry bounded by $N$. The item intervals and multiplier variables have polynomial bit length in $N$ and $\log(2+T)$ for fixed $r,s$. Summing the digit equations with their radix weights proves the forward implication from feasibility, and ordinary addition supplies the reverse implication. Since $\Delta=O_r((T+1)^{1/(r(s+1))})$, substitution proves the time bound.
\end{proof}
This consequence uses no hardness hypothesis. It isolates the power of the common coefficient bound when the row counts are fixed.

\subsection{The information terms for individual rows}\label{rsrowlb}
Under the same hypothesis and sequence conditions as Theorem~\ref{rslb}, the excluded time for individual row caps is $2^{(1-\varepsilon)\mathcal L_{\rm row}}\poly(I)$ with
\begin{equation}\label{rsrowinfo}
     \mathcal L_{\rm row}
         =\tfrac12 r\log r+A+r B_{\rm loc}+\tfrac12rs\log s .
\end{equation}
Here apply the sequence conditions to this expression, requiring the full lists of row caps to be produced. We prove the assertion to account in particular for a mixture of very large and very small rows.

\paragraph{Grouping local multipliers.}
Round each $b_i$ down to a power of two and group equal rounded values. For a group of size $s_j$ with value $2^j$ use its own multiplier $2^{js_j}P_{s_j}$. Concatenate the groups, obtaining a power of two $F_*$. Put $D_*=B_{\rm loc}+\frac12s\log s$. The loss in $\log F_*$ relative to $D_*$ is at most
\[
           O(s)+\tfrac12\sum_{j:s_j>0}s_j\log(s/s_j)
                   = O\big(s(1+\log(1+B_{\rm loc}/s))\big).
\]
For the last estimate use the probability vector $p_j=s_j/s$ with mean $\mu\le B_{\rm loc}/s$. Comparing with the geometric distribution of that mean gives entropy at most $\log(1+\mu)+\mu\log(1+1/\mu)$, with zero entropy at mean zero. This inequality follows from concavity of the logarithm applied to the ratios of the geometric probabilities to $p_j$. The loss is $o(D_*+\log r + A/r)$ whenever $\mathcal L_{\rm row}\to\infty$. Indeed if $B_{\rm loc}/s$ grows, its logarithm is lower order, if it is bounded with $s$ growing use $\log s$, and if both are bounded the denominator diverges. Rounding each $a_j$ down as well, we can thus use a separate power-of-two capacity
\[
                         M_j=2^{\lfloor\log a_j\rfloor}F_*
\]
for each linking row at total information loss $o(\mathcal L_{\rm row})$. The common interval construction still realizes a prescribed vector with entries between zero and these respective capacities. A carry out of row $j$ has linking output coefficient $-2^{\lfloor\log a_j\rfloor}$ and coefficient one on the input in the next row.

\paragraph{When ordinary digits suffice.}
Choose the tuple at $(1+\eta)n$ as in Theorem~\ref{rslb}. If $D_*+A/r>(\log n)^2$, then $\sum_j\log M_j=(1+\eta+o(1))n$. Apply the same Subset Sum reduction with the successive radices $M_j$, skipping radix one. Multiplying the equations by the successive prefix products proves equivalence. There are enough digits, and all numbers have polynomial bit length.

\paragraph{Separating very large linking rows.}
If $r<n/(\log n)^{3/2}$ then $r\log r=o(n)$ and the same ordinary digit construction on all rows works. In what follows assume $r\ge n/(\log n)^{3/2}$. Separate out the rows with $\log M_j>(\log n)^2$. Write $H$ for their number and $L$ for their total bit capacity. We have $H\le O(n/\log^2 n)$, hence $H=o(r)$ and their lost contribution $\frac12 H\log r$ is $o(n)$. Use them to check a first group of
\[
           n_1=\min\{n,\max(0,L-\lceil 3\log(2n)\rceil)\}
\]
elements. If $n_1>0$, encode for each selectable portion its intersection $P$ with that group by $|P|2^{n_1}+\operatorname{mask}(P)$ and use target $n_1 2^{n_1}+2^{n_1}-1$. The occurrence argument again forces an exact partition on these elements. This test needs no count of selected sets because the budget is imposed separately. Use the mixed radices on the separated rows with carries. If $n_1=0$ leave these rows unused. The budget can always use one of the other rows. If $n_1=n$ this completes the encoding.

\paragraph{Allocating the other rows.}
On these other rows we describe a block with unequal $M_j$. Use the same powers $h=2^d$ and the same colors as in Theorem~\ref{rslb} on the remaining $n-n_1$ elements. Each block contains $h$ main rows and $d+2$ count rows. With $V$ the zero-one parity matrix of that theorem, impose membership in
\[
                        \operatorname{diag}(M_j)\,V\Z^h.
\]
There are two families of available element positions.
\begin{itemize}
\item In coordinate $j$ use columns $2^q e_j$ for $0\le q<\log M_j$, where $e_j$ is a unit vector. Use one count row for the whole family in this block.
\item Use the parity construction of Theorem~\ref{rslb} at multiplier one, multiplying every resulting vector by $\operatorname{diag}(M_j)$. Use one count row per degree.
\end{itemize}
Rows of the membership test are now indexed by the chosen coordinates of the block. First reduce coordinate $j$ modulo $M_j$. The first family must supply at least $\log M_j$ occurrences. Its count forces equality separately in all coordinates and rules out any carry. Subtract the now correct first family and divide the rows by $M_j$. The second family is forced by the parity argument at multiplier one. Conversely multiplicity one satisfies all tests. The signed input bricks implementing the membership columns can read each output with its own linking coefficient $2^{\lfloor\log a_j\rfloor}$. This works for every column of $V$ simultaneously using one brick per column.

It remains to check capacity when the blocks have different sizes. Taking all available rows other than the separated ones, reserve one budget row and $O_C(n/\log^5 n)$ rows for exceptional elements. Form as many groups of $h+d+2$ rows as possible. Each block has capacity
\[
                    \sum_{j\ {\rm main}}\log M_j+h(d/2-1)+1 .
\]
Since every remaining row has $\log M_j\le(\log n)^2$, discarding the incomplete group, the special rows and the count rows loses $o(n)$ bits. In this calculation there are $O((r/h)(d+2))$ count rows. The difference between $\log r$ and $d$ is $O(\log\log n)$, costing $o(n)$ since $r\log r=O(n)$ and $\log r=\Theta(\log n)$. Thus the total capacity is at least $\mathcal L_{\rm row}-L-o(n)$. For $n_1<n$ this exceeds $n-n_1$ by a linear amount. Allocate successive whole blocks to each color, discarding the unused tail of the last block of that color. The additional waste is at most $O(g h(\log n)^2)=o(n)$. Exceptional elements and the budget use their reserved rows.

Finally use the same bit for a selected portion in both groups. Each bit can supply its entire vector across all the rows by the interval construction already proved. The remaining auxiliary columns are from separate carry and membership bricks. The same enumeration and polynomial size bounds prove the claim for~\eqref{rsrowinfo}. In particular the comparison with~\eqref{rssepbound} covers arbitrarily uneven distributions of coefficient sizes along the specified sequences.

\subsection{Allowing arbitrary set sizes}\label{fewsets}
\begin{proposition}\label{fewsetprop}
The exclusions of Theorem~\ref{rslb} and Section~\ref{rsrowlb} also
follow if one assumes that no deterministic fixed saving in the
universe size is possible for Set Cover with at most
$2^{\lceil\log(2n)\rceil^3}$ distinct sets of unrestricted size.
\end{proposition}
\begin{proof}
The logarithmic-width hypothesis implies this assumption since
there are at most $2^{O_C(\log^2 n)}$ distinct sets of size at most
$C\log n$. We prove the exclusion using only the new assumption.
Put $\ell=\lceil\log(2n)\rceil$ and $w=\ell^4$.
Enumerate up to $\lfloor n/w\rfloor$ sets, remove their union and
deduct their number from the budget. Discard sets with more than
$w$ uncovered elements. For a fixed cover one branch preserves it
by repeatedly taking a member with more than $w$ new elements.
Conversely adding the guessed sets extends any residual solution.
Restore the original universe size with mandatory singleton sets
on the removed elements and increase the budget by their number.
The enumeration costs $2^{O((1+n/w)\ell^3)}=2^{o(n)}$ and the
downward closure adds a factor at most $2^w$.

Use the same construction with $g=2^{\lceil9\log\ell\rceil}$
colors and the original block height $h$. In a witness partition
the expected number of endpoints of colliding pairs is at most
$nw/g\le n/\ell^5$. Enumerating exceptional subsets of that size
costs $2^{o(n)}$. The capacity lost at color boundaries is at most
$O(gh\ell^2)=O(n/\ell)$. Exceptional rows lose $O(n/\ell^3)$
bits. All other capacity estimates are unchanged, including those
for separated large rows. The constructed length and the number
of branches are $2^{o(n)}$, so any fixed polynomial in the length
still costs $2^{o(n)}$. The same choice of $\eta$ gives a fixed saving.
\end{proof}

\section{Lower bounds independent of Set Cover}\label{cnfbound}
\running{Alternative hypotheses}
The next reduction starts from satisfiability and uses no Set Cover
assumption. The distinction between fixed and arbitrary clause widths
is important for the quantifiers in the hypothesis.
Consider feasibility of $\sum_i A_ix_i=b_0$, $B_ix_i=b_i$, $\ell_i\le x_i\le u_i$, with integer variables, $r$ linking rows, at most $s$ local rows per brick, and finite binary bounds. Let $a,b\ge1$ be integer entry caps on the linking and local blocks, respectively. All logarithms are binary. Write
\[
  D=r\bigl(\log a+s\log b+\tfrac12s\log s\bigr),\qquad
  \Lambda=D+\tfrac12 r\log r.
\]
At a common cap $a=b=\Delta$ we have $D=r(s+1)\log\Delta+\tfrac12rs\log s$. The input length is $I$. Throughout, algorithms and hypotheses are deterministic.

\begin{theorem}[Balanced case]\label{balanced}
Assume that for each fixed $\gamma>0$ there is a constant $A$ for which CNF satisfiability on $n$ variables with at most $n^A$ clauses of arbitrary width has no $2^{(1-\gamma)n}n^{O(1)}$ algorithm. For every fixed $\varepsilon>0$, feasibility with $r=s=k$, entries in $\{-1,0,1\}$, common matrices and width $O(k)$ has no algorithm in time
\[
                   2^{(1/2-\varepsilon)k^2\log k}\poly(I).
\]
The same conclusion holds for minimizing a separable strictly convex quadratic on instances supplied with a feasible point.
\end{theorem}

The hypothesis in Theorem~\ref{balanced} is a deterministic consequence of Li's randomized strong exponential time hypothesis for CNF formulas with polynomially many clauses \cite[Hypothesis 2.9]{Li}. There is no constant upper bound on the clause width. The proof also works under the weaker assumption that there is no fixed saving on the class with at most $2^{n/\lceil\log(2n)\rceil^2}$ clauses. A fixed saving means a running time $2^{(1-\gamma)n}$ times a polynomial in the explicit input length, for some constant $\gamma>0$.

\subsection{From arbitrary clause widths to one integer target}
\begin{lemma}\label{sat}
For $m$ clauses on $n$ variables with $\log(m+n)=o(n/\log n)$, satisfiability reduces deterministically in $2^{o(n)}$ total time to the disjunction of $2^{o(n)}$ Subset Sum instances on positive integers. Each has $2^{o(n)}$ items and target at most $2^{n+o(n)}$.
\end{lemma}
\begin{proof}

\par\smallskip\noindent\textbf{Reducing the width.}
Set $\ell=\lceil\log(2n)\rceil$, $v=\lceil\log(m+n+2)\rceil$ and, for sufficiently large $n$, put
\[
  g=\left\lfloor(n/(\ell v))^{1/4}\right\rfloor,\quad
  h=\lceil n/g\rceil,\quad w=gv,\quad f=g\ell .
\]
Then $g\to\infty$, $gh=n+O(g)$ and $wf\le n/g^2=o(h)$. As usual, clauses are sets of literals. Remove tautologies. In a clause of width greater than $w$, either at least one of the first $w$ literals is true, in which case shorten the clause to those literals, or all are false, in which case assign their variables and simplify the formula. Choose clauses in a fixed order. The first outcome occurs at most $m$ times on a path, the second at most $n/w$ times. The positions of the latter outcomes and the path length give at most
\[
    (m+n+1)^{1+\lfloor n/w\rfloor}=2^{O(v+n/g)}=2^{o(n)}
\]
leaves. Reject contradictions and use dummy variables to keep the length $n$ at each surviving leaf. It remains to handle one leaf.

\par\smallskip\noindent\textbf{Assignment choices.}
Partition the bits into $g$ words of at most $h$ bits. Split each word into pieces of at most $f$ bits. Allocate a different prime of size $n^{O(1)}$ to each piece, using a sieve. For a piece of $b'$ bits with prime $p$, choose the smallest power $Q$ of $p$ at least $2^{b'}$. The code of the piece is its integer in $[0,2^{b'})$. By the Chinese remainder theorem every word assignment has a unique representative $t_j$ in $[0,\prod Q)$ giving these codes modulo the piece moduli of word $j$. Enumerate the assignments of this word and list their representatives in a set $S_j$. The list has at most $2^h$ entries. Each representative has at most
\[
          h+O((1+h/f)\log n)=h+o(h)
\]
bits, since $Q<2^{b'}p$. Padding and any unused words can be fixed to zero.

\par\smallskip\noindent\textbf{Reading a clause.}
Take the product $Q_C$ of the distinct moduli of the pieces touched by clause $C$. Its bit length is $O(w(f+\log n))=o(h)$. For every word $j$, let $a_{Cj}$ be a representative modulo $Q_C$ that is one on its touched moduli and zero on all other touched moduli. Then $\sum_j a_{Cj}t_j$ recovers each touched code by taking its residue. A function of this one integer can test the entire clause. Give it penalty one if the test fails and zero otherwise. Invalid codes can be given penalty one. In particular every satisfying assignment passes every such test.

\par\smallskip\noindent\textbf{Orthogonal columns.}
For each clause coefficient vector take its coordinatewise products with the rows of the first $g$ columns of a Sylvester sign matrix of order $2^{\lceil\log g\rceil}$. Its first row is all ones and its columns are orthogonal. Keep the penalty only on the first row. Stack the resulting rows and append the $g$ unit rows with zero penalty. Write $U$ for this integer matrix and $p_\alpha$ for the penalty on row $\alpha$. Thus
\[
           U^{\mathsf T}U=\operatorname{diag}(D_1,\ldots,D_g),
             \qquad D_j\ge1.
\]
There are at most $q=2gm+g$ rows, and $\log q=o(h)$. All entries of $U$ and all $D_j$ have $o(h)$ bits. Sign changes need no additional assignment tests.

\par\smallskip\noindent\textbf{Binary variables.}
Put $X=\max(\{1\}\cup\bigcup_j S_j)$. Use a selector bit $x_{ja}$ for each $a\in S_j$. For row $\alpha$ put $L_\alpha=X\sum_j|U_{\alpha j}|$ and introduce $2L_\alpha$ bits $y_{\alpha l}$. Define
\[
  u_\alpha=-L_\alpha+\sum_{l=1}^{2L_\alpha}y_{\alpha l},\quad
  Y=\max_j\sum_\alpha |U_{\alpha j}|L_\alpha,\quad
  B=4(1+Y+X\max_jD_j).
\]
In particular $| (U^{\mathsf T}u)_j|\le Y$ for \emph{all} bit selections. The intended value $u=Ut$ always fits the intervals. We have $L_\alpha,B\le 2^{h+o(h)}$ and the total number of bits is at most $2^{h+o(h)}=2^{o(n)}$.

The desired word equations set the following affine residuals equal to zero.
\[
  E_0=\sum_{j,a}x_{ja}-g,\qquad
  E_j=(U^{\mathsf T}u)_j+\sum_{a\in S_j}(B-D_j a)x_{ja}-B
       \quad(1\le j\le g).
\]
If $E_j=0$, the selector contribution belongs to $[B-Y,B+Y]$. Each summand is greater than $3B/4$ and at most $B$, and $Y<B/4$. Thus exactly one selector is used in this word. Denote its value by $t_j$. The equations then give $U^{\mathsf T}u=U^{\mathsf T}Ut$.

\par\smallskip\noindent\textbf{Testing consistency by one last equation.}
Put $F_\alpha(z)=z^2+p_\alpha(z)$ on the row interval. Every second difference is nonnegative, since a zero-one function has second differences at least $-2$. Define
\[
  E_*=\sum_\alpha\left(F_\alpha(-L_\alpha)+
  \sum_{l=1}^{2L_\alpha}
  [F_\alpha(l-L_\alpha)-F_\alpha(l-1-L_\alpha)]y_{\alpha l}\right)
   -\sum_{j,a}D_j a^2 x_{ja}.
\]
At fixed $u_\alpha$, taking the cheapest prefix minimizes the row cost and gives $F_\alpha(u_\alpha)$. For any selection satisfying the word equations,
\[
 E_*\ \ge\ \|u\|_2^2-\|Ut\|_2^2+\sum_\alpha p_\alpha(u_\alpha)
       =\|u-Ut\|_2^2+\sum_\alpha p_\alpha(u_\alpha).
\]
Indeed $(Ut)^{\mathsf T}(u-Ut)=t^{\mathsf T}U^{\mathsf T}(u-Ut)=0$, so the square on the right is exact. Hence $E_*=0$ forces $u=Ut$ and satisfaction of every clause. Conversely, use the representatives of a satisfying assignment, set $u=Ut$ and select the prefixes. All residuals vanish.

\par\smallskip\noindent\textbf{Packing the residuals.}
This step determines the leading constant. Let $P=1+g+\sum_j|S_j|$ and $R=(g+2)B$. Use the single signed equation
\begin{equation}\label{pack}
  E_0+P\left(\sum_{j=1}^g R^{j-1} E_j+R^g E_*\right)=0 .
\end{equation}
Since $|E_0|<P$, reduction modulo $P$ forces exactly $g$ selectors in total. Now $|E_j|\le Y+(g+1)B<R$ even if they all belong to one word. After division by $P$, successive reductions modulo $R$ force $E_1,\ldots,E_g$ to vanish, leaving $E_*=0$. Negative residuals cause no ambiguity. Conversely any simultaneous solution satisfies~\eqref{pack}. The preliminary count avoids reserving space for exponentially many selectors in every field.

Move the constant to the right, and complement every bit of negative coefficient, adjusting the target accordingly. Drop zero coefficients. Targets outside the attainable interval can be rejected, and zero can be accepted immediately. The sum of the absolute coefficients and constant of each unpacked residual is at most $2^{O(h)}$, since there are $2^{h+o(h)}$ bits of coefficient length $O(h)$. Thus the positive target $T$ satisfies
\[
  \log T\le \log P+g\log R+O(h+\log(g+1))
               \le g(h+o(h))+O(h+\log(g+1))=n+o(n).
\]
All lists and costs can be computed in $2^{o(n)}$ time, also after summing over the leaves.  In particular the target bound is in terms of the number of input variables. The list length may be superpolynomial in $n$. The transfer needs only a fixed polynomial dependence on this list length.

\end{proof}

\par\smallskip\noindent\textbf{Example.}
For two one-bit words use moduli $2$ and $3$. The form $3x-2y$ reads $x$ modulo two and $y$ modulo three. On $(0,0),(0,1),(1,0),(1,1)$ it takes the values $0,-2,3,1$. For the clause $x\lor\neg y$ only $-2$ incurs a penalty among these values. The second row $3x+2y$ cancels the cross term in the sum of the two squares.

\begin{corollary}\label{target}
Under either CNF assumption stated above, there is no deterministic algorithm for Subset Sum in $T^{1-\delta}\poly(p,\log(2T))$ for any fixed $0<\delta<1$, where $p$ is the number of items.
\end{corollary}
\begin{proof}
The total running time on the formulas in Lemma~\ref{sat} would be $2^{(1-\delta)n+o(n)}$. This gives a saving $\delta/2$ for every fixed polynomial clause degree, and also for the specified larger clause limit.
\end{proof}

In particular Proposition~\ref{ssimplies} excludes every fixed saving
in the exponent $r(s+1)$ for fixed $r,s$ under either assumption.
The prefactor $f(r,s)$ is then constant.

\subsection{Prescribed row counts and common matrices}
For a threshold $H$ such as $D$ or $\Lambda$, call a sequence regular when $H$ tends to infinity, consecutive values have ratio $1+o(1)$ and the first tuple crossing any integer threshold $t$ can be found with all parameters specified in $\poly(t)$ time. We require $r+s+\log(ab)=H^{O(1)}$. This includes the balanced sequence and fixed $r,s$ with growing common cap.

\begin{proposition}\label{digitlower}
Under either CNF assumption, on a sequence regular for $D$ with
$D/r\to\infty$, no deterministic feasibility algorithm takes
$2^{(1-\varepsilon)D}\poly(I)$ for fixed $0<\varepsilon<1$.
\end{proposition}
\begin{proof}
Use the multiplier $F=b^sP_s$ from Theorem~\ref{rslb}, whose
output is $F$ times its input. Let $p$ denote the number of items.

\par\smallskip\noindent\textbf{Items and carries.}
Use radix $M=aF$ if $M^r>T$. Delete oversized items. For an item bit $x$, write its digits as $q_iF+d_i$, with $0\le d_i<F$. Partition $[0,F)$ at the $d_i$ and replace the output by $\sum_J y_J$ over the resulting intervals, with $0\le y_J\le |J|$. Since the sum equals $Fx$, every $y_J=|J|x$. Linking row $i$ reads coefficient $q_i+1$ before $d_i$ and $q_i$ thereafter, realizing that digit times $x$. For each adjacent pair of digits add a carry brick with input $c\in[0,p]$, contributing $-aFc$ in the lower row and $c$ in the next. The right-hand sides are target digits. Ordinary addition supplies the carries and the weighted sum of the equations recovers Subset Sum. Concatenating groups of columns and fixing foreign groups to zero gives common matrices with polynomial expansion in the output size.

\par\smallskip\noindent\textbf{Range of the conclusion.}
If $\log a+s\log b+\tfrac12s\log s$ tends to infinity then $rs=o(D)$ and $r\log M=(1-o(1))D$. For large $T$ take the first tuple with $D\ge\lceil(1+\eta)\lceil\log T\rceil\rceil$ for fixed small rational $\eta>0$. By regularity $D=(1+\eta+o(1))\log T$. A $2^{(1-\varepsilon)D}\poly(I)$ algorithm with $(1-\varepsilon)(1+\eta)<1$ contradicts Corollary~\ref{target}. In particular this covers $r\log r=o(\Lambda)$. The per-row growth condition matters when $D$ alone is used.

\end{proof}

\begin{proof}[Proof of the feasibility assertion of Theorem~\ref{balanced}]
Let $j=\lceil\log k\rceil$. Use $2j$ rows for repeated doubling,
each step given by $v'=v$ and $v''=v+v'$. The remaining $k-2j$
rows implement the multiplier $F'=P_{k-2j}$ at unit cap.
Use radix $F'$ for sufficiently large $k$. An item bit $x$ feeds the
doubling chain. In its brick the multiplier output is split into $k$
variables capped at the digits of the item and one unused variable
capped at $2^j F'$ minus their sum. This is nonnegative since $2^j\ge k$.
All are zero at $x=0$ and all saturate at $x=1$.

To keep identical matrices, the multiplier input is the last doubled
value plus a sum of $k-1$ possible carry inputs. Its output is the
sum of the item variables, the unused variable and $k-1$ possible carry
outputs. For carry $i$ disable the item bit and item outputs and enable
only pair $i$. The input contributes $+c$ to row $i+1$ and the output
contributes $-F'c$ to row $i$. For an item disable all carry pairs.
All disabling uses zero bounds. The single multiplier needs $O(k)$
columns and all entries belong to $\{-1,0,1\}$.
Since $k\log F'=(1/2+o(1))k^2\log k$, choose the first sufficiently
large $k$ with $\tfrac12 k^2\log k\ge (1+\eta)\lceil\log(T+1)\rceil$.
The ratio of consecutive thresholds tends to one. For small fixed
$\eta>0$ the digits suffice and the proposed saving would contradict
Corollary~\ref{target}. Bounded targets can be handled directly.
\end{proof}

\subsection{An order bound and a strictly convex objective}
\begin{proposition}[Row Clique]\label{introrow}
Suppose no deterministic $2^{o(p\log p)}$ algorithm decides whether
a simple graph on $[p]\times[p]$ contains a clique meeting each row, where $[p]=\{1,\ldots,p\}$.
Then no regular sequence for $\Lambda$ admits deterministic feasibility
in $2^{o(\Lambda)}\poly(I)$, even for $I=\Lambda^{O(1)}$.
\end{proposition}
\begin{proof}
Indeed choose the first tuple crossing $C p\log p$ in $\Lambda$, for a sufficiently large absolute constant $C$. If $\frac12r\log r\ge\Lambda/2$, there are enough linking rows for the $O(p)$-row binary feasibility reduction of \cite[Theorem 4, proof]{JS}. Put the variables in one brick and pad unused rows. Otherwise $D>\Lambda/2$. Here $D/r\to\infty$ along this branch, since bounded $D/r$ would bound $r$ as well. Hence $r\log(aF)=(1-o(1))D$.

To see that this suffices, make one item per vertex and cross-row edge. Use four digits per row. A vertex of label $u$ contributes $(1,0,(p-1)(p-u),(p-1)(p^2-u^2))$ there. An edge contributes $(0,1,v,v^2)$ at either endpoint with its label $v$. Target $(1,p-1,(p-1)p,(p-1)p^2)$ in each row. A radix exceeding all digit totals is polynomial in $p$. At each selected label $u$, the endpoint labels have $\sum (v-u)^2=0$. Hence all selected edges join selected vertices, and degree $p-1$ forces the clique. The converse is immediate. The target has $O(p\log p)$ bits, so the item and carry construction of Proposition~\ref{digitlower} applies. Both branches are polynomial constructions and lead to the stated contradiction. This argument yields no sharp leading constant.

\end{proof}
\begin{proposition}[Squared distance with a supplied feasible point]\label{introstrict}
All feasibility exclusions above hold for minimizing squared Euclidean
distance to an integral vector on a system with a known feasible point.
Common matrices are preserved with $O(r+s)$ additional columns per brick.
\end{proposition}
\begin{proof}
Write any constructed feasibility system as $Mx=b'$, $\ell\le x\le u$, with integer $x$. Start at $\ell$ and let $\rho=b'-M\ell$. For every nonzero residual add a slack $z_i\in[0,|\rho_i|]$ with column $\operatorname{sign}(\rho_i)e_i$, initialized to $|\rho_i|$. Each local slack belongs to its brick. All linking slacks can share an extra brick with zero local entries. Thus the enlarged instance has a known feasible point. For common matrices provide both signs of all unit columns in every brick, fixing unused variables to zero. This uses $O(r+s)$ additional columns per brick and keeps the balanced width $O(k)$.

Put $K=1+\sum_j\max(\ell_j^2,u_j^2)$ and minimize the separable strictly convex quadratic
\[
                        \sum_j x_j^2+K\sum_i z_i^2 .
\]
An optimum below $K$ exists exactly when the original instance is feasible. A single nonzero integer slack already costs at least $K$, and every solution with zero slacks costs at most $K-1$. The bit length of $K$ is polynomial in the instance size. One may even minimize an unweighted squared distance by replacing $Kz_i^2$ by $(z_i+K)^2$ and increasing the comparison threshold by the constant $\sum_i K^2$. This proves the final statement of Theorem~\ref{balanced}.

\end{proof}
\section{Comparison of the exponents}\label{comparison}
\running{Comparison}
For a common bound $\Delta$ put
\[
 \mathcal L_\Delta=r(s+1)\log\Delta+\tfrac12rs\log s+\tfrac12r\log r.
\]
Let $M$ denote the parameter factor of the indicated implementation. The estimates below compare logarithms. The constants in the upper bounds are absolute.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Row counts & Upper bound on $\log M$ & Source\\
\midrule
$r\le s$ & $O((1+\mathcal L_\Delta)e_{r+s})$ & Theorem~\ref{rsmain}, single base\\
$r\ge s$ & $O((1+\mathcal L_\Delta)e_r^2)$ & Theorem~\ref{rssepthm}\\
$r=s=k$ & $O((1+\mathcal L_\Delta)e_k)$ & Theorem~\ref{firstresult}\\
\bottomrule
\end{tabular}
\end{center}
For the first line, $\log V=O(\log(2+s)+\log\Delta)$. For the second, inserting the two sums of row logarithms in~\eqref{rssepbound} avoids multiplying $rs$ by $\log r$ when $s$ is small. If the two row counts are equal, one can use the basic search directly. At $r=s=k$ and $\Delta=1$ the leading term of the conditional threshold is $\tfrac12 k^2\log k$. At fixed $s$ and $\Delta=1$ it is $\tfrac12 r\log r$. At fixed $r$ and $\Delta=1$ it is $\tfrac12rs\log s$. The last case uses the sequence formulation of Theorem~\ref{rslb}.

The analysis identifies two contributions to the extra factors. The comparison of successive resolutions uses a growing power in~\eqref{twovol}. In the implementation for many linking rows, the transfer of counts in~\eqref{zclose} introduces a further dependence on the number of resolutions. For our search, an improvement to $f(r,s)\Delta^{O(rs)}+\poly(I)$ would have to control the coefficient dependence of both estimates or replace the corresponding steps. The conditional reduction leaves this possibility open.

\paragraph{Additive and multiplicative bounds.}
The additive conversion in Section~\ref{intro} preserves the order of the exponents above. It need not preserve a leading constant. More generally, if $t>d>0$, then
\[
             M I^d\le M^{t/(t-d)}+I^t
\]
by weighted arithmetic--geometric mean. Conversely, for $M,I\ge1$ a bound of $M+I^d$ implies a bound of $2M I^d$. Thus the conditional exclusion in Theorem~\ref{rslb} also applies to the corresponding additive expression with any fixed input degree. Proposition~\ref{ssimplies} states the direct consequence for a common coefficient bound independently of that hypothesis.

\section*{Use of AI}
ChatGPT was used in developing the arguments and preparing this manuscript.

\clearpage
\running{References}
\phantomsection

\end{document}